\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{longtable}
\usepackage[margin=1.25in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={The Esperet-Hendrey-Lagoutte-Marseloo-Norin-Steiner (2025) flow reconfiguration problem has a positive answer},pdfauthor={Dave Goel},
  pdfkeywords={nowhere-zero flows, flow reconfiguration, abelian groups}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gam}{\Gamma}                      %
\newcommand{\quo}[1]{\overline{#1}}            %
\newcommand{\Sig}{\Sigma}                      %
\newcommand{\SigA}{\Sigma_A}                   %
\newcommand{\SigB}{\Sigma_B}                   %
\newcommand{\lift}{\gamma}                     %
\newcommand{\Fl}{F}                            %
\newcommand{\Ik}[1][k]{I_{#1}}                 %
\newcommand{\Mk}[1][k]{M_{#1}}                 %
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}                 %
\newcommand{\len}{\ell}                        %
\newcommand{\thr}[1]{P_{#1}}                   %
\newcommand{\HP}{H_P}                          %
\newcommand{\Deps}{D_{\eps}}                   %
\newcommand{\Te}{T^{e}}                        %
\newcommand{\Tg}{T^{g}}                        %
\newcommand{\red}{\mathrm{red}}                %
\newcommand{\Lam}{\Lambda}                     %
\newcommand{\PL}[1]{P(#1)}                     %
\newcommand{\RI}{\textup{(R1)}}
\newcommand{\RIm}{\textup{(R1$^-$)}}
\newcommand{\RII}{\textup{(R2)}}
\newcommand{\RIII}{\textup{(R3$^*$)}}
\newcommand{\AV}{\textup{(AV)}}
\newcommand{\AVpp}{\textup{(AV$''$)}}
\newcommand{\Hone}{\textup{(H1)}}
\newcommand{\Htwo}{\textup{(H2)}}
\newcommand{\Czero}{\textup{(C0)}}
\newcommand{\Cone}{\textup{(C1)}}
\newcommand{\Ctwo}{\textup{(C2)}}
\newcommand{\Cthree}{\textup{(C3)}}
\newcommand{\Cfour}{\textup{(C4)}}
\newcommand{\condS}{\textup{(S)}}
\newcommand{\condNR}{\textup{(NR)}}
\newcommand{\condLone}{\textup{(L1)}}
\newenvironment{condlist}[1]{\begin{list}{}{%
  \settowidth{\labelwidth}{\textup{#1}}\setlength{\labelsep}{0.5em}%
  \setlength{\leftmargin}{\labelwidth}\addtolength{\leftmargin}{\labelsep}%
  \setlength{\itemsep}{2pt}\setlength{\topsep}{4pt}\setlength{\parsep}{2pt}\setlength{\listparindent}{0pt}}}%
  {\end{list}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{criterion}[theorem]{Criterion}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\newcommand{\F}{\mathbb F}

\setlist{}

\begin{document}

\title[Flow reconfiguration: one modulus]{The Esperet--Hendrey--Lagoutte--Marseloo--Norin--Steiner (2025) flow reconfiguration problem has a positive answer}
\author{Dave Goel}
\thanks{A preprint of this paper is Part~I of the paper \emph{Flow reconfiguration with one modulus for all graphs, Cereceda's conjecture for bipartite 2-degenerate graphs, and other miscellanea}; its section, theorem and table numbers are the same as here. It is available at
\url{https://hexagonmath.org/2611.00520}\nopunct}
\dedicatory{\upshape\footnotesize First version: October 9, 2026. This version: November 27, 2026.}

\gdef\fnone{\raggedright This is an expanded version of the following focused version~\cite{GoelFocused}: \url{https://hexagonmath.org/2611.01150}\spacefactor=3000 }

\begin{abstract}
For a finite multigraph $G$ and an integer $k\ge 2$, let $M_k(G)$ be the graph on the nowhere-zero
$\mathbb{Z}_k$-flows of $G$, and $I_k(G)$ the graph on the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ on every
edge; two flows are adjacent if the support of their difference is a cycle. We prove that $M_k(G)$ and $I_k(G)$ are
connected for every finite bridgeless loopless multigraph $G$ if $k=40$, if $k=48$, or if $k$ is a multiple of $4$ with
$k\ge 52$. This gives a positive answer to Problem~1.2 of Esperet, Hendrey, Lagoutte, Marseloo, Norin and Steiner. The same holds for
$k=66$, for every prime power $p^N$ with $N\ge 6$, and for a set of moduli of natural density one; these results do not
cover every $k\ge 40$. For one fixed graph $G$ it holds for every $k$ above a bound that depends on $G$, primes
included. The main tool is a master theorem for a finite abelian group $\Gamma$ with a subgroup $B$ and a set of
steps. It gives the connectivity of the flow graph $F(G,\Gamma)$ for every finite abelian group $\Gamma$ that is not
cyclic of prime-power order and has a subgroup of order at least $4$ and index at least $10$, for example every
abelian group of order $40$.\footnotemark[1]
\end{abstract}


\maketitle\footnotetext[1]{\fnone}

\setcounter{section}{-1}

\section{Introduction}\label{a0:sec}

The table compares the main results with the best results known before this paper; the notation is fixed below.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\toprule
New result & Best result before this paper\\
\midrule
\emph{One modulus for all graphs:} $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless multigraph
$G$ if $k=40$, $k=48$, or $k$ is a multiple of $4$ with $k\ge 52$ (Theorem~\ref{thm:bases}). This answers Problem~1.2
of~\cite{EHLMNS}.
& $\Ik(G)$ is connected for a modulus $k$ that depends on $G$ \cite{EHLMNS}; $\Mk(G)$ is connected for every $k$ above a
bound of the order of $10^{694}$ \cite{EHLMNS}.\\
\addlinespace
\emph{Groups:} $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$ if $\Gam$ is not cyclic of
prime-power order and $|\Gam|$ has a divisor $d$ with $4\le d\le|\Gam|/10$; for example for every abelian group of
order $40$ (Theorem~\ref{thm:G10}).
& $\Gam=\F_2^8$, of order $256$, and every abelian group $\Gam$ of order above a bound of the order of $10^{694}$
\cite{EHLMNS}.\\
\addlinespace
\emph{One graph:} for a fixed $G$, $\Mk(G)$ and $\Ik(G)$ are connected for every $k\ge 40$ if $G$ has at most $149$
vertices, or at most $189$ edges, or no cycle with more than $39$ edges (Section~\ref{a10:sec}).
& $\Ik(G)$ is connected for a modulus $k$ that depends on $G$ \cite{EHLMNS}.\\
\bottomrule
\end{tabular}
\end{center}

\noindent The new results are the following.
\begin{itemize}
\item \emph{One modulus for all graphs}: $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless
 multigraph $G$ if $k=40$, $k=48$, or $k$ is a multiple of $4$ with $k\ge 52$ (Theorem~\ref{thm:bases}, proved in
 Section~\ref{a9:sec} from the cases proved in Sections~\ref{a5:sec}, \ref{a6:sec} and~\ref{a7:sec}). Before, $\Ik(G)$ was known to be connected only for a modulus that depends
 on $G$, and Problem~1.2 of~\cite{EHLMNS} asked for one modulus for all graphs.
\item \emph{Further moduli}: $k=66$ (Corollary~\ref{cor:k66}, Section~\ref{a5:sec}); every prime power $p^N$ with
 $N\ge 6$ (Theorem~\ref{thm:pp}, Section~\ref{a7:sec}); every $k$ that is not a prime power and has at least four prime
 factors, counted with multiplicity, except $24$, $36$ and $54$ (Theorem~\ref{thm:omega4}, Section~\ref{a9:sec}); a set
 of moduli of natural density one (Corollary~\ref{cor:density}). Before, no modulus was known for $\Ik(G)$ for all
 graphs, and for $\Mk(G)$ only those above a bound of the order of $10^{694}$ \cite{EHLMNS}.
\item \emph{Groups}: $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$, loops allowed, if $\Gam$ is
 not cyclic of prime-power order and $|\Gam|$ has a divisor $d$ with $4\le d\le|\Gam|/10$ (Theorem~\ref{thm:G10},
 proved in Section~\ref{a4:sec}). Before, this was known for $\F_2^8$ and for orders above a bound of the order of
 $10^{694}$ \cite{EHLMNS}; whether the order $2^8$ can be improved was one of the two main questions left open
 there. Every abelian group of order $40$ works.
\item \emph{One graph}: for a fixed $G$, the results go from a base $k_0$ to every $k\ge k_0$, prime $k$ included; for
 example every $k\ge 40$ if $G$ has at most $149$ vertices, or at most $189$ edges, or no cycle with more than $39$
 edges, or if $G$ is connected with diameter at most $3$ (Section~\ref{a10:sec}, Table~\ref{a0:tab:graph}).
\end{itemize}

\subsection*{The problem}

Let $G$ be a finite multigraph and $k\ge 2$ an integer. A \emph{nowhere-zero $\Z_k$-flow} of $G$ gives every
edge a non-zero element of $\Z_k$, with conservation at every vertex; an \emph{integer $k$-flow} gives every
edge an integer $F(e)$ with $1\le|F(e)|\le k-1$, with conservation at every vertex. The reconfiguration
graphs $\Mk(G)$ and $\Ik(G)$ have these flows as their vertices; two flows are adjacent if their difference
is $\lambda\chi_C$ for a cycle $C$ of $G$ and a non-zero $\lambda$, that is, if the support of the
difference is a cycle. For a finite abelian group $\Gam$ the graph $\Fl(G,\Gam)$ is defined in the same way,
and $\Mk(G)=\Fl(G,\Z_k)$. The exact definitions are in Section~\ref{a1:sec}. A graph with a bridge has no
nowhere-zero flow, so the graphs $G$ of interest are the bridgeless ones.

These graphs are studied by Esperet, Hendrey, Lagoutte, Marseloo, Norin and Steiner~\cite{EHLMNS}. Their
Problem~1.2 asks whether there is \emph{one} integer $k$ such that $\Ik(G)$ is connected for every
$2$-edge-connected graph $G$; they prove that $\Ik(G)$ is connected for a modulus $k$ that depends on $G$.
For groups they prove that $\Fl(G,\F_2^8)$ is connected for every $2$-edge-connected graph $G$ \textup{(}$\F_2^m$ is
the elementary abelian group of order $2^m$\textup{)}, and that
$\Fl(G,\Gam)$ is connected for every abelian group $\Gam$ whose order is at least an explicit bound of the
order of $10^{694}$; they also show that the modulus $5$ fails. \textup{(}In~\cite{EHLMNS} the graphs $\Ik(G)$
and $\Mk(G)$ are $\mathcal{F}(G,k)$ and $\mathcal{F}(G,\Z_k)$.\textup{)} Their
Problem~2.6 asks whether the connectivity of $\Mk(G)$ implies the connectivity of $\Ik(G)$; Cranston, Li,
Su, Wang and Xu~\cite{CLSWX} conjecture that $\Ik(G)$ is connected if and only if $\Mk(G)$ is connected.

\subsection*{The results}

All results below are for every finite bridgeless loopless multigraph $G$; $G$ need not be connected. ``$k$
is reached'' means: one of the results of this paper applies to $k$ \textup{(}in Section~\ref{a9:sec}: $k$ is
\emph{covered}, Definition~\ref{a9:def:covered}\textup{)}; then $\Mk(G)$ and $\Ik(G)$ are connected for every
such $G$.

\begin{condlist}{(6)}
\item[\textup{(1)}] \emph{The bases} \textup{(}Theorem~\ref{thm:bases}\textup{)}. $k=40$, $k=48$ and every
  multiple $k$ of $4$ with $k\ge 52$ are reached. In particular $k=40$ gives a positive answer to
  Problem~1.2 of~\cite{EHLMNS}.
\item[\textup{(2)}] \emph{Further moduli.} $k=66$ (Corollary~\ref{cor:k66}); every prime power $k=p^N$ with
  $N\ge 6$ (Theorem~\ref{thm:pp}); every product $k=ab$ of two coprime \emph{admitted factors}, that is
  integers $a$, $b$ each of which is at least $43$ or a product $de$ with $d\ge 4$, $e\ge 7$
  (Corollary~\ref{cor:enlarged}): so every multiple of $1120$, every $pq$ with different primes
  $p,q\ge 43$, and every $p^2q$ with different primes $p\ge 7$, $q\ge 43$; every $k$ that is not a prime
  power and has at least four prime factors, counted with multiplicity, except $24$, $36$ and $54$
  (Theorem~\ref{thm:omega4}); every $k=2p^3$ with a prime $p\ge 5$ (Proposition~\ref{prop:2p3}); and every
  $k$ to which Criterion~\ref{crit:F10} applies.
\item[\textup{(3)}] \emph{Exactly which $k$ these results reach} \textup{(}Corollary~\ref{a9:cor:table},
  Proposition~\ref{prop:omega3}\textup{)}, by the number $\Omega(k)$ of prime factors with multiplicity:
  see Table~\ref{a0:tab:omega}. The reached moduli have natural density~$1$
  \textup{(}Corollary~\ref{cor:density}\textup{)}. Up to $100$ they are $40$, $48$, $52$, $56$, $60$, $64$,
  $66$, $68$, $72$, $76$, $78$, $80$, $84$, $88$, $90$, $92$, $96$, $100$.
\item[\textup{(4)}] \emph{One graph} \textup{(}Section~\ref{a10:sec}\textup{)}. For a fixed $G$ the
  results go from a base $k_0$ to every $k\ge k_0$, prime $k$ included: see Table~\ref{a0:tab:graph}. For
  example, $\Mk(G)$ and $\Ik(G)$ are connected for every $k\ge 40$ if $G$ has at most $149$ vertices, or at
  most $189$ edges, or no cycle with more than $39$ edges, or if $G$ is connected with diameter at most~$3$.
\item[\textup{(5)}] \emph{Groups} \textup{(}Theorem~\ref{thm:G10}\textup{)}. If $\Gam$ is not cyclic of
  prime-power order and $|\Gam|$ has a divisor $d$ with $4\le d\le|\Gam|/10$, then $\Fl(G,\Gam)$ is
  connected for every finite bridgeless multigraph $G$, loops allowed; the least such orders are $40$,
  $44$, $48$, $50$. The final remarks of~\cite{EHLMNS} name two main questions left open there: Problem~1.2, and
  whether the order $2^8=256$ of the group $\F_2^8$ in the positive answer to their Problem~1.4 can be improved.
  Item~\textup{(1)} answers the first, and this theorem answers the second: every abelian group of order $40$ works.
  By \cite[Corollary~13.2]{GoelS1}, so does every abelian group of order $32$ whose exponent divides $4$.
\item[\textup{(6)}] \emph{Loops.} Every $k$ of \textup{(1)} and \textup{(2)} is reached through
  Theorem~\ref{thm:Z} or through Theorem~\ref{thm:twocoord}, and part~(a) of these two theorems gives the
  connectivity of $\Mk(G)$ also for every finite bridgeless multigraph $G$ with loops.
\end{condlist}

\noindent\emph{Open cases.} For all graphs, the moduli that are not reached include those from $6$ to $39$, those
from $41$ to $47$, and the primes from $7$ on \textup{(}Remark~\ref{a9:rem:notcovered}\textup{)}; the modulus $5$
fails~\cite{EHLMNS}. Table~\ref{a0:tab:omega} gives exactly which moduli are reached. For the modular graph alone more is known: by the theorem of~\cite{EHLMNS} for large groups, $\Mk(G)$ is
connected for every $k$ above a bound of the order of $10^{694}$, primes included; by~\cite{GoelM2}, for every $k\ge 3024$. For $k=44$
the group theorem gives the connectivity of $\Mk[44](G)$ for every bridgeless $G$; the connectivity of
$\Ik[44](G)$ is a case of Problem~2.6 of~\cite{EHLMNS}. Section~\ref{a11:sec} explains where
the method stops, and Section~\ref{a12:sec} lists open problems.

\begin{table}[ht]
\centering\small
\caption{The moduli $k$ for which this paper proves that $\Mk(G)$ and $\Ik(G)$ are connected for every finite
bridgeless loopless multigraph $G$ \textup{(}Corollary~\ref{a9:cor:table}; ``covered'' in Definition~\ref{a9:def:covered}\textup{)}.}\label{a0:tab:omega}
\begin{tabular}{@{}p{0.30\textwidth}p{0.62\textwidth}@{}}
\hline
\rule{0pt}{2.4ex}$k$ & reached exactly when\\[1pt]
\hline
\rule{0pt}{2.4ex}prime power $p^e$ & $e\ge 6$ \textup{(}no prime\textup{)}\\
$pq$, $p\ne q$ primes & $p\ge 43$ and $q\ge 43$\\
$\Omega(k)=3$, not a prime power & Proposition~\ref{prop:omega3}: $p^2q$ by the rules $(\alpha)$, $(\beta)$,
  $(\gamma)$ there; every odd $pqr$ except $105$; every $2pq$ except $30$, $42$, $70$, $110$, $182$, $286$,
  $506$, $646$, $1406$, $1798$\\
$\Omega(k)\ge 4$, not a prime power & $k\notin\{24,36,54\}$\\[1pt]
\hline
\end{tabular}
\end{table}

\begin{table}[ht]
\centering\small
\caption{One graph $G$ \textup{(}finite, bridgeless, loopless\textup{)}: the moduli $k$ for which this paper
proves that $\Mk(G)$ and $\Ik(G)$ are connected. $c(G)$ is the number of edges of a longest cycle, $n$ the number of vertices.}
\label{a0:tab:graph}
\begin{tabular}{@{}p{0.50\textwidth}p{0.24\textwidth}p{0.16\textwidth}@{}}
\hline
\rule{0pt}{2.4ex}condition on $G$ & every $k$ with & where\\[1pt]
\hline
\rule{0pt}{2.4ex}none & $k\ge\max(48,c(G)+4)$ & Cor.~\ref{cor:pergraph}\\
$c(G)\le 39$ & $k\ge 40$ & Cor.~\ref{cor:pergraph}\\
at most $189$ edges \textup{(}at most $235$ edges\textup{)} & $k\ge 40$ \textup{(}$k\ge 48$\textup{)} &
  Cor.~\ref{cor:C189}\\
at most $149$ vertices \textup{(}at most $187$ vertices\textup{)} & $k\ge 40$ \textup{(}$k\ge 48$\textup{)} &
  Cor.~\ref{cor:N149}\\
$n\ge 150$ vertices & $k\ge 2n/\ln n+4$ & Cor.~\ref{cor:N149}\\
every edge on a cycle with at most $8$ edges & $k\ge 40$ & Cor.~\ref{cor:SC1}\\
connected, diameter at most $3$ & $k\ge 40$ & Cor.~\ref{cor:diam}\\
all edges but at most $40$ on cycles with at most $8$ edges & $k\ge 40$ & Cor.~\ref{cor:SC2}\\[1pt]
\hline
\end{tabular}
\end{table}

\subsection*{The method}

\emph{From groups to integers.} A non-zero element $z$ of $\Z_k$ is \emph{liftable} if, for every loopless $G$
and every move $f\to f+z\chi_C$ of $\Mk(G)$, all integer lifts of the two flows lie in one component of
$\Ik(G)$.
Section~\ref{a1:sec} shows that $\pm 1$, $\pm 2$ and $\pm q$ for every divisor $q<k$ of $k$ are liftable,
and that $cz$ is liftable with $z$ if the unit $c$ is $1$ modulo both factors of a factorization of $k$
\textup{(}so $\pm(1+2p)$ is liftable for $k=4p$\textup{)}. Integer lifts exist, and the lifts of one flow
are joined in $\Ik(G)$. So if any two nowhere-zero $\Z_k$-flows are joined by moves whose steps are
liftable, then $\Ik(G)$ is connected \textup{(}Theorem~\ref{thm:Z}\textup{)}.

\emph{The master theorem} \textup{(}Section~\ref{a3:sec}\textup{)}. Let $\Gam$ be a finite abelian group,
$B$ a subgroup, $A=\Gam/B$, and $\Sig=-\Sig$ a set of non-zero elements of $\Gam$, the \emph{steps}.
Theorem~\ref{thm:master} says: if the steps join the elements of $A$ after the deletion of any $6$
elements \RI, join the elements of $B$ after the deletion of any $2$ elements \RII, join the non-zero
elements of $\Gam$ \RIII, if an averaging condition \AVpp{} holds, and if $|A|\ge 10$ and $|B|\ge 4$
\textup{(}Corollary~\ref{cor:i}; more precisely, $|A|\ge 8$ and certain counts\textup{)}, then any two
nowhere-zero $\Gam$-flows of a bridgeless multigraph are joined by moves with steps in $\Sig$. The proof
is an induction on the number of vertices. Loops are handled by \RIII{}, and a cut with two edges by a
contraction. In a $3$-edge-connected graph, \AVpp{} leads to a flow whose $A$-coordinate has no zero on a
\emph{good subgraph} $H$: a cycle with at most $5$ edges, or a subdivision of a $3$-edge-connected graph
$H_0$ in which every edge becomes a path with at most $3$ edges. Such an $H$ exists in every loopless graph with
$n\ge 3$ vertices and more than $(4/3)\,n-2$ edges \textup{(}Section~\ref{a2:sec}\textup{)}. The graph
$G/H$ is smaller, and each of its moves is lifted to moves of $G$ that keep the $A$-coordinate non-zero on
$H$ \textup{(}Lemma~\ref{lem:L2}\textup{)}. For this, every block of $H_0$ is expanded to a truncated cubic graph; their union is $Q$, and
the well-colouring lemma of the appendix \textup{(}Lemma~\ref{app:wellcolouring}, one of the two facts of
Jaeger, Linial, Payan and Tarsi~\cite{JLPT} that the appendix proves\textup{)} gives a \emph{frame} of $H$: a
spanning forest of $Q$, with a tree in every component, whose edges come in pairs, and one \emph{official cycle}
for every pair. The $A$-flows of $Q$ are combinations of the official cycles; the coefficients are chosen in
reverse order to avoid lists of forbidden values \textup{(}the reverse choice\textup{)}, and they are changed
one step at a time inside the allowed flows \textup{(}the walk lemma\textup{)}. A thread has at most $3$
edges, so a list has at most $3$ values; the largest count is $9<|A|$, and in $B$ it is $3<|B|$. This is
where $|A|\ge 10$ and $|B|\ge 4$ come from, hence the bound $k=ab\ge 40$.

This scheme of extraction and contraction follows~\cite[Section~6, in particular Lemmas~6.1
and~6.14]{EHLMNS}: the averaging that finds the subgraph, and the preparation of the flow on it before a move
of the contracted graph is lifted; their Section~6.2 also brings in the closure theory of~\cite{JLPT}. What we
add is the quotient $\Gam/B$ with a prescribed set of steps, the counts for the avoidance and for the
averaging, and the double step of Section~\ref{a6:sec}; together with the liftable steps of
Section~\ref{a1:sec} this gives the results on integer flows.

\emph{Averaging} \textup{(}Section~\ref{a4:sec}\textup{)}. If $\Gam=\Gam_1\times\Gam_2$ with both factors
non-trivial, and the steps generate both factors, then random changes of one coordinate on the support of
the other make the value of every edge almost uniform. So some flow has at most $m/9$ edges where the
$A$-coordinate is $0$, if $(|B|-1)/(|\Gam|-1)<1/9$ \textup{(}Lemma~\ref{lem:AVG}\textup{)}; with the count of
the edges this gives a good subgraph.

\emph{The moduli.} For $k=40=10\cdot 4$ the steps are $\pm 1$, $\pm 2$ and $\pm q$ for the divisors $q$; modulo
$10$ they miss only $\pm 3$, which an elementary lemma allows; and $\Z_{40}=\Z_8\times\Z_5$
\textup{(}Section~\ref{a5:sec}; $48$ and $66$ in the same way, and Criterion~\ref{crit:F10} in
general\textup{)}. For $k=4p$ the steps modulo $p$ are only $\pm 1$, $\pm 2$, $\pm 4$, and six deletions can
isolate a value, so \RI{} fails. The frame form of the master theorem \textup{(}Theorem~\ref{thm:masterframe}\textup{)}
needs \RI{} only with five deletions, which holds by the theorem of Cauchy and Davenport \textup{(}and
Vosper's theorem shows that six deletions can only isolate one value\textup{)}, and
replaces the walk lemma by a walk with \emph{double steps} that pass an isolated value; one of four choices
\textup{(}two routes, and the two lifts $\pm 1$, $\pm(1+2p)$ of the step $\pm 1$\textup{)} works, by a parity
argument in $B=\Z_4$ \textup{(}Section~\ref{a6:sec}\textup{)}. A cyclic group of prime-power order is not a
product, so for $k=p^N$ the averaging is replaced by a flattening of the $p$-adic valuations of the values
\textup{(}Section~\ref{a7:sec}\textup{)}. For two coprime factors $a$, $b$, moves that change one residue on
a cycle where the other residue has no zero lift to integers whatever their step
\textup{(}Section~\ref{a8:sec}\textup{)}. Section~\ref{a9:sec} puts the moduli together.

\emph{One graph} \textup{(}Section~\ref{a10:sec}\textup{)}. If $\Ik[k-1](G)$ is connected and every flow of
$\Ik(G)$ is joined to a flow without the value $\pm(k-1)$, then $\Ik(G)$ is connected. This step from
$k-1$ to $k$ is made under a bound on the longest cycle, on the number of edges, on the number of vertices,
or on the lengths of short cycles, starting at a base.

\subsection*{Related results}

Part~II of the preprint~\cite{GoelS1}, whose Part~I is this paper, is mainly about groups of exponent $2$ or $4$,
with the moves and the graphs $\Fl(G,\Gam)$ of this paper. Its main theorem \cite[Theorem~13.1]{GoelS1}
is a binary form of the master theorem: if a subgroup $B$ of $\Gam$ and $A=\Gam/B$ satisfy $2B=0$, $2A=0$,
$|B|\ge 4$, $|A|\ge 8$ and $(|B|-1)/(|\Gam|-1)\le 1/9$, then $\Fl(G,\Gam)$ is connected for every finite
bridgeless multigraph $G$. Its proof uses the extraction and the frames of this paper \textup{(}Section~\ref{a2:sec}
and the appendix\textup{)} and the estimate of Remark~\ref{rem:avground} \textup{(}from the proof of
Lemma~\ref{lem:AVG}\textup{)}, which also covers the ratio $1/9$. So
$\Fl(G,\Gam)$ is connected for every finite abelian group $\Gam$ whose exponent divides $4$ and whose order is
at least $32$ \cite[Corollary~13.2]{GoelS1}; at order $32$ these groups are $\F_2^5$,
$\Z_4\times\F_2^3$ and $\Z_4^2\times\Z_2$, which item~\textup{(5)} does not reach. Part~II of~\cite{GoelS1} also
proves, independently of this paper and with the tree-packing theorem of Nash-Williams and Tutte, that
$\Fl(G,\F_2^m)$ is connected for every $4$-edge-connected multigraph $G$ and every $m\ge 3$
\cite[Theorem~13.3]{GoelS1}; and that $\Fl(G,\F_2^3)$ and $\Fl(G,\F_2^4)$ are connected if every component of the
finite bridgeless multigraph $G$ has at most $44$, respectively $19022$, vertices of odd degree
\cite[Theorems~22.1 and~28.6]{GoelS1}. The paper~\cite{GoelM2} proves that $\Fl(G,\Gam)$ is connected for every
finite bridgeless multigraph $G$ and every finite abelian group $\Gam$ of order at least $3024$. No proof in this
paper uses these results.

\subsection*{Organization}

Section~\ref{a1:sec}: conventions, integer lifts, liftable steps. Section~\ref{a2:sec}: good subgraphs, the
truncated cubic reduction, threads, frames and official cycles. Section~\ref{a3:sec}: step systems, the
master theorem and its integer form. Section~\ref{a4:sec}: averaging in a product, and the group theorem.
Sections~\ref{a5:sec}--\ref{a9:sec}: the moduli. Section~\ref{a10:sec}: one graph.
Section~\ref{a11:sec}: limits of the method. Section~\ref{a12:sec}: open problems. The appendix proves the closure lemma
of Jaeger, Linial, Payan and Tarsi and the other facts from their paper that this paper uses. The results for $k=40$, $48$ and $66$, and so the answer to
Problem~1.2 of~\cite{EHLMNS}, use only Sections~\ref{a1:sec}--\ref{a5:sec} and the appendix.

\subsection*{Theorems quoted from the literature}

The proofs of Sections~\ref{a1:sec}--\ref{a10:sec} use the following theorems from the literature, in the form
stated here, and no other ones.
Standard facts are used without a reference: the Chinese remainder theorem; a finite abelian group is a
direct product of cyclic groups of prime-power order and has a subgroup of every order that divides its
order; blocks of a graph. Some published results are proved again, in the form that is used: Tutte's lifting
theorem \textup{(}Corollary~\ref{cor:lifting}; \cite[Theorem~2.3]{EHLMNS}\textup{)}, the connected fibres
\textup{(}Lemma~\ref{lem:fibres}; \cite[Lemma~5.5]{EHLMNS}\textup{)}, the extraction lemma
\textup{(}Lemma~\ref{lem:extraction}; \cite[Lemma~6.1]{EHLMNS}\textup{)}, the closure lemma
of~\cite{JLPT} \textup{(}Lemma~\ref{app:closure}\textup{)}, the signed cycle decomposition
\textup{(}Lemma~\ref{lem:cycledec}~(b)\textup{)}, and the potential of a cost function without negative
cycles \textup{(}Lemma~\ref{lem:N1}\textup{)}.

\begin{theorem}[Seymour~\cite{Seymour}; Tutte~\cite{Tutte}]\label{q:flows}
Every bridgeless multigraph, loops allowed, has a nowhere-zero flow with values in any abelian group of
order at least $6$.
\end{theorem}

\noindent Used in the proof of Theorem~\ref{thm:master} \textup{(}the target flow\textup{)} and of
Theorem~\ref{thm:twocoord}.

\begin{theorem}[Cauchy--Davenport \cite{Cauchy,Davenport}]\label{q:CD}
Let $p$ be a prime, and let $U_1$ and $U_2$ be non-empty subsets of $\Z_p$. Then
\[
  |U_1+U_2|\ \ge\ \min\{\,p,\ |U_1|+|U_2|-1\,\},\qquad\text{where } U_1+U_2=\{\,u_1+u_2 : u_1\in U_1,\ u_2\in
  U_2\,\}.
\]
\end{theorem}

\noindent Used in Lemma~\ref{lem:sevensteps} and Lemma~\ref{lem:V}.

\begin{theorem}[Vosper~\cite{Vosper}]\label{q:vosper}
Let $p$ be a prime, and let $U_1$, $U_2$ be subsets of $\Z_p$ with $|U_1|\ge 2$, $|U_2|\ge 2$ and
$|U_1+U_2|=|U_1|+|U_2|-1\le p-2$. Then $U_1$ and $U_2$ are arithmetic progressions with the same
difference.
\end{theorem}

\noindent Used in Lemma~\ref{lem:V}.

\begin{theorem}[Mader, Watkins \cite{Mader,Watkins}]\label{q:MW}
Let $\Delta$ be a connected vertex-transitive graph without loops and without multiple edges, in which every
vertex has $h\ge 2$ neighbours. Then the vertex-connectivity of $\Delta$ is at least $2(h+1)/3$: the deletion
of any set of fewer than $2(h+1)/3$ vertices leaves a connected graph. \textup{(}See also
\cite[Theorem~3.4.2, p.~40]{GodsilRoyle}.\textup{)}
\end{theorem}

\noindent Used in Lemma~\ref{lem:ninesteps}, hence in the last sentence of Criterion~\ref{crit:F10} and in
its uses, and in Theorem~\ref{thm:pp} for an odd prime $p$ \textup{(}the check of \RI\textup{)}.

\begin{theorem}[Hoffman's circulation theorem \cite{Hoffman}]\label{q:hoffman}
Let $G$ be a multigraph with an orientation, and let $l\le u$ be integer functions on its arcs. There is an
integer flow $Y$ of $G$ \textup{(}in this orientation\textup{)} with $l(e)\le Y(e)\le u(e)$ for every arc
$e$ if and only if, for every set $X$ of vertices, the sum of $l$ over the arcs that leave $X$ is at most the
sum of $u$ over the arcs that enter $X$.
\end{theorem}

\noindent Used three times in Section~\ref{a10:sec}.

\begin{theorem}[Euler; see~\cite{HardyWright}]\label{q:euler}
The sum of $1/p$ over all primes $p$ diverges.
\end{theorem}

\begin{theorem}[Chebyshev's inequality; see~\cite{Feller}]\label{q:chebyshev}
Let $X$ be a real random variable on a finite probability space, with mean $\mu$ and variance $V$. Then
$\Pr[\,|X-\mu|\ge t\,]\le V/t^2$ for every real $t>0$.
\end{theorem}

\noindent Theorems~\ref{q:euler} and~\ref{q:chebyshev} are used only in Corollary~\ref{cor:density}.

\section{Conventions; lifting to integers; liftable steps}\label{a1:sec}\label{sec:flows}

\subsection*{Graphs, flows and the reconfiguration graphs}\label{a1:conventions}

Graphs are finite multigraphs. Loops are allowed, unless the graph is called loopless. A \emph{cycle} is a
connected subgraph in which every vertex has degree~$2$; a loop is a cycle of length~$1$, and two parallel
edges form a cycle of length~$2$. An edge that lies on no cycle is a \emph{bridge}; a graph is \emph{bridgeless} if it has no bridge, that is, if every edge lies on a cycle. A graph
without edges is bridgeless. A multigraph is \emph{$j$-edge-connected} if, for every partition of its vertex
set into two non-empty sets, at least $j$ edges have one end in each set.

Every graph has a fixed reference orientation: every edge has a tail and a head \textup{(}for a loop they
are the same vertex\textup{)}. Let $x$ be a map from $E(G)$ to an abelian group. Its \emph{boundary} at a
vertex $v$ is
\[
  (\partial x)(v)\;=\sum_{e\,:\,v\text{ is the head of }e}x(e)\;-\sum_{e\,:\,v\text{ is the tail of }e}x(e).
\]
A loop at $v$ is in both sums, so it adds nothing. The map $x$ is a \emph{flow} if $\partial x=0$
\textup{(}conservation at every vertex\textup{)}. An \emph{integer flow} is a flow with values in $\Z$. Groups
are finite abelian groups, if nothing else is said. For a group $\Gam$, a \emph{$\Gam$-flow} of $G$ is a flow
$E(G)\to\Gam$; it is \emph{nowhere zero} if no value is $0$. The \emph{support} $\supp(x)$ is the set of the
edges $e$ with $x(e)\ne 0$.

For a cycle $C$ with a direction, $\chi_C$ is its signed indicator: $\chi_C(e)=1$ if $C$ passes the edge $e$
from the tail to the head \textup{(}\emph{forward}\textup{)}, $\chi_C(e)=-1$ if $C$ passes $e$ from the head
to the tail, and $\chi_C(e)=0$ if $e$ is not on $C$. So $\chi_C$ is an integer flow, and $\lambda\chi_C$ is
a $\Gam$-flow for every $\lambda$ in $\Gam$.

If the reference orientation of one edge is reversed and the value of every flow on this edge is replaced
by its negative, then flows stay flows, and nothing else changes. No statement of this paper depends on the
reference orientation, and we change it freely inside proofs.

$\Fl(G,\Gam)$ is the graph on the nowhere-zero $\Gam$-flows of $G$; two flows are adjacent if their
difference is $\lambda\chi_C$ for a cycle $C$ of $G$ and $\lambda\ne 0$ \textup{(}a \emph{move}\textup{)}.
$\Mk(G)=\Fl(G,\Z_k)$. $\Ik(G)$ is the graph on the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ for
every edge $e$; two of them are adjacent if their difference is $\lambda\chi_C$ with an integer
$\lambda\ne 0$. An \emph{integer lift} of a $\Z_k$-flow $f$ is a vertex $F$ of $\Ik(G)$ with $F=f$ modulo
$k$. These are the three \emph{reconfiguration graphs}.

In each of the three graphs, two different vertices are adjacent if and only if the support of their
difference is the edge set of a cycle: a flow whose support is a cycle $C$ has, by conservation at the
vertices of $C$, the form $\lambda\chi_C$.

A graph $G$ without edges has exactly one flow, the empty map; it is a vertex of each of the three
reconfiguration graphs. A reconfiguration graph that has no vertex counts as connected.

In this section $G$ is a finite multigraph, and loops are allowed. Only
Definition~\ref{def:liftable}, Lemma~\ref{lem:liftable} and Corollary~\ref{a1:4p} speak of loopless graphs.

\subsection*{The cycle decomposition}\label{a1:cycledec-sec}

\begin{lemma}[Cycle decomposition]\label{lem:cycledec}\label{a1:cycledec}
Let $G$ be a multigraph.
\begin{condlist}{(a)}
\item[\textup{(a)}] Let $A$ be an abelian group, finite or not, and let $T_0$ be a spanning forest of $G$
  \textup{(}a spanning tree in every component of $G$\textup{)}. For an edge $e$ outside $T_0$ let $C_e$ be
  the fundamental cycle of $e$ in $T_0$, directed along $e$. Then every $A$-flow $h$ of $G$ is
  \[
    h=\sum_{e\notin E(T_0)}h(e)\,\chi_{C_e},
  \]
  and this is the only way to write $h$ as a sum $\sum_{e\notin E(T_0)}x_e\chi_{C_e}$ with $x_e$ in $A$. In
  particular every $A$-flow of $G$ is a sum of flows $x\chi_C$ with $x$ in $A$ and $C$ a cycle of $G$.
\item[\textup{(b)}] \textup{(}The signed form.\textup{)} Every integer flow $h$ of $G$ is a sum
  \[
    h=\chi_{O_1}+\dots+\chi_{O_j}\qquad(j\ge 0)
  \]
  of signed indicators of directed cycles $O_1,\dots,O_j$ of $G$ \textup{(}a cycle can occur several
  times\textup{)}, such that every $O_i$ passes each of its edges in the direction of the sign of $h$:
  $\chi_{O_i}(e)\,h(e)>0$ for every edge $e$ of $O_i$. Hence, for every edge $e$: exactly $|h(e)|$ of the
  cycles contain $e$; every sum of some of the numbers $\chi_{O_1}(e),\dots,\chi_{O_j}(e)$ lies between $0$
  and $h(e)$; and all cycles lie in $\supp(h)$. If all values of $h$ are in $\{-1,0,1\}$, then
  $O_1,\dots,O_j$ are pairwise edge-disjoint.
\end{condlist}
\end{lemma}

\begin{proof}
(a) Put $h'=h-\sum_{e\notin E(T_0)}h(e)\chi_{C_e}$. This is an $A$-flow. The cycle $C_e$ contains $e$ and no
other edge outside $T_0$, and $\chi_{C_e}(e)=1$. \textup{(}A loop is not in $T_0$, and it is its own
fundamental cycle.\textup{)} So $h'$ is $0$ on every edge outside $T_0$. Suppose that $h'\ne 0$. The edges
with $h'\ne 0$ form a forest with at least one edge. It has a vertex that meets exactly one of these edges.
Conservation at this vertex says that the value of $h'$ on this edge is $0$, a contradiction. So $h'=0$.
The sum $\sum x_e\chi_{C_e}$ has the value $x_e$ on the edge $e$ outside $T_0$; so the coefficients are
determined by the flow.

(b) Induction on $\sum_e|h(e)|$. If this sum is $0$, take $j=0$. Otherwise reverse the reference orientation
of every edge $e$ with $h(e)<0$; now $h\ge 0$. If a loop has a positive value, let $O$ be this loop, passed
forward. Otherwise use conservation: at every vertex, the sum of $h$ over the edges that enter is equal to
the sum over the edges that leave \textup{(}loops are left out on both sides\textup{)}. So the head of an
edge with a positive value is the tail of an edge with a positive value. Start with an edge with a positive
value and go on in this way. The walk does not end, so it comes back to a vertex that it has seen. This
gives a directed cycle $O$ that passes all its edges forward, and $h>0$ on all its edges. Now $h-\chi_O$ is
an integer flow with $h-\chi_O\ge 0$ and with a smaller sum. By induction it is a sum of signed indicators
of directed cycles that pass their edges forward. Add $\chi_O$. In the first reference orientation,
``forward'' is the direction of the sign of $h(e)$.

For a fixed edge $e$, all non-zero numbers $\chi_{O_i}(e)$ have the sign of $h(e)$, and their sum is $h(e)$.
This gives the three consequences. If $|h(e)|\le 1$ for all $e$, every edge is on at most one of the cycles.
\end{proof}

\subsection*{Rounding, integer lifts, and the fibres}\label{a1:lifting-sec}

\begin{lemma}[Rounding]\label{lem:rounding}\label{a1:rounding}
Let $x$ be a map from $E(G)$ to the real interval $[0,1]$ such that $(\partial x)(v)$ is an integer for every
vertex $v$. Then there is a map $z\colon E(G)\to\{0,1\}$ with $\partial z=\partial x$ and with $z(e)=x(e)$
for every edge $e$ with $x(e)$ in $\{0,1\}$.
\end{lemma}

\begin{proof}
Call an edge $e$ fractional if $0<x(e)<1$. If there is no fractional edge, take $z=x$. Otherwise the
fractional edges contain a cycle $C$. Indeed, a fractional loop is such a cycle. If no loop is fractional,
then no vertex $v$ meets exactly one fractional edge: the other edges at $v$ have integer values,
$(\partial x)(v)$ is an integer, and so the one fractional value would be an integer. A loopless graph
with at least one edge in which no vertex has degree~$1$ contains a cycle.

Give $C$ a direction. Let $\delta>0$ be the least number such that $x+\delta\chi_C$ has the value $0$ or $1$
on some edge of $C$; it exists, because all values of $x$ on $C$ are strictly between $0$ and $1$. The map
$x+\delta\chi_C$ has values in $[0,1]$ and the same boundary as $x$, because $\partial\chi_C=0$. The values
on the edges that are not fractional have not changed, and the number of fractional edges is smaller.
Repeat this until no edge is fractional.
\end{proof}

\begin{corollary}[Integer lifts]\label{cor:lifting}\label{a1:lifting}
Let $k\ge 2$ and let $f$ be a $\Z_k$-flow of $G$; zeros are allowed. Then there is an integer flow $F$ of $G$
with $F=f$ modulo $k$, with $|F(e)|\le k-1$ for every edge $e$, and with $F(e)=0$ exactly for the edges $e$
with $f(e)=0$. In particular every nowhere-zero $\Z_k$-flow of $G$ has an integer lift.
\end{corollary}

\begin{proof}
For every edge $e$ let $r(e)$ in $\{0,\dots,k-1\}$ be the residue of $f(e)$. Then $\partial r=\partial f=0$
modulo $k$, so the map $x=r/k$ has values in $[0,1)$ and an integer boundary. Lemma~\ref{lem:rounding}
gives $z\colon E(G)\to\{0,1\}$ with $\partial z=\partial x$ and with $z(e)=0$ if $r(e)=0$. Put $F=r-kz$.
Then $\partial F=\partial r-k\,\partial x=0$, and $F=f$ modulo $k$. If $r(e)=0$, then $F(e)=0$. If
$r(e)\ne 0$, then $F(e)$ is $r(e)$ or $r(e)-k$; the first number is in $[1,k-1]$ and the second one is in
$[-(k-1),-1]$.
\end{proof}

Corollary~\ref{cor:lifting} is Tutte's lifting theorem in the form of \cite[Theorem~2.3]{EHLMNS}.

\begin{lemma}[Connected fibres]\label{lem:fibres}\label{a1:fibres}
Let $k\ge 2$ and let $f$ be a nowhere-zero $\Z_k$-flow of $G$. Then the integer lifts of $f$ induce a
connected subgraph of $\Ik(G)$.
\end{lemma}

\begin{proof}
Let $F$ and $F'$ be integer lifts of $f$. On every edge $e$, both $F(e)$ and $F'(e)$ are in
$\{r(e),\,r(e)-k\}$, where $r(e)$ in $\{1,\dots,k-1\}$ is the residue of $f(e)$. So $h=(F'-F)/k$ is an
integer flow with values in $\{-1,0,1\}$. By Lemma~\ref{lem:cycledec}~(b), $h=\chi_{O_1}+\dots+\chi_{O_j}$
with pairwise edge-disjoint directed cycles. Put $F_i=F+k\,(\chi_{O_1}+\dots+\chi_{O_i})$. On every edge,
$F_i$ has the value of $F$ or the value of $F'$. So every $F_i$ is an integer lift of $f$, $F_0=F$,
$F_j=F'$, and $F_i-F_{i-1}=k\chi_{O_i}$. This is a path from $F$ to $F'$ in $\Ik(G)$ through integer lifts of
$f$.
\end{proof}

Lemma~\ref{lem:fibres} is \cite[Lemma~5.5]{EHLMNS}.

\subsection*{The divisor extension}\label{a1:divext-sec}

Let $k=mq$ with integers $m,q\ge 2$. Reduction modulo $q$ is a homomorphism from $\Z_k$ onto $\Z_q$; so the
\emph{reduction modulo $q$} of a $\Z_k$-flow, taken edge by edge, is a $\Z_q$-flow. The multiples of $q$ in
$\Z_k$ form the subgroup $q\Z_k$, and $qj\mapsto j$ modulo $m$ is an isomorphism from $q\Z_k$ onto $\Z_m$.
For a $\Z_k$-flow $y$ with all values in $q\Z_k$ we write $y/q$ for its image, a $\Z_m$-flow.

The next two proofs use the same setting.

\smallskip
\noindent\textbf{Setting.} $w$ is a $\Z_q$-flow of $G$, and $E_0$ is the set of the edges $e$ with $w(e)=0$.
By Corollary~\ref{cor:lifting} there is an integer flow $W$ of $G$ with $W=w$ modulo $q$, with
$|W(e)|\le q-1$, and with $W(e)=0$ exactly on $E_0$. Reverse the reference orientation of every edge with
$W(e)<0$. So from now on
\[
  1\le W(e)\le q-1\quad\text{for every edge }e\notin E_0,\qquad W(e)=0\quad\text{for every edge }e\in E_0.
\]
A \emph{state} is a nowhere-zero $\Z_k$-flow of $G$ whose reduction modulo $q$ is $w$.

\smallskip
\noindent\textbf{Claim 1} \textup{(}the standard lift of a state\textup{)}. \emph{For every state $h$ there
is an integer flow $L$ of $G$ with $|L(e)|\le m-1$ for every edge $e$, such that $F=W+qL$ is an integer lift
of $h$. For every edge $e$ in $E_0$: $L(e)\ne 0$, and $h(e)=qL(e)$ modulo $k$.}

\smallskip
\noindent\emph{Proof.} The $\Z_k$-flow $h-W$ has the reduction $0$ modulo $q$, so all its values are in
$q\Z_k$, and $y=(h-W)/q$ is a $\Z_m$-flow. By Corollary~\ref{cor:lifting} there is an integer flow $L$ with
$L=y$ modulo $m$, with $|L(e)|\le m-1$, and with $L(e)=0$ exactly where $y(e)=0$. Put $F=W+qL$. This is an
integer flow. The residue of $qL(e)$ modulo $k$ depends only on the residue of $L(e)$ modulo $m$; so
$qL=h-W$ modulo $k$, and $F=h$ modulo $k$.

Let $e\notin E_0$. Then $F(e)=W(e)$ modulo $q$, and this is not $0$; so $F(e)\ne 0$. And
$1-q(m-1)\le F(e)\le q-1+q(m-1)$, so $|F(e)|\le k-1$.

Let $e\in E_0$. Then $W(e)=0$ and $h(e)\ne 0$, so $y(e)\ne 0$ and $L(e)\ne 0$. So $F(e)=qL(e)$ is not $0$,
and $|F(e)|\le q(m-1)<k$.\qed

\smallskip
\noindent\textbf{Claim 2} \textup{(}one step of size $q$\textup{)}. \emph{Let $O$ be a cycle of $G$ with a
direction that passes each of its edges outside $E_0$ forward. Let $h$ and $h-q\chi_O$ be states. Then some
integer lift of $h$ is adjacent in $\Ik(G)$ to some integer lift of $h-q\chi_O$.}

\smallskip
\noindent\emph{Proof.} Take $L$ and $F=W+qL$ from Claim~1. We show that $F-q\chi_O$ is a vertex of $\Ik(G)$.
It is an integer flow, it is equal to $h-q\chi_O$ modulo $k$, and outside $O$ it is equal to $F$.

Let $e$ be an edge of $O$ outside $E_0$. Then $\chi_O(e)=1$, and the new value is $W(e)+q\,(L(e)-1)$. It is
equal to $W(e)$ modulo $q$, so it is not $0$. It is at least $W(e)-qm\ge 1-k$ and at most
$W(e)+q(m-2)\le k-q-1$.

Let $e$ be an edge of $O$ in $E_0$. Choose its reference orientation such that $O$ passes $e$ forward
\textup{(}on $E_0$ the orientation was free\textup{)}. By Claim~1, $h(e)=qi$ modulo $k$ with
$1\le i\le m-1$, and $L(e)=i$ modulo $m$; so $L(e)$ is $i$ or $i-m$. The state $h-q\chi_O$ has the value
$q(i-1)$ on $e$, which is not $0$; so $i\ge 2$. The new integer value on $e$ is $q(i-1)$ or $q(i-m-1)$. Here
$1\le i-1\le m-2$ and $1-m\le i-m-1\le -2$. So the new value is not $0$, and its absolute value is at most
$q(m-1)<k$.

So $F-q\chi_O$ is an integer lift of $h-q\chi_O$. It is adjacent to $F$, because $q\ne 0$.\qed

\begin{theorem}[Divisor extension]\label{thm:divext}\label{a1:divext}
Let $k=mq$ with $m,q\ge 2$. Let $f$ and $g$ be nowhere-zero $\Z_k$-flows of $G$ that have the same reduction
$w$ modulo $q$, and let $f(e)=g(e)$ for every edge $e$ with $w(e)=0$. Then all integer lifts of $f$ and all
integer lifts of $g$ lie in one component of $\Ik(G)$.
\end{theorem}

\begin{proof}
Use the setting above for this $w$. Then $f$ and $g$ are states. Let $G'$ be the graph with the vertex set
$V(G)$ and the edge set $E(G)\setminus E_0$. The $\Z_k$-flow $g-f$ has all values in $q\Z_k$, and it is $0$
on $E_0$. So $y_0=(g-f)/q$ is a $\Z_m$-flow of $G'$. By Corollary~\ref{cor:lifting}, used for $G'$, there
is an integer flow $L_0$ of $G'$ with $L_0=y_0$ modulo $m$ and $|L_0(e)|\le m-1$.

The integer flow $mW+L_0$ of $G'$ is positive on every edge of $G'$: $|L_0(e)|\le m-1<m\le mW(e)$. By
Lemma~\ref{lem:cycledec}~(b),
\[
  mW+L_0=\chi_{O_1}+\dots+\chi_{O_j}
\]
with directed cycles $O_1,\dots,O_j$ of $G'$ that pass all their edges forward. Modulo $m$ this gives
$y_0=\chi_{O_1}+\dots+\chi_{O_j}$, and so $g-f=q\,(\chi_{O_1}+\dots+\chi_{O_j})$ modulo $k$.

Put $h_0=g$ and $h_i=h_{i-1}-q\chi_{O_i}$ for $i=1,\dots,j$. Then $h_j=f$. Every $h_i$ is a state: its
reduction modulo $q$ is $w$, so it is not $0$ outside $E_0$; and on $E_0$ it is equal to $g$, because the
cycles $O_i$ have no edge in $E_0$. By Claim~2, some integer lift of $h_{i-1}$ is adjacent to some integer
lift of $h_i$. By Lemma~\ref{lem:fibres} all integer lifts of one $h_i$ lie in one component of $\Ik(G)$. So
all integer lifts of $g=h_0$ and of $f=h_j$ lie in one component. \textup{(}If $j=0$, then $f=g$, and this
is Lemma~\ref{lem:fibres}.\textup{)}
\end{proof}

\begin{remark}\label{a1:rem-divext}
For $m=2$ the two flows of Theorem~\ref{thm:divext} are always equal on the edges with $w(e)=0$: the only
element of $q\Z_k$ other than $0$ is $q$. For $m\ge 3$ the theorem says nothing about two flows that are
different on such an edge. Lemma~\ref{lem:divmove} below treats one such case, a single move of size $q$.
\end{remark}

\subsection*{Liftable steps}\label{a1:liftable-sec}

\begin{definition}[Liftable step]\label{def:liftable}\label{a1:liftable-def}
Let $k\ge 3$. An element $z\ne 0$ of $\Z_k$ is \emph{liftable} if for every finite loopless multigraph $G$
and every move $f\to f+z\chi_C$ of $\Mk(G)$, all integer lifts of $f$ and all integer lifts of $f+z\chi_C$
lie in one component of $\Ik(G)$.
\end{definition}

In the next three lemmas $C$ is a cycle of $G$ with a direction. In the first two of them we choose the
reference orientation such that $C$ passes all its edges forward. So $\chi_C$ is $1$ on the edges of $C$ and
$0$ on all other edges.

\begin{lemma}[A step of size $1$]\label{lem:step1}\label{a1:step1}
Let $k\ge 2$, and let $f$ and $f+\chi_C$ be nowhere-zero $\Z_k$-flows of $G$. Then for every integer lift $F$
of $f$, the flow $F+\chi_C$ is an integer lift of $f+\chi_C$.
\end{lemma}

\begin{proof}
$F+\chi_C$ is an integer flow, and it is equal to $f+\chi_C$ modulo $k$. Let $e$ be an edge of $C$ and
$r(e)$ in $\{1,\dots,k-1\}$ the residue of $f(e)$. Then $r(e)\ne k-1$, because $f+\chi_C$ is not $0$ on $e$.
The value $F(e)$ is $r(e)$ or $r(e)-k$. So $F(e)+1$ is in $[2,k-1]$ or in $[2-k,-1]$.
\end{proof}

\begin{lemma}[A step of size $2$]\label{lem:step2}\label{a1:step2}
Let $k\ge 3$, and let $f$ and $f+2\chi_C$ be nowhere-zero $\Z_k$-flows of $G$. Then there is an integer lift
$F$ of $f$ such that $F+2\chi_C$ is an integer lift of $f+2\chi_C$.
\end{lemma}

The flow $f+\chi_C$ can have zeros, so Lemma~\ref{lem:step1} cannot be used twice.

\begin{proof}
For every edge $e$ let $r(e)$ in $\{1,\dots,k-1\}$ be the residue of $f(e)$. No edge of $C$ has $r(e)=k-2$,
because $f+2\chi_C$ is nowhere zero. Let $E_1$ be the set of the edges $e$ of $C$ with $r(e)=k-1$. Put
\[
  x=(r+\chi_C)/k .
\]
All values of $x$ are in $[0,1]$, and $x(e)=1$ exactly for the edges $e$ in $E_1$. The boundary
$\partial x=(\partial r)/k$ is an integer at every vertex, because $\partial r=\partial f=0$ modulo $k$. By
Lemma~\ref{lem:rounding} there is $z\colon E(G)\to\{0,1\}$ with $\partial z=\partial x$ and with $z(e)=1$ for
every $e$ in $E_1$. Put $F=r-kz$. As in the proof of Corollary~\ref{cor:lifting}, $F$ is an integer lift of
$f$.

$F+2\chi_C$ is an integer flow, it is equal to $f+2\chi_C$ modulo $k$, and outside $C$ it is equal to $F$.
For $e$ in $E_1$: $F(e)=-1$, and the new value is $1$. For an edge $e$ of $C$ outside $E_1$:
$r(e)\le k-3$. If $F(e)=r(e)$, then $3\le F(e)+2\le k-1$. If $F(e)=r(e)-k$, then $3-k\le F(e)+2\le -1$. So
$F+2\chi_C$ is a vertex of $\Ik(G)$.
\end{proof}

\begin{lemma}[Divisor move]\label{lem:divmove}\label{a1:divmove}
Let $q$ be a divisor of $k$ with $1\le q<k$, and let $f$ and $f+q\chi_C$ be nowhere-zero $\Z_k$-flows of $G$.
Then there is a path in $\Ik(G)$ from an integer lift of $f$ to an integer lift of $f+q\chi_C$.
\end{lemma}

\begin{proof}
For $q=1$ this is Lemma~\ref{lem:step1}. Let $q\ge 2$ and $k=mq$; then $m\ge 2$. Let $w$ be the reduction of
$f$ modulo $q$, and use the setting of this section for $w$, with $E_0$, $W$ and the states. The reference
orientation is now the one of the setting, and $\chi_C$ is read in it. The flows $f$ and $f+q\chi_C$ are
states.

The integer flow $mW-\chi_C$ has a value of at least $m-1\ge 1$ on every edge outside $E_0$, and the value
$-\chi_C(e)$ on every edge $e$ in $E_0$. By Lemma~\ref{lem:cycledec}~(b),
\[
  mW-\chi_C=\chi_{O_1}+\dots+\chi_{O_j}
\]
with directed cycles that pass their edges in the direction of the sign of $mW-\chi_C$. So every $O_i$
passes its edges outside $E_0$ forward. An edge of $E_0$ that is not on $C$ is on no $O_i$. An edge $e$ of
$E_0$ on $C$ is on exactly one $O_i$, and $\chi_{O_i}(e)=-\chi_C(e)$.

Put $h_0=f$ and $h_i=h_{i-1}-q\chi_{O_i}$ for $i=1,\dots,j$. Then
$h_j=f-q\,(mW-\chi_C)=f-kW+q\chi_C=f+q\chi_C$ modulo $k$. Every $h_i$ is a state. Indeed, its reduction modulo $q$ is
$w$, so it is not $0$ outside $E_0$. On an edge of $E_0$ outside $C$ it is equal to $f$. On an edge $e$ of
$E_0$ on $C$ it has the value $f(e)$, or the value $f(e)+q\chi_C(e)$ of the state $f+q\chi_C$; both are not
$0$.

By Claim~2, for every $i$ some integer lift of $h_{i-1}$ is adjacent to some integer lift of $h_i$. By
Lemma~\ref{lem:fibres}, all integer lifts of one $h_i$ are joined in $\Ik(G)$. Together this is a path from
an integer lift of $f$ to an integer lift of $f+q\chi_C$.
\end{proof}

\begin{lemma}[Multiplier]\label{lem:multiplier}\label{a1:multiplier}
Let $k=mq$ with $m,q\ge 2$, and let $c$ be an integer that is invertible modulo $k$, with $c=1$ modulo $m$
and modulo $q$. Then for every nowhere-zero $\Z_k$-flow $f$ of $G$, the map $cf$ is a nowhere-zero
$\Z_k$-flow of $G$, and all integer lifts of $f$ and all integer lifts of $cf$ lie in one component of
$\Ik(G)$.
\end{lemma}

\begin{proof}
Multiplication by $c$ is an automorphism of $\Z_k$, so $cf$ is a nowhere-zero $\Z_k$-flow. Because $q$
divides $c-1$, the flows $f$ and $cf$ have the same reduction $w$ modulo $q$. Let $w(e)=0$. Then $f(e)=qi$
for an integer $i$, and $cf(e)-f(e)=(c-1)\,qi$ is a multiple of $mq=k$, because $m$ divides $c-1$. So
$cf(e)=f(e)$. Theorem~\ref{thm:divext} gives the result.
\end{proof}

\begin{lemma}[Liftable steps]\label{lem:liftable}\label{a1:liftable}
Let $k\ge 3$.
\begin{condlist}{(a)}
\item[\textup{(a)}] Every nowhere-zero $\Z_k$-flow of a finite loopless multigraph $G$ has an integer lift,
  and all its integer lifts lie in one component of $\Ik(G)$.
\item[\textup{(b)}] $1$ and $-1$ are liftable.
\item[\textup{(c)}] $2$ and $-2$ are liftable.
\item[\textup{(d)}] $q$ and $-q$ are liftable for every divisor $q$ of $k$ with $1\le q<k$.
\item[\textup{(e)}] Let $k=mq$ with $m,q\ge 2$, and let $c$ be invertible modulo $k$ with $c=1$ modulo $m$
  and modulo $q$. If $z$ is liftable, then $cz$ is liftable. In particular, for $k=4p$ with an odd prime
  $p$, the elements $1+2p$ and $-(1+2p)$ are liftable.
\end{condlist}
\end{lemma}

\begin{proof}
(a) Corollary~\ref{cor:lifting} and Lemma~\ref{lem:fibres}.

(b), (c), (d) Let $z$ be $1$, or $2$, or a divisor $q$ of $k$ with $1\le q<k$, and let $f\to f+z\chi_C$ be
a move of $\Mk(G)$. By Lemma~\ref{lem:step1}, Lemma~\ref{lem:step2} or Lemma~\ref{lem:divmove}, some integer
lift of $f$ is joined in $\Ik(G)$ to some integer lift of $f+z\chi_C$. With (a) for $f$ and for $f+z\chi_C$,
all integer lifts of the two flows lie in one component. A move $f\to f-z\chi_C$ is the move
$f\to f+z\chi_{C'}$ for the cycle $C'$ that is $C$ with the other direction. So $-z$ is liftable, too.

(e) Let $c'$ be an integer with $cc'=1$ modulo $k$. Then $c'$ is invertible modulo $k$, and $c'=1$ modulo
$m$ and modulo $q$. Let $f\to g=f+cz\chi_C$ be a move of $\Mk(G)$. Then $c'f$ and
$c'g=c'f+z\chi_C$ are nowhere-zero $\Z_k$-flows, and $c'f\to c'g$ is a move of $\Mk(G)$. Because $z$ is
liftable, all integer lifts of $c'f$ and of $c'g$ lie in one component of $\Ik(G)$. By
Lemma~\ref{lem:multiplier}, used for the flow $c'f$ and for the flow $c'g$, all integer lifts of $c'f$ and
of $f=c\,(c'f)$ lie in one component, and all integer lifts of $c'g$ and of $g=c\,(c'g)$ lie in one
component. So all integer lifts of $f$ and of $g$ lie in one component.

Let $k=4p$ with an odd prime $p$. Take $m=2$, $q=2p$ and $c=1+2p$. Then $c=1$ modulo $2$ and modulo $2p$.
The number $c$ is odd, and it is $1$ modulo $p$; so it is invertible modulo $4p$. By (b), $z=1$ and $z=-1$
are liftable. So $1+2p$ and $-(1+2p)$ are liftable.
\end{proof}

\begin{corollary}[The steps for $k=4p$]\label{a1:4p}
Let $k=4p$ with an odd prime $p$. Then $1+2p$ and $-(1+2p)$ are liftable, and every element of the set
\[
  \{\pm 1,\ \pm(1+2p),\ \pm 2,\ \pm 4,\ \pm p,\ 2p\}
\]
of elements of\/ $\Z_{4p}$ is liftable.
\end{corollary}

\begin{proof}
$\pm(1+2p)$: Lemma~\ref{lem:liftable}~(e). $\pm 1$: (b). $\pm 2$: (c). The numbers $4$, $p$ and $2p$ are
divisors of $4p$ that are smaller than $4p$, and $-2p=2p$ in $\Z_{4p}$; so (d) gives $\pm 4$, $\pm p$ and
$2p$.
\end{proof}

\section{Extraction; the truncated cubic reduction; threads; official cycles}\label{a2:sec}

\subsection*{Good subgraphs and the extraction lemma}\label{a2:extraction-sec}

\begin{definition}[Good subgraph]\label{def:good}\label{a2:good}
A \emph{good subgraph} of a multigraph is a subgraph $H$ of one of two kinds:
\begin{condlist}{(SUB)}
\item[\textup{(CYC)}] a cycle with at most $5$ edges and at least $2$ vertices;
\item[\textup{(SUB)}] a subdivision of a loopless $3$-edge-connected multigraph $H_0$ on at least two
  vertices, in which every edge of $H_0$ is replaced by a path with at most $3$ edges.
\end{condlist}
\end{definition}

In \textup{(SUB)} the paths are internally disjoint, and their interior vertices are the vertices of $H$
that are not vertices of $H_0$; these have degree $2$ in $H$.

\begin{lemma}[Extraction]\label{lem:extraction}\label{a2:extraction}
Let $G$ be a loopless multigraph with $n\ge 3$ vertices and more than $(4/3)\,n-2$ edges. Call a subgraph of
$G$ \emph{dense} if it has $n'\ge 3$ vertices and more than $(4/3)\,n'-2$ edges.
\begin{condlist}{(a)}
\item[\textup{(a)}] $G$ contains a good subgraph.
\item[\textup{(b)}] Let $G$ contain no cycle with at most $5$ edges, and let $H$ be a dense subgraph of $G$
  with the least number of vertices \textup{(}a \emph{vertex-minimal} dense subgraph\textup{)}. Then $H$ is
  a good subgraph of the kind \textup{(SUB)}, and:
  \begin{condlist}{(X4)}
  \item[\textup{(X1)}] The vertices of $H_0$ are the vertices of $H$ of degree at least $3$. $H_0$ is
    loopless and $3$-edge-connected, it has at least two vertices, and every edge of $H_0$ is replaced by a
    path with at most $3$ edges.
  \item[\textup{(X2)}] $H$ contains no cycle with at most $5$ edges. So $H$ is a simple graph, and the paths
    that replace the edges of a cycle of $H_0$ have together at least $6$ edges. In particular, if two edges
    of $H_0$ are parallel, both are replaced by paths with $3$ edges.
  \item[\textup{(X3)}] $3\,|E(H)|\ge 4\,|V(H)|-5$. So $H$ has at most $3m_0-4n_0+5$ vertices of degree $2$,
    where $n_0$ and $m_0$ are the numbers of vertices and of edges of $H_0$.
  \item[\textup{(X4)}] For every set $V'$ of vertices of $H$ with $1\le|V'|\le|V(H)|-3$, more than
    $(4/3)\,|V'|$ edges of $H$ have an end in $V'$.
  \end{condlist}
\end{condlist}
\end{lemma}

\begin{proof}
$G$ is a dense subgraph of $G$, so there is a dense subgraph $H$ with the least number of vertices. If $G$
contains a cycle with at most $5$ edges, this cycle is a good subgraph of the kind \textup{(CYC)}: it has at
least $2$ vertices, because $G$ is loopless. So (a) follows from (b). For the proof of (b) let $G$ contain no
cycle with at most $5$ edges. Then $H$ contains no such cycle; in particular $H$ has no parallel edges. Put
$n_H=|V(H)|$ and $m_H=|E(H)|$.

\smallskip
\emph{\textup{(X3)}, first part.} $H$ is dense, so $3m_H>4n_H-6$, that is $3m_H\ge 4n_H-5$.

\smallskip
\emph{\textup{(X4)}.} The graph $H-V'$ has $n_H-|V'|\ge 3$ vertices, fewer than $H$. So it is not dense:
$3\,|E(H-V')|\le 4\,(n_H-|V'|)-6$. With \textup{(X3)}, the number of the edges of $H$ with an end in $V'$ is
$m_H-|E(H-V')|\ge(4\,|V'|+1)/3$.

\smallskip
\emph{Step 1: $n_H\ge 6$, $m_H>n_H$, and every vertex of $H$ has degree at least $2$.} We have
$m_H>(4/3)\,n_H-2\ge n_H-1$, so $m_H\ge n_H$, and $H$ contains a cycle. It has at least $6$ edges, so
$n_H\ge 6$. Then $(4/3)\,n_H-2\ge n_H$, so $m_H>n_H$. By \textup{(X4)} for a set $V'$ with one vertex, more
than $4/3$ edges meet this vertex.

\smallskip
\emph{Step 2: $H$ is connected.} Suppose that $H$ is the disjoint union of two graphs $H_1$, $H_2$ with
$n_1$, $n_2$ vertices and $m_1$, $m_2$ edges. By Step~1 every vertex has degree at least $2$, so both graphs
contain a cycle, and $n_1,n_2\ge 6$. Both have fewer vertices than $H$, so they are not dense:
$m_i\le(4/3)\,n_i-2$. Then $m_H\le(4/3)\,n_H-4$, a contradiction.

\smallskip
\emph{Step 3: the partitions with at most two edges.} Let $V(H)$ be the disjoint union of two non-empty sets
$V_1$, $V_2$ such that at most two edges of $H$ join $V_1$ and $V_2$. Let $H_i$ be the subgraph of $H$
induced on $V_i$, with $n_i$ vertices and $m_i$ edges. If $m_i\le(4/3)\,n_i-2$ for $i=1$ and for $i=2$, then
$m_H\le(4/3)\,n_H-4+2$, a contradiction. So $m_i>(4/3)\,n_i-2$ for one $i$. This $H_i$ has fewer vertices
than $H$, so it is not dense; hence $n_i\le 2$. A graph with at most $2$ vertices and without parallel edges
has no cycle. So $n_i=1$ and $m_i=0$, or $n_i=2$ and $m_i=1$. Every vertex of $V_i$ has degree at least $2$
in $H$, and at most two edges leave $V_i$. So exactly two edges leave $V_i$, and every vertex of $V_i$ has
degree exactly $2$ in $H$. Result: \emph{exactly two edges join $V_1$ and $V_2$, and one of the two sets has
at most $2$ vertices, all of degree $2$ in $H$.}

\smallskip
\emph{Step 4: the threads.} Let $V_0$ be the set of the vertices of $H$ of degree at least $3$. It is not
empty: $H$ is connected, every degree is at least $2$, and $m_H>n_H$. Because $H$ is connected and $V_0$ is
not empty, $H$ is the union of paths and cycles of the following kind \textup{(}we call them
\emph{threads} here\textup{)}: the two ends of a thread are in $V_0$ \textup{(}they are equal if the thread
is a cycle\textup{)}, its interior vertices have degree $2$ in $H$, every edge of $H$ is on exactly one
thread, and every vertex of degree $2$ is an interior vertex of exactly one thread. Let $I$ be the set of the
interior vertices of a thread, and let $I$ be not empty. The first and the last edge of the thread are the
only edges between $I$ and $V(H)\setminus I$. The set $V(H)\setminus I$ contains a vertex of degree at least
$3$. So by Step~3, $|I|\le 2$. Hence every thread has at most $3$ edges. A thread that is a cycle would be
a cycle with at most $3$ edges; there is none. So every thread is a path with two different ends in $V_0$.
Let $H_0$ be the multigraph with the vertex set $V_0$ in which every thread is replaced by one edge between
its ends. $H_0$ is loopless, and $H$ is a subdivision of $H_0$ in which every edge of $H_0$ is replaced by a
path with at most $3$ edges.

\smallskip
\emph{Step 5: $H_0$ is $3$-edge-connected and has at least two vertices.} A thread has two different ends,
so $|V_0|\ge 2$. Let $V_0$ be the disjoint union of two non-empty sets $V'_0$, $V''_0$ such that at most two
edges of $H_0$ join $V'_0$ and $V''_0$ \textup{(}possibly none\textup{)}. Put the interior vertices of every
thread on the side of the first end of the thread. This is a partition of $V(H)$ into two sets; at most two
edges of $H$ join them \textup{(}for every thread between $V'_0$ and $V''_0$ its last edge\textup{)}; and
both sets contain a vertex of degree at least $3$. This contradicts Step~3.

\smallskip
Steps~4 and~5 give \textup{(X1)}. \textup{(X2)}: a cycle of $H_0$ becomes a cycle of $H$ when its edges are
replaced by their paths; it has at least $6$ edges; two parallel edges of $H_0$ are a cycle of $H_0$, and
each of the two paths has at most $3$ edges. \textup{(X3)}, second part: let $j$ be the number of the
vertices of degree $2$ of $H$. Then $n_H=n_0+j$ and $m_H=m_0+j$, and $3\,(m_0+j)\ge 4\,(n_0+j)-5$ gives
$j\le 3m_0-4n_0+5$.
\end{proof}

Part~(a) of Lemma~\ref{lem:extraction} is the extraction lemma of \cite[Lemma~6.1]{EHLMNS}. The proof
above treats the case of a cycle that is a thread explicitly.

\begin{remark}[What the later sections use]\label{a2:rem-extraction}
The proofs of the later sections use of a good subgraph $H$ only the two lines of
Definition~\ref{def:good}. In the case \textup{(SUB)} this is \textup{(X1)}: $H_0$ is loopless and
$3$-edge-connected, it has at least two vertices, and every edge of $H_0$ is replaced by a path with at most
$3$ edges. So every good subgraph serves, and Lemma~\ref{lem:extraction}~(a) is all that the proofs need.
The equivalent form of (a): a loopless multigraph with $n\ge 3$ vertices that contains no good subgraph has
at most $(4/3)\,n-2$ edges.

Part~(b) says more. Whenever the lemma is used for a graph $G$ without a cycle with at most $5$ edges, the
good subgraph can be chosen as a dense subgraph with the least number of vertices, and then it has the
properties \textup{(X2)}, \textup{(X3)} and \textup{(X4)} in addition. These three properties are not
used in the proofs. They limit the edges of $H_0$ that are replaced by paths with $3$ edges, and the
conditions \condS{} and \condNR{} of Definition~\ref{def:counts} speak of these edges. The bound in
\textup{(X3)} is attained. Let $G$ consist of two vertices joined by three paths with $3$ edges each. It has
$8$ vertices and $9>(4/3)\cdot 8-2$ edges, and no cycle with fewer than $6$ edges. A subgraph with $j\le 7$
vertices has at most $j$ edges if $j\ge 6$, and at most $j-1$ edges if $j\le 5$; so it is not dense. Hence
$H=G$ in Lemma~\ref{lem:extraction}~(b), with $n_0=2$, $m_0=3$ and $6=3m_0-4n_0+5$ vertices of degree $2$.
\end{remark}

\subsection*{The truncated cubic reduction}\label{a2:reduction-sec}

\begin{definition}[Truncated cubic graph]\label{a2:tc}
A \emph{truncated cubic $3$-edge-connected graph} is a graph $Q=Q^+-v$, where $Q^+$ is a cubic
$3$-edge-connected graph on at least four vertices and $v$ is a vertex of $Q^+$.
\end{definition}

Such a graph is simple and connected; three of its vertices have degree $2$ and all others have degree $3$
\textup{(}Lemma~\ref{app:count}~(a)\textup{)}.

A \emph{cut vertex} of a connected graph is a vertex whose deletion leaves a graph that is not connected. A
\emph{block} of a graph is a maximal connected subgraph without a cut vertex. A graph with two vertices and
one or more edges between them has no cut vertex. We use the standard facts: every edge of a graph lies in
exactly one block, and every cycle lies in one block.

\begin{lemma}[Truncated cubic reduction]\label{lem:reduction}\label{a2:reduction}
\begin{condlist}{(a)}
\item[\textup{(a)}] Let $H_0$ be a loopless $3$-edge-connected multigraph on at least two vertices. Then
  every block $K$ of $H_0$ is loopless and $3$-edge-connected, has at least two vertices, and has no cut
  vertex.
\item[\textup{(b)}] Let $K$ be a loopless $3$-edge-connected multigraph on at least two vertices without a
  cut vertex. Then there is a truncated cubic $3$-edge-connected graph $Q_K$ with these properties: $E(K)$ is
  a subset of $E(Q_K)$; the edges of $Q_K$ that are not in $E(K)$ form pairwise disjoint cycles; and $K$ is
  obtained from $Q_K$ by the contraction of each of these cycles to one vertex, that is, by the contraction
  of the edges of $Q_K$ that are not in $E(K)$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) $H_0$ is connected and loopless and has an edge at every vertex; so a block has an edge, it has at least
two vertices, and it is loopless. It has no cut vertex by definition. Let $V(K)$ be the disjoint union of two
non-empty sets $V_1$, $V_2$. For a vertex $x$ of $K$ let $V[x]$ be the set of the vertices $y$ of $H_0$ that
are joined to $x$ by a path without an edge of $K$ \textup{(}so $x$ is in $V[x]$\textup{)}. Every vertex of
$H_0$ is in some $V[x]$: take a path to a vertex of $K$ and stop at the first vertex of $K$. No vertex is in
$V[x]$ and in $V[x']$ with $x\ne x'$: otherwise there is a path without an edge of $K$ between two
different vertices of $K$, and with no other vertex in $K$; the graph $K$ together with this path is
connected, has no cut vertex, and is larger than $K$. An edge $yy'$ of $H_0$ that is not in $K$ has both
ends in one set $V[x]$: a path from $x$ to $y$ without an edge of $K$, together with this edge, shows that
$y'$ is in $V[x]$. So the edges of $H_0$ between the union of the $V[x]$ with $x$ in $V_1$ and the union of
the $V[x]$ with $x$ in $V_2$ are exactly the edges of $K$ between $V_1$ and $V_2$. There are at least three
of them, because $H_0$ is $3$-edge-connected.

(b) \emph{Step 1.} Add to $K$ a new vertex $v$ and three new edges from $v$ to vertices of $K$, not all three
to the same vertex. Call the result $K^+$. It is loopless. It has no cut vertex: for a vertex $u$ of $K$ the
graph $K-u$ is connected, and $v$ has a neighbour other than $u$; so $K^+-u$ is connected; and $K^+-v=K$ is
connected. It is $3$-edge-connected: let $V(K^+)$ be the disjoint union of two non-empty sets; if both
contain vertices of $K$, at least three edges of $K$ join them; if not, one of them is $\{v\}$, and three
edges join them. So every vertex of $K^+$ has degree at least $3$. A neighbour of $v$ has degree at least
$3$ in $K$, so it has degree at least $4$ in $K^+$.

\emph{Step 2.} For every vertex $u\ne v$ of $K^+$ of degree $j\ge 4$ take a cycle $O_u$ of length $j$ with
new vertices and new edges. Replace $u$ by $O_u$: the $j$ edges at $u$ end now at the $j$ vertices of $O_u$,
one edge at each vertex. Call the result $K^c$. It is cubic and loopless, the cycles $O_u$ are pairwise
disjoint, and the contraction of every $O_u$ to one vertex gives $K^+$ back. Every vertex of $O_u$ has
exactly one edge that is not on $O_u$, and the other end of this edge is not on $O_u$, because $K^+$ is
loopless.

\emph{Step 3: $K^c$ is $3$-edge-connected.} Let $V(K^c)$ be the disjoint union of two non-empty sets $V_1$,
$V_2$ such that at most two edges join them. First case: every cycle $O_u$ is in one of the two sets. Then
the contraction of the cycles gives two non-empty sets of vertices of $K^+$ with the same edges between
them; this contradicts Step~1. Second case: some cycle $O_u$ has vertices in both sets. Then at least two
edges of $O_u$ join the two sets. So exactly two edges join them, both are on $O_u$, and every other cycle
$O_{u'}$ is in one of the two sets. A vertex of $O_u$ in $V_1$ has a neighbour outside $O_u$, and this
neighbour is in $V_1$; the same for $V_2$. Now contract all cycles other than $O_u$ and delete $O_u$. The
result is $K^+-u$. Its vertex set is split into two non-empty sets, which come from $V_1$ and from $V_2$,
with no edge between them. So $K^+-u$ is not connected; this contradicts Step~1.

\emph{Step 4.} By Step~1 the ends in $K$ of the three edges at $v$ have degree at least $4$ in $K^+$. So in
$K^c$ the three edges at $v$ end at three different vertices, and $K^c$ has at least four vertices. Put
$Q_K=K^c-v$. This is a truncated cubic $3$-edge-connected graph. Its edges are the edges of $K$ and the edges
of the cycles $O_u$. The contraction of every $O_u$ to one vertex gives $K^+-v=K$.
\end{proof}

\subsection*{Threads and the auxiliary graph}\label{a2:threads-sec}\label{sec:frames}

In the rest of this section $H$ is a subdivision as in Definition~\ref{def:good}~\textup{(SUB)}, and $A$ is
an abelian group. \textup{(}In the later sections $A$ is the quotient $\Gam/B$ of a group $\Gam$ by a
subgroup $B$.\textup{)}

\begin{definition}[Threads and the auxiliary graph]\label{def:threads}\label{a2:threads}
For an edge $t$ of $H_0$, the path $\thr{t}$ of $H$ that replaces $t$ is the \emph{thread} of $t$, and
$\len(t)\in\{1,2,3\}$ is its number of edges. Every thread is directed as a path; its edges and the edge $t$
have this direction as reference orientation. Let $K_1,\dots,K_r$ be the blocks of $H_0$. For every block
$K_b$ let $Q_b$ be a truncated cubic $3$-edge-connected graph \textup{(}a cubic $3$-edge-connected graph
on at least four vertices minus one vertex\textup{)} such that $E(K_b)$ is a subset of $E(Q_b)$ and $K_b$ is
obtained from $Q_b$ by the contraction of the other edges of $Q_b$. $Q$ is the disjoint union of the $Q_b$.
The edges of $H_0$ are the \emph{original} edges of $Q$; the other edges of $Q$ are \emph{expansion} edges,
and $\len(t)=0$ for an expansion edge $t$. For an $A$-flow $Y$ of $Q$, $\pi(Y)$ is the $A$-flow of $H$ that
has the value $Y(t)$ on every edge of $\thr{t}$, for every original edge $t$.
\end{definition}

The graphs $Q_b$ exist by Lemma~\ref{lem:reduction}. We fix them, one for every block, with disjoint vertex
sets. A vertex $x$ of $K_b$ is a set $V_x$ of vertices of $Q_b$: a component of the graph formed by the
expansion edges of $Q_b$. The map $\pi(Y)$ is defined in the same way for every abelian group in the place
of $A$, also for $\Z$; Lemma~\ref{a2:flows}~(c) says that it is a flow.

\begin{lemma}[The flows of $H$, of $H_0$ and of $Q$]\label{a2:flows}
Let $A$ be an abelian group, finite or not.
\begin{condlist}{(a)}
\item[\textup{(a)}] Every cycle of $H$ is a union of threads. If $O$ is a cycle of $H$ with a direction,
  then $\chi_O$ is constant, $1$ or $-1$, on the edges of each thread of $O$. Every $A$-flow of $H$ is
  constant on every thread. So the $A$-flows of $H$ are the maps
  that have the value $h_0(t)$ on every edge of $\thr{t}$, for an $A$-flow $h_0$ of $H_0$.
\item[\textup{(b)}] The restriction of an $A$-flow of $H_0$ to a block $K_b$ is an $A$-flow of $K_b$.
\item[\textup{(c)}] For every $A$-flow $Y$ of $Q$, the restriction of $Y$ to the original edges is an
  $A$-flow of $H_0$, and $\pi(Y)$ is an $A$-flow of $H$. Every $A$-flow of $H$ is $\pi(Y)$ for some $A$-flow
  $Y$ of $Q$.
\item[\textup{(d)}] Let $C$ be a cycle of $Q$ with a direction. Then there are pairwise edge-disjoint
  directed cycles $O_1,\dots,O_j$ of $H$ \textup{(}$j\ge 0$\textup{)} such that
  $\pi(x\chi_C)=x\,(\chi_{O_1}+\dots+\chi_{O_j})$ for every $x$ in $A$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) An interior vertex of a thread has degree $2$ in $H$, and the thread is directed as a path. So a
cycle that contains one edge of a thread contains the whole thread and passes it in one direction; this
gives the first two statements. And conservation at an interior vertex says that its two edges have the
same value. For a map that is constant on
every thread, conservation at a vertex of $H_0$ is the same condition in $H$ and in $H_0$.

(b) By Lemma~\ref{lem:cycledec}~(a) an $A$-flow of $H_0$ is a sum of flows $x\chi_C$ with cycles $C$ of
$H_0$. Every cycle lies in one block. So the restriction to $K_b$ is the sum of the terms with $C$ in $K_b$.

(c) Let $x$ be a vertex of $K_b$. Add the conservation conditions of $Y$ at the vertices of $V_x$. Every
edge with both ends in $V_x$ is in this sum with both signs. What is left is conservation at $x$ for the
restriction of $Y$ to $E(K_b)$. So this restriction is an $A$-flow of $K_b$. At a vertex of $H_0$,
conservation is the sum of the conservation conditions in the blocks that contain this vertex. So the
restriction of $Y$ to the original edges is an $A$-flow of $H_0$, and by (a) $\pi(Y)$ is an $A$-flow of $H$.

Now let an $A$-flow of $H$ be given. By (a) and (b) it comes from an $A$-flow $h_0$ of $H_0$ whose
restriction to every block is a flow of the block. Let $x$ be a vertex of $K_b$. For a vertex $y$ in $V_x$
let $\nu(y)$ be the boundary at $y$ of the map that is $h_0$ on the original edges and $0$ on the expansion
edges. The sum of $\nu(y)$ over $y$ in $V_x$ is the boundary of $h_0$ at $x$ in $K_b$, which is $0$. The
expansion edges connect $V_x$; choose a spanning tree of $V_x$ that consists of expansion edges. There are
values on the edges of this tree whose boundary at every $y$ in $V_x$ is $-\nu(y)$. \textup{(}Induction on
$|V_x|$: for one vertex, $\nu=0$. Otherwise let $y$ be a vertex that meets only one edge $yy'$ of the tree;
the value on this edge is fixed by the condition at $y$; delete $y$ and add $\nu(y)$ to
$\nu(y')$.\textup{)} Give all other expansion edges the value $0$. Do this for every $x$ and every $b$. The
result is an $A$-flow $Y$ of $Q$ that is equal to $h_0$ on the original edges; so $\pi(Y)$ is the given
flow.

(d) By (c), used for the group $\Z$, the map $\pi(\chi_C)$ is an integer flow of $H$. Its values are in
$\{-1,0,1\}$. By Lemma~\ref{lem:cycledec}~(b) it is $\chi_{O_1}+\dots+\chi_{O_j}$ with pairwise
edge-disjoint directed cycles of $H$. And $\pi(x\chi_C)=x\,\pi(\chi_C)$ edge by edge.
\end{proof}

\subsection*{Frames}\label{a2:frames-sec}

\begin{definition}[$2$-joins and $2$-constructions]\label{a2:twoC}
A \emph{$2$-join} of two graphs $U'$ and $U''$ with disjoint vertex sets is a graph that consists of $U'$,
of $U''$ and of exactly two new edges, each with one end in $U'$ and one end in $U''$ \textup{(}the two new
edges can be parallel\textup{)}. A graph is \emph{$2$-constructible} if it has one vertex and no edge, or if
it is a $2$-join of two $2$-constructible graphs.

A \emph{$2$-construction} of a $2$-constructible graph $U_0$ fixes one way to obtain $U_0$. If $U_0$ has
more than one vertex, it names two graphs $U'_0$, $U''_0$ of which $U_0$ is a $2$-join, and it contains a
$2$-construction of $U'_0$ and a $2$-construction of $U''_0$. The \emph{stages} of the $2$-construction are
$U_0$ and, if $U_0$ has more than one vertex, the stages of the $2$-constructions of $U'_0$ and of $U''_0$.
So the stages are subgraphs of $U_0$, and the stages with one vertex are the vertices of $U_0$. A stage $U$
with more than one vertex is a \emph{node}; it stands for the $2$-join that makes it. The two stages $U'$,
$U''$ that it joins are its \emph{operands}, and its two new edges are the \emph{edges of the node}.
\end{definition}

\begin{definition}[Frame]\label{def:frame}\label{a2:frame}
A \emph{frame} of $H$ consists of the following, for every component $Q_b$ of $Q$:
\begin{condlist}{(F3)}
\item[\textup{(F1)}] a \emph{well colouring} of $Q_b$: every edge is blue or red, the blue edges form a
  spanning tree $T_b$ of $Q_b$, and the graph $Q_b/\red$ \textup{(}its vertices are the components of the
  red edges, its edges are the blue edges\textup{)} is $2$-constructible;
\item[\textup{(F2)}] a $2$-construction of $Q_b/\red$ from single vertices; its $2$-joins are the
  \emph{nodes}, and the two graphs that a node joins are its \emph{operands};
\item[\textup{(F3)}] for every node $i$, names $e_i$ and $f_i$ for its two new edges. The set
  $N_i=\{e_i,f_i\}$ is the \emph{pair} of the node $i$.
\end{condlist}
The nodes of all components are numbered $1,\dots,s$: component after component, and in every component
every node after all nodes that are subgraphs of its two operands. $T$ is the union of the trees $T_b$; its
edge set is the
disjoint union of the pairs $N_1,\dots,N_s$. Every truncated cubic $3$-edge-connected graph has a well
colouring \textup{(}Lemma~\ref{app:wellcolouring}\textup{)}, so every $H$ has a frame. The names in
\textup{(F3)} are free: at every node the two names can be exchanged.
\end{definition}

In \textup{(F1)}, ``the components of the red edges'' are the \emph{red components}: the components of the
graph with the vertex set $V(Q_b)$ and the red edges. The ends of a blue edge in $Q_b/\red$ are the red
components of its two ends.

\smallskip
\noindent\textbf{Notation for a frame.} Let a frame of $H$ be given. For a stage $U$ of the $2$-construction
of $Q_b/\red$, $V_U$ is the union of the red components that are the vertices of $U$, and $Q_U$ is the
subgraph of $Q_b$ induced on $V_U$, the \emph{graph of $U$}. For a node $i$, $U_i$ is its stage, and $U'_i$,
$U''_i$ are its operands. A node $h$ is \emph{below} the node $i$ if $h\ne i$ and $U_h$ is a subgraph of
$U_i$; then $U_h$ lies in $U'_i$ or in $U''_i$ and is a stage of its $2$-construction \textup{(}two stages are
disjoint or nested, Lemma~\ref{app:count}~(b), and $U_h\ne U_i$\textup{)}, and $h<i$ by the numbering of
Definition~\ref{def:frame}. The following facts are proved in the
appendix \textup{(}Lemma~\ref{app:count}~(b),~(c) and Lemma~\ref{app:operands}\textup{)}.
\begin{condlist}{(G4)}
\item[\textup{(G1)}] The red edges of $Q_b$ form a forest. No blue edge has both ends in one red component.
\item[\textup{(G2)}] Every blue edge is an edge of exactly one node. So $E(T)$ is the disjoint union of the
  pairs.
\item[\textup{(G3)}] The edges of $Q_U$ are the red edges with both ends in $V_U$ and the edges of the pairs
  $N_h$ of the nodes $h$ with $U_h$ a subgraph of $U$. $Q_U$ is connected.
\item[\textup{(G4)}] For a node $i$: $V_{U_i}$ is the disjoint union of $V_{U'_i}$ and $V_{U''_i}$; each of
  $e_i$, $f_i$ has one end in $V_{U'_i}$ and one end in $V_{U''_i}$; and
  $E(Q_{U_i})=E(Q_{U'_i})\cup E(Q_{U''_i})\cup\{e_i,f_i\}$.
\end{condlist}

\subsection*{Protected and free threads; the official cycles}\label{a2:official-sec}

\begin{definition}[Protected and free threads; official cycles]\label{def:official}\label{a2:official-def}
Let a frame of $H$ be given. The thread $\thr{t}$ is \emph{protected} if $t$ is an original blue edge, and
\emph{free} if $t$ is an original red edge; then $t$ is a \emph{free edge}. $\HP$ is the union of the
protected threads. For a free edge
$\eps$, $\Deps$ is a fixed cycle of $H$ that contains $\thr{\eps}$ and no other free thread, directed along
$\thr{\eps}$. $\Te$ is the subgraph of $Q$ formed by all red edges and the edges $e_1,\dots,e_s$. The
\emph{official cycle} $C_i$ is the fundamental cycle of $f_i$ in $\Te$, directed along $f_i$.
\end{definition}

\begin{lemma}[Official cycles]\label{lem:official}\label{a2:official}
For every frame of $H$:
\begin{condlist}{(O6)}
\item[\textup{(O1)}] The red edges of $Q$ form a forest. For every choice of one edge $g_i$ in every pair
  $N_i$, the red edges and the edges $g_1,\dots,g_s$ form a spanning tree $\Tg$ of every component $Q_b$,
  and of the graph of every stage. In particular $\Te$ is such a tree.
\item[\textup{(O2)}] $C_i$ contains $e_i$ and $f_i$.
\item[\textup{(O3)}] If $l<i$, then $C_l$ contains no edge of $N_i$.
\item[\textup{(O4)}] If $l>i$, then $C_l$ does not contain $f_i$. \textup{(}It can contain
  $e_i$.\textup{)}
\item[\textup{(O5)}] For every abelian group $A$, every $A$-flow of $Q$ is a sum
  $x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ with $x_i$ in $A$, in exactly one way.
\item[\textup{(O6)}] $\HP$ is connected and contains every vertex of $H$ that is not an interior vertex of
  a free thread; and the cycle $\Deps$ exists for every free edge $\eps$.
\end{condlist}
\end{lemma}

In \textup{(O1)}, ``$\Tg$ is a spanning tree of the graph $Q_U$ of a stage $U$'' means: the edges of $\Tg$ in
$Q_U$ form a spanning tree of $Q_U$. This holds for every stage, also for the stages with one vertex.

\begin{proof}
\textup{(O1)} The red edges form a forest by \textup{(G1)}. Let one edge $g_i$ in every pair $N_i$ be
chosen. For a stage $U$ let $\Tg_U$ be the graph with the vertex set $V_U$ whose edges are the red edges with
both ends in $V_U$ and the edges $g_h$ of the nodes $h$ with $U_h$ a subgraph of $U$. We show by induction
on the $2$-construction that $\Tg_U$ is a spanning tree of $Q_U$. If $U$ has one vertex, then $V_U$ is one
red component; it is connected by its red edges, and they form a forest; so it is a tree. Let $U=U_i$ be a
node. By induction $\Tg_{U'_i}$ and $\Tg_{U''_i}$ are trees; by \textup{(G4)} their vertex sets are disjoint
with the union $V_{U_i}$, and $g_i$ has one end in each of them. A red edge with both ends in $V_{U_i}$ has
both ends in one red component, so in $V_{U'_i}$ or in $V_{U''_i}$. A node $h$ with $U_h$ a subgraph of
$U_i$ is $i$, or $U_h$ is a subgraph of $U'_i$ or of $U''_i$. So $\Tg_{U_i}$ is the union of the two trees
and the edge $g_i$: a spanning tree of $Q_{U_i}$. For $U=Q_b/\red$ this is the statement on $Q_b$.

\emph{Consequence.} For every stage $U$ and two vertices of $V_U$, the path of $\Tg$ between them lies in
$Q_U$: it is the path of the tree $\Tg_U$.

\smallskip
\textup{(O2)} By \textup{(G2)} the edges of $Q$ outside $\Te$ are $f_1,\dots,f_s$. So $C_i$ consists of
$f_i$ and of the path of $\Te$ between the ends of $f_i$. Both ends are in $V_{U_i}$, so by the consequence
of \textup{(O1)} this path lies in $Q_{U_i}$. By \textup{(G4)} one end of $f_i$ is in $V_{U'_i}$ and the
other one is in $V_{U''_i}$, and the only edges of $Q_{U_i}$ between these two sets are $e_i$ and $f_i$. The
path does not contain $f_i$. So it contains $e_i$. We note the result as \textup{($\ast$)}: \emph{$C_i$ is
a cycle of $Q_{U_i}$; it consists of $f_i$, of $e_i$, of a path of $\Te$ in $Q_{U'_i}$ and of a path of $\Te$
in $Q_{U''_i}$.}

\smallskip
\textup{(O3)} Let $l<i$. By \textup{($\ast$)}, $C_l$ is a cycle of $Q_{U_l}$. By \textup{(G3)} the
blue edges of $Q_{U_l}$ are the edges of the pairs $N_h$ with $h=l$ or $h$ below $l$; so $h\le l<i$. The
pairs are disjoint. So no edge of $N_i$ is an edge of $Q_{U_l}$.

\smallskip
\textup{(O4)} All edges of $C_l$ other than $f_l$ are in $\Te$. The edge $f_i$ is not in $\Te$, and
$f_i\ne f_l$.

\smallskip
\textup{(O5)} By \textup{(O1)}, $\Te$ is a spanning tree in every component of $Q$. The edges outside $\Te$
are $f_1,\dots,f_s$, and $C_i$ is the fundamental cycle of $f_i$, directed along $f_i$. This is
Lemma~\ref{lem:cycledec}~(a); the coefficients are $x_i=Y(f_i)$ for the flow $Y$.

\smallskip
\textup{(O6)} $T_b$ is a spanning tree of $Q_b$. The contraction of the expansion edges maps it onto a
connected spanning subgraph of $K_b$; its edges are the original edges of $T_b$, that is the original blue
edges of $Q_b$. The graph $H_0$ is connected, and every edge of $H_0$ is in a block. So the original blue
edges of $Q$ form a connected spanning subgraph of $H_0$: two vertices of $H_0$ are joined by a path of
$H_0$, and the two ends of every edge of this path are joined by original blue edges in the block of this
edge. Replace the edges by their threads: $\HP$ is connected, and it contains all vertices of $H_0$ and the
interior vertices of the protected threads. The other vertices of $H$ are interior vertices of free threads.

Let $\eps$ be a free edge, in the block $K_b$. It is an original edge of $Q_b$ that is not in $T_b$. Its
fundamental cycle in $T_b$ is mapped by the contraction of the expansion edges to a closed trail of $K_b$
that contains $\eps$ once and, apart from $\eps$, original blue edges only. The edges of a closed trail form
a graph in which every vertex has an even degree; so every edge of it lies on a cycle of this graph. Take
such a cycle through $\eps$. $K_b$ is loopless, so this cycle has more edges than $\eps$, and they are
original blue edges. Replace the edges of this cycle by their threads. This gives a cycle of $H$ that
contains $\thr{\eps}$ and, apart from it, protected threads only.
\end{proof}

By \textup{(O2)}, \textup{(O3)} and by \textup{($\ast$)} in the proof above, the official cycles are a
closure sequence in the sense of Lemma~\ref{app:closureseq}: every edge of $C_i$ other than $e_i$ and $f_i$
is a red edge or an edge of a pair $N_h$ with $h<i$, and no edge of $N_i$ is on a cycle $C_l$ with $l<i$.

\begin{definition}[The two cycles of a node]\label{a2:twocycles-def}
Let a frame of $H$ be given. $T^{f}$ is the tree $\Tg$ of \textup{(O1)} for the choice $g_i=f_i$ for every
$i$: all red edges and the edges $f_1,\dots,f_s$. For a node $i$ put $C_i^{e}=C_i$, and let $C_i^{f}$ be the
fundamental cycle of $e_i$ in $T^{f}$, with the direction in which it passes $f_i$ forward
\textup{(}by Lemma~\ref{a2:twocycles}~(a) it contains $f_i$\textup{)}.
\end{definition}

\begin{lemma}[The two cycles of a node]\label{a2:twocycles}
Let a frame of $H$ be given and let $i$ be a node.
\begin{condlist}{(a)}
\item[\textup{(a)}] $C_i^{f}$ is a cycle of $Q_{U_i}$. It consists of $e_i$, of $f_i$, of a path of $T^{f}$
  in $Q_{U'_i}$ and of a path of $T^{f}$ in $Q_{U''_i}$. The cycles $C_i^{e}$ and $C_i^{f}$ pass $f_i$
  forward, and they pass $e_i$ in the same direction. So $\chi_{C_i^{e}}$ and $\chi_{C_i^{f}}$ are equal on
  $N_i$.
\item[\textup{(b)}] Let $h\ne i$ be a node. If $h$ is below $i$, then $C_i^{e}$ does not contain $f_h$, and
  $C_i^{f}$ does not contain $e_h$. If $h$ is not below $i$, then no edge of $N_h$ is on $C_i^{e}$ or on
  $C_i^{f}$; this is so for every $h>i$.
\item[\textup{(c)}] $\Delta_i=\chi_{C_i^{f}}-\chi_{C_i^{e}}$ is an integer flow of $Q$. It is $0$ on $N_i$
  and outside $Q_{U_i}$. So it is an integer flow of the graph $Q_{U'_i}\cup Q_{U''_i}$, whose edges are red
  edges and edges of pairs $N_h$ with $h$ below $i$. In particular $\Delta_i$ is $0$ on
  $N_i\cup N_{i+1}\cup\dots\cup N_s$. For every abelian group $A$ and every $x$ in $A$, the $A$-flow
  $x\Delta_i$ is a sum of flows $x'\chi_C$ with $x'$ in $A$ and $C$ a cycle of $Q_{U'_i}\cup Q_{U''_i}$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) The proof of \textup{(O2)}, with the tree $T^{f}$ in the place of $\Te$ and with the names $e_i$ and
$f_i$ exchanged, gives the first two sentences. By \textup{($\ast$)} in the proof of
Lemma~\ref{lem:official}, the cycle $C_i^{e}$ has the same form, with paths of $\Te$. Let both cycles pass
$f_i$ forward, say from its end in $V_{U'_i}$ to its end in $V_{U''_i}$ \textup{(}the other case is the
same\textup{)}. After $f_i$ each of the two cycles stays in
$Q_{U''_i}$ until it passes $e_i$, from the end of $e_i$ in $V_{U''_i}$ to its end in $V_{U'_i}$; then it
goes back in $Q_{U'_i}$. So both pass $e_i$ in the same direction.

(b) Let $h$ be below $i$. All edges of $C_i^{e}$ other than $f_i$ are in $\Te$, and $f_h$ is not in $\Te$.
All edges of $C_i^{f}$ other than $e_i$ are in $T^{f}$, and $e_h$ is not in $T^{f}$. Let $h\ne i$ be not
below $i$. Both cycles are cycles of $Q_{U_i}$, and by \textup{(G3)} the pair $N_h$ has no edge in
$Q_{U_i}$. A node $h>i$ is not below $i$.

(c) $\Delta_i$ is a difference of two integer flows. It is $0$ on $N_i$ by (a), and outside $Q_{U_i}$
because both cycles are in $Q_{U_i}$. By \textup{(G4)} it is therefore $0$ outside $Q_{U'_i}\cup Q_{U''_i}$;
so it is an integer flow of this graph. By \textup{(G3)} the edges of this graph are red edges and edges of
pairs $N_h$ with $U_h$ a subgraph of $U'_i$ or of $U''_i$, that is with $h$ below $i$. The last sentence is
Lemma~\ref{lem:cycledec}~(a) for the $A$-flow $x\Delta_i$ of the graph $Q_{U'_i}\cup Q_{U''_i}$.
\end{proof}

\subsection*{Lists and counts}\label{a2:lists-sec}

In this subsection $\Gam$ is a group, $B$ is a subgroup, $A=\Gam/B$, and $x\mapsto\quo{x}$ is the quotient
map. The \emph{$A$-coordinate} of a $\Gam$-flow $f$ is the $A$-flow $u$ with the values $u(e)=\quo{f(e)}$.
The \emph{$A$-part} of an element $x$ of $\Gam$ is $\quo{x}$.

\begin{definition}[Lists; $H$-good flows]\label{def:lists}\label{a2:lists}
Let a frame of $H$ be given. A \emph{list assignment} $\Lam$ gives every blue edge $t$ of $Q$ a set
$\Lam(t)$ of elements of $A$, with $\Lam(t)$ empty for every expansion edge. $\PL{\Lam}$ is the set of the
$A$-flows $Y$ of $Q$ with $Y(t)\notin\Lam(t)$ for every blue edge $t$.

Let $G$ be a multigraph that contains $H$, and $f$ a nowhere-zero $\Gam$-flow of $G$ with $A$-coordinate
$u$. In the case \textup{(SUB)}, $f$ is \emph{$H$-good} if $u(e)\ne 0$ for every edge $e$ of every
protected thread; then
\[
  \Lam_f(t)=\{\,-u(e) : e\in E(\thr{t})\,\}\qquad\textup{for every original blue edge $t$.}
\]
So $|\Lam_f(t)|\le\len(t)$, $0$ is in $\PL{\Lam_f}$, and for an $A$-flow $Y$ of $Q$: $Y$ is in
$\PL{\Lam_f}$ if and only if $u+\pi(Y)$ is non-zero on all protected threads. \textup{(}$u+\pi(Y)$ means:
add $\pi(Y)$ on $E(H)$ and nothing outside $E(H)$.\textup{)} In the case \textup{(CYC)}, $f$ is
\emph{$H$-good} if $u(e)\ne 0$ for every edge $e$ of $H$.
\end{definition}

The three claims after the display are clear: the thread $\thr{t}$ has $\len(t)$ edges; no element $-u(e)$
of a list is $0$; and $Y(t)\ne -u(e)$ for all edges $e$ of $\thr{t}$ says that $u+\pi(Y)$ is not $0$ on
$\thr{t}$.

\begin{definition}[The counts; counted frame]\label{def:counts}\label{a2:counts}
Let a frame of $H$ be given. The \emph{counts} for $A$ and $B$ are the following inequalities.
\begin{condlist}{(C4)}
\item[\Cone] $2\,\len(e_i)+\len(f_i)<|A|$ for every node $i$ \textup{(}the walk lemma\textup{)}.
\item[\Ctwo] $\len(e_i)+\len(f_i)+\max\{\len(e_i),\len(f_i)\}<|A|$ for every node $i$ \textup{(}the reverse
  choice for a step with non-zero $A$-part\textup{)}.
\item[\Cthree] $\len(e_i)+\len(f_i)+2<|A|$ for every node $i$ \textup{(}the reverse choice for a step in
  $B$\textup{)}.
\item[\Cfour] $\len(\eps)<|B|$ for every free edge $\eps$ \textup{(}the preparation in $B$\textup{)}.
\end{condlist}
The frame is \emph{counted} \textup{(}for $A$ and $B$\textup{)} if \Cone--\Cfour{} hold. Two conditions on
a frame that do not use the groups:
\begin{condlist}{(NR)}
\item[\condS] no pair $N_i$ consists of two original edges whose threads both have $3$ edges;
\item[\condNR] no free thread has $3$ edges \textup{(}every original edge whose thread has $3$ edges is
  blue\textup{)}.
\end{condlist}
\end{definition}

\begin{remark}\label{rem:counts}\label{a2:rem-counts}
The left sides of \Cone, \Ctwo, \Cthree, \Cfour{} are at most $9$, $9$, $8$, $3$. So every frame is counted
if $|A|\ge 10$ and $|B|\ge 4$. If the names are chosen with $\len(e_i)\le\len(f_i)$ for every $i$, then
\Ctwo{} implies \Cone. With these names: a frame with \condS{} is counted if $|A|\ge 9$ and $|B|\ge 4$
\textup{(}left sides at most $7$, $8$, $7$, $3$\textup{)}; a frame with \condNR{} is counted if $|A|\ge 10$
and $|B|\ge 3$ \textup{(}the left side of \Cfour{} is at most $2$\textup{)}.
\end{remark}

\section{Step systems and the master theorem}\label{a3:sec}

This section proves the master theorem in its two forms (Theorems~\ref{thm:master}
and~\ref{thm:masterframe}), three corollaries, and the integer form (Theorem~\ref{thm:Z}). All proofs
are complete here. What is taken from other sections is cited at the place of use, with the property that
is used: liftable steps (Definition~\ref{def:liftable}, Lemma~\ref{lem:liftable}); good subgraphs
(Definition~\ref{def:good}) and the extraction lemma (Lemma~\ref{lem:extraction}); threads, the auxiliary graph, frames, official
cycles, lists and counts (Definitions~\ref{def:threads}, \ref{def:frame}, \ref{def:official},
\ref{def:lists}, \ref{def:counts} and Lemma~\ref{lem:official}). The averaging conditions \AV{} and \AVpp{}
are hypotheses in this section; Lemma~\ref{lem:AVG} proves them for products.

Two rules hold in every proof of this section.
\begin{condlist}{(b)}
\item[\textup{(a)}] Every use of $|A|$ or of $|B|$, other than in the hypotheses of Lemmas~\ref{lem:reverse} and~\ref{lem:walk}, names the count
  that it uses: \Czero{} of Theorem~\ref{thm:master}, or one of \Cone--\Cfour{} of Definition~\ref{def:counts}; every use of the bound
  $\len(t)\le 3$ names \textup{(i)}. Remark~\ref{a3:rem:countuses} lists the places.
\item[\textup{(b)}] \RI{} with six deleted elements, the count \Cone{} and the walk lemma
  (Lemma~\ref{lem:walk}) are used only in the proof of Lemma~\ref{lem:L1}. Every later proof uses
  Lemma~\ref{lem:L1} only through its conclusion. This is why the frame form of the theorem holds.
\end{condlist}

\subsection*{Step systems}

Throughout, $\Gam$ is a finite abelian group, $B$ a subgroup, $A=\Gam/B$, and $x\mapsto\quo{x}$ is the
quotient map. For a $\Gam$-flow $f$ of a multigraph the $A$-flow $u=\quo{f}$ (edge by edge) is the
\emph{$A$-coordinate} of $f$.

\begin{definition}[Step system]\label{def:stepsystem}
A \emph{step system} is a set $\Sig$ of non-zero elements of $\Gam$ with $\Sig=-\Sig$. Put
\[
  \SigB=\Sig\cap B,\qquad \SigA=\{\,\quo{\lambda} : \lambda\in\Sig\,\}\setminus\{0\},
\]
and for every $s$ in $\SigA$ fix one $\lift(s)$ in $\Sig$ with $\quo{\lift(s)}=s$. A \emph{$\Sig$-move} of a
multigraph $G$ is a move $f\to f+\lambda\chi_C$ of $\Fl(G,\Gam)$ with $\lambda$ in $\Sig$. Two flows are
\emph{$\Sig$-joined} if a sequence of $\Sig$-moves leads from one to the other.
\end{definition}

So a $\Sig$-move leads from a nowhere-zero flow to a nowhere-zero flow. The reverse of a $\Sig$-move is a
$\Sig$-move, because $\Sig=-\Sig$. A flow is $\Sig$-joined to itself (the empty sequence).

\begin{definition}[The conditions on a step system]\label{def:conditions}
\begin{condlist}{(R3$^*$)}
\item[\RI] For every set $X$ of at most $6$ elements of $A$, any two elements of $A\setminus X$ are joined
  by a walk in $A\setminus X$ all of whose steps are in $\SigA$.
\item[\RIm] The same for every set $X$ of at most $5$ elements of $A$.
\item[\RII] For every set $X$ of at most $2$ elements of $B$, any two elements of $B\setminus X$ are joined
  by a walk in $B\setminus X$ all of whose steps are in $\SigB$.
\item[\RIII] Any two non-zero elements of $\Gam$ are joined by a walk in $\Gam\setminus\{0\}$ all of whose
  steps are in $\Sig$.
\item[\AV] For every loopless $3$-edge-connected multigraph $G$ with $n\ge 2$ vertices and $m$ edges, every
  nowhere-zero $\Gam$-flow of $G$ is $\Sig$-joined to a nowhere-zero $\Gam$-flow whose $A$-coordinate has at
  most $m/9$ zeros.
\item[\AVpp] For every loopless $3$-edge-connected multigraph $G$ with $n\ge 2$ vertices, every nowhere-zero
  $\Gam$-flow of $G$ is $\Sig$-joined to a nowhere-zero $\Gam$-flow $f'$ such that the multigraph
  $(V(G),\supp(\quo{f'}))$ contains a good subgraph.
\end{condlist}
\end{definition}

A \emph{step} of a walk is the difference of two consecutive terms. \RI{} implies \RIm. \RI{} or \RIm{} with
$X$ empty says: every element of $A$ is a sum of elements of $\SigA$. \RII{} with $X$ empty says: every
element of $B$ is a sum of elements of $\SigB$.

\medskip
\noindent\textbf{Five elementary facts.} Here $G$ is a multigraph, $f$ a $\Gam$-flow of $G$ and $u=\quo{f}$.
An \emph{integer flow} of $G$ is a map $E(G)\to\Z$ with conservation at every vertex.
\begin{condlist}{(E5)}
\item[\textup{(E1)}] $f(e)\ne 0$ if and only if $u(e)\ne 0$, or $u(e)=0$ and $f(e)$ is an element of $B$
  other than $0$. \textup{(}If $u(e)=0$, then $f(e)$ is in $B$.\textup{)}
\item[\textup{(E2)}] If $y$ is in $B$ and $C$ is a cycle of $G$, then $f+y\chi_C$ has the $A$-coordinate
  $u$.
\item[\textup{(E3)}] \emph{Cycle decomposition} \textup{(}Lemma~\ref{lem:cycledec}\textup{)}. Every flow of $G$ with values in an abelian group is a sum
  of flows $x\chi_C$, where $C$ is a cycle of $G$ and $x$ is in the group. Every integer flow of $G$ with
  values in $\{0,1,-1\}$ is a sum $\chi_{O_1}+\dots+\chi_{O_\nu}$ with pairwise edge-disjoint cycles
  $O_1,\dots,O_\nu$ of $G$ \textup{(}$\nu=0$ for the zero flow\textup{)}.
\item[\textup{(E4)}] Every $A$-flow of $G$ is the $A$-coordinate of some $\Gam$-flow of $G$.
\item[\textup{(E5)}] \emph{Contraction.} Let $G'$ be obtained from $G$ in this way: the vertices of each
  class of a partition of $V(G)$ are identified to one vertex, and some edges that have both ends in one
  class are deleted. Then the restriction of a flow of $G$ to $E(G')$ is a flow of $G'$ \textup{(}values in
  any abelian group\textup{)}.
\end{condlist}

\noindent\emph{Proofs.} (E1) and (E2) hold because $B$ is the kernel of the quotient map.

(E3) The first statement is Lemma~\ref{lem:cycledec}~(a). The second one is Lemma~\ref{lem:cycledec}~(b):
for an integer flow with values in $\{0,1,-1\}$ the cycles of the signed form are pairwise edge-disjoint.

(E4) By (E3) the $A$-flow is a sum $\sum_r a_r\chi_{C_r}$. Choose $x_r$ in $\Gam$ with $\quo{x_r}=a_r$. The
$\Gam$-flow $\sum_r x_r\chi_{C_r}$ has this $A$-coordinate.

(E5) Add the conservation equations of $G$ over the vertices of one class. An edge with both ends in the
class enters the class once and leaves it once, so it drops out. What is left is the conservation equation
of $G'$ at the vertex made from the class.\qed

\begin{lemma}\label{lem:AVtoAVpp}
\AV{} implies \AVpp. \textup{(}A loopless multigraph with $n\ge 3$ vertices and more than $(4/3)\,n-2$ edges
contains a good subgraph; for $n=2$ the support has two parallel edges.\textup{)}
\end{lemma}

\begin{proof}
Let $G$ be loopless and $3$-edge-connected with $n\ge 2$ vertices and $m$ edges. Every vertex has degree at
least $3$, so $m\ge 3n/2$. Let $f'$ be the flow that \AV{} gives, with $A$-coordinate $u'$. Then
\[
  |\supp(u')|\ \ge\ m-m/9\ \ge\ (8/9)(3/2)\,n\ =\ (4/3)\,n\ >\ (4/3)\,n-2 .
\]
Let $n\ge 3$. The multigraph $(V(G),\supp(u'))$ is loopless and has $n$ vertices and more than $(4/3)\,n-2$
edges. By Lemma~\ref{lem:extraction}~(a) it contains a cycle with at most $5$ edges or a subdivision of
a loopless $3$-edge-connected multigraph on at least two vertices in which every edge is replaced by a path
with at most $3$ edges. The cycle has at least $2$ vertices, because the multigraph is loopless. This is a
good subgraph (Definition~\ref{def:good}). Let $n=2$. Then $m\ge 3$, so $\supp(u')$ has at least $8m/9>2$
edges. $G$ is loopless, so two of them are parallel. They form a cycle with $2$ edges and $2$ vertices, a
good subgraph of the kind (CYC).
\end{proof}

\subsection*{The subdivision: what is used}

From here to the end of the proof of Lemma~\ref{lem:P}, $H$ is a subdivision as in
Definition~\ref{def:good}~(SUB), with the graphs $H_0$, $K_b$, $Q_b$, $Q$ of Definition~\ref{def:threads},
and a frame of $H$ is given (Definition~\ref{def:frame}). The proofs use the following properties of these
objects, and no other property.
\begin{condlist}{(iii)}
\item[\textup{(i)}] \emph{Threads} \textup{(Definition~\ref{def:threads})}. Every edge of $H$ lies on
  exactly one thread $\thr{t}$, where $t$ is an edge of $H_0$, and $1\le\len(t)\le 3$. The interior vertices
  of a thread have degree $2$ in $H$; the other vertices of $H$ are the vertices of $H_0$. $H_0$ is
  connected and loopless, every edge of $H_0$ lies in exactly one block $K_b$, and every cycle of $H_0$
  lies in one block.
\item[\textup{(ii)}] \emph{The auxiliary graph} \textup{(Definition~\ref{def:threads})}. $E(K_b)$ is a
  subset of $E(Q_b)$, and $K_b$ is obtained from $Q_b$ by the contraction of the expansion edges: the
  vertices of $K_b$ are the components of the subgraph of $Q_b$ formed by all vertices and the expansion
  edges, and an original edge joins the components of its two ends. $\len(t)=0$ for an expansion edge $t$.
\item[\textup{(iii)}] \emph{The frame} \textup{(Definition~\ref{def:frame})}. The blue edges of $Q_b$ form
  a spanning tree $T_b$ of $Q_b$. Every blue edge of $Q$ lies in exactly one pair $N_i$. A \emph{stage}
  is a graph $U$ of the $2$-construction \textup{(}Definition~\ref{a2:twoC}\textup{)}; its vertices are components of the red edges. $V_U$ is the union
  of these components, and $Q_U$ is the subgraph of $Q$ induced on $V_U$. If $U'$ and $U''$ are the two
  operands of the node $i$, then $V_{U'}$ and $V_{U''}$ are disjoint, and each of the edges $e_i$, $f_i$ has
  one end in $V_{U'}$ and the other end in $V_{U''}$ \textup{(}a $2$-join adds two edges, each with one end
  in each of the two graphs; Lemma~\ref{app:operands}~(c)\textup{)}. The names $e_i$, $f_i$ can be exchanged at every node; the result is
  a frame again.
\item[\textup{(iv)}] \emph{Official cycles} \textup{(Definition~\ref{def:official},
  Lemma~\ref{lem:official})}. The statements \textup{(O1)--(O6)}. Of \textup{(O1)} we use, with $Q_U$ as in the notation for a frame after Definition~\ref{def:frame} and the paragraph after
  Lemma~\ref{lem:official}: for every choice
  of one edge $g_i$ in every pair, $\Tg$ is a spanning tree of every component $Q_b$; and for every stage
  $U$, the edges of $\Te$ in $Q_U$ form a spanning tree of $Q_U$ \textup{(}the proof of \textup{(O1)}
  shows this for every stage, by induction on the $2$-construction, from Lemmas~\ref{app:count}
  and~\ref{app:operands}\textup{)}. The blue edges of $\Tg$ are the edges
  $g_i$. The cycle $\Deps$ contains $\thr{\eps}$ and no other free thread, and it is directed along
  $\thr{\eps}$.
\item[\textup{(v)}] \emph{Lists and counts} \textup{(Definitions~\ref{def:lists}, \ref{def:counts})}. A
  list assignment is empty on every expansion edge. An $H$-good flow is nowhere zero. For an $H$-good flow
  $f$ with $A$-coordinate $u$: $|\Lam_f(t)|\le\len(t)$; $0$ is in $\PL{\Lam_f}$; and an $A$-flow $Y$ of $Q$
  is in $\PL{\Lam_f}$ if and only if $u+\pi(Y)$ is non-zero on every edge of every protected thread.
  Here and below, $u+\pi(Y)$ means: add $\pi(Y)$ on $E(H)$ and nothing outside $E(H)$.
\end{condlist}
Whenever $H$ is a subgraph of a multigraph $G$, the reference orientation of $G$ on $E(H)$ is the direction
of the threads. This is no restriction: a change of the reference orientation of an edge changes the sign of
all flow values on this edge and nothing else. For a flow $Y$ of $Q$, with values in $A$ or in $\Z$, $\pi(Y)$
has the value $Y(t)$ on every edge of $\thr{t}$, for every original edge $t$.

Lemma~\ref{a2:flows} describes the flows of $H$ and of $Q$. Below we use its parts \textup{(a)},
\textup{(c)} and \textup{(d)}: every cycle of $H$ is a union of threads, and for a cycle $O$ of $H$ with a
direction, $\chi_O$ is constant, $1$ or $-1$, on the edges of each thread of $O$; every flow of $H$ is
constant on the edges of each thread; $\pi(Y)$ is an $A$-flow of $H$ for every $A$-flow $Y$ of $Q$, and
every $A$-flow of $H$ is $\pi(Y)$ for some $A$-flow $Y$ of $Q$; and for every cycle $C$ of $Q$ with a
direction there are pairwise edge-disjoint directed cycles $O_1,\dots,O_\nu$ of $H$ \textup{(}$\nu=0$ is
possible\textup{)} with $\pi(x\chi_C)=x\,(\chi_{O_1}+\dots+\chi_{O_\nu})$ for every $x$ in $A$.

\subsection*{The reverse choice and the walk lemma}

\begin{lemma}[Reverse choice]\label{lem:reverse}
Let $\Lam$ be a list assignment.
\begin{condlist}{(a)}
\item[\textup{(a)}] If $|\Lam(e_i)|+|\Lam(f_i)|<|A|$ for every node $i$, then for every $A$-flow $Y_0$ of
  $Q$ there are $x_1,\dots,x_s$ in $A$ with $Y_0+x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ in $\PL{\Lam}$.
\item[\textup{(b)}] Let $E'$ be a set of red edges of $Q$, and for every $\eps$ in $E'$ let $\Phi(\eps)$ be
  a set of elements of $A$, not all of $A$. Let $i(\eps)$ be the least $i$ with $\eps$ on $C_i$, if there is
  one. If for every node $i$
  \[
    |\Lam(e_i)|+|\Lam(f_i)|+\sum_{\eps\in E',\ i(\eps)=i}|\Phi(\eps)|\ <\ |A|,
  \]
  then there is $Y$ in $\PL{\Lam}$ with $Y(\eps)\notin\Phi(\eps)$ for every $\eps$ in $E'$.
\end{condlist}
\end{lemma}

\begin{proof}
Every blue edge of $Q$ lies in exactly one pair \textup{(iii)}. By (O2) the cycle $C_i$ contains $e_i$ and
$f_i$; so $\chi_{C_i}$ has the value $1$ or $-1$ on each of them. By (O3) no cycle $C_l$ with $l<i$ contains
an edge of $N_i$.

(a) Choose $x_s,x_{s-1},\dots,x_1$ in this order. Let $x_s,\dots,x_{i+1}$ be chosen, and put
$Z_i=Y_0+\sum_{l>i}x_l\chi_{C_l}$. For an edge $t$ of $N_i$ the flow
$Y=Y_0+x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ has the value
\[
  Y(t)=Z_i(t)+x_i\,\chi_{C_i}(t),
\]
whatever $x_{i-1},\dots,x_1$ are (O3). Since $\chi_{C_i}(t)$ is $1$ or $-1$, the condition
$Y(t)\notin\Lam(t)$ forbids exactly $|\Lam(t)|$ values of $x_i$. The two edges of $N_i$ together forbid at
most $|\Lam(e_i)|+|\Lam(f_i)|<|A|$ values. So $x_i$ can be chosen. In the end $Y(t)\notin\Lam(t)$ for every
blue edge $t$.

(b) Let $E'_0$ be the set of the edges of $E'$ that lie on no official cycle. For $\eps$ in $E'_0$ choose
$y_\eps$ in $A$ outside $\Phi(\eps)$. The blue edges form a spanning tree of the component of $Q$ that
contains $\eps$ \textup{(iii)}. Let $F_\eps$ be the cycle formed by $\eps$ and the path of this tree between
the ends of $\eps$, directed along $\eps$. Its only red edge is $\eps$. Put
$Y_0=\sum_{\eps\in E'_0}y_\eps\chi_{F_\eps}$; so $Y_0(\eps)=y_\eps$ for every $\eps$ in $E'_0$. Choose
$x_s,\dots,x_1$ as in (a), for the flow $Y=Y_0+x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$, with one more condition
on $x_i$: $Y(\eps)\notin\Phi(\eps)$ for every $\eps$ in $E'$ with $i(\eps)=i$. For such an $\eps$ the value
$Y(\eps)=Z_i(\eps)+x_i\,\chi_{C_i}(\eps)$ does not depend on $x_{i-1},\dots,x_1$, because no cycle $C_l$
with $l<i(\eps)$ contains $\eps$. And $\chi_{C_i}(\eps)$ is $1$ or $-1$, so the condition forbids
$|\Phi(\eps)|$ values of $x_i$. By the hypothesis fewer than $|A|$ values of $x_i$ are forbidden in all. So
$x_i$ can be chosen. The flow $Y$ is in $\PL{\Lam}$; $Y(\eps)\notin\Phi(\eps)$ for every $\eps$ in $E'$ that
lies on an official cycle; and $Y(\eps)=Y_0(\eps)=y_\eps\notin\Phi(\eps)$ for $\eps$ in $E'_0$, because no
official cycle contains $\eps$.
\end{proof}

\begin{lemma}[Walk lemma]\label{lem:walk}
Assume \RI. Let $\Lam$ be a list assignment such that for every node $i$
\[
  |\Lam(e_i)|+|\Lam(f_i)|\le 6\qquad\text{and}\qquad 2\,|\Lam(e_i)|+|\Lam(f_i)|<|A|.
\]
Then any two $Y$, $Y'$ in $\PL{\Lam}$ are joined by a sequence $Y=Y_0,Y_1,\dots,Y_n=Y'$ in $\PL{\Lam}$ in
which every difference $Y_r-Y_{r-1}$ is $\sigma\chi_{C_l}$ with $\sigma$ in $\SigA$ and an official cycle
$C_l$. In particular this holds for $\Lam=\Lam_f$, for every $H$-good flow $f$
\textup{(}Definition~\ref{def:lists}\textup{)}, if the frame has \Cone.
\end{lemma}

\begin{proof}
A \emph{good sequence} is a sequence of $A$-flows of $Q$ in which every difference of two consecutive terms
is $\sigma\chi_{C_l}$ with $\sigma$ in $\SigA$ and an official cycle $C_l$. For $i=1,\dots,s+1$ let $\Lam_i$
be the list assignment that is equal to $\Lam$ on the edges of $N_i\cup\dots\cup N_s$ and empty on all other
blue edges. So $\Lam_1=\Lam$ \textup{(iii)}, and $\PL{\Lam_{s+1}}$ is the set of all $A$-flows of $Q$.
Claim($i$): any two members of $\PL{\Lam_i}$ are joined by a good sequence in $\PL{\Lam_i}$. Claim($1$) is
the lemma.
\begin{condlist}{(3c)}
\item[\textup{(1)}] \emph{Claim\textup{(}$s+1$\textup{)}.} Let $Y$, $Y'$ be $A$-flows of $Q$. By (O5),
  $Y'-Y=x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ with $x_i$ in $A$. By \RI{} with $X$ empty every $x_i$ is a sum
  of elements of $\SigA$.\label{a3:use:walk:R1base} Add these terms one by one, cycle after cycle. This is a
  good sequence from $Y$ to $Y'$.
\item[\textup{(2)}] \emph{Notation for the step from Claim\textup{(}$i+1$\textup{)} to
  Claim\textup{(}$i$\textup{)}}, $1\le i\le s$. Write $\chi=\chi_{C_i}$. By (O2), $\chi(e_i)$ and
  $\chi(f_i)$ are $1$ or $-1$. For an $A$-flow $Z$ of $Q$ put
  \[
    X_i^e(Z)=\{\,c\in A : Z(e_i)+c\,\chi(e_i)\in\Lam(e_i)\,\},\qquad
    X_i^f(Z)=\{\,c\in A : Z(f_i)+c\,\chi(f_i)\in\Lam(f_i)\,\},
  \]
  and $X_i(Z)=X_i^e(Z)\cup X_i^f(Z)$. Then $|X_i^e(Z)|=|\Lam(e_i)|$ and $|X_i^f(Z)|=|\Lam(f_i)|$;
  $X_i^e(Z)$ depends only on $Z(e_i)$, and $X_i^f(Z)$ only on $Z(f_i)$; and
  \[
    |X_i(Z)|\ \le\ |\Lam(e_i)|+|\Lam(f_i)|\ \le\ 6 .
  \]
  By (O3) the cycle $C_i$ contains no edge of $N_{i+1}\cup\dots\cup N_s$. So for $Z$ in $\PL{\Lam_{i+1}}$
  and $c$ in $A$:
  \[
    Z+c\chi\in\PL{\Lam_{i+1}};\qquad\text{and}\qquad Z+c\chi\in\PL{\Lam_i}\ \text{ if and only if }\
    c\notin X_i(Z). \tag{$*$}
  \]
\item[\textup{(3)}] \emph{The step.} Assume Claim($i+1$), and let $Y$, $Y'$ be in $\PL{\Lam_i}$. They are
  in $\PL{\Lam_{i+1}}$. Take a good sequence $Y=Y_0,\dots,Y_n=Y'$ in $\PL{\Lam_{i+1}}$, with
  $Y_r-Y_{r-1}=\sigma_r\chi_{C_{l_r}}$. We build a good sequence in $\PL{\Lam_i}$ that starts with $Y$ and
  passes through flows $Y_r+c_r\chi$, $r=0,1,\dots,n$, with $c_0=0$ and $c_r\notin X_i(Y_r)$. For $r=0$:
  $0\notin X_i(Y_0)$ by $(*)$, because $Y$ is in $\PL{\Lam_i}$. Let $r\ge 1$, and let the sequence be built
  up to $Y_{r-1}+c_{r-1}\chi$.
  \begin{condlist}{(3c)}
  \item[\textup{(3a)}] $l_r=i$. Then $Y_{r-1}+c_{r-1}\chi=Y_r+(c_{r-1}-\sigma_r)\chi$. Put
    $c_r=c_{r-1}-\sigma_r$ and add no term. This flow is in $\PL{\Lam_i}$, so $c_r\notin X_i(Y_r)$ by
    $(*)$. No count is used.
  \item[\textup{(3b)}] $l_r<i$. By (O3), $C_{l_r}$ contains no edge of $N_i$. So $Y_r=Y_{r-1}$ on $N_i$ and
    $X_i(Y_r)=X_i(Y_{r-1})$. Choose $c_r$ outside this set. This is possible:
    $|\Lam(e_i)|+|\Lam(f_i)|\le 2\,|\Lam(e_i)|+|\Lam(f_i)|<|A|$, by the second hypothesis of the
    lemma.\label{a3:use:walk:C1weak}
  \item[\textup{(3c)}] $l_r>i$. By (O4), $C_{l_r}$ does not contain $f_i$. So
    $X_i^f(Y_r)=X_i^f(Y_{r-1})$, and
    \[
      |X_i(Y_{r-1})\cup X_i(Y_r)|\ \le\ |X_i^e(Y_{r-1})|+|X_i^e(Y_r)|+|X_i^f(Y_{r-1})|\ =\
      2\,|\Lam(e_i)|+|\Lam(f_i)|\ <\ |A|.
    \]
    The last inequality is the second hypothesis of the lemma; for $\Lam=\Lam_f$ it is the count \Cone,
    see \textup{(5)}. Choose $c_r$ outside $X_i(Y_{r-1})\cup X_i(Y_r)$.\label{a3:use:walk:C1}
  \end{condlist}
  In \textup{(3b)} and \textup{(3c)}: $c_{r-1}$ and $c_r$ are outside $X_i(Y_{r-1})$, a set of at most $6$
  elements by the first hypothesis of the lemma. By \RI{} there is a walk from $c_{r-1}$ to $c_r$ in
  $A\setminus X_i(Y_{r-1})$ with steps in $\SigA$.\label{a3:use:walk:R1} Add the flows $Y_{r-1}+c\chi$ for
  the terms $c$ of this walk after the first term. They are in
  $\PL{\Lam_i}$ by $(*)$, and two consecutive ones differ by $\sigma\chi_{C_i}$ with $\sigma$ in $\SigA$.
  Then add $Y_r+c_r\chi$. It is in $\PL{\Lam_i}$ by $(*)$, because $c_r\notin X_i(Y_r)$; it differs from
  the term before it, $Y_{r-1}+c_r\chi$, by $\sigma_r\chi_{C_{l_r}}$.
\item[\textup{(4)}] \emph{The end of the step.} The sequence has reached $Y_n+c_n\chi$ with
  $c_n\notin X_i(Y_n)$. Also $0\notin X_i(Y_n)$ by $(*)$, because $Y_n=Y'$ is in $\PL{\Lam_i}$. By \RI{}
  there is a walk from $c_n$ to $0$ in $A\setminus X_i(Y_n)$ with steps in $\SigA$.\label{a3:use:walk:R1end}
  Add the flows
  $Y_n+c\chi$ for its terms after the first term. The last one is $Y'$. This proves Claim($i$).
\item[\textup{(5)}] \emph{The case $\Lam=\Lam_f$.} $|\Lam_f(t)|\le\len(t)\le 3$ for every blue edge $t$
  \textup{(v)}, \textup{(i)}. So $|\Lam_f(e_i)|+|\Lam_f(f_i)|\le 6$, and
  $2\,|\Lam_f(e_i)|+|\Lam_f(f_i)|\le 2\,\len(e_i)+\len(f_i)<|A|$ by \Cone.\label{a3:use:walk:C1f}\qedhere
\end{condlist}
\end{proof}

\subsection*{A change of the \texorpdfstring{$A$}{A}-coordinate inside \texorpdfstring{$H$}{H}}

Lemma~\ref{lem:L1} is put together from three parts: the walk lemma, which gives a sequence of steps
$\sigma\chi_{C_l}$; Lemma~\ref{a3:lem:step}, which makes one such step in $G$; and
Lemma~\ref{a3:lem:prepB}, which prepares the free threads for the step. Lemmas~\ref{a3:lem:prepB}
and~\ref{a3:lem:step} do not use \RI, \Cone{} or the walk lemma, and Lemma~\ref{a3:lem:step} holds for every
cycle $C$ of $Q$.

\begin{lemma}[Preparation in $B$]\label{a3:lem:prepB}
Assume \RII, and let the frame have \Cfour. Let $G$ be a multigraph that contains $H$, and $f$ an $H$-good
$\Gam$-flow of $G$ with $A$-coordinate $u$. Let $E^{\circ}$ be a set of free edges. For every $\eps$ in
$E^{\circ}$ put
\[
  W_\eps=\{\,-f(e) : e\in E(\thr{\eps}),\ u(e)=0\,\},
\]
and let $T_\eps$ be a set of at most $\len(\eps)$ elements of $B$ that contains $W_\eps$. Then $f$ is
$\Sig$-joined, by $\Sig$-moves $y\chi_{\Deps}$ with $y$ in $\SigB$ and $\eps$ in $E^{\circ}$, to an $H$-good
flow $f^{\circ}$ with $A$-coordinate $u$ such that for every $\eps$ in $E^{\circ}$
\[
  f^{\circ}=f+y_\eps\ \text{ on } E(\thr{\eps}),\qquad\text{with an element } y_\eps \text{ of } B
  \text{ outside } T_\eps .
\]
$f^{\circ}$ is equal to $f$ outside $E(H)$, and on every free thread $\thr{\eps}$ with $\eps$ not in
$E^{\circ}$.
\end{lemma}

\begin{proof}
$W_\eps$ is a subset of $B$ by (E1), and $0$ is not in $W_\eps$, because $f$ is nowhere zero.
\begin{condlist}{(2)}
\item[\textup{(1)}] \emph{One free edge $\eps$.} If $0$ is not in $T_\eps$, put $y_\eps=0$ and make no
  move. Let $0$ be in $T_\eps$. By \Cfour, $|T_\eps|\le\len(\eps)<|B|$.\label{a3:use:prepB:C4} So there is
  $y_\eps$ in $B$ outside $T_\eps$. $0$ is in $T_\eps$ and not in $W_\eps$, so
  $|W_\eps|\le|T_\eps|-1\le\len(\eps)-1\le 2$; the last step holds because a thread has at most $3$
  edges \textup{(i)}. By \RII{} there is a walk $0=z_0,z_1,\dots,z_\nu=y_\eps$ in
  $B\setminus W_\eps$ with steps in $\SigB$.\label{a3:use:prepB:R2} Make the moves
  $(z_r-z_{r-1})\chi_{\Deps}$, $r=1,\dots,\nu$. After the $r$-th move the flow is $f+z_r\chi_{\Deps}$. Its
  $A$-coordinate is $u$ (E2). It is nowhere zero. Indeed, $\Deps$ is a union of threads
  (Lemma~\ref{a2:flows}~(a)); it contains $\thr{\eps}$ and no other free thread \textup{(iv)}; so its
  edges outside $\thr{\eps}$ lie on protected threads. An edge $e$ of a protected thread has $u(e)\ne 0$,
  because $f$ is $H$-good. An edge $e$ of $\thr{\eps}$ with $u(e)=0$ has the value $f(e)+z_r$, because
  $\Deps$ is directed along $\thr{\eps}$; this is not $0$, because $z_r$ is not in $W_\eps$. The other
  edges of $\thr{\eps}$ have $u(e)\ne 0$. The edges outside $\Deps$ do not change. With (E1): every move is
  a $\Sig$-move. The result $f+y_\eps\chi_{\Deps}$ is $H$-good, it is equal to $f+y_\eps$ on
  $E(\thr{\eps})$, and it is equal to $f$ outside $E(\Deps)$: on every other free thread and outside
  $E(H)$.
\item[\textup{(2)}] \emph{All edges of $E^{\circ}$, one after the other.} Step~(1) for $\eps$ does not
  change the $A$-coordinate, and it changes no value on a free thread other than $\thr{\eps}$. So when the
  turn of $\eps$ comes, the flow at hand is $H$-good with $A$-coordinate $u$, it is still equal to $f$ on
  $\thr{\eps}$, its set $W_\eps$ is the set $W_\eps$ of the statement, and Step~(1) can be made with the
  same $T_\eps$. Later steps do not change
  the values on $\thr{\eps}$.\qedhere
\end{condlist}
\end{proof}

\begin{lemma}[One step inside $H$]\label{a3:lem:step}
Assume \RII, and let the frame have \Cfour. Let $G$ be a multigraph that contains $H$, and $f$ an $H$-good
$\Gam$-flow of $G$ with $A$-coordinate $u$. Let $C$ be a cycle of $Q$ with a direction and $\sigma$ an
element of $\SigA$ such that $u'=u+\pi(\sigma\chi_C)$ is non-zero on every edge of every protected thread.
Then $f$ is $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with $A$-coordinate $u'$
that is equal to $f$ outside $E(H)$.
\end{lemma}

\begin{proof}
Put $\gamma=\lift(\sigma)$; so $\gamma$ is in $\Sig$ and $\quo{\gamma}=\sigma$. By
Lemma~\ref{a2:flows}~(d) and~(a),
\[
  u'=u+\sigma\,(\chi_{O_1}+\dots+\chi_{O_\nu})\quad\text{on } E(H),
\]
with pairwise edge-disjoint cycles $O_1,\dots,O_\nu$ of $H$; every $O_j$ is a union of threads, and
$\chi_{O_j}$ is constant, $1$ or $-1$, on each of its threads. A thread lies on at most one $O_j$. For a free
edge $\eps$ put
\[
  \delta_\eps=\gamma\cdot(\text{the value of }\chi_{O_j}\text{ on }\thr{\eps})\ \text{ if } \thr{\eps}
  \text{ lies on } O_j,\qquad \delta_\eps=0\ \text{ if } \thr{\eps} \text{ lies on no } O_j.
\]
So $\delta_\eps$ is an element of $\Gam$ with
\[
  \quo{\delta_\eps}=u'(e)-u(e)\quad\text{for every edge } e \text{ of } \thr{\eps}. \tag{$**$}
\]
\begin{condlist}{(ii)}
\item[\textup{(i)}] \emph{Preparation in $B$.} For every free edge $\eps$ let $W_\eps$ be as in
  Lemma~\ref{a3:lem:prepB}, and
  \[
    T_\eps=W_\eps\cup\{\,-f(e)-\delta_\eps : e\in E(\thr{\eps}),\ u'(e)=0\,\}.
  \]
  $T_\eps$ is a subset of $B$: if $u'(e)=0$, then $\quo{f(e)+\delta_\eps}=u(e)+u'(e)-u(e)=0$ by $(**)$.
  Every edge $e$ of $\thr{\eps}$ gives at most one element of $T_\eps$. Indeed, let $u(e)=0$ and $u'(e)=0$.
  Then $\quo{\delta_\eps}=0$ by $(**)$. If $\thr{\eps}$ were on some $O_j$, then $\quo{\delta_\eps}$ would
  be $\sigma$ or $-\sigma$, which is not $0$. So $\thr{\eps}$ lies on no $O_j$, $\delta_\eps=0$, and the
  two elements $-f(e)$ and $-f(e)-\delta_\eps$ are equal. Hence $|T_\eps|\le\len(\eps)$.
  Lemma~\ref{a3:lem:prepB}, with $E^{\circ}$ the set of all free edges, gives an $H$-good flow $f^{\circ}$
  with $A$-coordinate $u$, equal to $f$ outside $E(H)$, with $f^{\circ}=f+y_\eps$ on $E(\thr{\eps})$ and
  $y_\eps\notin T_\eps$.\label{a3:use:step:prepB} So for every edge $e$ of a free thread $\thr{\eps}$:
  \[
    \textup{(T)}\qquad \text{if } u'(e)=0,\ \text{ then } f^{\circ}(e)+\delta_\eps\ne 0 .
  \]
  \textup{(}$-f(e)-\delta_\eps$ is in $T_\eps$, so it is not $y_\eps$.\textup{)}
\item[\textup{(ii)}] \emph{The step.} Make the moves $\gamma\chi_{O_1},\dots,\gamma\chi_{O_\nu}$, in this
  order. After the first $j$ of them an edge $e$ of $H$ carries the value $f^{\circ}(e)+\gamma\chi_{O}(e)$,
  with the $A$-coordinate $u(e)+\sigma\chi_O(e)=u'(e)$, if $e$ lies on a cycle $O$ among $O_1,\dots,O_j$;
  and it carries the value $f^{\circ}(e)$, with the $A$-coordinate $u(e)$, if not. These values are not
  $0$:
  \begin{condlist}{--}
  \item[--] on a protected thread, $u(e)\ne 0$ because $f$ is $H$-good, and $u'(e)\ne 0$ by hypothesis;
    use (E1);
  \item[--] on a free thread $\thr{\eps}$ that lies on one of $O_1,\dots,O_j$, the value is
    $f^{\circ}(e)+\delta_\eps$; it is not $0$ by (E1) if $u'(e)\ne 0$, and by \textup{(T)} if $u'(e)=0$;
  \item[--] on every other free thread the value is $f^{\circ}(e)$, and $f^{\circ}$ is nowhere zero.
  \end{condlist}
  The edges outside $E(H)$ do not change. So all these moves are $\Sig$-moves on cycles of $H$. After the
  last one every edge $e$ of $H$ has the $A$-coordinate $u'(e)$; for an edge on no $O_j$ note that
  $u'(e)=u(e)$. The result is nowhere zero and its $A$-coordinate $u'$ is non-zero on the protected
  threads: it is $H$-good. It is equal to $f$ outside $E(H)$.\qedhere
\end{condlist}
\end{proof}

\begin{lemma}[A change of the $A$-coordinate inside $H$]\label{lem:L1}
Assume \RI{} and \RII, and let the frame have \Cone{} and \Cfour. Let $G$ be a multigraph that contains
$H$, $f$ an $H$-good $\Gam$-flow of $G$ with $A$-coordinate $u$, and $Y$ a flow in $\PL{\Lam_f}$. Then $f$
is $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with $A$-coordinate $u+\pi(Y)$ that
is equal to $f$ outside $E(H)$.
\end{lemma}

\begin{proof}
$0$ and $Y$ are in $\PL{\Lam_f}$ \textup{(v)}. The frame has \Cone, so the walk lemma
(Lemma~\ref{lem:walk}, its last sentence) gives a sequence $0=Y_0,Y_1,\dots,Y_n=Y$ in $\PL{\Lam_f}$ with
$Y_r-Y_{r-1}=\sigma_r\chi_{C_{l_r}}$, $\sigma_r$ in $\SigA$.\label{a3:use:L1:walk} We build $H$-good flows
$f=f_0,f_1,\dots,f_n$ of $G$, each $\Sig$-joined to the one before it by $\Sig$-moves on cycles of $H$ and
equal to $f$ outside $E(H)$, such that $f_r$ has the $A$-coordinate $u_r=u+\pi(Y_r)$. Let $f_{r-1}$ be
built. Then
\[
  u_{r-1}+\pi(\sigma_r\chi_{C_{l_r}})=u+\pi(Y_{r-1})+\pi(Y_r-Y_{r-1})=u_r ,
\]
and $u_r$ is non-zero on every edge of every protected thread, because $Y_r$ is in $\PL{\Lam_f}$
\textup{(v)}. So Lemma~\ref{a3:lem:step}, for the flow $f_{r-1}$, the cycle $C_{l_r}$ and $\sigma_r$, gives
$f_r$; its hypotheses \RII{} and \Cfour{} are assumed.\label{a3:use:L1:step} The flow $f_n$ has the $A$-coordinate $u+\pi(Y)$.
\end{proof}

\noindent In the rest of this section we write \condLone{} for the conclusion of Lemma~\ref{lem:L1}, for
a given subdivision $H$ with a given frame: \emph{for every multigraph $G$ that contains $H$, every $H$-good
$\Gam$-flow $f$ of $G$ with $A$-coordinate $u$, and every $Y$ in $\PL{\Lam_f}$, the flow $f$ is
$\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with $A$-coordinate $u+\pi(Y)$ that is
equal to $f$ outside $E(H)$.} By Lemma~\ref{lem:L1}, \condLone{} holds if \RI{} and \RII{} hold and the
frame has \Cone{} and \Cfour.

\subsection*{The path}

\begin{lemma}[The path]\label{lem:P}
Let $p\ne p'$ be vertices of $H$. There is a path $J$ of $H$ from $p$ to $p'$ such that, for every node
$i$, at most $\max\{\len(e_i),\len(f_i)\}$ edges of $J$ lie on the threads of the edges of $N_i$
\textup{(}both threads together; so at most $3$\textup{)}. $J$ can contain any number of free threads.
\end{lemma}

\begin{proof}
An expansion edge has no thread. So ``the threads of the edges of $N_i$'' are the threads of the original
edges of $N_i$; there are two, one or none of them.
\begin{condlist}{(4)}
\item[\textup{(1)}] \emph{The subgraph $H_g$.} Let $g=(g_1,\dots,g_s)$ be a choice of one edge $g_i$ in
  every pair $N_i$. Let $H_g$ be the subgraph of $H$ formed by the vertices of $H_0$ and the threads of all
  original edges of the trees $\Tg$ of all components $Q_b$. Then:
  \begin{condlist}{(1c)}
  \item[\textup{(1a)}] $H_g$ is connected. Reason: $\Tg$ is a spanning tree of $Q_b$ \textup{(iv)}. Under
    the contraction of the expansion edges \textup{(ii)} it becomes a connected subgraph of $K_b$ that
    contains all vertices of $K_b$; its edges are the original edges of $\Tg$. Any two vertices of $H_0$
    are joined by a path of $H_0$; the two ends of an edge of this path lie in one block $K_b$
    \textup{(i)}, and they are joined by original edges of $\Tg$. So the original edges of the trees $\Tg$
    form a connected subgraph of $H_0$ on all vertices of $H_0$. Replace these edges by their threads.
  \item[\textup{(1b)}] A vertex of $H$ is outside $H_g$ only if it is an interior vertex of the thread of
    an original edge that is in some pair $N_i$ and is not $g_i$. Reason: $\Tg$ contains all red edges and
    all edges $g_i$, and every blue edge is in a pair \textup{(iii)}.
  \item[\textup{(1c)}] A path of $H_g$ has, on the threads of the edges of $N_i$, only edges of the thread
    of $g_i$: at most $\len(g_i)\le\max\{\len(e_i),\len(f_i)\}$ edges. Reason: $g_i$ is the only edge of
    $N_i$ in $\Tg$ \textup{(iv)}.
  \end{condlist}
\item[\textup{(2)}] \emph{Case 1: $p$ and $p'$ are interior vertices of the same thread $\thr{t}$.} Let $J$
  be the part of $\thr{t}$ between them. A thread has at most $3$ edges \textup{(i)}, so at most $2$
  interior vertices; hence $J$ has one edge. If $t$ is in a pair $N_i$, then $J$ has
  $1\le\len(t)\le\max\{\len(e_i),\len(f_i)\}$ edge on the threads of $N_i$. $J$ has no edge on the threads
  of the other pairs.
\item[\textup{(3)}] \emph{Case 2: not Case 1, and there is no pair $N_i$ such that $p$ is an interior
  vertex of the thread of one edge of $N_i$ and $p'$ an interior vertex of the thread of the other edge.}
  A vertex is an interior vertex of at most one thread. So, by the case, every pair $N_i$ has at most one
  edge whose thread has $p$ or $p'$ as an interior vertex. If there is such an edge, let it be $g_i$; if
  not, put $g_i=e_i$. By \textup{(1b)}, $p$ and $p'$ are in $H_g$. By \textup{(1a)} there is a path $J$ of
  $H_g$ from $p$ to $p'$. By \textup{(1c)} it is as stated.
\item[\textup{(4)}] \emph{Case 3: $p$ is an interior vertex of $\thr{t}$ and $p'$ an interior vertex of
  $\thr{t'}$, where $t\ne t'$ are the two edges of one pair $N_i$.} Let $U'$, $U''$ be the two operands of
  the node $i$. By \textup{(iii)}, $t$ has an end $x_1$ in $V_{U'}$ and an end in $V_{U''}$, and $t'$ has
  an end $x_2$ in $V_{U'}$ and an end in $V_{U''}$. So each of the threads $\thr{t}$, $\thr{t'}$ has one
  end \emph{on the side of $U'$} \textup{(}the vertex of $H_0$ that comes from $x_1$, from
  $x_2$\textup{)} and one end on the side of $U''$. Let $c$ be the number of edges of $\thr{t}$ between
  $p$ and the end on the side of $U'$, and $c'$ the same for $\thr{t'}$ and $p'$. The numbers of edges to
  the ends on the side of $U''$ are $\len(t)-c$ and $\len(t')-c'$. The two sums $c+c'$ and
  $(\len(t)-c)+(\len(t')-c')$ add up to $\len(t)+\len(t')$. So one of them is at most
  $(\len(t)+\len(t'))/2\le\max\{\len(t),\len(t')\}$. Let it be $c+c'$; the other case is the same with
  $U'$ and $U''$ exchanged.

  By \textup{(iv)} the edges of $\Te$ in $Q_{U'}$ form a spanning tree of $Q_{U'}$. It contains a path $R$
  from $x_1$ to $x_2$. The edges $t$, $t'$ are not edges of $Q_{U'}$: each has an end outside $V_{U'}$. So
  $R$ contains neither $t$ nor $t'$, and every blue edge of $R$ is an edge $e_l$ with $l\ne i$. Contract
  the expansion edges and replace the original edges of $R$ by their threads. The result $L$ is a connected
  subgraph of $H$ \textup{(}one vertex, if $R$ has no original edge\textup{)}. It contains the ends of
  $\thr{t}$ and of $\thr{t'}$ on the side of $U'$. It has no edge on $\thr{t}$ or $\thr{t'}$. For a pair
  $N_l$ with $l\ne i$ it has edges on the thread of $e_l$ only.

  Let $J$ be a path from $p$ to $p'$ in the union of $L$, the part of $\thr{t}$ from $p$ to its end on
  the side of $U'$, and the part of $\thr{t'}$ from $p'$ to its end on the side of $U'$. This union is
  connected, so $J$ exists. On the threads of $N_i$ the path $J$ has at most
  $c+c'\le\max\{\len(e_i),\len(f_i)\}$ edges. On the threads of a pair $N_l$, $l\ne i$, it has at most
  $\len(e_l)\le\max\{\len(e_l),\len(f_l)\}$ edges.
\end{condlist}
The three cases cover all pairs $p\ne p'$. The bound ``at most $3$'' holds because $\len(t)\le 3$
\textup{(i)}.
\end{proof}

\subsection*{The lift of one move of the contracted graph}

Now $H$ is a cycle or a subdivision. If $H$ is a cycle of a multigraph $G$, a nowhere-zero $\Gam$-flow $f$
of $G$ is \emph{$H$-good} if $\quo{f}(e)\ne 0$ for every edge $e$ of $H$ (Definition~\ref{def:lists}).

\begin{lemma}[The lift of one move of the contracted graph]\label{lem:L2}
Assume $|A|\ge 8$, \RI{} and \RII. Let $G$ be a bridgeless multigraph and $H$ a subgraph of $G$ that is a
cycle with at most $5$ edges \textup{(}case \textup{CYC)}, or a subdivision with a counted frame
\textup{(}case \textup{SUB)}. Let $G^*=G/H$ be the multigraph obtained from $G$ by the identification of
$V(H)$ to one vertex and the deletion of $E(H)$. Let $f$ be an $H$-good $\Gam$-flow of $G$ with restriction
$f^*$ to $G^*$, and let $g^*=f^*+\lambda\chi_{C^*}$ be the result of a $\Sig$-move of $G^*$. Then $f$ is
$\Sig$-joined to an $H$-good $\Gam$-flow $g$ of $G$ whose restriction to $G^*$ is $g^*$.

\textup{(}The frame form: the same holds with \RIm{} in the place of \RI{} and, in the place of \Cone, the
conclusion of Lemma~\textup{\ref{lem:L1}} for this $H$ and all $f$, $Y$.\textup{)}
\end{lemma}

\begin{proof}
We prove the frame form. It contains the first form: \RI{} implies \RIm, and for a subdivision with a
counted frame \condLone{} holds by Lemma~\ref{lem:L1}. So we assume: $|A|\ge 8$; \RIm; \RII; and in the
case SUB the frame has \Ctwo, \Cthree, \Cfour, and \condLone{} holds. Let $u$ be the $A$-coordinate of $f$.
\begin{condlist}{(5)}
\item[\textup{(1)}] \emph{The contracted graph.} $E(G^*)=E(G)\setminus E(H)$. Let $v^*$ be the vertex of
  $G^*$ made from $V(H)$. By (E5) the restriction of a flow of $G$ to $E(G^*)$ is a flow of $G^*$. $C^*$ is
  a cycle of $G^*$ with a direction, $\lambda$ is in $\Sig$, and $f^*$ and $g^*$ are nowhere zero.
\item[\textup{(2)}] \emph{The cycle $C$.} If $C^*$ does not contain $v^*$, its edges form a cycle of $G$.
  If $C^*$ contains $v^*$, its edges form in $G$ a path between two vertices $p$, $p'$ of $H$ whose other
  vertices are outside $V(H)$, or, if $p=p'$, a cycle of $G$. \textup{(}$C^*$ is a loop at $v^*$, or it has
  exactly two edges at $v^*$.\textup{)}

  If the edges of $C^*$ form a cycle of $G$, direct it as $C^*$ and put $g=f+\lambda\chi_{C^*}$. This flow
  is equal to $g^*$ on $E(G^*)$ and to $f$ on $E(H)$. So it is nowhere zero, the move is a $\Sig$-move,
  $g$ is $H$-good, and its restriction is $g^*$.

  From now on the edges of $C^*$ form a path between $p\ne p'$. For every path $J$ of $H$ from $p$ to $p'$
  the union $C=C^*\cup J$ is a cycle of $G$, because all vertices of $J$ are in $V(H)$. Direct $C$ so that
  $\chi_C=\chi_{C^*}$ on $E(G^*)$. The path $J$ is chosen below. In each case we reach an $H$-good flow
  $f'$ that is equal to $f$ outside $E(H)$, and then make the move $g=f'+\lambda\chi_C$. On $E(G^*)$ the
  flow $g$ is equal to $f^*+\lambda\chi_{C^*}=g^*$; so it is not $0$ there, and the restriction of $g$ is
  $g^*$. It remains to look at the edges of $H$.
\item[\textup{(3)}] \emph{Case \textup{CYC}.} Direct the cycle $H$. Let $J$ be an arc of $H$ between $p$
  and $p'$ with at most $2$ edges; it exists because $H$ has at most $5$ edges.

  $\quo{\lambda}=0$. Put $f'=f$. By (E2) the move $\lambda\chi_C$ does not change the $A$-coordinate, which
  is non-zero on $E(H)$. So $g$ is nowhere zero (E1) and $H$-good.

  $\quo{\lambda}\ne 0$. Put
  \begin{align*}
    X  &= \{\,c\in A : u+c\chi_H \text{ has a zero on } E(H)\,\},\\
    X' &= \{\,c\in A : u+c\chi_H+\quo{\lambda}\chi_C \text{ has a zero on } E(J)\,\}.
  \end{align*}
  Every edge of $H$ excludes one value of $c$, because $\chi_H$ is $1$ or $-1$ on it. So $|X|\le 5$,
  $|X'|\le 2$, and $0$ is not in $X$, because $f$ is $H$-good. By the hypothesis $|A|\ge 8$ \textup{(}it is \Czero{} of
  Theorem~\ref{thm:master}\textup{)}, $|X\cup X'|\le 5+2<|A|$; choose
  $c$ outside $X\cup X'$.\label{a3:use:L2:C0} By \RIm{} there is a walk $0=c_0,c_1,\dots,c_\nu=c$ in
  $A\setminus X$ with steps $d_r=c_r-c_{r-1}$ in $\SigA$.\label{a3:use:L2:R1m} Make the moves
  $\lift(d_r)\chi_H$, $r=1,\dots,\nu$. After the $r$-th move the $A$-coordinate is $u+c_r\chi_H$; it is
  non-zero on $E(H)$, because $c_r$ is not in $X$; outside $E(H)$ nothing changes. So these are
  $\Sig$-moves (E1). The result $f'$ is $H$-good and equal to $f$ outside $E(H)$. Now $g=f'+\lambda\chi_C$
  has, on $E(H)$, the $A$-coordinate $u+c\chi_H$ outside $J$ and $u+c\chi_H+\quo{\lambda}\chi_C$ on $J$.
  Both are non-zero, because $c$ is not in $X$ and not in $X'$. So $g$ is nowhere zero and $H$-good.
\item[\textup{(4)}] \emph{Case \textup{SUB}, $\quo{\lambda}\ne 0$.} Let $J$ be the path of
  Lemma~\ref{lem:P}, and let $j_i$ be the number of edges of $J$ on the threads of the edges of $N_i$.
  So $j_i\le\max\{\len(e_i),\len(f_i)\}$.
  \begin{condlist}{(4c)}
  \item[\textup{(4a)}] \emph{The protected threads.} For an original blue edge $t$ put
    \[
      \Lam_1(t)=\Lam_f(t)\cup\{\,-u(e)-\quo{\lambda}\chi_C(e) : e\in E(\thr{t})\cap E(J)\,\},
    \]
    and let $\Lam_1$ be empty on the expansion edges. Then, for every node $i$,
    \[
      |\Lam_1(e_i)|+|\Lam_1(f_i)|\ \le\ \len(e_i)+\len(f_i)+j_i\ \le\
      \len(e_i)+\len(f_i)+\max\{\len(e_i),\len(f_i)\}\ <\ |A|
    \]
    by \textup{(v)} and \Ctwo.\label{a3:use:L2:C2} By Lemma~\ref{lem:reverse}~(a), with $Y_0=0$, there
    is $Y$ in $\PL{\Lam_1}$. It is in $\PL{\Lam_f}$, because $\Lam_1$ contains $\Lam_f$. By \condLone{},
    $f$ is $\Sig$-joined to an $H$-good flow $f_1$ with $A$-coordinate $u_1=u+\pi(Y)$ that is equal to $f$
    outside $E(H)$.\label{a3:use:L2:L1a} For an edge $e$ of $J$ on a protected thread $\thr{t}$:
    $u_1(e)+\quo{\lambda}\chi_C(e)=u(e)+Y(t)+\quo{\lambda}\chi_C(e)\ne 0$, because $Y(t)$ is not in
    $\Lam_1(t)$.
  \item[\textup{(4b)}] \emph{The free threads.} Let $E^{\circ}$ be the set of the free edges $\eps$ such
    that $\thr{\eps}$ has an edge on $J$. Their number is not bounded. For $\eps$ in $E^{\circ}$ put
    \begin{align*}
      W_\eps &= \{\,-f_1(e) : e\in E(\thr{\eps}),\ u_1(e)=0\,\},\\
      T_\eps &= W_\eps\cup\{\,-f_1(e)-\lambda\chi_C(e) : e\in E(\thr{\eps})\cap E(J),\
                u_1(e)+\quo{\lambda}\chi_C(e)=0\,\}.
    \end{align*}
    $T_\eps$ is a subset of $B$: the $A$-coordinate of $f_1(e)+\lambda\chi_C(e)$ is
    $u_1(e)+\quo{\lambda}\chi_C(e)$. Every edge $e$ of $\thr{\eps}$ gives at most one element of $T_\eps$:
    for an edge of $J$, $\chi_C(e)$ is $1$ or $-1$ and $\quo{\lambda}\ne 0$, so $u_1(e)=0$ and
    $u_1(e)+\quo{\lambda}\chi_C(e)=0$ exclude each other. Hence $|T_\eps|\le\len(\eps)$. By
    Lemma~\ref{a3:lem:prepB} \textup{(}it uses \RII{} and \Cfour\textup{)}, $f_1$ is $\Sig$-joined to an
    $H$-good flow $f_2$ with $A$-coordinate $u_1$, equal to $f_1$ outside $E(H)$, with $f_2=f_1+y_\eps$ on
    $E(\thr{\eps})$ and $y_\eps\notin T_\eps$, for every $\eps$ in $E^{\circ}$.\label{a3:use:L2:prepB}
  \item[\textup{(4c)}] \emph{The move.} Put $f'=f_2$ and $g=f_2+\lambda\chi_C$. On an edge $e$ of $J$ the
    new $A$-coordinate is $u_1(e)+\quo{\lambda}\chi_C(e)$. If $e$ is on a protected thread, this is not
    $0$ by \textup{(4a)}. If $e$ is on a free thread $\thr{\eps}$ and this is $0$, then
    $-f_1(e)-\lambda\chi_C(e)$ is in $T_\eps$, so it is not $y_\eps$, and
    $g(e)=f_1(e)+y_\eps+\lambda\chi_C(e)\ne 0$. The edges of $H$ outside $J$ do not change. So $g$ is
    nowhere zero (E1), the move is a $\Sig$-move, and $g$ is $H$-good: on the protected threads its
    $A$-coordinate is $u_1$ outside $J$ and $u_1+\quo{\lambda}\chi_C$ on $J$.
  \end{condlist}
\item[\textup{(5)}] \emph{Case \textup{SUB}, $\quo{\lambda}=0$.} So $\lambda$ is in $\SigB$.
  \begin{condlist}{(5c)}
  \item[\textup{(5a)}] \emph{The path $J$.} A thread has at most $3$ edges \textup{(i)}. So every
    interior vertex of a thread is next to an end of the thread, and two interior vertices of one thread
    are next to each other. If $p$ and $p'$ are interior vertices of the same free thread, $J$ is the edge
    of this thread between them. Otherwise: if $p$ is an interior vertex of a free thread, let $q$ be an
    end of this thread that is next to $p$, and let $J$ start with the edge from $p$ to $q$; if not, put
    $q=p$. In the same way $p'$ gives $q'$, and $J$ ends with the edge from $q'$ to $p'$ if $q'\ne p'$. By
    (O6), $q$ and $q'$ are in $\HP$, and $\HP$ is connected; between $q$ and $q'$ the path $J$ runs inside
    $\HP$. \textup{(}An interior vertex of a free thread is not in $\HP$; so $J$ is a path.\textup{)} A
    \emph{free piece} of $J$ is the part of $J$ on one free thread. Hence: $J$ has at most two free pieces;
    they lie on different free threads; \emph{each has exactly one edge}; and all other edges of $J$ are on
    protected threads.
  \item[\textup{(5b)}] \emph{The $A$-coordinate on $J$.} Let $E'$ be the set of the free edges $\eps$ such
    that $\thr{\eps}$ has a free piece of $J$; so $|E'|\le 2$. For $\eps$ in $E'$ let $e_\eps$ be the edge
    of this free piece, and $\Phi(\eps)=\{-u(e_\eps)\}$: one element, not all of $A$ by
    the hypothesis $|A|\ge 8$ \textup{(}\Czero\textup{)}.\label{a3:use:L2:C0phi} For every
    node $i$,
    \[
      |\Lam_f(e_i)|+|\Lam_f(f_i)|+\sum_{\eps\in E',\ i(\eps)=i}|\Phi(\eps)|\ \le\ \len(e_i)+\len(f_i)+2\
      <\ |A|
    \]
    by \textup{(v)} and \Cthree.\label{a3:use:L2:C3} By Lemma~\ref{lem:reverse}~(b) there is $Y$ in
    $\PL{\Lam_f}$ with $Y(\eps)\ne -u(e_\eps)$ for every $\eps$ in $E'$. By \condLone{}, $f$ is
    $\Sig$-joined to an $H$-good flow $f_1$ with $A$-coordinate $u_1=u+\pi(Y)$ that is equal to $f$ outside
    $E(H)$.\label{a3:use:L2:L1b} $u_1$ is non-zero on the protected threads, and on a free piece
    $u_1(e_\eps)=u(e_\eps)+Y(\eps)\ne 0$. So $u_1$ is non-zero on every edge of $J$.
  \item[\textup{(5c)}] \emph{The move.} Put $f'=f_1$ and $g=f_1+\lambda\chi_C$. By (E2) the $A$-coordinate
    does not change; it is non-zero on $J$. So $g$ is nowhere zero (E1) and $H$-good. The group $B$ and
    the condition \RII{} are not used in this case, except inside \condLone.\qedhere
  \end{condlist}
\end{condlist}
\end{proof}

\subsection*{The master theorem}

\begin{theorem}[The master theorem]\label{thm:master}
Let $\Gam$ be a finite abelian group, $B$ a subgroup, $A=\Gam/B$, and $\Sig$ a step system. Assume:
\begin{condlist}{(H2)}
\item[\Hone] the step conditions \RI, \RII, \RIII, and the averaging condition \AVpp;
\item[\Htwo] the counts:
  \begin{condlist}{(C0)}
  \item[\Czero] $|A|\ge 8$;
  \item[] and in \AVpp{} the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a
    subdivision that has a counted frame, that is a frame with \Cone, \Ctwo, \Cthree, \Cfour.
  \end{condlist}
\end{condlist}
Then on every connected bridgeless multigraph $G$ \textup{(}loops allowed\textup{)} every nowhere-zero
$\Gam$-flow is $\Sig$-joined to every $\Gam$-flow whose $A$-coordinate is nowhere zero. Hence any two
nowhere-zero $\Gam$-flows of a bridgeless multigraph are $\Sig$-joined, and $\Fl(G,\Gam)$ is connected for
every finite bridgeless multigraph $G$.
\end{theorem}

\begin{theorem}[The master theorem, frame form]\label{thm:masterframe}
The conclusion of Theorem~\textup{\ref{thm:master}} holds also if, in \Hone, \RI{} is replaced by \RIm,
and, in \Htwo, \Cone{} is replaced by
\begin{condlist}{(L1)}
\item[\condLone] the conclusion of Lemma~\textup{\ref{lem:L1}} holds for the subdivisions $H$ and the
  frames of \Htwo, for every multigraph $G$ that contains $H$.
\end{condlist}
\textup{(}\RI{} for six deleted elements and \Cone{} are used only in the walk lemma, and the walk lemma is
used only in Lemma~\textup{\ref{lem:L1}}.\textup{)}
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:master} and~\ref{thm:masterframe}]
The hypotheses of Theorem~\ref{thm:master} imply those of Theorem~\ref{thm:masterframe}: \RI{}
implies \RIm, and \condLone{} holds by Lemma~\ref{lem:L1}, which uses \RI, \RII, \Cone{} and
\Cfour.\label{a3:use:M:L1} So let the hypotheses of the frame form hold: \RIm, \RII, \RIII, \AVpp, \Czero,
and the good subgraph in \AVpp{} can be chosen \emph{admissible}: a cycle with at most $5$ edges, or a
subdivision with a frame that has \Ctwo, \Cthree, \Cfour{} and \condLone. For an admissible $H$
Lemma~\ref{lem:L2} holds in its frame form.

A \emph{target} of a multigraph is a $\Gam$-flow whose $A$-coordinate is nowhere zero. A target is nowhere
zero (E1).

\smallskip
\noindent\textsc{Claim.} On every connected bridgeless multigraph $G$, every nowhere-zero $\Gam$-flow is
$\Sig$-joined to every target.
\begin{condlist}{(4)}
\item[\textup{(1)}] \emph{The claim gives the theorem.} The first statement is the claim. Let $G$ be a
  bridgeless multigraph. It has a nowhere-zero $A$-flow, because $|A|\ge 6$ by
  \Czero\label{a3:use:M:C0target} \textup{(}Theorem~\ref{q:flows}, the theorems of Seymour and of Tutte: every bridgeless multigraph,
  loops allowed, has a nowhere-zero flow with values in any abelian group of order at least $6$\textup{)}. By (E4) it is the $A$-coordinate of a $\Gam$-flow $h$:
  a target. A cycle of $G$ lies in one component of $G$, and a $\Sig$-move of a component is a $\Sig$-move
  of $G$. So, component after component, the claim joins every nowhere-zero $\Gam$-flow of $G$ to $h$. The
  reverse of a $\Sig$-move is a $\Sig$-move; so any two nowhere-zero $\Gam$-flows are $\Sig$-joined through
  $h$. $\Sig$-moves are moves of $\Fl(G,\Gam)$; so $\Fl(G,\Gam)$ is connected.
\item[\textup{(2)}] \emph{The induction.} We prove the claim by induction on the number $n$ of vertices of
  $G$; for each $n$ first for the loopless graphs, then for the graphs with loops. A connected loopless
  multigraph with one vertex has no edge and only the empty flow. A connected bridgeless loopless
  multigraph with $n\ge 2$ has a cut with exactly $2$ edges or is $3$-edge-connected. So three cases
  remain: \textup{(a)}, \textup{(b)}, \textup{(c)}. In all of them $f$ is a nowhere-zero $\Gam$-flow and
  $h$ a target of $G$.
\item[\textup{(a)}] \emph{$G$ has a loop.} Let $G^-$ be $G$ without its loops. It is connected, bridgeless
  and loopless, and it has $n$ vertices; so the claim holds for $G^-$ \textup{(}the loopless graphs with
  $n$ vertices come first\textup{)}. The restrictions of $f$ and $h$ to
  $G^-$ are a nowhere-zero flow and a target. A $\Sig$-move of $G^-$ is a $\Sig$-move of $G$: the values on
  the loops do not change. So $f$ is $\Sig$-joined to the flow that is equal to $h$ on $E(G^-)$ and to $f$
  on the loops. Now let $e$ be a loop, with the values $x=f(e)$ and $x'=h(e)$. Both are non-zero; $x'$
  because $\quo{x'}\ne 0$. By \RIII{} there is a walk from $x$ to $x'$ in $\Gam\setminus\{0\}$ with steps
  in $\Sig$.\label{a3:use:M:R3} A loop is a cycle with one edge. The moves $\lambda\chi_e$, for the steps
  $\lambda$ of the walk, are $\Sig$-moves: the value on $e$ is never $0$, and no other edge changes. Do
  this for every loop. The result is $h$.
\item[\textup{(b)}] \emph{$G$ is loopless and has a cut with exactly two edges $e_1$, $e_2$.} Let $G/e_1$
  be obtained from $G$ by the identification of the two ends of $e_1$ and the deletion of $e_1$. It is
  connected, it has $n-1$ vertices, and it is bridgeless \textup{(}a cycle of $G$ through an edge $b\ne e_1$ becomes a closed trail of $G/e_1$
  through $b$, and a closed trail through $b$ contains a cycle through $b$\textup{)}; it can have loops. By induction the claim holds for $G/e_1$. By (E5) the restriction of a flow of
  $G$ to $E(G/e_1)$ is a flow of $G/e_1$. Every flow of $G/e_1$ is the restriction of exactly one flow of
  $G$: the value on $e_1$ is fixed by conservation at one end of $e_1$, and conservation at the other end
  then follows from conservation at the vertex of $G/e_1$ made from the two ends. In a flow of $G$ the
  value on $e_1$ is the value on $e_2$ or its negative \textup{(}conservation over one side of the
  cut\textup{)}. So a flow of $G$ is nowhere zero if and only if its restriction is, and it is a target if
  and only if its restriction is. Let $g'\to g'+\lambda\chi_{C'}$ be a $\Sig$-move of $G/e_1$. The edges of
  $C'$ form a cycle of $G$, or a path of $G$ between the two ends of $e_1$; in the second case add $e_1$.
  This gives a cycle $C$ of $G$ with $\chi_C=\chi_{C'}$ on $E(G/e_1)$. If $g$ is the flow of $G$ with
  restriction $g'$, then $g+\lambda\chi_C$ is the flow of $G$ with restriction $g'+\lambda\chi_{C'}$. Both
  are nowhere zero. So every $\Sig$-move of $G/e_1$ lifts to a $\Sig$-move of $G$, and the claim for
  $G/e_1$ gives the claim for $G$.
\item[\textup{(c)}] \emph{$G$ is loopless and $3$-edge-connected, $n\ge 2$.} By \AVpp{} and \Htwo, $f$ is
  $\Sig$-joined to a nowhere-zero flow $f'$ with $A$-coordinate $u'$ such that $(V(G),\supp(u'))$ contains
  an admissible good subgraph $H$.\label{a3:use:M:AVpp} If $H$ is a subdivision, fix a frame of $H$ as in
  \Htwo. $u'$ is non-zero on $E(H)$, so $f'$ is $H$-good. $H$ has at least $2$ vertices
  (Definition~\ref{def:good}). So $G^*=G/H$ has fewer vertices than $G$. It is connected. It is bridgeless: the edges outside $E(H)$ of a cycle of $G$ through an edge $b$ of
  $G^*$ form a closed trail of $G^*$ through $b$, and it contains a cycle through $b$. It can have loops. By induction the claim holds for $G^*$. The restriction of
  $f'$ to $G^*$ is nowhere zero, and the restriction $h^*$ of $h$ is a target of $G^*$. So there are
  $\Sig$-moves of $G^*$ that lead from the restriction of $f'$ through flows $g_0,g_1,\dots,g_\nu=h^*$.
  Lemma~\ref{lem:L2}, used $\nu$ times, gives $H$-good flows $f'=f_0,f_1,\dots,f_\nu$ of $G$, each
  $\Sig$-joined to the one before it, such that the restriction of $f_r$ to $G^*$ is
  $g_r$.\label{a3:use:M:L2} So $f_\nu$ is $H$-good and equal to $h$ outside $E(H)$. Let $u_\nu$ be its
  $A$-coordinate.

  \emph{End, case \textup{CYC}.} Direct the cycle $H$. The $A$-flow $\quo{h}-u_\nu$ is $0$ outside $E(H)$,
  so it is $c\chi_H$ with $c$ in $A$. The set $X=\{\,c'\in A : u_\nu+c'\chi_H \text{ has a zero on }
  E(H)\,\}$ has at most $5$ elements. $0$ is not in $X$, because $f_\nu$ is $H$-good; $c$ is not in $X$,
  because $\quo{h}$ is nowhere zero. By \RIm{} there is a walk from $0$ to $c$ in $A\setminus X$ with steps
  $d_r$ in $\SigA$.\label{a3:use:M:R1m} The moves $\lift(d_r)\chi_H$ are $\Sig$-moves: after each of them
  the $A$-coordinate is non-zero on $E(H)$, and nothing changes outside $E(H)$. The result $f''$ has the
  $A$-coordinate $\quo{h}$ and is equal to $h$ outside $E(H)$. So $h-f''=y\chi_H$ with $\quo{y}=0$, that is
  with $y$ in $B$. By \RII{} with $X$ empty, $y$ is a sum of elements of $\SigB$.\label{a3:use:M:R2cyc} The
  moves on $H$ with these elements are $\Sig$-moves: the $A$-coordinate stays $\quo{h}$ (E2), which is
  nowhere zero (E1). The result is $h$.

  \emph{End, case \textup{SUB}.} The $A$-flow $\quo{h}-u_\nu$ is $0$ outside $E(H)$, so it is an $A$-flow
  of $H$. By Lemma~\ref{a2:flows}~(c) there is an $A$-flow $Y$ of $Q$ with $\pi(Y)=\quo{h}-u_\nu$. $Y$
  is in $\PL{\Lam_{f_\nu}}$, because $u_\nu+\pi(Y)=\quo{h}$ has no zero \textup{(v)}. By \condLone{},
  $f_\nu$ is $\Sig$-joined to a flow $f''$ with $A$-coordinate $\quo{h}$ that is equal to $f_\nu$, hence to
  $h$, outside $E(H)$.\label{a3:use:M:L1end} So $h-f''$ is a flow of $H$ with values in $B$. By (E3) it is
  a sum of flows $y\chi_O$ with $O$ a cycle of $H$ and $y$ in $B$, and by \RII{} with $X$ empty every $y$
  is a sum of elements of $\SigB$.\label{a3:use:M:R2sub} Make these moves one by one. They are
  $\Sig$-moves: the $A$-coordinate stays $\quo{h}$ (E2), which is nowhere zero (E1). The result is
  $h$.\qedhere
\end{condlist}
\end{proof}

\begin{remark}[Where the deletions are used]\label{rem:deletions}
\RI: the walk lemma deletes at most $\len(e_i)+\len(f_i)\le 6$ elements of $A$; the case CYC of
Lemma~\ref{lem:L2} and the end of the proof of Theorem~\ref{thm:master} in the case CYC delete at most
$5$. \RII: the preparation in $B$ \textup{(}Lemma~\ref{lem:L1}, and Lemma~\ref{lem:L2} for a step with
non-zero $A$-part\textup{)} deletes at most $\len(\eps)-1\le 2$ elements of $B$; the end of the proof uses
only that $\SigB$ generates $B$. \RIII{} is used for loops only. \Czero{} is the count $5+2<|A|$ of the
case CYC; the target flow needs $|A|\ge 6$.
\end{remark}

\begin{remark}[Where the counts are used]\label{a3:rem:countuses}
The proofs of this section use the order of $A$, the order of $B$ and the numbers $\len(t)$ at the
following places, and at no other place. $j_i$ is the number of edges of the path $J$ on the threads of the
edges of $N_i$.
\begin{condlist}{(C0)}
\item[\Czero] Lemma~\ref{lem:L2}, case CYC: at most $5+2$ values of $c$ are excluded. Case SUB,
  $\quo{\lambda}=0$: the set $\Phi(\eps)$ of one element is not all of $A$.
  Theorem~\ref{thm:master}: the target needs $|A|\ge 6$.
\item[\Cone] The walk lemma: an offset $c_r$ outside a set of at most
  $2\,|\Lam_f(e_i)|+|\Lam_f(f_i)|\le 2\,\len(e_i)+\len(f_i)$ elements. It is used only through
  Lemma~\ref{lem:L1}.
\item[\Ctwo] Lemma~\ref{lem:L2}, case SUB, $\quo{\lambda}\ne 0$: the reverse choice for lists with
  $\len(e_i)+\len(f_i)+j_i$ elements at the node $i$, and $j_i\le\max\{\len(e_i),\len(f_i)\}$ by
  Lemma~\ref{lem:P}.
\item[\Cthree] Lemma~\ref{lem:L2}, case SUB, $\quo{\lambda}=0$: the reverse choice for lists with
  $\len(e_i)+\len(f_i)$ elements and at most two free edges with one excluded value each.
\item[\Cfour] Lemma~\ref{a3:lem:prepB}: an element of $B$ outside a set of at most $\len(\eps)$ elements.
  It is used in Lemma~\ref{a3:lem:step}, hence in Lemma~\ref{lem:L1}, and in Lemma~\ref{lem:L2}, case
  SUB, $\quo{\lambda}\ne 0$.
\end{condlist}
The bound $\len(t)\le 3$ is used for: at most $6$ deleted elements in the walk lemma; at most $2$ deleted
elements in Lemma~\ref{a3:lem:prepB}; the free pieces with one edge in Lemma~\ref{lem:L2}, case SUB,
$\quo{\lambda}=0$; Case~1 of Lemma~\ref{lem:P}. The frame form uses \Czero, \Ctwo, \Cthree, \Cfour{}
and, in the place of \Cone, the hypothesis \condLone.
\end{remark}

\subsection*{Three corollaries}

Each corollary is Theorem~\ref{thm:master} together with a check of \Htwo. By
Remark~\ref{a3:rem:countuses} this check is a check of the five inequalities \Czero--\Cfour.

\begin{corollary}[No condition on the colouring]\label{cor:i}
Let $|A|\ge 10$ and $|B|\ge 4$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and \AVpp. Then the
conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{proof}
\Hone{} is assumed. \Czero: $|A|\ge 10\ge 8$. Let $H$ be a subdivision that \AVpp{} gives. It has a frame
(Definition~\ref{def:frame}: every truncated cubic $3$-edge-connected graph has a well colouring,
Lemma~\ref{app:wellcolouring}). In every
frame $\len(t)\le 3$ for all $t$. So the left sides of \Cone, \Ctwo, \Cthree{} are at most $2\cdot 3+3=9$,
$3+3+3=9$ and $3+3+2=8$; all are below $10\le|A|$. The left side of \Cfour{} is at most $3<4\le|B|$. So
every frame is counted, and \Htwo{} holds.
\end{proof}

\begin{corollary}[Quotient of order $9$, condition \condS]\label{cor:ii}
Let $|A|\ge 9$ and $|B|\ge 4$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and with \AVpp{} in
this form: the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a subdivision
that has a frame with \condS. Then the conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{proof}
\Hone{} is assumed. \Czero: $|A|\ge 9\ge 8$. Let $H$ be a subdivision with a frame that has \condS. Exchange
the names at the nodes so that $\len(e_i)\le\len(f_i)$ for every node $i$; the result is a frame
\textup{(iii)}, and \condS{} does not depend on the names. If $\len(e_i)=3$, then $\len(f_i)=3$, and $N_i$
consists of two original edges whose threads have $3$ edges; \condS{} excludes this. So $\len(e_i)\le 2$
and $\len(f_i)\le 3$ for every $i$. The left sides: \Cone{} at most $2\cdot 2+3=7$; \Ctwo{} at most
$2+3+3=8$; \Cthree{} at most $2+3+2=7$; all are below $9\le|A|$. \Cfour: at most $3<4\le|B|$. So this frame
is counted, and \Htwo{} holds.
\end{proof}

\begin{corollary}[Subgroup of order $3$, condition \condNR]\label{cor:iii}
Let $|A|\ge 10$ and $|B|=3$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and with \AVpp{} in
this form: the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a subdivision
that has a frame with \condNR. Then the conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{proof}
\Hone{} is assumed. \Czero: $|A|\ge 10\ge 8$. Let $H$ be a subdivision with a frame that has \condNR. The
left sides of \Cone, \Ctwo, \Cthree{} are at most $9$, $9$, $8$, as in the proof of
Corollary~\ref{cor:i}; all are below $10\le|A|$. By \condNR{} every free thread has at most $2$ edges;
so the left side of \Cfour{} is at most $2<3=|B|$. So this frame is counted, and \Htwo{} holds.
\end{proof}

\begin{remark}\label{rem:open}
Corollaries~\ref{cor:ii} and~\ref{cor:iii} are conditional: no statement of this paper says that a
frame with \condS, or a frame with \condNR, exists for every subdivision that the averaging step gives, so
as they stand they give no new modulus and no new group.
\end{remark}

\subsection*{The integer form}

\begin{theorem}[The integer form]\label{thm:Z}
Let $k=ab$ with integers $a,b\ge 2$, $\Gam=\Z_k$, $B=a\Z_k$ \textup{(}the multiples of $a$; $b$
elements\textup{)} and $A=\Z_a$ \textup{(}reduction modulo $a$\textup{)}. Let $\Sig$ be a step system all
of whose elements are liftable, and let $\Gam$, $B$, $\Sig$ satisfy the hypotheses of
Theorem~\textup{\ref{thm:master}} or of Theorem~\textup{\ref{thm:masterframe}}. Then
\begin{condlist}{(a)}
\item[\textup{(a)}] $\Mk(G)$ is connected for every finite bridgeless multigraph $G$ \textup{(}loops
  allowed\textup{)};
\item[\textup{(b)}] $\Ik(G)$ is connected for every finite bridgeless loopless multigraph $G$.
\end{condlist}
\end{theorem}

\begin{proof}
The quotient $\Z_k/a\Z_k$ is $\Z_a$, and the quotient map is the reduction modulo $a$. \Czero{} gives
$a\ge 8$, so $k\ge 16$.

(a) $\Mk(G)=\Fl(G,\Z_k)$. It is connected by Theorem~\ref{thm:master} or
Theorem~\ref{thm:masterframe}.

(b) Let $G$ be loopless, and let $F$, $F'$ be two vertices of $\Ik(G)$. Their reductions $f$, $f'$ modulo
$k$ are nowhere-zero $\Z_k$-flows of $G$, because $1\le|F(e)|\le k-1$. By
Theorem~\ref{thm:master} or Theorem~\ref{thm:masterframe} there are $\Sig$-moves of $G$ that lead
from $f$ through flows $f=f_0,f_1,\dots,f_\nu=f'$. For $r\ge 1$ the step from $f_{r-1}$ to $f_r$ is a move
$f_{r-1}\to f_{r-1}+\lambda\chi_C$ of $\Mk(G)$ with a liftable $\lambda$. By
Definition~\ref{def:liftable}, all integer lifts of $f_{r-1}$ and all integer lifts of $f_r$ lie in one
component of $\Ik(G)$. Every $f_r$ has an integer lift (Lemma~\ref{lem:liftable}~(a)). So this is the same
component for all $r$. It contains $F$ and $F'$. For $\nu=0$ use Lemma~\ref{lem:liftable}~(a): all integer
lifts of one flow lie in one component.

Liftable steps are used only for the $\Sig$-moves of the given loopless graph $G$. Graphs with loops occur
only inside the induction in the proof of Theorem~\ref{thm:master}, where all flows have values in
$\Gam$.
\end{proof}

\section{Averaging in a product}\label{a4:sec}

This section proves Lemma~\ref{lem:AVG} and, as a first consequence, a theorem on groups
\textup{(}Theorem~\ref{thm:G10}\textup{)}. Lemma~\ref{lem:AVG} gives the averaging conditions \AV{} and \AVpp{} of
Definition~\ref{def:conditions} for every step system that contains generators of the two factors of a
product, if $(|B|-1)/(|\Gam|-1)<1/9$. The subgroup $B$ need not be a direct factor: the proof uses it only
through this ratio.

The notation is that of Definition~\ref{def:stepsystem}: $\Gam$ is a finite abelian group, $B$ a subgroup,
$A=\Gam/B$, $x\mapsto\quo{x}$ the quotient map, and the $A$-coordinate of a $\Gam$-flow $f$ is the $A$-flow
$\quo{f}$. A \emph{zero} of the $A$-coordinate of $f$ is an edge $e$ with $\quo{f(e)}=0$.

\begin{lemma}[Averaging in a product]\label{lem:AVG}\label{a4:lem:AVG}
Let $\Gam=\Gam_1\times\Gam_2$ with both factors non-trivial, and let $B$ be a subgroup of $\Gam$ with
\[
  \frac{|B|-1}{|\Gam|-1}<\frac19 \qquad\textup{(true for every subgroup of index at least $9$).}
\]
Let $\Sig$ be a step system that contains a set of generators of $\Gam_1\times 0$ and a set of generators of
$0\times\Gam_2$. Then on every multigraph $G$ with $m$ edges, every nowhere-zero $\Gam$-flow is
$\Sig$-joined to a nowhere-zero $\Gam$-flow whose $A$-coordinate has at most $m/9$ zeros. In particular
\AV{} and \AVpp{} hold. \textup{(}$B$ need not be a direct factor, and it need not be one of the two
factors.\textup{)}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:AVG}]
Let $m$ be the number of edges of $G$ and $f$ a nowhere-zero $\Gam$-flow of $G$. If $m=0$, then $f$ itself
has no zero. Let $m\ge 1$, and put $g=|\Gam|$.

We write an element $x$ of $\Gam$ as $x=(x_{(1)},x_{(2)})$ with $x_{(1)}$ in $\Gam_1$ and $x_{(2)}$ in
$\Gam_2$, and a $\Gam$-flow $\varphi$ as $\varphi=(\varphi_{(1)},\varphi_{(2)})$; here $\varphi_{(i)}$ is a
$\Gam_i$-flow. Put $\Sig_1=\Sig\cap(\Gam_1\times 0)$ and $\Sig_2=\Sig\cap(0\times\Gam_2)$. The given set of
generators of $\Gam_1\times 0$ is a subset of $\Sig_1$, and $\Sig_1=-\Sig_1$ because $\Sig=-\Sig$. So
every element of $\Gam_1\times 0$ is a finite sum of elements of $\Sig_1$ (the empty sum for $0$). In the
same way every element of $0\times\Gam_2$ is a finite sum of elements of $\Sig_2$.

For a nowhere-zero $\Gam$-flow $\varphi$ of $G$, let $G\langle\varphi_{(2)}\rangle$ be the spanning subgraph of
$G$ with the edge set $\supp(\varphi_{(2)})$, and $G\langle\varphi_{(1)}\rangle$ the one with the edge set
$\supp(\varphi_{(1)})$. A $\Gam_1$-flow of $G\langle\varphi_{(2)}\rangle$, with the value $0$ on all other
edges, is a $\Gam_1$-flow of $G$; and in the same way for $\Gam_2$.

\begin{condlist}{(6)}
\item[\textup{(1)}] \emph{Rounds.} A \emph{round of type~$1$} replaces a nowhere-zero $\Gam$-flow $\varphi$ by
  $(\varphi_{(1)}+\xi,\ \varphi_{(2)})$, where $\xi$ is a $\Gam_1$-flow of $G\langle\varphi_{(2)}\rangle$. A
  \emph{round of type~$2$} replaces $\varphi$ by $(\varphi_{(1)},\ \varphi_{(2)}+\xi)$, where $\xi$ is a
  $\Gam_2$-flow of $G\langle\varphi_{(1)}\rangle$. In a \emph{random} round, $\xi$ is chosen uniformly at
  random in the finite group of these flows.
\item[\textup{(2)}] \emph{The result of a round is nowhere zero and $\Sig$-joined to $\varphi$.} Take type~$1$;
  type~$2$ is the same with the coordinates exchanged. Let $e$ be an edge. If $e$ is in
  $\supp(\varphi_{(2)})$, the second coordinate of the new value is $\varphi_{(2)}(e)\ne 0$. If not, then
  $\xi(e)=0$ and the value is $\varphi(e)\ne 0$. So the result is nowhere zero. By the cycle decomposition
  (Lemma~\ref{lem:cycledec}~(a), for the graph $G\langle\varphi_{(2)}\rangle$ and the group $\Gam_1$),
  \[
    \xi=z_1\chi_{C_1}+\dots+z_\nu\chi_{C_\nu}
  \]
  with cycles $C_1,\dots,C_\nu$ of $G\langle\varphi_{(2)}\rangle$, each with a direction, and $z_r$ in
  $\Gam_1$. Every $(z_r,0)$ is a sum of elements of $\Sig_1$. Add these elements one at a time, each one times
  $\chi_{C_r}$, for $r=1,\dots,\nu$. Every flow in this sequence is $(\varphi_{(1)}+\xi',\ \varphi_{(2)})$, where
  $\xi'$ is a $\Gam_1$-flow that is $0$ outside $\supp(\varphi_{(2)})$; as above, it is nowhere zero. So
  every addition is a $\Sig$-move, and the last flow is the result of the round.
\item[\textup{(3)}] \emph{The law of one edge after one random round.} Define two matrices $\Pi_1$, $\Pi_2$ with
  rows and columns indexed by $\Gam\setminus\{0\}$:
  \begin{align*}
    \Pi_1(x,y)&=1/|\Gam_1|\ \text{ if } x_{(2)}=y_{(2)}\ne 0, & \Pi_1(x,x)&=1\ \text{ if } x_{(2)}=0,
      & \Pi_1(x,y)&=0\ \text{ otherwise;}\\
    \Pi_2(x,y)&=1/|\Gam_2|\ \text{ if } x_{(1)}=y_{(1)}\ne 0, & \Pi_2(x,x)&=1\ \text{ if } x_{(1)}=0,
      & \Pi_2(x,y)&=0\ \text{ otherwise.}
  \end{align*}
  \emph{Claim:} if $\varphi'$ is the result of a random round of type~$i$ applied to $\varphi$, then for every
  edge $e$ and every $y$ in $\Gam\setminus\{0\}$
  \[
    \Pr[\,\varphi'(e)=y\,]=\Pi_i(\varphi(e),y).
  \]
  Take type~$1$. If $e$ is not in $\supp(\varphi_{(2)})$, then $\xi(e)=0$, $\varphi'(e)=\varphi(e)$, and
  $\varphi(e)_{(2)}=0$: this is the second case of the definition of $\Pi_1$. Let $e$ be in
  $\supp(\varphi_{(2)})$. First, $e$ lies on a cycle of $G\langle\varphi_{(2)}\rangle$. Indeed, suppose it
  does not. Then $e$ is not a loop, because a loop is a cycle. Let $X$ be the vertex set of the component of
  $G\langle\varphi_{(2)}\rangle-e$ that contains one end of $e$. The other end of $e$ is not in $X$: otherwise
  a path of $G\langle\varphi_{(2)}\rangle-e$ between the two ends, together with $e$, is a cycle through $e$.
  So $e$ is the only edge of
  $G\langle\varphi_{(2)}\rangle$ with exactly one end in $X$. Add the conservation equations of
  $\varphi_{(2)}$ at the vertices of $X$: an edge with both ends in $X$ enters $X$ once and leaves it once,
  so it drops out. The sum is $\pm\varphi_{(2)}(e)$ plus the values of $\varphi_{(2)}$ on the other edges of $G$
  with exactly one end in $X$; these edges are not in $\supp(\varphi_{(2)})$. So $\varphi_{(2)}(e)=0$, a
  contradiction. Hence $e$ lies on a cycle $C$ of $G\langle\varphi_{(2)}\rangle$. For every $x$ in $\Gam_1$
  the flow $x\chi_C$ has the value $x$ or $-x$ on $e$. So the map $\xi\mapsto\xi(e)$ is a homomorphism of the
  group of the $\Gam_1$-flows of $G\langle\varphi_{(2)}\rangle$ onto $\Gam_1$. All its fibres are cosets of
  its kernel, so they have the same size, and $\xi(e)$ is uniform on $\Gam_1$. So $\varphi'(e)=(\varphi(e)_{(1)}
  +\xi(e),\ \varphi(e)_{(2)})$ is uniform on the $|\Gam_1|$ elements $y$ with $y_{(2)}=\varphi(e)_{(2)}$; these
  elements are not $0$. This is the first case of the definition of $\Pi_1$.
\item[\textup{(4)}] \emph{The chain.} Put $f^{(0)}=f$. For $r\ge 0$ let $f^{(r+1)}$ be the result of a random
  round applied to $f^{(r)}$, of type~$1$ if $r$ is even and of type~$2$ if $r$ is odd, with a new
  independent choice. This is a finite probability space, and every sequence of choices has positive
  probability. By \textup{(2)}, every $f^{(r)}$ is a nowhere-zero $\Gam$-flow that is $\Sig$-joined to $f$, for
  every sequence of choices. Fix an edge $e$, and let $\mu_r$ be the law of $f^{(r)}(e)$: a row vector
  indexed by $\Gam\setminus\{0\}$, with non-negative entries and sum $1$. If $\Pr[f^{(r)}=\varphi]>0$, then
  under the condition $f^{(r)}=\varphi$ the law of $f^{(r+1)}(e)$ is the row $\Pi_i(\varphi(e),\cdot)$, by
  \textup{(3)}. Summing over $\varphi$ gives $\mu_{r+1}=\mu_r\Pi_i$, with $i=1$ for even $r$ and $i=2$ for odd
  $r$. So, with $\Pi=\Pi_1\Pi_2$,
  \[
    \mu_{2h}=\mu_0\Pi^h\qquad\text{for every integer } h\ge 0,
  \]
  where $\mu_0$ has the entry $1$ at $f(e)$. Only the law of one edge is used, not the joint law of
  two edges.
\item[\textup{(5)}] \emph{Mixing.} The matrices $\Pi_1$, $\Pi_2$ have non-negative entries and row sums $1$.
  They are symmetric: for $x\ne y$ the condition $x_{(2)}=y_{(2)}\ne 0$ is symmetric in $x$ and $y$, and the
  same holds for $\Pi_2$. So their column sums are $1$ too, and the same holds for $\Pi$. Let $\eta$ be the
  row vector with all entries $1/(g-1)$. Then $\eta\Pi=\eta$.

  \emph{Claim: every entry of $\Pi^3$ is positive.} Four facts, for $x$, $y$ in $\Gam\setminus\{0\}$:
  \begin{condlist}{(iii)}
  \item[\textup{(i)}] $\Pi(x,x)>0$. If $x_{(2)}\ne 0$: $\Pi_1(x,x)=1/|\Gam_1|$, and $\Pi_2(x,x)$ is
    $1/|\Gam_2|$ or $1$. If $x_{(2)}=0$, then $x_{(1)}\ne 0$: $\Pi_1(x,x)=1$ and $\Pi_2(x,x)=1/|\Gam_2|$.
  \item[\textup{(ii)}] If $x_{(2)}\ne 0$ and $y_{(1)}\ne 0$, then $\Pi(x,y)>0$: $\Pi_1$ leads from $x$ to
    $(y_{(1)},x_{(2)})$, and $\Pi_2$ leads from there to $y$, because $y_{(1)}\ne 0$.
  \item[\textup{(iii)}] If $x_{(2)}=0$, then $\Pi(x,x')>0$ for $x'=(x_{(1)},z)$ and every $z$ in $\Gam_2$:
    $\Pi_1$ keeps $x$, and $\Pi_2$ leads to $x'$, because $x_{(1)}\ne 0$.
  \item[\textup{(iv)}] If $y_{(1)}=0$, then $\Pi(x'',y)>0$ for $x''=(z,y_{(2)})$ and every $z$ in $\Gam_1$:
    $\Pi_1$ leads from $x''$ to $y$, because $y_{(2)}\ne 0$, and $\Pi_2$ keeps $y$, because $y_{(1)}=0$.
  \end{condlist}
  Let $x$, $y$ be given. There is $x'$ with $x'_{(2)}\ne 0$ and $\Pi(x,x')>0$: take $x'=x$ by (i) if
  $x_{(2)}\ne 0$, and otherwise $x'=(x_{(1)},z)$ with $z\ne 0$ by (iii); such a $z$ exists because $\Gam_2$ is
  not trivial. If $y_{(1)}\ne 0$, then $\Pi(x',y)>0$ by (ii), and
  $\Pi^3(x,y)\ge\Pi(x,x')\,\Pi(x',y)\,\Pi(y,y)>0$ by (i). If $y_{(1)}=0$, choose $z\ne 0$ in $\Gam_1$ (it
  exists because $\Gam_1$ is not trivial) and put $x''=(z,y_{(2)})$. Then $\Pi(x',x'')>0$ by (ii), and
  $\Pi(x'',y)>0$ by (iv); so $\Pi^3(x,y)\ge\Pi(x,x')\,\Pi(x',x'')\,\Pi(x'',y)>0$.

  \emph{A bound.} Every positive entry of $\Pi_i$ is $1/|\Gam_i|$ or $1$, so it is at least $1/|\Gam_i|$.
  A positive entry of $\Pi$ is a sum of products $\Pi_1(x,z)\Pi_2(z,y)$, one of which is positive; so it is
  at least $1/(|\Gam_1|\,|\Gam_2|)=1/g$. In the same way every entry of $\Pi^3$, which is positive, is at least
  $1/g^3$. Put
  \[
    \delta=(g-1)/g^3,\qquad\text{so } 0<\delta<1,
  \]
  and let $\Pi_{\mathrm u}$ be the matrix with all entries $1/(g-1)$. The matrix $\Pi^3-\delta\Pi_{\mathrm u}$
  has non-negative entries \textup{(}each is at least $1/g^3-\delta/(g-1)=0$\textup{)} and row sums $1-\delta$.
  So $\Pi^3=\delta\Pi_{\mathrm u}+(1-\delta)\Pi_{\mathrm r}$ with a matrix $\Pi_{\mathrm r}$ that has
  non-negative entries and row sums $1$. From $\eta\Pi^3=\eta$ and $\eta\Pi_{\mathrm u}=\eta$ we get
  $\eta\Pi_{\mathrm r}=\eta$. For a row vector $v$ put $\|v\|=\sum_y|v(y)|$. If $R$ has non-negative entries
  and row sums $1$, then $\|vR\|\le\|v\|$. Let $\mu$ be a row vector with non-negative entries and sum $1$.
  Then $\mu\Pi_{\mathrm u}=\eta$, and
  \[
    \mu\Pi^3-\eta=\delta\eta+(1-\delta)\,\mu\Pi_{\mathrm r}-\eta=(1-\delta)\,(\mu-\eta)\,\Pi_{\mathrm r},
  \]
  and so $\|\mu\Pi^3-\eta\|\le(1-\delta)\,\|\mu-\eta\|$.
  The vector $\mu\Pi^3$ again has non-negative entries and sum $1$. By induction, for every integer
  $j\ge 0$,
  \[
    \|\mu\Pi^{3j}-\eta\|\le(1-\delta)^j\,\|\mu-\eta\|\le 2\,(1-\delta)^j.
  \]
\item[\textup{(6)}] \emph{Zeros.} Every $f^{(r)}$ is nowhere zero. So an edge $e$ is a zero of the
  $A$-coordinate of $f^{(r)}$ if and only if $f^{(r)}(e)$ is in $B\setminus\{0\}$. Let $j\ge 0$. After $6j$
  rounds, that is $3j$ pairs of rounds, the law of $f^{(6j)}(e)$ is $\mu_{6j}=\mu_0\Pi^{3j}$ by \textup{(4)}.
  Let $\mathcal{E}_e$ be the event that $e$ is a zero of the $A$-coordinate of $f^{(6j)}$. By
  \textup{(5)},
  \begin{align*}
    \Pr[\mathcal{E}_e]
    &=\sum_{y\in B\setminus\{0\}}\mu_{6j}(y)
    \le\sum_{y\in B\setminus\{0\}}\Bigl(\frac{1}{g-1}+\Bigl|\mu_{6j}(y)-\frac{1}{g-1}\Bigr|\Bigr)\\
    &\le\frac{|B|-1}{|\Gam|-1}+\|\mu_{6j}-\eta\|
    \le\frac{|B|-1}{|\Gam|-1}+2\,(1-\delta)^j.
  \end{align*}
  By hypothesis $(|B|-1)/(|\Gam|-1)<1/9$. Fix $j$ so large that
  $2\,(1-\delta)^j<1/9-(|B|-1)/(|\Gam|-1)$. Then every edge is a zero with probability less than $1/9$. By
  linearity of expectation, the expected number of zeros of the $A$-coordinate of $f^{(6j)}$ is less than
  $m/9$. So some sequence of choices gives a flow $f^{(6j)}$ with fewer than $m/9$ zeros. By \textup{(4)} it is
  a nowhere-zero $\Gam$-flow that is $\Sig$-joined to $f$. This proves the first statement.
\end{condlist}
\AV{} is the first statement for the loopless $3$-edge-connected multigraphs with at least two vertices.
\AVpp{} follows from \AV{} by Lemma~\ref{lem:AVtoAVpp}. The group $B$ is used only in step \textup{(6)},
through its order; it need not be a direct factor.
\end{proof}

\begin{remark}[The estimate behind Lemma~\ref{lem:AVG}]\label{rem:avground}
Steps \textup{(1)}--\textup{(5)} and the first display of step \textup{(6)} of the proof of
Lemma~\ref{lem:AVG} do not use the hypothesis $(|B|-1)/(|\Gam|-1)<1/9$. They show: let
$\Gam=\Gam_1\times\Gam_2$ with both factors non-trivial, let $B$ be any subgroup of $\Gam$, and let $\Sig$ be
as in Lemma~\ref{lem:AVG}. Then for every multigraph $G$, every nowhere-zero $\Gam$-flow $f$ of $G$ and every
integer $j\ge 0$, every outcome of the random flow $f^{(6j)}$ of the proof is a nowhere-zero $\Gam$-flow that
is $\Sig$-joined to $f$, and every edge of $G$ is a zero of the $A$-coordinate of $f^{(6j)}$ with probability at most
\[
  \frac{|B|-1}{|\Gam|-1}+2\,(1-\delta)^j,\qquad \delta=\frac{|\Gam|-1}{|\Gam|^3}.
\]
Part~II of~\cite{GoelS1} uses this estimate also at the ratio $1/9$ \cite[Lemma~14.3]{GoelS1}.
\end{remark}

\begin{remark}[The ratio]\label{a4:rem:ratio}
Put $a=|A|$ and $b=|B|$, so $|\Gam|=ab$. The condition $(b-1)/(ab-1)<1/9$ is the inequality
$9b-9<ab-1$, that is $(9-a)\,b<8$. It holds for every $a\ge 9$. More precisely, $(b-1)/(ab-1)<1/a$ for
every $a\ge 2$, because this inequality is $a(b-1)<ab-1$, that is $a>1$.
\end{remark}

\begin{remark}[Internal direct sums]\label{a4:rem:internal}
Lemma~\ref{lem:AVG} speaks only of the group $\Gam$, its subgroup $B$, the set $\Sig$ and flows; an
isomorphism of groups carries all of them along. So the lemma applies to a group $\Gam$ with two
non-trivial subgroups $\Gam_1$, $\Gam_2$ such that $\Gam_1\cap\Gam_2=\{0\}$ and $\Gam_1+\Gam_2=\Gam$: the map
$(x_1,x_2)\mapsto x_1+x_2$ is an isomorphism of $\Gam_1\times\Gam_2$ onto $\Gam$, and $\Sig$ must contain a
set of generators of $\Gam_1$ and a set of generators of $\Gam_2$. For $\Gam=\Z_k$ with $k=cc'$, where $c$,
$c'\ge 2$ are coprime, take $\Gam_1=c'\Z_k$ and $\Gam_2=c\Z_k$. Then $\Gam_1$ has order $c$ and is generated
by $c'$, and $\Gam_2$ has order $c'$ and is generated by $c$. Their intersection is $\{0\}$, because its order
divides $c$ and $c'$; so $|\Gam_1+\Gam_2|=cc'=k$.
\end{remark}

\subsection*{A consequence for groups}

\begin{theorem}[The group theorem for a subgroup of index at least $10$]\label{thm:G10}
Let $\Gam$ be a finite abelian group that is not cyclic of prime-power order, and let $|\Gam|$ have a
divisor $d$ with $4\le d\le|\Gam|/10$. Then $\Fl(G,\Gam)$ is connected for every finite bridgeless
multigraph $G$ \textup{(}loops allowed\textup{)}. The smallest orders are $40$, $44$, $48$, $50$.
\textup{(}This is Corollary~\ref{cor:i} with $\Sig=\Gam\setminus\{0\}$ and a subgroup $B$ of order $d$;
\AVpp{} by Lemma~\ref{lem:AVG}.\textup{)}
\end{theorem}

\begin{proof}
$|\Gam|\ge 10\,d\ge 40$. The group $\Gam$ is a direct product of cyclic groups of prime-power order. It is
not cyclic of prime-power order and not trivial, so there are at least two factors, and
$\Gam=\Gam_1\times\Gam_2$ with both factors non-trivial. Let $B$ be a subgroup of $\Gam$ of order $d$; it
exists, because $d$ divides $|\Gam|$. Put $A=\Gam/B$. Then $|B|=d\ge 4$ and $|A|=|\Gam|/d\ge 10$.

Put $\Sig=\Gam\setminus\{0\}$. This is a step system. Every move of $\Fl(G,\Gam)$ is a $\Sig$-move. Here
$\SigB=B\setminus\{0\}$, and $\SigA=A\setminus\{0\}$, because every non-zero element of $A$ is the image of a
non-zero element of $\Gam$. So \RI, \RII{} and \RIII{} hold with walks of one step: two different elements
of $A\setminus X$, of $B\setminus X$, or of $\Gam\setminus\{0\}$, differ by an element of $\SigA$, of
$\SigB$, or of $\Sig$. The set $\Sig$ contains all non-zero elements of $\Gam_1\times 0$ and of
$0\times\Gam_2$, and the index of $B$ is $|A|\ge 10$; so \AVpp{} holds by Lemma~\ref{lem:AVG}.
Corollary~\ref{cor:i} gives the connectivity of $\Fl(G,\Gam)$.

The orders: an order $n$ of such a group has a divisor $d$ with $4\le d\le n/10$, so $n\ge 40$. For
$40\le n\le 50$ such a divisor exists exactly for $n=40$, $44$, $48$ \textup{(}$d=4$\textup{)} and $n=50$
\textup{(}$d=5$\textup{)}; for these $n$ the cyclic group $\Z_n$ is not of prime-power order.
\end{proof}

For the cyclic group $\Z_k$ the theorem is a statement on $\Mk(G)=\Fl(G,\Z_k)$ only. It says nothing about
the integer graph $\Ik(G)$: Theorem~\ref{thm:Z} needs a step system of liftable elements, and the lemmas of
Section~\ref{a1:sec} do not show that every element of $\Z_k\setminus\{0\}$ is liftable
\textup{(}Remark~\ref{a8:rem:master}\textup{)}.

\section{The moduli \texorpdfstring{$40$, $48$ and $66$}{40, 48 and 66}; the divisor criterion}\label{a5:sec}

This section proves that $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless
multigraph $G$ when $k=40$, $k=48$ or $k=66$ (Theorems~\ref{thm:k40} and~\ref{thm:k48},
Corollary~\ref{cor:k66}), and Criterion~\ref{crit:F10} for $k=ab$ with $a\ge 10$ and a
composite $b\ge 4$. Every result comes from Theorem~\ref{thm:master}, in the form of
Corollary~\ref{cor:i}, and from Theorem~\ref{thm:Z}. Lemma~\ref{a5:lem:route} says which hypotheses must be
checked; for each modulus they are checked one by one. Criterion~\ref{crit:F10} uses the theorems of Cauchy and
Davenport and of Mader and Watkins, but only in its last sentence; the proofs for $40$, $48$ and $66$ use
neither of them.

\subsection*{Setting}

Throughout this section $k=ab$ with integers $a,b\ge 2$, $\Gam=\Z_k$, $B=a\Z_k$ \textup{(}the multiples of
$a$; $b$ elements\textup{)} and $A=\Z_a$; the quotient map is the reduction modulo $a$. This is the setting of
Theorem~\ref{thm:Z}. For an integer $z$ we write $z$ also for its residue in $\Z_k$. Because $a$ divides $k$,
the image in $A$ of the residue of $z$ is the residue of $z$ modulo $a$.

Let $D$ be a set of non-zero elements of $\Z_a$ with $D=-D$. The \emph{graph on $\Z_a$ with the step set
$D$} has the vertex set $\Z_a$; two vertices $x$, $y$ are adjacent if $y-x$ is in $D$. It \emph{stays
connected after the deletion of at most $6$ elements} if for every set $X$ of at most $6$ elements of $\Z_a$,
any two elements of $\Z_a\setminus X$ are joined by a walk in $\Z_a\setminus X$ all of whose steps are in
$D$. For $D=\SigA$ this is condition \RI{} of Definition~\ref{def:conditions}.

\subsection*{The master theorem for \texorpdfstring{$\Z_k$}{Z\_k} with a quotient of order at least \texorpdfstring{$10$}{10}}

\begin{lemma}[The master theorem for $\Z_k$ with a quotient of order at least $10$]\label{a5:lem:route}
Let $k=ab$ with integers $a\ge 10$ and $b\ge 4$, $\Gam=\Z_k$, $B=a\Z_k$ and $A=\Z_a$. Let $\Sig$ be a step
system with the following three properties.
\begin{condlist}{(c)}
\item[\textup{(a)}] Every element of $\Sig$ is liftable.
\item[\textup{(b)}] $\Sig$ has the properties \RI, \RII{} and \RIII.
\item[\textup{(c)}] $\Z_k$ has two non-trivial subgroups $\Gam_1$ and $\Gam_2$ whose orders are coprime and
  have the product $k$, and $\Sig$ contains a generator of $\Gam_1$ and a generator of $\Gam_2$.
\end{condlist}
Then $\Gam$, $B$ and $\Sig$ satisfy the hypotheses of Theorem~\ref{thm:master}. Hence $\Mk(G)$ and $\Ik(G)$
are connected for every finite bridgeless loopless multigraph $G$, and $\Mk(G)$ is connected also for every
finite bridgeless multigraph $G$ with loops.
\end{lemma}

\begin{proof}
\emph{The averaging condition.} The subgroups of $\Z_k$ are cyclic; so by (c) the set $\Sig$ contains a set
of generators of $\Gam_1$ and a set of generators of $\Gam_2$. The order of $\Gam_1\cap\Gam_2$ divides the two
coprime orders, so $\Gam_1\cap\Gam_2=\{0\}$, and $|\Gam_1+\Gam_2|=|\Gam_1|\,|\Gam_2|=k$, so
$\Gam_1+\Gam_2=\Z_k$. By Remark~\ref{a4:rem:internal}, Lemma~\ref{lem:AVG} applies to these two factors. Its
ratio condition holds:
\[
  \frac{|B|-1}{|\Gam|-1}=\frac{b-1}{ab-1}<\frac1a\le\frac1{10}<\frac19 ;
\]
the first inequality is $a(b-1)<ab-1$, that is $a>1$. So \AVpp{} holds by Lemma~\ref{lem:AVG}.

\emph{\Hone.} \RI, \RII{} and \RIII{} hold by (b), and \AVpp{} holds.

\emph{\Htwo.} \Czero: $|A|=a\ge 10\ge 8$. Let $H$ be a good subgraph that \AVpp{} gives. If $H$ is a cycle
with at most $5$ edges, nothing is to be checked. If $H$ is a subdivision, it has a frame
(Lemma~\ref{app:wellcolouring}; see Definition~\ref{def:frame}). Every frame of $H$ is counted, because $|A|=a\ge 10$ and $|B|=b\ge 4$: the left
sides of \Cone, \Ctwo, \Cthree, \Cfour{} are at most $9$, $9$, $8$, $3$ (Remark~\ref{rem:counts}). So \Htwo{}
holds. (This is the proof of Corollary~\ref{cor:i}.)

\emph{Conclusion.} By (a), every element of $\Sig$ is liftable. So Theorem~\ref{thm:Z} applies:
part~(a) gives $\Mk(G)$ for every finite bridgeless multigraph $G$, loops allowed, and part~(b) gives
$\Ik(G)$ for every finite bridgeless loopless multigraph $G$.
\end{proof}

\subsection*{The moduli \texorpdfstring{$40$, $48$ and $66$}{40, 48 and 66}}

For these three moduli, every non-zero element of $A$ except two is the image of a step. The following
lemma gives \RI{} in this case.

\begin{lemma}[At most two non-steps]\label{a5:lem:twononsteps}
Let $a\ge 10$, and let $D$ be a set of non-zero elements of $\Z_a$ with $D=-D$ and $|D|\ge a-3$. Then the
graph on $\Z_a$ with the step set $D$ stays connected after the deletion of at most $6$ elements.
\end{lemma}

\begin{proof}
Let $D^{\mathrm c}$ be the set of the non-zero elements of $\Z_a$ that are not in $D$. Then
$|D^{\mathrm c}|\le 2$ and $D^{\mathrm c}=-D^{\mathrm c}$. Let $X$ be a set of at most $6$ elements of
$\Z_a$, and suppose that two elements of $\Z_a\setminus X$ are not joined by a walk in $\Z_a\setminus X$
with steps in $D$. Let $U$ be the set of the elements of $\Z_a\setminus X$ that are joined to the first of
them, and $V=\Z_a\setminus(X\cup U)$. Both are not empty, and no step of $D$ leads from $U$ to $V$. So $v-u$
is in $D^{\mathrm c}$ for all $u$ in $U$ and $v$ in $V$. For a fixed $u$ this gives
$|V|\le|D^{\mathrm c}|\le 2$, and for a fixed $v$ it gives $|U|\le 2$. But
$|U|+|V|=|\Z_a\setminus X|\ge a-6\ge 4$. Hence $a=10$ and $|U|=|V|=|D^{\mathrm c}|=2$. The group $\Z_a$
has at most one non-zero element $x$ with $x=-x$ (namely $a/2$, if $a$ is even). So
$D^{\mathrm c}=\{d_0,-d_0\}$ with $d_0\ne -d_0$. Write $U=\{u_1,u_2\}$. Then
$V=u_1+D^{\mathrm c}=u_2+D^{\mathrm c}$. The element $u_2+d_0$ is in $u_1+D^{\mathrm c}$ and differs from
$u_1+d_0$; so $u_2+d_0=u_1-d_0$. In the same way $u_2-d_0=u_1+d_0$. Subtracting the two equations gives $4d_0=0$ in
$\Z_{10}$. So $5$ divides $2d_0$, hence $5$ divides $d_0$, and $2d_0=0$ in $\Z_{10}$, that is $d_0=-d_0$. This
is a contradiction.
\end{proof}

\begin{theorem}[The modulus $40$]\label{thm:k40}\label{a5:thm:k40}
$\Mk[40](G)$ and $\Ik[40](G)$ are connected for every finite bridgeless loopless multigraph $G$.
\end{theorem}

\begin{proof}
Here $k=40$, $a=10$, $b=4$, $\Gam=\Z_{40}$, $B=10\Z_{40}=\{0,10,20,30\}$ and $A=\Z_{10}$. We check the
hypotheses of Lemma~\ref{a5:lem:route}.
\begin{condlist}{(Product)}
\item[\textup{(Set)}] $\Sig=\{\pm 1,\pm 2,\pm 4,\pm 5,\pm 8,\pm 10,20\}$, a set of $13$ elements of
  $\Z_{40}$. They are not $0$, and $\Sig=-\Sig$ because $-20=20$. So $\Sig$ is a step system.
\item[\textup{(Lifts)}] $\pm 1$ are liftable by Lemma~\ref{lem:liftable}~(b). The numbers $2$, $4$, $5$, $8$,
  $10$, $20$ are divisors of $40$ smaller than $40$; so $\pm 2$, $\pm 4$, $\pm 5$, $\pm 8$, $\pm 10$ and $20$ are
  liftable by Lemma~\ref{lem:liftable}~(d). This is hypothesis~(a) of Lemma~\ref{a5:lem:route}.
\item[\textup{(}$\SigA$\textup{)}] The residues modulo $10$ of $1,-1,2,-2,4,-4,5,-5,8,-8$ are $1,9,2,8,4,6,5,5,8,2$; those of
  $\pm 10$ and $20$ are $0$. So $\SigA=\{1,2,4,5,6,8,9\}$: all non-zero elements of $\Z_{10}$ except $3$
  and $7$.
\item[\textup{(}$\SigB$\textup{)}] $\SigB=\Sig\cap B=\{10,20,30\}=B\setminus\{0\}$.
\item[\RI] $\SigA=-\SigA$ and $|\SigA|=7=a-3$. Lemma~\ref{a5:lem:twononsteps}. With \RII{} and \RIII{} below,
  this is hypothesis~(b).
\item[\RII] Two different elements of $B$ differ by an element of $B\setminus\{0\}=\SigB$. So for every set
  $X$, any two elements of $B\setminus X$ are joined by a walk of one step.
\item[\RIII] $1$ is in $\Sig$. For $1\le x<x'\le 39$ the walk $x,x+1,\dots,x'$ joins $x$ to $x'$ in
  $\Z_{40}\setminus\{0\}$.
\item[\textup{(Product)}] $\Gam_1=5\Z_{40}$ has order $8$ and is generated by $5$; $\Gam_2=8\Z_{40}$ has order $5$
  and is generated by $8$. The orders $8$ and $5$ are coprime, $8\cdot 5=40$, and $5$, $8$ are in $\Sig$. The
  ratio of Lemma~\ref{lem:AVG} is $(|B|-1)/(|\Gam|-1)=3/39=1/13<1/9$. This is hypothesis~(c) of
  Lemma~\ref{a5:lem:route}.
\item[\textup{(Counts)}] $a=10\ge 10$ and $b=4\ge 4$.
\end{condlist}
Lemma~\ref{a5:lem:route} gives the theorem.
\end{proof}

\begin{theorem}[The modulus $48$]\label{thm:k48}\label{a5:thm:k48}
$\Mk[48](G)$ and $\Ik[48](G)$ are connected for every finite bridgeless loopless multigraph $G$.
\end{theorem}

\begin{proof}
Here $k=48$, $a=12$, $b=4$, $\Gam=\Z_{48}$, $B=12\Z_{48}=\{0,12,24,36\}$ and $A=\Z_{12}$.
\begin{condlist}{(Product)}
\item[\textup{(Set)}] $\Sig=\{\pm 1,\pm 2,\pm 3,\pm 4,\pm 6,\pm 8,\pm 12,\pm 16,24\}$, a set of $17$
  elements of $\Z_{48}$. They are not $0$, and $\Sig=-\Sig$ because $-24=24$. So $\Sig$ is a step system.
\item[\textup{(Lifts)}] $\pm 1$: Lemma~\ref{lem:liftable}~(b). The numbers $2$, $3$, $4$, $6$, $8$, $12$, $16$,
  $24$ are divisors of $48$ smaller than $48$; so the other elements are liftable by
  Lemma~\ref{lem:liftable}~(d). This is hypothesis~(a).
\item[\textup{(}$\SigA$\textup{)}] The residues modulo $12$ of $\pm 1$, $\pm 2$, $\pm 3$, $\pm 4$ are $1,11,2,10,3,9,4,8$; those of
  $6,-6,8,-8,16,-16$ are $6,6,8,4,4,8$; those of $\pm 12$ and $24$ are $0$. So
  $\SigA=\{1,2,3,4,6,8,9,10,11\}$: all non-zero elements of $\Z_{12}$ except $5$ and $7$.
\item[\textup{(}$\SigB$\textup{)}] $\SigB=\Sig\cap B=\{12,24,36\}=B\setminus\{0\}$.
\item[\RI] $\SigA=-\SigA$ and $|\SigA|=9=a-3$. Lemma~\ref{a5:lem:twononsteps}.
\item[\RII] As for $k=40$: $\SigB=B\setminus\{0\}$.
\item[\RIII] $1$ is in $\Sig$; the walk with steps $+1$ inside $\{1,\dots,47\}$.
\item[\textup{(Product)}] $\Gam_1=3\Z_{48}$ has order $16$ and is generated by $3$; $\Gam_2=16\Z_{48}$ has order $3$
  and is generated by $16$. The orders $16$ and $3$ are coprime, $16\cdot 3=48$, and $3$, $16$ are in $\Sig$.
  The ratio of Lemma~\ref{lem:AVG} is $3/47<1/9$, because $27<47$. The subgroup $B$ is not one of the two
  factors; Lemma~\ref{lem:AVG} does not ask this. This is hypothesis~(c).
\item[\textup{(Counts)}] $a=12\ge 10$ and $b=4\ge 4$.
\end{condlist}
Lemma~\ref{a5:lem:route} gives the theorem.
\end{proof}

\begin{corollary}[The modulus $66$]\label{cor:k66}\label{a5:cor:k66}
$\Mk[66](G)$ and $\Ik[66](G)$ are connected for every finite bridgeless loopless multigraph $G$.
\end{corollary}

\begin{proof}
Here $k=66$, $a=11$, $b=6$, $\Gam=\Z_{66}$, $B=11\Z_{66}=\{0,11,22,33,44,55\}$ and $A=\Z_{11}$.
\begin{condlist}{(Product)}
\item[\textup{(Set)}] $\Sig=\{\pm 1,\pm 2,\pm 3,\pm 6,\pm 11,\pm 22,33\}$, a set of $13$ elements of
  $\Z_{66}$. They are not $0$, and $\Sig=-\Sig$ because $-33=33$. So $\Sig$ is a step system.
\item[\textup{(Lifts)}] $\pm 1$: Lemma~\ref{lem:liftable}~(b). The numbers $2$, $3$, $6$, $11$, $22$, $33$ are
  divisors of $66$ smaller than $66$; Lemma~\ref{lem:liftable}~(d). This is hypothesis~(a).
\item[\textup{(}$\SigA$\textup{)}] The residues modulo $11$ of $1,-1,2,-2,3,-3,6,-6$ are $1,10,2,9,3,8,6,5$; those of $\pm 11$,
  $\pm 22$ and $33$ are $0$. So $\SigA=\{1,2,3,5,6,8,9,10\}$: all non-zero elements of $\Z_{11}$ except $4$
  and $7$.
\item[\textup{(}$\SigB$\textup{)}] $\SigB=\Sig\cap B=\{11,22,33,44,55\}=B\setminus\{0\}$.
\item[\RI] $\SigA=-\SigA$ and $|\SigA|=8=a-3$. Lemma~\ref{a5:lem:twononsteps}.
\item[\RII] As for $k=40$: $\SigB=B\setminus\{0\}$.
\item[\RIII] $1$ is in $\Sig$; the walk with steps $+1$ inside $\{1,\dots,65\}$.
\item[\textup{(Product)}] $\Gam_1=6\Z_{66}$ has order $11$ and is generated by $6$; $\Gam_2=11\Z_{66}$ has order $6$
  and is generated by $11$. The orders $11$ and $6$ are coprime, $11\cdot 6=66$, and $6$, $11$ are in $\Sig$.
  The ratio of Lemma~\ref{lem:AVG} is $5/65=1/13<1/9$. This is hypothesis~(c).
\item[\textup{(Counts)}] $a=11\ge 10$ and $b=6\ge 4$.
\end{condlist}
Lemma~\ref{a5:lem:route} gives the corollary.
\end{proof}

The three proofs in one table \textup{(}$D^{\mathrm c}$ is the set of the non-zero elements of $A$ that are not in
$\SigA$; the last column is the ratio $(|B|-1)/(|\Gam|-1)$ of Lemma~\ref{lem:AVG}\textup{)}:

\begin{center}
\small
\begin{tabular}{@{}rrrp{0.36\textwidth}cccc@{}}
\hline
\rule{0pt}{2.4ex}$k$ & $a$ & $b$ & $\Sig$ & $D^{\mathrm c}$ & $\SigB$ & generators & ratio\\[1pt]
\hline
\rule{0pt}{2.4ex}$40$ & $10$ & $4$ & $\pm 1,\pm 2,\pm 4,\pm 5,\pm 8,\pm 10,20$ & $\pm 3$ & $B\setminus\{0\}$
  & $5$, $8$ & $3/39$\\
$48$ & $12$ & $4$ & $\pm 1,\pm 2,\pm 3,\pm 4,\pm 6,\pm 8,\pm 12,\pm 16,24$ & $\pm 5$ & $B\setminus\{0\}$
  & $3$, $16$ & $3/47$\\
$66$ & $11$ & $6$ & $\pm 1,\pm 2,\pm 3,\pm 6,\pm 11,\pm 22,33$ & $\pm 4$ & $B\setminus\{0\}$
  & $6$, $11$ & $5/65$\\[1pt]
\hline
\end{tabular}
\end{center}

\begin{remark}[What this section does not give]\label{a5:rem:limits}
\begin{condlist}{(b)}
\item[\textup{(a)}] \emph{The modulus $44$.} The only factorization $44=ab$ with $a\ge 10$ and $b\ge 4$ is
  $a=11$, $b=4$. The divisors of $44$ smaller than $44$ are $1$, $2$, $4$, $11$, $22$; so the step set of the
  kind used here is $\{\pm 1,\pm 2,\pm 4,\pm 11,22\}$, and its set $\SigA$ in $\Z_{11}$ is
  $\{\pm 1,\pm 2,\pm 4\}$, six elements. The deletion of the six neighbours $1$, $2$, $4$, $7$, $9$, $10$ of $0$
  leaves $0$ without a neighbour. So \RI{} fails for this step set, and Criterion~\ref{crit:F10} does not
  apply. No statement of this section concerns $\Ik[44](G)$. \textup{(}The group
  $\Z_{44}$ is covered by Theorem~\ref{thm:G10}, with a subgroup of order $4$; that is a statement on
  $\Mk[44](G)=\Fl(G,\Z_{44})$ only.\textup{)}
\item[\textup{(b)}] \emph{Primes and prime powers.} Lemma~\ref{a5:lem:route} needs $k=ab$ with $a\ge 10$ and
  $b\ge 4$, so $k$ is not a prime. It also needs two non-trivial subgroups of $\Z_k$ of coprime orders with the
  product $k$; a prime power $k$ has no such subgroups. So no prime and no prime power is reached in this
  section.
\end{condlist}
\end{remark}

\subsection*{The divisor criterion}

The criterion uses one more elementary lemma, for \RII, and two quoted theorems, for its last sentence.

\begin{lemma}[$\Z_b$ minus two elements]\label{lem:Zb}\label{a5:lem:Zb}
Let $b\ge 4$, let $d$ be a divisor of $b$ with $1<d<b$, and let $X$ be a set of at most $2$ elements of
$\Z_b$. Then any two elements of $\Z_b\setminus X$ are joined by a walk in $\Z_b\setminus X$ all of whose
steps are in $\{1,-1,d,-d\}$.
\end{lemma}

\begin{proof}
The steps $\pm 1$ make $\Z_b$ a cycle of length $b$. If $|X|\le 1$, then $\Z_b\setminus X$ is this cycle or
a path, and the steps $\pm 1$ are enough. Let $X=\{x,x'\}$ with $x\ne x'$. The cycle without $x$ and $x'$
consists of two arcs, and the steps $\pm 1$ join the elements of each arc. If one arc is empty, we are done.
Otherwise, exchange the names $x$, $x'$ if necessary, and translate (a translation keeps the steps), so that
$x=0$, $x'=n+1$, and the two arcs are $I=\{1,\dots,n\}$ and $I'=\{n+2,\dots,b-1\}$ with $1\le|I|\le|I'|$.
Then $n\le b-n-2$, that is $n\le(b-2)/2$. Because $d$ is a divisor of $b$ with $d<b$, $d\le b/2$. So
\[
  n+2\ \le\ n+d\ \le\ \frac{b-2}{2}+\frac b2\ =\ b-1,
\]
and $n+d$ is in $I'$. The step $d$ joins $n$ in $I$ to $n+d$ in $I'$.
\end{proof}

The two quoted theorems are those of Cauchy and Davenport (Theorem~\ref{q:CD}) and of Mader and Watkins
(Theorem~\ref{q:MW}); both are stated in the list of quoted theorems at the end of Section~\ref{a0:sec}.

\begin{lemma}[Seven steps, prime quotient]\label{lem:sevensteps}\label{a5:lem:sevensteps}
Let $a$ be a prime, and let $D$ be a set of non-zero elements of $\Z_a$ with $D=-D$ and $|D|\ge 7$. Then
the graph on $\Z_a$ with the step set $D$ stays connected after the deletion of at most $6$ elements.
\end{lemma}

\begin{proof}
Let $X$ be a set of at most $6$ elements of $\Z_a$, and suppose that two elements of $\Z_a\setminus X$ are
not joined by a walk in $\Z_a\setminus X$ with steps in $D$. Let $U$ be the set of the elements of
$\Z_a\setminus X$ that are joined to the first of them, and $V=\Z_a\setminus(X\cup U)$; both are not empty.
Put $D_0=D\cup\{0\}$, so $|D_0|=|D|+1\ge 8$. Let $u$ be in $U$ and $z$ in $D_0$. If $z=0$, then $u+z=u$ is
in $U$. If $z$ is in $D$ and $u+z$ is not in $X$, then $u+z$ is joined to $u$ by one step, so it is in $U$.
Hence $U+D_0$ is a subset of $U\cup X$, and
\[
  |U+D_0|\ \le\ |U|+6 .
\]
The set $U+D_0$ misses $V$, so $|U+D_0|<a$. By Theorem~\ref{q:CD} \textup{(}with $p=a$\textup{)},
$|U+D_0|\ge\min\{a,\ |U|+|D_0|-1\}$; the minimum is not $a$, because $|U+D_0|<a$. So
$|U+D_0|\ge|U|+|D_0|-1=|U|+|D|\ge|U|+7$. This contradicts $|U+D_0|\le|U|+6$.
\end{proof}

\begin{lemma}[Nine steps]\label{lem:ninesteps}\label{a5:lem:ninesteps}
Let $a\ge 10$, and let $D$ be a set of non-zero elements of $\Z_a$ with $D=-D$, $1\in D$ and $|D|\ge 9$.
Then the graph on $\Z_a$ with the step set $D$ stays connected after the deletion of at most $6$ elements.
\end{lemma}

\begin{proof}
Let $\Delta$ be the graph on $\Z_a$ with the step set $D$. It has no loop, because $0$ is not in $D$. Two
vertices $x$, $y$ are joined by at most one edge, and $x$ is adjacent to $y$ if and only if $y$ is adjacent
to $x$, because $D=-D$. The neighbours of $x$ are the $|D|$ different elements $x+z$ with $z$ in $D$; so
every vertex has $h=|D|\ge 9$ neighbours. $\Delta$ is connected: $1$ is in $D$, and the walk
$x,x+1,x+2,\dots$ reaches every vertex. $\Delta$ is vertex-transitive: for every $c$ in $\Z_a$ the
translation $y\mapsto y+c$ maps edges to edges, and it maps $0$ to $c$. By Theorem~\ref{q:MW}, the
deletion of fewer than $2(h+1)/3$ vertices leaves $\Delta$ connected; and $2(h+1)/3\ge 20/3>6$. So the
deletion of a set $X$ of at most $6$ elements leaves a connected graph on $\Z_a\setminus X$; a path in it is
a walk in $\Z_a\setminus X$ with steps in $D$.

The proof uses $a$ only through the fact that $\Z_a$ has a set $D$ as in the lemma; such a set exists only
if $a-1\ge|D|\ge 9$, that is $a\ge 10$. No larger lower bound on $a$ is used.
\end{proof}

\begin{remark}[Nine steps for $a\le 12$ without a quoted theorem]\label{a5:rem:ninesmall}
For $a=10$, $11$, $12$ Theorem~\ref{q:MW} is not needed in Lemma~\ref{lem:ninesteps}: there
$|D|\ge 9\ge a-3$, and Lemma~\ref{a5:lem:twononsteps} gives the same conclusion.
\end{remark}

\begin{criterion}[The divisor criterion]\label{crit:F10}\label{a5:crit:F10}
Let $k$ be not a prime power, and $k=ab$ with $a\ge 10$ and a composite number $b\ge 4$. Let $D$ be the set
of the non-zero residues modulo $a$ of $\pm 1$, $\pm 2$ and $\pm q$, for all divisors $q$ of $k$ with
$1\le q<k$. If the graph on $\Z_a$ with the step set $D$ stays connected after the deletion of at most $6$
elements, then $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless multigraph $G$.
This holds if $D$ has at least $9$ elements; and if $a$ is a prime, it holds if $D$ has at least $7$
elements.
\end{criterion}

\begin{proof}
Let $\Gam=\Z_k$, $B=a\Z_k$, $A=\Z_a$, and let $\Sig$ be the set of the residues in $\Z_k$ of the integers
$\pm 1$, $\pm 2$ and $\pm q$, for all divisors $q$ of $k$ with $1\le q<k$. We check the hypotheses of
Lemma~\ref{a5:lem:route}.
\begin{condlist}{(Product)}
\item[\textup{(Set)}] $k=ab\ge 40$. So the residues of $\pm 1$ and $\pm 2$ are not $0$, and the residue of
  $\pm q$ is not $0$ because $1\le q<k$. $\Sig=-\Sig$ by its definition. So $\Sig$ is a step system.
\item[\textup{(Lifts)}] $\pm 1$: Lemma~\ref{lem:liftable}~(b). $\pm 2$: Lemma~\ref{lem:liftable}~(c).
  $\pm q$: Lemma~\ref{lem:liftable}~(d). This is hypothesis~(a).
\item[\textup{(}$\SigA$\textup{)}] The image in $A$ of the residue of an integer $z$ is the residue of $z$ modulo $a$. So $\SigA$,
  the set of the non-zero images, is $D$.
\item[\textup{(}$\SigB$\textup{)}] Because $b$ is composite, it has a divisor $d$ with $1<d<b$. The numbers $a$ and $ad$ are
  divisors of $k$, and $1\le a<ad<ab=k$. So $\pm a$ and $\pm ad$ are in $\Sig$. They are multiples of $a$, so
  they are in $\SigB$.
\item[\RI] It is the hypothesis, because $\SigA=D$.
\item[\RII] The map $j\mapsto aj$ is an isomorphism of $\Z_b$ onto $B$: it is well defined and additive,
  because $k=ab$; it is injective, because $aj=0$ in $\Z_k$ means that $b$ divides $j$; and its image is $B$.
  It maps $1$, $-1$, $d$, $-d$ to $a$, $-a$, $ad$, $-ad$. Let $X$ be a set of at most $2$ elements of $B$,
  and $X'$ its preimage in $\Z_b$. By Lemma~\ref{lem:Zb} \textup{(}$b\ge 4$\textup{)}, any two elements of
  $\Z_b\setminus X'$ are joined by a walk in $\Z_b\setminus X'$ with steps $\pm 1$, $\pm d$. Its image is a
  walk in $B\setminus X$ with steps $\pm a$, $\pm ad$, which are in $\SigB$.
\item[\RIII] $1$ is in $\Sig$. For $1\le x<x'\le k-1$ the walk $x,x+1,\dots,x'$ joins $x$ to $x'$ in
  $\Z_k\setminus\{0\}$.
\item[\textup{(Product)}] Let $p$ be a prime divisor of $k$, $c$ the largest power of $p$ that divides $k$, and
  $c'=k/c$. Then $c\ge 2$; $c'\ge 2$, because $k$ is not a power of $p$; and $c$, $c'$ are coprime. Both are
  divisors of $k$ smaller than $k$, so $c$ and $c'$ are in $\Sig$. The subgroup $c'\Z_k$ has order $c$ and is
  generated by $c'$; the subgroup $c\Z_k$ has order $c'$ and is generated by $c$ (Remark~\ref{a4:rem:internal}).
  The ratio of Lemma~\ref{lem:AVG} is $(b-1)/(ab-1)<1/a\le 1/10$. This is hypothesis~(c).
\item[\textup{(Counts)}] $a\ge 10$ and $b\ge 4$.
\end{condlist}
Lemma~\ref{a5:lem:route} gives the first statement. For the last sentence: $1$ is in $D$, because $a\ge 10$;
and $D=-D$. If $D$ has at least $9$ elements, Lemma~\ref{lem:ninesteps} gives the deletion condition. If $a$
is a prime and $D$ has at least $7$ elements, Lemma~\ref{lem:sevensteps} gives it.
\end{proof}

\begin{remark}[The three moduli as cases of the criterion]\label{a5:rem:F10cases}
The moduli $40$, $48$ and $66$ are cases of Criterion~\ref{crit:F10}. In each of the three proofs above,
$\Sig$ is the set of the residues of $\pm 1$, $\pm 2$ and $\pm q$ for the divisors $q$ of $k$ with
$1\le q<k$; the number $b$ is composite ($4$, $4$, $6$); and $D=\SigA$. For $k=48$ the set $D$ has $9$
elements. For $k=66$ the number $a=11$ is a prime and $D$ has $8$ elements. For $k=40$ the set $D$ has $7$
elements and $a=10$ is not a prime, so the last sentence of the criterion does not apply; the deletion
condition is Lemma~\ref{a5:lem:twononsteps}. The proofs above use neither of the two quoted theorems.
\end{remark}

\section{The modulus \texorpdfstring{$4p$}{4p} for a prime \texorpdfstring{$p\ge 13$}{p >= 13}: the double
step}\label{a6:sec}

This section proves Theorem~\ref{a6:thm:4p}: for every prime $p\ge 13$ and $k=4p$, the graphs $\Mk(G)$ and
$\Ik(G)$ are connected for every finite bridgeless loopless multigraph $G$ \textup{(}$\Mk(G)$ also with loops\textup{)}. The theorem is Theorem~\ref{thm:Z} together with the frame form of the master
theorem, Theorem~\ref{thm:masterframe}.

The step system $\Sig$ of this section has only six $A$-parts: $\pm 1$, $\pm 2$, $\pm 4$ modulo $p$. If six
elements of $A$ are deleted, one element can be isolated (Remark~\ref{a6:rem:R1}). So \RI{} fails, and the
walk lemma and Lemma~\ref{lem:L1} of Section~\ref{a3:sec} cannot be used. The frame form asks instead for \RIm, which
holds (Lemma~\ref{a6:lem:V}), and for the conclusion \condLone{} of Lemma~\ref{lem:L1}, which
Lemma~\ref{a6:lem:L14p} proves. Its proof walks in the flows of the auxiliary graph that avoid the lists,
with ordinary steps and with \emph{double steps} (Lemma~\ref{a6:lem:walk4p}). Lemma~\ref{a6:lem:DS2} makes a
double step in the graph. A double step leaves an isolated value through a middle flow that has exactly one
zero on the protected threads. It has two routes, and its step $\pm 1$ has two lifts, $\pm 1$ and
$\pm(1+2p)$. A parity argument in $B$ shows that one of the four choices works.

Two conventions of Section~\ref{a3:sec} hold in this section. If $H$ is a subgraph of a multigraph $G$, the
reference orientation of $G$ on $E(H)$ is the direction of the threads. And $u+\pi(Y)$ means: add $\pi(Y)$
on $E(H)$ and nothing outside $E(H)$.

\subsection*{The setting}

Throughout this section $p$ is a prime with $p\ge 13$, and
\[
  k=4p,\qquad \Gam=\Z_k,\qquad B=p\Z_k=\{0,p,2p,3p\},\qquad A=\Gam/B=\Z_p,
\]
where the quotient map $x\mapsto\quo{x}$ is the reduction modulo $p$. So $k=ab$ with $a=p$ and $b=4$, as in
Theorem~\ref{thm:Z}. As in Section~\ref{a2:sec}, the $A$-part of $x$ in $\Gam$ is $\quo{x}$. A \emph{protected edge} is an edge of
a protected thread. The step system of this section is
\[
  \Sig=\{\pm 1,\ \pm(1+2p),\ \pm 2,\ \pm 4,\ \pm p,\ 2p\}\subseteq\Gam .
\]
\begin{condlist}{(S6)}
\item[\textup{(S1)}] \emph{The group $B$.} $B$ is cyclic of order $4$, generated by $p$. Its only element of
  order $2$ is $2p$. So $y+2p\ne y$ for $y$ in $B$, $2p+2p=0$, and $2p\,\xi=2p$ for every odd integer $\xi$.
  For $x$ in $\Gam$: if $\quo{x}\ne 0$, then $x\ne 0$; if $\quo{x}=0$, then $x$ is in $B$. Adding an element
  of $B$ does not change the $A$-part.
\item[\textup{(S2)}] \emph{Small integers.} An integer $\xi$ with $1\le|\xi|\le 12$ is not $0$ modulo $p$,
  because $p\ge 13$.
\item[\textup{(S3)}] \emph{$\Sig$ is a step system of liftable elements.} $0$ is not in $\Sig$: $1+2p$ is
  odd, and $1$, $2$, $4$, $p$, $2p$ and their negatives are not multiples of $4p$. $\Sig=-\Sig$, because
  $-2p=2p$. Every element of $\Sig$ is liftable (Definition~\ref{def:liftable}), by
  Corollary~\ref{a1:4p}; in detail, by Lemma~\ref{lem:liftable}: $\pm 1$ by~(b); $\pm(1+2p)$ by~(e);
  $\pm 2$ by~(c), and also by~(d); $\pm 4$, $\pm p$, $2p$ by~(d), because $4$, $p$, $2p$ are divisors of $k$
  smaller than $k$, $-p=3p$ and $-2p=2p$.
\item[\textup{(S4)}] \emph{$\SigB$, $\SigA$ and the lifts.} The elements $\pm1$, $\pm(1+2p)$, $\pm2$,
  $\pm4$ are $\pm 1$, $\pm 2$, $\pm 4$ modulo $p$, so they are not in $B$ (S2). Hence
  $\SigB=\Sig\cap B=\{p,2p,3p\}=B\setminus\{0\}$. The $A$-parts are
  \[
    \SigA=\{1,-1,2,-2,4,-4\}\subseteq\Z_p
  \]
  \textup{(}the $A$-part of $1+2p$ is $1$\textup{)}. These six elements are different and non-zero: they and
  their differences are integers $\xi$ with $1\le|\xi|\le 8$ (S2). The fixed lifts
  (Definition~\ref{def:stepsystem}) are $\lift(\sigma)=\sigma$, the integer $\sigma$ in
  $\{\pm1,\pm2,\pm4\}$ read modulo $k$. The elements $\pm(1+2p)$ are used only in the double step
  (Lemma~\ref{a6:lem:DS2}).
\item[\textup{(S5)}] \emph{The two lifts of $\pm 1$.} Let $\mu_1$ be $1$ or $-1$. The elements $\mu_1$ and
  $\mu_1(1+2p)$ of $\Sig$ both have the $A$-part $\mu_1$, and $\mu_1(1+2p)-\mu_1=2p\,\mu_1=2p$ by (S1).
\item[\textup{(S6)}] \emph{Condition \RII.} Let $X$ be a set of at most $2$ elements of $B$. Two elements of
  $B\setminus X$ differ by an element of $B\setminus\{0\}=\SigB$: they are joined by a walk with one step.
  So \RII{} holds. Also $|B|=4$.
\end{condlist}

\subsection*{Six steps modulo \texorpdfstring{$p$}{p}}

The proof of the next lemma uses two quoted theorems on sums of sets in $\Z_p$: the theorem of Cauchy
and Davenport (Theorem~\ref{q:CD}) and the theorem of Vosper (Theorem~\ref{q:vosper}). For subsets
$\mathcal U$, $\mathcal V$ of $\Z_p$ we write $\mathcal U+\mathcal V=\{\,x+x' : x\in\mathcal U,\ x'\in\mathcal V\,\}$.

\begin{lemma}[Six steps modulo $p$]\label{lem:V}\label{a6:lem:V}
Let $X$ be a set of at most $6$ elements of $A=\Z_p$, and consider the graph on $A\setminus X$ in which $x$
and $x'$ are adjacent if $x'-x$ is in $\SigA=\{\pm1,\pm2,\pm4\}$.
\begin{condlist}{(a)}
\item[\textup{(a)}] If $|X|\le 5$, this graph is connected. So \RIm{} holds for $\Sig$.
\item[\textup{(b)}] If $|X|=6$ and $X\ne c+\SigA$ for every $c$ in $A$, this graph is connected.
\item[\textup{(c)}] If $X=c+\SigA$, then $c$ is not in $X$, no other element $c'$ has $X=c'+\SigA$, and
  the graph has exactly two components: $\{c\}$ and $A\setminus(X\cup\{c\})$.
\end{condlist}
\end{lemma}

\begin{proof}
Put $\Sigma^0_A=\SigA\cup\{0\}$; it has $7$ elements (S4). Let $\Omega$ be the vertex set of a
component of the graph, and assume $\Omega\ne A\setminus X$.
\begin{condlist}{(5)}
\item[\textup{(1)}] $\Omega+\Sigma^0_A\subseteq\Omega\cup X$. Reason: for $x$ in $\Omega$ and
  $\sigma$ in $\Sigma^0_A$, the element $x+\sigma$ is in $X$, or it is a vertex that is equal or adjacent
  to $x$, hence in $\Omega$. So $|\Omega+\Sigma^0_A|\le|\Omega|+|X|$. Some vertex is not in
  $\Omega$, so $\Omega\cup X\ne A$ and $|\Omega+\Sigma^0_A|\le p-1$.
\item[\textup{(2)}] By the theorem of Cauchy and Davenport,
  $|\Omega+\Sigma^0_A|\ge\min\{p,\ |\Omega|+6\}$. By (1) this minimum is not $p$; so
  $|\Omega+\Sigma^0_A|\ge|\Omega|+6$. With (1): $|X|\ge 6$. This proves (a): if $|X|\le 5$, no such
  $\Omega$ exists. If $|X|=6$, then $|\Omega+\Sigma^0_A|=|\Omega|+6$, and
  $\Omega+\Sigma^0_A=\Omega\cup X$, because the two sets have the same number of elements
  \textup{(}$\Omega$ and $X$ are disjoint\textup{)}. From now on $|X|=6$.
\item[\textup{(3)}] $\Sigma^0_A$ is not an arithmetic progression. Suppose that
  $\Sigma^0_A=\{\,b'+r d : r=0,1,\dots,6\,\}$ with $d\ne 0$. The sum of the seven elements is $0$, because
  $\SigA=-\SigA$; it is also $7b'+21d=7(b'+3d)$. Since $p\ne 7$, $b'=-3d$, and
  $\Sigma^0_A=\{\,r d : -3\le r\le 3\,\}$. Let $x$ be the inverse of $d$ in $\Z_p$. Then
  $x\,\Sigma^0_A=\{-3,\dots,3\}$, so $x$, $2x$ and $4x$ are in $\{\pm1,\pm2,\pm3\}$. If $x=\pm1$, then
  $4x=\pm 4$; if $x=\pm 2$, then $2x=\pm 4$; if $x=\pm 3$, then $2x=\pm 6$. But $\pm4$ and $\pm6$ are not in
  $\{\pm1,\pm2,\pm3\}$: the differences are integers $\xi$ with $1\le|\xi|\le 9$ (S2). This is a
  contradiction.
\item[\textup{(4)}] By (2), $|\Omega+\Sigma^0_A|=|\Omega|+|\Sigma^0_A|-1$. If $|\Omega|\ge 2$
  and $|\Omega|+6\le p-2$, the theorem of Vosper says that $\Sigma^0_A$ is an arithmetic progression,
  against (3). So $|\Omega|=1$, or $|\Omega|+6\ge p-1$; in the second case $|\Omega|+6=p-1$ by
  (1).
\item[\textup{(5)}] If $|\Omega|=1$, say $\Omega=\{c\}$, then (2) gives
  $\{c\}\cup(c+\SigA)=\{c\}\cup X$. Here $c$ is not in $X$ (it is a vertex) and not in $c+\SigA$ ($0$ is
  not in $\SigA$). So $X=c+\SigA$. If $|\Omega|=p-7$, then $|\Omega\cup X|=p-1$, so exactly one
  element $c$ of $A$ is outside $\Omega\cup X$. It is a vertex. Its component is not $\Omega$, and it
  lies in $A\setminus(\Omega\cup X)=\{c\}$. So $\{c\}$ is a component, and the first case, for this
  component, gives $X=c+\SigA$.
\end{condlist}
(b) By (5), if the graph is not connected, then $X=c+\SigA$ for some $c$.

(c) Let $X=c+\SigA$. Then $c$ is not in $X$, because $0$ is not in $\SigA$. If also $X=c'+\SigA$, then the
sum of the elements of $X$ is $6c=6c'$, so $c=c'$ by (S2). All neighbours $c+\sigma$ of $c$ are in $X$, so
$\{c\}$ is a component. The set $A\setminus(X\cup\{c\})$ has $p-7\ge 6$ elements; let $\Omega$ be a
component that meets it. $\Omega\ne A\setminus X$, because $\{c\}$ is another component. By (4) and
(5), $|\Omega|=1$ or $|\Omega|=p-7$. If $|\Omega|=1$, then (5) gives $\Omega=\{c'\}$ with
$X=c'+\SigA$, so $c'=c$; but $\Omega$ meets $A\setminus(X\cup\{c\})$. So $|\Omega|=p-7$, and
$\Omega\subseteq A\setminus(X\cup\{c\})$ is all of this set. Hence the components are $\{c\}$ and
$A\setminus(X\cup\{c\})$.
\end{proof}

\begin{remark}[Condition \RI{} fails]\label{a6:rem:R1}
Let $X=\SigA$. Then $0$ is not in $X$, every element $0+\sigma$ with $\sigma$ in $\SigA$ is in $X$, and
$p-7\ge 6$ elements other than $0$ are outside $X$. So $0$ is isolated, and \RI{} is false for $\Sig$.
Theorem~\ref{thm:master} and Corollary~\ref{cor:i} do not apply. By Lemma~\ref{a6:lem:V}, this is
the only way in which six deleted elements disconnect $A$: $X=c+\SigA$, with the one isolated value $c$.
\end{remark}

\subsection*{Double steps on the auxiliary graph}

From here to the end of the proof of Lemma~\ref{a6:lem:L14p}, $H$ is a subdivision as in
Definition~\ref{def:good}~(SUB), with the graphs $H_0$, $Q$ of Definition~\ref{def:threads}, and a frame of
$H$ is given
(Definition~\ref{def:frame}). $C_1,\dots,C_s$ are the official cycles (Definition~\ref{def:official}). For a
node $j$, $C_j^{e}=C_j$ and $C_j^{f}$ are the two cycles of the node $j$
(Definition~\ref{a2:twocycles-def}), and $\Delta_j=\chi_{C_j^{f}}-\chi_{C_j^{e}}$. We use three facts of
Lemma~\ref{a2:twocycles}:
\begin{condlist}{(TC3)}
\item[\textup{(TC1)}] $\chi_{C_j^{e}}$ and $\chi_{C_j^{f}}$ are equal on $N_j$ (part (a)).
\item[\textup{(TC2)}] If $h>j$, no edge of $N_h$ lies on $C_j^{e}$ or on $C_j^{f}$. If $i<j$, then
  $C_j^{e}$ does not contain $f_i$, and $C_j^{f}$ does not contain $e_i$. (Part (b): if $i$ is below $j$,
  this is its first sentence; if not, no edge of $N_i$ lies on the two cycles. A node $h>j$ is not below
  $j$.)
\item[\textup{(TC3)}] $\Delta_j$ is $0$ on $N_j\cup N_{j+1}\cup\dots\cup N_s$. For every $x$ in $A$, the
  $A$-flow $x\Delta_j$ is a sum of flows $x'\chi_C$ with $x'$ in $A$ and $C$ a cycle of $Q$ that has no edge
  in $N_j\cup\dots\cup N_s$. (Part (c): the cycles $C$ lie in $Q_{U'_j}\cup Q_{U''_j}$, whose edges are red
  edges and edges of pairs $N_h$ with $h$ below $j$, so $h<j$.)
\end{condlist}

\noindent\textbf{The sets $X_i$.} Let $\Lam$ be a list assignment (Definition~\ref{def:lists}). For a node
$i$, an edge $t$ of $N_i$ and an $A$-flow $Z$ of $Q$ put
\[
  X_i^{t}(Z)=\{\,c\in A : Z(t)+c\,\chi_{C_i}(t)\in\Lam(t)\,\},\qquad X_i(Z)=X_i^{e_i}(Z)\cup X_i^{f_i}(Z).
\]
These are the sets of the proof of the walk lemma of Section~\ref{a3:sec}. By (O2) of
Lemma~\ref{lem:official}, $\chi_{C_i}(t)$ is $1$ or $-1$. Hence:
\begin{condlist}{(Y4)}
\item[\textup{(Y1)}] $|X_i^{t}(Z)|=|\Lam(t)|$, and $X_i^{t}(Z)$ depends only on the value $Z(t)$.
\item[\textup{(Y2)}] For $c$ in $A$, the value of $Z+c\chi_{C_i}$ on $t$ is in $\Lam(t)$ if and only if $c$ is
  in $X_i^{t}(Z)$. In particular $Z(e_i)\notin\Lam(e_i)$ and $Z(f_i)\notin\Lam(f_i)$ if and only if $0$ is
  not in $X_i(Z)$.
\item[\textup{(Y3)}] $X_i(Z+c\chi_{C_i})=X_i(Z)-c$ for $c$ in $A$.
\item[\textup{(Y4)}] If an $A$-flow $Z'$ is equal to $Z$ on $N_i$, then $X_i^{t}(Z')=X_i^{t}(Z)$ for both
  edges $t$ of $N_i$.
\end{condlist}

\begin{definition}[Charged node; double step]\label{def:doublestep}\label{a6:def:doublestep}
Let $\Lam$ be a list assignment with $|\Lam(t)|\le 3$ for every blue edge $t$, let $Z$ be an $A$-flow of
$Q$, and let $j$ be a node.
\begin{condlist}{(d)}
\item[\textup{(a)}] The node $j$ is \emph{charged} at $Z$ if $X_j(Z)=\SigA$. Then exactly one edge $t$ of
  $N_j$ has $1$ in $X_j^{t}(Z)$ (Lemma~\ref{a6:lem:fourflows}~(a)). It is the \emph{charged edge}, written
  $t^*$; it is an original blue edge. If $\Lam=\Lam_f$ for an $H$-good flow $f$, the protected thread
  $\thr{t^*}$ is the \emph{charged thread}; it has $3$ edges, because
  $3=|\Lam_f(t^*)|\le\len(t^*)\le 3$.
\item[\textup{(b)}] Let $j$ be charged at $Z$. An \emph{admissible pair} is a pair $(\mu_1,\mu_2)$ of integers
  with $\mu_1\in\{1,-1\}$ and $\mu_2\in\{2,-2,4,-4\}$ such that $\mu_1$ and $\mu_2$, read modulo $p$, are in
  $X_j^{t^*}(Z)$, and $\mu_1+\mu_2$, read modulo $p$, is not in $\SigA$.
\item[\textup{(c)}] A \emph{double step} of the node $j$ at $Z$ is given by $Z$, a node $j$ that is charged
  at $Z$, and an admissible pair $(\mu_1,\mu_2)$. Its four \emph{flows} are
  \begin{gather*}
    Z\ \textup{(start)},\qquad Z^{(1)}=Z+\mu_1\chi_{C_j^{e}}\quad\text{and}\quad Z^{(2)}=Z+\mu_2\chi_{C_j^{f}}\
    \textup{(middle)},\\
    Z^{(3)}=Z+\mu_1\chi_{C_j^{e}}+\mu_2\chi_{C_j^{f}}\ \textup{(end)}.
  \end{gather*}
  The number $z=\mu_1+\mu_2$ is its \emph{end value}.
\item[\textup{(d)}] The double step is \emph{good} for $\Lam$ if $Z$ and $Z^{(3)}$ are in $\PL{\Lam}$, and
  $Z^{(1)}(t)\notin\Lam(t)$ and $Z^{(2)}(t)\notin\Lam(t)$ for every blue edge $t$ other than $t^*$.
\end{condlist}
\end{definition}

\begin{lemma}[The four flows of a double step]\label{a6:lem:fourflows}
Let $\Lam$ be a list assignment with $|\Lam(t)|\le 3$ for every blue edge $t$, let $Z$ be an $A$-flow of $Q$,
and let the node $j$ be charged at $Z$.
\begin{condlist}{(d)}
\item[\textup{(a)}] Both edges of $N_j$ are original, $|\Lam(e_j)|=|\Lam(f_j)|=3$, and the sets
  $X_j^{e_j}(Z)$, $X_j^{f_j}(Z)$ are disjoint. So the charged edge $t^*$ is well defined. An admissible pair
  exists. Every admissible pair has the end value $z\in\{3,-3,5,-5\}$, and $z$ is not in $\SigA\cup\{0\}$.
\item[\textup{(b)}] Let $(\mu_1,\mu_2)$ be an admissible pair. On the edges of $N_j$ the four flows $Z$,
  $Z^{(1)}$, $Z^{(2)}$, $Z^{(3)}$ are equal to $Z+x\chi_{C_j}$ with $x=0$, $\mu_1$, $\mu_2$, $z$. Hence $Z$ and
  $Z^{(3)}$ have no value in $\Lam$ on $N_j$; $Z^{(1)}$ and $Z^{(2)}$ have a value in $\Lam(t^*)$ on $t^*$
  and no value in $\Lam$ on the other edge of $N_j$. On $N_h$ with $h>j$, the four flows are equal to $Z$.
\item[\textup{(c)}] Let $i<j$ be a node. Then $Z^{(2)}(e_i)=Z(e_i)$, $Z^{(3)}(e_i)=Z^{(1)}(e_i)$,
  $Z^{(1)}(f_i)=Z(f_i)$ and $Z^{(3)}(f_i)=Z^{(2)}(f_i)$. So each edge of $N_i$ has at most two values in the
  four flows.
\item[\textup{(d)}] $Z^{(3)}=Z+z\chi_{C_j}+\mu_2\Delta_j$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) By (Y1), $|X_j(Z)|\le|\Lam(e_j)|+|\Lam(f_j)|\le 6=|\SigA|$ (S4). Since $X_j(Z)=\SigA$, equality holds
everywhere: both lists have $3$ elements, and the two sets are disjoint. A list assignment is empty on the
expansion edges (Definition~\ref{def:lists}); so $e_j$ and $f_j$ are original. The element $1$ of $\SigA$
lies in exactly one of the two disjoint sets; so $t^*$ is well defined. Now
$X_j^{t^*}(Z)=\{1,x,x'\}$ with two different elements $x$, $x'$ of $\SigA\setminus\{1\}=\{-1,2,-2,4,-4\}$.
If one of $x$, $x'$ is in $\{2,4,-4\}$, the pair $(1,\text{this element})$ is admissible: its end value is
$3$, $5$ or $-3$, not in $\SigA$. If not, $\{x,x'\}\subseteq\{-1,-2\}$, so $x$ and $x'$ are $-1$ and $-2$,
and $(-1,-2)$ is admissible: its end value is $-3$. For every pair $(\mu_1,\mu_2)$ with $\mu_1=\pm1$ and
$\mu_2\in\{\pm2,\pm4\}$, the sum $\mu_1+\mu_2$ is one of $\pm1$, $\pm3$, $\pm5$; for an admissible pair it is not
$\pm 1$, because $\pm1$ is in $\SigA$. So $z$ is one of $\pm3$, $\pm5$. Each of $\pm3$, $\pm5$ differs from
each of $0$, $\pm1$, $\pm2$, $\pm4$ by an integer $\xi$ with $1\le|\xi|\le 9$; so $z$ is not in
$\SigA\cup\{0\}$ (S2).

(b) $C_j^{e}=C_j$, and by (TC1) $\chi_{C_j^{f}}=\chi_{C_j}$ on $N_j$. This gives the first sentence. By (Y2),
$Z+x\chi_{C_j}$ has a value in $\Lam(t)$ on the edge $t$ of $N_j$ if and only if $x$ is in $X_j^{t}(Z)$. The
number $0$ is not in $\SigA=X_j(Z)$, and $z$ is not in $\SigA$ by (a). $\mu_1$ and $\mu_2$ are in
$X_j^{t^*}(Z)$, and not in the set of the other edge, because the two sets are disjoint. The last sentence
is (TC2).

(c) By (TC2), $C_j^{f}$ does not contain $e_i$ and $C_j^{e}$ does not contain $f_i$. So the value on $e_i$
changes only by the term $\mu_1\chi_{C_j^{e}}$, which $Z^{(1)}$ and $Z^{(3)}$ have and $Z$, $Z^{(2)}$ do not
have; the value on $f_i$ changes only by the term $\mu_2\chi_{C_j^{f}}$, which $Z^{(2)}$ and $Z^{(3)}$ have.

(d) $\mu_1\chi_{C_j^{e}}+\mu_2\chi_{C_j^{f}}=(\mu_1+\mu_2)\chi_{C_j}+\mu_2(\chi_{C_j^{f}}-\chi_{C_j^{e}})$, because
$C_j^{e}=C_j$.
\end{proof}

\subsection*{The walk lemma with double steps}

\begin{lemma}[Walk lemma with double steps]\label{lem:walk4p}\label{a6:lem:walk4p}
Let $\Lam$ be a list assignment with $|\Lam(t)|\le 3$ for every blue edge $t$. Then any two $Y$, $Y'$ in
$\PL{\Lam}$ are joined by a sequence $Y=Y_0,Y_1,\dots,Y_\nu=Y'$ in $\PL{\Lam}$ in which every pair
$Y_{r-1}$, $Y_r$ is
\begin{condlist}{--}
\item[--] an \emph{ordinary step}: $Y_r-Y_{r-1}=\sigma\chi_C$ with $\sigma$ in $\SigA$ and a cycle $C$ of
  $Q$ with a direction; or
\item[--] a \emph{double step}: $Y_{r-1}$ and $Y_r$ are the start and the end, in one of the two orders, of a
  double step that is good for $\Lam$.
\end{condlist}
\end{lemma}

\begin{proof}
For $i=1,\dots,s+1$ let $\Lam_i$ be the list assignment that is equal to $\Lam$ on the edges of
$N_i\cup\dots\cup N_s$ and empty on all other blue edges. So $\Lam_1=\Lam$, because every blue edge lies in
a pair, and $\PL{\Lam_{s+1}}$ is the set of all $A$-flows of $Q$. For $j\ge i$ the assignments $\Lam_i$ and
$\Lam$ agree on $N_j$; so the sets $X_j$, the charged nodes $j$, their charged edges and the double steps of
the node $j$ are the same for $\Lam_i$ and for $\Lam$. Claim($i$): any two members of $\PL{\Lam_i}$ are
joined by a sequence in $\PL{\Lam_i}$ whose steps are ordinary steps and double steps of nodes $j\ge i$ that
are good for $\Lam_i$. Claim($1$) is the lemma.
\begin{condlist}{(3d)}
\item[\textup{(1)}] \emph{Claim\textup{(}$s+1$\textup{)}.} Let $Y$, $Y'$ be $A$-flows of $Q$. By (O5) of
  Lemma~\ref{lem:official}, $Y'-Y=x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ with $x_l$ in $A$. Every $x_l$ is a sum
  of copies of $1$, and $1$ is in $\SigA$. Add these terms one by one: this is a sequence of ordinary steps
  from $Y$ to $Y'$.
\item[\textup{(2)}] \emph{Notation.} Let $1\le i\le s$ and write $\chi=\chi_{C_i}$. By (O3) of
  Lemma~\ref{lem:official}, $C_i$ has no edge in $N_{i+1}\cup\dots\cup N_s$. With (Y2): for $Z$ in
  $\PL{\Lam_{i+1}}$ and $c$ in $A$,
  \[
    Z+c\chi\in\PL{\Lam_{i+1}};\qquad\text{and}\qquad Z+c\chi\in\PL{\Lam_i}\ \text{ if and only if }\
    c\notin X_i(Z). \tag{$*$}
  \]
  Also $|X_i(Z)|\le 6$ by (Y1).
\item[\textup{(3)}] \emph{From Claim\textup{(}$i+1$\textup{)} to Claim\textup{(}$i$\textup{)}.} Let $Y$,
  $Y'$ be in $\PL{\Lam_i}$. They are in $\PL{\Lam_{i+1}}$. By Claim($i+1$) there is a sequence
  $Y=Y_0,\dots,Y_\nu=Y'$ in $\PL{\Lam_{i+1}}$ whose steps are ordinary steps and double steps of nodes
  $j\ge i+1$ that are good for $\Lam_{i+1}$.
  \begin{condlist}{(3d)}
  \item[\textup{(3a)}] \emph{The corrections.} Choose $d_1,\dots,d_\nu$ in $A$ as follows. If the step $r$
    is ordinary: $d_r$ outside $X_i(Y_{r-1})\cup X_i(Y_r)$, a set of at most $12$ elements. If the step $r$
    is a double step of a node $j\ge i+1$, with the four flows $Z$, $Z^{(1)}$, $Z^{(2)}$, $Z^{(3)}$: $d_r$
    outside $X_i(Z)\cup X_i(Z^{(1)})\cup X_i(Z^{(2)})\cup X_i(Z^{(3)})$. This set has at most $12$ elements.
    Reason: by (Y1) the part $X_i^{e_i}$ of each of the four sets depends only on the value on $e_i$; by
    Lemma~\ref{a6:lem:fourflows}~(c), with $i<j$, the four flows have at most two values on $e_i$; so the
    four parts $X_i^{e_i}$ have at most $2\,|\Lam(e_i)|\le 6$ elements together. The same holds for $f_i$.
    In both cases $d_r$ exists, because $p\ge 13>12$. \textup{(}This is the count $12<p$. The proof uses
    $p\ge 13$ also through Lemmas~\ref{a6:lem:V} and~\ref{a6:lem:fourflows}.\textup{)}
  \item[\textup{(3b)}] \emph{The shifted steps.} Let $1\le r\le\nu$. The flows $Y_{r-1}+d_r\chi$ and
    $Y_r+d_r\chi$ are in $\PL{\Lam_i}$, by $(*)$: $d_r$ is not in $X_i(Y_{r-1})\cup X_i(Y_r)$ \textup{(}for
    a double step, $\{Y_{r-1},Y_r\}=\{Z,Z^{(3)}\}$\textup{)}. If the step $r$ is ordinary, their difference
    is the same step $\sigma\chi_C$. Let the step $r$ be a double step of the node $j\ge i+1$ with start $Z$
    and pair $(\mu_1,\mu_2)$. Then $Z+d_r\chi$ is the start of a double step of the node $j$ with the same pair,
    and this double step is good for $\Lam_i$. Reasons: $C_i$ has no edge in $N_j$ (O3), so $Z+d_r\chi=Z$
    on $N_j$; by (Y4), $X_j^{t}(Z+d_r\chi)=X_j^{t}(Z)$ for both edges $t$ of $N_j$; so $j$ is charged at
    $Z+d_r\chi$, with the same charged edge $t^*$, and $(\mu_1,\mu_2)$ is admissible. The four flows of the new
    double step are $Z^{(x)}+d_r\chi$, $x=0,1,2,3$ \textup{(}with $Z^{(0)}=Z$\textup{)}. Start and end are in
    $\PL{\Lam_i}$, as shown. The middle flow $Z^{(1)}+d_r\chi$ has no value in $\Lam$ on $N_i$, because
    $d_r\notin X_i(Z^{(1)})$ (Y2); on $N_{i+1}\cup\dots\cup N_s$ it is equal to $Z^{(1)}$ (O3), which has
    no value in $\Lam_{i+1}=\Lam$ there except on $t^*$, because the old double step is good for
    $\Lam_{i+1}$; and $\Lam_i$ is empty on the other blue edges. The same holds for $Z^{(2)}+d_r\chi$. So
    the shifted pair $Y_{r-1}+d_r\chi$, $Y_r+d_r\chi$ is a double step of a node $j\ge i$ that is good for
    $\Lam_i$.
  \item[\textup{(3c)}] \emph{The connections.} Put $d_0=d_{\nu+1}=0$. For $r=0,\dots,\nu$ a
    \emph{connection at $Y_r$} is a sequence in $\PL{\Lam_i}$ from $Y_r+d_r\chi$ to $Y_r+d_{r+1}\chi$ whose
    steps are ordinary steps and double steps of the node $i$ that are good for $\Lam_i$. We construct one.
    Write $d=d_r$, $d'=d_{r+1}$ and $X=X_i(Y_r)$. Then $d$ and $d'$ are not in $X$: for $r\ge 1$ and for
    $r+1\le\nu$ by (3a); and $d_0=0$ is not in $X_i(Y_0)$, $d_{\nu+1}=0$ is not in $X_i(Y_\nu)$, by $(*)$,
    because $Y$ and $Y'$ are in $\PL{\Lam_i}$. For every $c$ outside $X$ the flow $Y_r+c\chi$ is in
    $\PL{\Lam_i}$ $(*)$, and $Y_r+c'\chi-(Y_r+c\chi)=(c'-c)\chi$ is an ordinary step if $c'-c$ is in $\SigA$.
    \begin{condlist}{--}
    \item[--] If $d=d'$, the connection has no step.
    \item[--] If $A\setminus X$ has a walk from $d$ to $d'$ with steps in $\SigA$, take the flows
      $Y_r+c\chi$ for the terms $c$ of the walk. By Lemma~\ref{a6:lem:V} ($|X|\le 6$), such a walk exists
      unless $X=c+\SigA$ for some $c$ and exactly one of $d$, $d'$ is $c$.
    \item[--] Let $X=c+\SigA$ and $d=c\ne d'$. Put $Z=Y_r+c\chi$; it is in $\PL{\Lam_i}$. By (Y3),
      $X_i(Z)=X-c=\SigA$: the node $i$ is charged at $Z$. Take an admissible pair $(\mu_1,\mu_2)$
      (Lemma~\ref{a6:lem:fourflows}~(a)) and the double step of the node $i$ at $Z$ with this pair. It is
      good for $\Lam_i$: $Z$ is in $\PL{\Lam_i}$; by Lemma~\ref{a6:lem:fourflows}~(b), $Z^{(3)}$ has no value
      in $\Lam$ on $N_i$, $Z^{(1)}$ and $Z^{(2)}$ have none on $N_i$ except on $t^*$, and on
      $N_{i+1}\cup\dots\cup N_s$ all four flows are equal to $Z$; and $\Lam_i$ is empty on the other blue
      edges. By Lemma~\ref{a6:lem:fourflows}~(d), $Z^{(3)}=Y_r+(c+z)\chi+\mu_2\Delta_i$. The connection is: the
      double step from $Z$ to $Z^{(3)}$, then Part~1, then Part~2.

      \emph{Part 1.} $c+z$ is not in $c+(\SigA\cup\{0\})=X\cup\{c\}$
      (Lemma~\ref{a6:lem:fourflows}~(a)), and $d'$ is not in $X\cup\{c\}$. By Lemma~\ref{a6:lem:V}~(c),
      $A\setminus(X\cup\{c\})$ is a component of the graph of that lemma; so it has a walk from $c+z$ to $d'$
      with steps in $\SigA$. Take the flows $Y_r+w\chi+\mu_2\Delta_i$ for the terms $w$ of this walk. By
      (TC3), $\Delta_i$ is $0$ on $N_i\cup\dots\cup N_s$; so on these edges such a flow is equal to
      $Y_r+w\chi$, which has no value in $\Lam$ there, because $w\notin X$ $(*)$. $\Lam_i$ is empty on the
      other blue edges. So these flows are in $\PL{\Lam_i}$, and two consecutive ones differ by an ordinary
      step on $C_i$.

      \emph{Part 2.} By (TC3), $\mu_2\Delta_i$ is a sum of flows $x'\chi_{C'}$ with $x'$ in $A$ and cycles
      $C'$ of $Q$ that have no edge in $N_i\cup\dots\cup N_s$. Write every $x'$ as a sum of copies of $1$
      and subtract the flows $\chi_{C'}$ one by one: these are ordinary steps with $\sigma=-1$. Every flow
      on the way is equal to $Y_r+d'\chi$ on $N_i\cup\dots\cup N_s$, so it is in $\PL{\Lam_i}$. The last
      flow is $Y_r+d'\chi$.
    \item[--] Let $X=c+\SigA$ and $d'=c\ne d$. Do the same in the reverse order: from $Y_r+d\chi$ add the
      flows $\chi_{C'}$ of Part~2 one by one (ordinary steps with $\sigma=1$), then walk from $d$ to $c+z$
      as in Part~1 \textup{(}$d$ is not in $X\cup\{c\}$\textup{)}, and end with the double step from
      $Z^{(3)}$ to $Z=Y_r+c\chi$.
    \end{condlist}
  \item[\textup{(3d)}] \emph{The new sequence.} Put together: the connection at $Y_0$, the shifted step $1$,
    the connection at $Y_1$, \dots, the shifted step $\nu$, the connection at $Y_\nu$. Consecutive pieces
    fit: the shifted step $r$ goes from $Y_{r-1}+d_r\chi$ to $Y_r+d_r\chi$. The sequence goes from
    $Y_0+d_0\chi=Y$ to $Y_\nu+d_{\nu+1}\chi=Y'$, all its terms are in $\PL{\Lam_i}$, and every step is an
    ordinary step or a double step of a node $j\ge i$ that is good for $\Lam_i$. This is
    Claim($i$).\qedhere
  \end{condlist}
\end{condlist}
\end{proof}

\subsection*{The double step in the graph}

The next lemma makes a double step in a multigraph $G$ that contains $H$. Its setting:
\begin{condlist}{--}
\item[--] $G$ is a multigraph that contains $H$, and $u_0$ is an $A$-flow of $G$; in part~(a), $f_0$ is an
  $H$-good $\Gam$-flow of $G$ with $A$-coordinate $u_0$;
\item[--] $\mathcal O^e$ and $\mathcal O^f$ are two sets of directed cycles of $H$; the cycles in
  $\mathcal O^e$ are pairwise edge-disjoint, and so are the cycles in $\mathcal O^f$ \textup{(}a cycle of
  $\mathcal O^e$ and a cycle of $\mathcal O^f$ can have common edges\textup{)};
  $\chi^e=\sum_{O\in\mathcal O^e}\chi_O$ and $\chi^f=\sum_{O\in\mathcal O^f}\chi_O$, integer flows of $H$
  with values in $\{0,1,-1\}$;
\item[--] $\mu_1\in\{1,-1\}$ and $\mu_2\in\{2,-2,4,-4\}$ are integers, read modulo $p$ in $A$ and modulo $k$ in
  $\Gam$; and, on $E(G)$ (all three are equal to $u_0$ outside $E(H)$),
  \[
    u_1=u_0+\mu_1\chi^e,\qquad u_2=u_0+\mu_2\chi^f,\qquad u_3=u_0+\mu_1\chi^e+\mu_2\chi^f .
  \]
\end{condlist}
\textbf{Hypothesis (J):}
\begin{condlist}{(J2)}
\item[\textup{(J1)}] $u_3$ is non-zero on every edge of every protected thread;
\item[\textup{(J2)}] there are edges $e^*_1$ and $e^*_2$ of one protected thread $\thr{t^*}$ such that
  $u_1(e^*_1)=0$ and $u_2(e^*_2)=0$; $u_1$ is non-zero on every other edge of every protected thread; and
  $u_2$ is non-zero on every other edge of every protected thread.
\end{condlist}

\begin{lemma}[The double step in $G$]\label{lem:DS2}\label{a6:lem:DS2}
In this setting:
\begin{condlist}{(a)}
\item[\textup{(a)}] Assume \textup{(J)}. Then $f_0$ is $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to
  an $H$-good flow with $A$-coordinate $u_3$ that is equal to $f_0$ outside $E(H)$.
\item[\textup{(b)}] Let $g$ be an $H$-good $\Gam$-flow of $G$ with $A$-coordinate $u_3$. Assume
  \textup{(J2)}, and assume that $u_0$ is non-zero on every edge of every protected thread. Then $g$ is
  $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with $A$-coordinate $u_0$ that is
  equal to $g$ outside $E(H)$.
\end{condlist}
\end{lemma}

\begin{proof}
\emph{Part \textup{(b)} from part \textup{(a)}.} Use (a) for the flow $g$, with $-\mu_1$, $-\mu_2$ and the same
$\mathcal O^e$, $\mathcal O^f$. The three flows of (a) are now $u_3-\mu_1\chi^e=u_2$, $u_3-\mu_2\chi^f=u_1$ and
$u_3-\mu_1\chi^e-\mu_2\chi^f=u_0$. (J1) for this use says that $u_0$ is non-zero on the protected threads: this
is assumed. (J2) for this use holds with $e^*_2$ in the place of $e^*_1$ and $e^*_1$ in the place of
$e^*_2$. And $-\mu_1\in\{1,-1\}$, $-\mu_2\in\{2,-2,4,-4\}$. So (a) gives (b).

\emph{Part \textup{(a)}.} Assume (J). The proof has fourteen steps.
\begin{condlist}{(14)}
\item[\textup{(1)}] \emph{Constant values on threads.} Every cycle $O$ of $H$ is a union of threads, and
  $\chi_O$ is constant, $1$ or $-1$, on each thread of $O$ (Lemma~\ref{a2:flows}~(a)). The cycles of
  $\mathcal O^e$ are pairwise edge-disjoint; so a thread lies on at most one of them. Hence $\chi^e$ is
  constant on every thread, with a value in $\{0,1,-1\}$; the same holds for $\chi^f$. For a free edge
  $\eps$ let $c^e_\eps$ and $c^f_\eps$ be the values of $\chi^e$ and $\chi^f$ on $\thr{\eps}$. Moreover
  $\chi^e(e^*_1)=\pm1$: $u_0(e^*_1)\ne 0$ because $f_0$ is $H$-good, and $u_1(e^*_1)=0$; so
  $\mu_1\chi^e(e^*_1)=-u_0(e^*_1)\ne 0$.
\item[\textup{(2)}] \emph{Moves, routes, choices.} Let $\gamma$ be one of the two lifts $\mu_1$,
  $\mu_1(1+2p)$ of $\mu_1$ (not necessarily the fixed lift of $\mu_1$, which is $\mu_1$); both are in $\Sig$ and
  have the $A$-part $\mu_1$, and they differ by $2p$ (S5). The
  integer $\mu_2$ is in $\Sig$, with the $A$-part $\mu_2$. The moves are, in this order:
  \begin{condlist}{(iii)}
  \item[\textup{(i)}] the \emph{preparation}: for every free edge $\eps$ the move $y_\eps\chi_{\Deps}$, with
    $y_\eps$ in $B$ (no move if $y_\eps=0$); in Case~1 below, also one move $y\chi_D$ with $y$ in $B$ and a
    cycle $D$ of $\HP$;
  \item[\textup{(ii)}] \emph{route 1}: the moves $\gamma\chi_O$ for $O$ in $\mathcal O^e$, one after the
    other, and then the moves $\mu_2\chi_O$ for $O$ in $\mathcal O^f$; \emph{route 2}: first the moves
    $\mu_2\chi_O$ for $O$ in $\mathcal O^f$, and then the moves $\gamma\chi_O$ for $O$ in $\mathcal O^e$.
  \end{condlist}
  A non-zero element of $B$ is in $\SigB$ (S4). So every move is $\lambda\chi_O$ with $\lambda$ in $\Sig$
  and a cycle $O$ of $H$. A \emph{choice} is a route together with a lift $\gamma$: there are four choices.
  If all flows reached are nowhere zero, all moves are $\Sig$-moves, and the last flow has the
  $A$-coordinate $u_0+\mu_1\chi^e+\mu_2\chi^f=u_3$ (the moves (i) do not change the $A$-coordinate, (S1)); it is
  equal to $f_0$ outside $E(H)$; and it is $H$-good by (J1). We show: for some choice there are $y_\eps$
  (and $y$) such that all flows reached are nowhere zero.
\item[\textup{(3)}] \emph{The preparation.} Let $f^{\circ}$ be the flow after (i). Its $A$-coordinate is
  $u_0$ (S1). The cycle $\Deps$ contains $\thr{\eps}$ and no other free thread, and it is directed along
  $\thr{\eps}$ (Definition~\ref{def:official}); $D$ lies in $\HP$. So the move of $\eps$ is the only move of
  (i) that changes an edge of $\thr{\eps}$, and $f^{\circ}=f_0+y_\eps$ on $E(\thr{\eps})$. All other edges
  that (i) changes are on protected threads, where the $A$-coordinate $u_0$ is non-zero. So all flows of (i)
  are nowhere zero if
  \begin{condlist}{(W0)}
  \item[\textup{(W0)}] $f_0(e)+y_\eps\ne 0$ for every edge $e$ of every free thread $\thr{\eps}$ with
    $u_0(e)=0$.
  \end{condlist}
  \textup{(}An edge with $u_0(e)\ne 0$ is never $0$ in (i), by (S1).\textup{)}
\item[\textup{(4)}] \emph{The routes.} Assume (W0). In route~1, after some of the moves $\gamma\chi_O$, an
  edge $e$ has the value $f^{\circ}(e)+\gamma\chi^e(e)$, with the $A$-coordinate $u_1(e)$, if it lies on a
  cycle $O$ already used, and the value $f^{\circ}(e)$ otherwise; this holds because the cycles of
  $\mathcal O^e$ are pairwise edge-disjoint. After all moves $\gamma\chi_O$ and some of the moves
  $\mu_2\chi_O$, an edge $e$ has the value $f^{\circ}(e)+\gamma\chi^e(e)+\mu_2\chi^f(e)$, with the $A$-coordinate
  $u_3(e)$, if it lies on a cycle of $\mathcal O^f$ already used, and $f^{\circ}(e)+\gamma\chi^e(e)$
  otherwise. Edges outside $E(H)$ do not change. A value with a non-zero $A$-coordinate is not $0$ (S1). So
  all flows of route~1 are nowhere zero if
  \begin{condlist}{(W1)}
  \item[\textup{(W1)}] $f^{\circ}(e)+\gamma\chi^e(e)\ne 0$ for every edge $e$ of $H$ with $u_1(e)=0$, and
  \item[\textup{(W3)}] $f^{\circ}(e)+\gamma\chi^e(e)+\mu_2\chi^f(e)\ne 0$ for every edge $e$ of $H$ with
    $u_3(e)=0$.
  \end{condlist}
  In the same way all flows of route~2 are nowhere zero if (W3) holds and
  \begin{condlist}{(W2)}
  \item[\textup{(W2)}] $f^{\circ}(e)+\mu_2\chi^f(e)\ne 0$ for every edge $e$ of $H$ with $u_2(e)=0$.
  \end{condlist}
  We say that a choice \emph{works} for the given $y_\eps$ (and $y$) if (W0), (W3) and (W1) (route~1) or
  (W2) (route~2) hold. By (2)--(4) it suffices to find a choice and values that work.
\item[\textup{(5)}] \emph{The protected edges.} A protected edge $e$ has $u_0(e)\ne 0$ ($f_0$ is $H$-good)
  and $u_3(e)\ne 0$ (J1). By (J2), $u_1(e)=0$ only for $e=e^*_1$, and $u_2(e)=0$ only for $e=e^*_2$. So on
  the protected threads the only conditions are (W1) at $e^*_1$ in route~1 and (W2) at $e^*_2$ in route~2.
  All other conditions are at edges of free threads.
\item[\textup{(6)}] \emph{One excluded value for each edge of a free thread.} Let $e$ be an edge of
  $\thr{\eps}$, and write $c^e=c^e_\eps$, $c^f=c^f_\eps$. Then $f^{\circ}(e)=f_0(e)+y_\eps$ by (3), and
  \[
    u_1(e)=u_0(e)+\mu_1c^e,\qquad u_2(e)=u_0(e)+\mu_2c^f,\qquad u_3(e)=u_0(e)+\mu_1c^e+\mu_2c^f .
  \]
  In route~1 the conditions at $e$ say that $y_\eps$ is not
  \begin{gather*}
    -f_0(e)\ \text{ if } u_0(e)=0\ \text{(W0)};\qquad -f_0(e)-\gamma c^e\ \text{ if } u_1(e)=0\
    \text{(W1)};\\
    -f_0(e)-\gamma c^e-\mu_2c^f\ \text{ if } u_3(e)=0\ \text{(W3)}.
  \end{gather*}
  Each of these is an element of $B$, because its $A$-part is $-u_0(e)$, $-u_1(e)$ or $-u_3(e)$, which is
  $0$ (S1). If two of the numbers $u_0(e)$, $u_1(e)$, $u_3(e)$ are $0$, the two excluded elements are equal:
  \begin{condlist}{--}
  \item[--] $u_0(e)=u_1(e)=0$: then $\mu_1c^e=0$, so $c^e=0$;
  \item[--] $u_1(e)=u_3(e)=0$: then $\mu_2c^f=0$, so $c^f=0$ ($\mu_2\ne 0$ modulo $p$, (S2));
  \item[--] $u_0(e)=u_3(e)=0$: then $\mu_1c^e+\mu_2c^f=0$. If $c^e\ne 0$ and $c^f\ne 0$, this number is one of
    $\pm1\pm2$, $\pm1\pm4$; if exactly one of them is $0$, it is one of $\pm1$, $\pm2$, $\pm4$. None of
    these is $0$ modulo $p$ (S2). So $c^e=c^f=0$.
  \end{condlist}
  So in route~1 every edge of a free thread excludes at most one value of $y_\eps$. In route~2 the
  conditions exclude $-f_0(e)$ if $u_0(e)=0$, $-f_0(e)-\mu_2c^f$ if $u_2(e)=0$, and $-f_0(e)-\gamma c^e-\mu_2c^f$
  if $u_3(e)=0$; in the same way ($u_0(e)=u_2(e)=0$ gives $c^f=0$, $u_2(e)=u_3(e)=0$ gives $c^e=0$,
  $u_0(e)=u_3(e)=0$ gives $c^e=c^f=0$) every edge excludes at most one value. For a choice let
  $\mathrm{AL}_\eps$ be the set of the elements of $B$ that no edge of $\thr{\eps}$ excludes. A thread has
  at most $3$ edges and $|B|=4$, so $\mathrm{AL}_\eps$ is not empty. The free thread $\thr{\eps}$ is
  \emph{rigid} for the choice if $\mathrm{AL}_\eps$ has exactly one element; then $\thr{\eps}$ has $3$
  edges, and they exclude three different elements. The conditions at the edges of $\thr{\eps}$ concern
  $y_\eps$ only.
\item[\textup{(7)}] \emph{The condition at $e^*_1$ or $e^*_2$.} By (3),
  $f^{\circ}(e^*_1)=f_0(e^*_1)+\sum y_\eps\chi_{\Deps}(e^*_1)$ \textup{(}$+\,y\chi_D(e^*_1)$ in
  Case~1\textup{)}, the sum over the free edges $\eps$ with $e^*_1$ on $\Deps$; the same for $e^*_2$. In
  route~1 the condition (W1) at $e^*_1$ is $\Psi_1\ne 0$, and in route~2 the condition (W2) at $e^*_2$ is
  $\Psi_2\ne 0$, where
  \[
    \Psi_1=f^{\circ}(e^*_1)+\gamma\chi^e(e^*_1),\qquad \Psi_2=f^{\circ}(e^*_2)+\mu_2\chi^f(e^*_2).
  \]
  Both are in $B$, because their $A$-parts are $u_1(e^*_1)=0$ and $u_2(e^*_2)=0$. If $\Deps$ contains
  $\thr{t^*}$, then $\chi_{\Deps}$ is $1$ or $-1$, the same on all edges of $\thr{t^*}$ (1). By (4)--(6): a
  choice works if one can take $y_\eps$ in $\mathrm{AL}_\eps$ for every free edge $\eps$ (and $y$) such
  that $\Psi_1\ne 0$ (route~1) or $\Psi_2\ne 0$ (route~2).
\item[\textup{(8)}] \emph{Case 1: $\thr{t^*}$ lies on a cycle $D$ of $\HP$.} Take route~1 and $\gamma=\mu_1$.
  Take any $y_\eps$ in $\mathrm{AL}_\eps$, for every free edge $\eps$. Then $\Psi_1$ is a fixed element plus
  $y\chi_D(e^*_1)$, and $\chi_D(e^*_1)=\pm1$. As $y$ runs through $B$, $\Psi_1$ runs through $B$; choose
  $y$ with $\Psi_1\ne 0$. The move $y\chi_D$ changes only protected edges, so the conditions at the edges
  of the free threads still hold. This choice works.
\item[\textup{(9)}] \emph{Case 2: $\thr{t^*}$ lies on no cycle of $\HP$. Two sides.} Let $x_1$, $x_2$ be the
  ends of $\thr{t^*}$; they are different vertices of $H_0$, because $H_0$ is loopless. $\HP$ is connected
  ((O6) of Lemma~\ref{lem:official}). Let $\HP^-$ be $\HP$ without the edges and the interior vertices of
  $\thr{t^*}$. An interior vertex of $\thr{t^*}$ has degree $2$ in $H$, with both edges on $\thr{t^*}$. So
  a path of $\HP$ from a vertex of $\HP^-$ to $x_1$ stays in $\HP^-$ until it first meets $x_1$ or $x_2$;
  hence every vertex of $\HP^-$ is joined in $\HP^-$ to $x_1$ or to $x_2$. And $x_1$, $x_2$ are not joined
  in $\HP^-$: such a path and $\thr{t^*}$ would form a cycle of $\HP$ through $\thr{t^*}$. So $\HP^-$ has
  exactly two components; let $V_1\ni x_1$ and $V_2\ni x_2$ be their vertex sets. A path of $\HP$ with both
  ends in $V_1\cup V_2$ contains $\thr{t^*}$ if and only if it has one end in $V_1$ and the other in $V_2$.
  Reason: a path in $\HP^-$ stays in one component, so a path from $V_1$ to $V_2$ has an edge of
  $\thr{t^*}$; its ends are not interior vertices of $\thr{t^*}$, so it contains all of $\thr{t^*}$.
  Conversely, if the path contains $\thr{t^*}$, the rest of it consists of a path of $\HP^-$ that ends at
  $x_1$ and a path of $\HP^-$ that ends at $x_2$; so one end is in $V_1$ and the other in $V_2$.

  The ends of a free thread $\thr{\eps}$ are vertices of $H_0$; so they are in $\HP$ (O6) and are not
  interior vertices of $\thr{t^*}$: they are in $V_1\cup V_2$. Call $\eps$ \emph{crossing} if $\thr{\eps}$
  has one end in $V_1$ and the other in $V_2$. The cycle $\Deps$ without the edges and the interior vertices
  of $\thr{\eps}$ is a path of $\HP$ between the ends of $\thr{\eps}$, because its other threads are
  protected (Definition~\ref{def:official}). So $\Deps$ contains $\thr{t^*}$ if and only if $\eps$ is
  crossing; and $e^*_1$, $e^*_2$, which are edges of $\thr{t^*}$, lie on $\Deps$ if and only if $\eps$ is
  crossing. In Case~2 no move $y\chi_D$ is made. So, by (7),
  \[
    \Psi_1=f_0(e^*_1)+\gamma\chi^e(e^*_1)+\sum_{\eps\ \mathrm{crossing}}y_\eps\chi_{\Deps}(e^*_1),\qquad
    \Psi_2=f_0(e^*_2)+\mu_2\chi^f(e^*_2)+\sum_{\eps\ \mathrm{crossing}}y_\eps\chi_{\Deps}(e^*_2).
  \]
\item[\textup{(10)}] \emph{Claim: if, for some choice, some crossing $\eps_0$ is not rigid, then this
  choice works.} Take $y_\eps$ in $\mathrm{AL}_\eps$ for every free edge $\eps\ne\eps_0$. Then $\Psi_r$ ($r$
  the route) is a fixed element plus $y_{\eps_0}\chi_{D_{\eps_0}}(e^*_r)$, with
  $\chi_{D_{\eps_0}}(e^*_r)=\pm1$ by (9) and (7). Two different elements $y_{\eps_0}$ of
  $\mathrm{AL}_{\eps_0}$ give two different values of $\Psi_r$; at most one of them is $0$. Take the other
  one; by (7) the choice works.
\item[\textup{(11)}] \emph{From now on assume that no choice works} (in Case~2). By (10), every crossing
  thread is rigid for each of the four choices. Let $\eps$ be crossing and $e$ an edge of $\thr{\eps}$. By
  (6), $e$ excludes a value in each choice. We show: $u_0(e)=0$ or $u_3(e)=0$. In route~1, $e$ excludes a
  value, so one of $u_0(e)$, $u_1(e)$, $u_3(e)$ is $0$; in route~2, one of $u_0(e)$, $u_2(e)$, $u_3(e)$ is
  $0$.
  \begin{condlist}{--}
  \item[--] $c^e\ne 0$ and $c^f\ne 0$. The differences of the four numbers $u_0(e)$, $u_1(e)$, $u_2(e)$,
    $u_3(e)$ are $\pm \mu_1c^e$, $\pm \mu_2c^f$, $\pm(\mu_1c^e+\mu_2c^f)$ and $\pm(\mu_2c^f-\mu_1c^e)$: integers $\xi$
    with $1\le|\xi|\le 5$, not $0$ modulo $p$ (S2). So at most one of the four numbers is $0$. If it is
    $u_1(e)$, route~2 excludes nothing at $e$; if it is $u_2(e)$, route~1 excludes nothing at $e$. So it is
    $u_0(e)$ or $u_3(e)$.
  \item[--] $c^e\ne 0$ and $c^f=0$. Then $u_2(e)=u_0(e)$ and $u_3(e)=u_1(e)$; route~2 gives $u_0(e)=0$ or
    $u_3(e)=0$.
  \item[--] $c^e=0$ and $c^f\ne 0$. Then $u_1(e)=u_0(e)$ and $u_3(e)=u_2(e)$; route~1 gives $u_0(e)=0$ or
    $u_3(e)=0$.
  \item[--] $c^e=c^f=0$. Then the four numbers are equal, and route~1 gives $u_0(e)=0$.
  \end{condlist}
\item[\textup{(12)}] \emph{The same allowed set in both routes.} Let $\eps$ be crossing and $e$ an edge of
  $\thr{\eps}$. By (6) and (11), the value that $e$ excludes is
  \begin{condlist}{--}
  \item[--] $-f_0(e)$ if $u_0(e)=0$, in both routes (if also $u_1(e)$, $u_2(e)$ or $u_3(e)$ is $0$, (6)
    gives the same value);
  \item[--] $-f_0(e)-\gamma c^e-\mu_2c^f$ if $u_0(e)\ne 0$ and $u_3(e)=0$, in both routes (if also $u_1(e)=0$
    in route~1, or $u_2(e)=0$ in route~2, (6) gives the same value).
  \end{condlist}
  So, for each lift $\gamma$, the set $\mathrm{AL}_\eps$ is the same in the two routes. Call $e$
  \emph{shifting} if $u_0(e)\ne 0$, $u_3(e)=0$ and $c^e\ne 0$, and let $\kappa_\eps$ be the number of the
  shifting edges of $\thr{\eps}$. It depends neither on the route nor on the lift. (All edges of
  $\thr{\eps}$ have the same $c^e$; if $c^e=0$, then $\kappa_\eps=0$.)
\item[\textup{(13)}] \emph{The other lift.} Replace $\gamma$ by the other lift $\gamma+2p$ (S5). The value
  that a shifting edge excludes changes by $-2p\,c^e=2p$ (S1). The value that any other edge of
  $\thr{\eps}$ excludes does not change: it is $-f_0(e)$, or $-f_0(e)-\mu_2c^f$ because $c^e=0$. The thread is
  rigid for both lifts: for each lift its three excluded values are different, and the allowed value is the
  fourth element of $B$.
  \begin{condlist}{--}
  \item[--] $\kappa_\eps=0$: the set of the excluded values does not change; so the allowed value does not
    change.
  \item[--] $\kappa_\eps=3$: the three excluded values change by $2p$; so the allowed value changes by
    $2p$.
  \item[--] $\kappa_\eps=1$: the shifting edge excludes $w$, then $w+2p$; the other two edges exclude $w'$
    and $w''$ for both lifts. By rigidity, $w'\ne w''$, and $w'$, $w''$ are not in $\{w,w+2p\}$. So
    $\{w',w''\}=B\setminus\{w,w+2p\}$, and the allowed value is $w+2p$, then $w$: it changes by $2p$.
  \item[--] $\kappa_\eps=2$: the shifting edges exclude $w$, $w'$, then $w+2p$, $w'+2p$; the third edge
    excludes $w''$ for both lifts. Suppose $w'\ne w+2p$. Then $w$, $w'$, $w+2p$, $w'+2p$ are four different
    elements: $w\ne w'$ by rigidity, and $w'\ne w+2p$, which is the same as $w\ne w'+2p$ (S1). So they are
    all of $B$, and $w''$ is one of them; this contradicts rigidity for one of the two lifts. So
    $w'=w+2p$, the set of the excluded values $\{w,w+2p,w''\}$ does not change, and the allowed value does
    not change.
  \end{condlist}
  So the allowed value of $\thr{\eps}$ changes by $2p$ if $\kappa_\eps$ is odd, and it does not change if
  $\kappa_\eps$ is even; by (12) this holds in both routes.
\item[\textup{(14)}] \emph{Parity.} Let $\omega$ be the number of the crossing threads with $\kappa_\eps$
  odd. Every crossing thread is rigid, so in each choice its $y_\eps$ must be its allowed value. For the
  other free edges take any $y_\eps$ in $\mathrm{AL}_\eps$; they do not enter $\Psi_1$, $\Psi_2$ (9). Since
  no choice works, (7) gives $\Psi_1=0$ for both lifts in route~1 and $\Psi_2=0$ for both lifts in route~2,
  with these values of $y_\eps$. When $\gamma$ is replaced by $\gamma+2p$, the sum over the crossing threads
  in (9) changes by $2p$ for every thread with $\kappa_\eps$ odd \textup{(}$2p\cdot(\pm1)=2p$, (S1)\textup{)}
  and by $0$ for the others: by $2p\,\omega$ in total, in both routes.

  Route~1: the term $\gamma\chi^e(e^*_1)$ changes by $2p\,\chi^e(e^*_1)=2p$, by (1) and (S1). So $\Psi_1$
  changes by $2p\,(1+\omega)$. It is $0$ for both lifts; so $2p\,(1+\omega)=0$, and $\omega$ is odd (S1).

  Route~2: the term $\mu_2\chi^f(e^*_2)$ does not depend on $\gamma$. So $\Psi_2$ changes by $2p\,\omega$. It
  is $0$ for both lifts; so $2p\,\omega=0$, and $\omega$ is even.

  This is a contradiction. So in Case~2 some choice works; in Case~1 a choice works by (8). By (2) this
  proves (a).\qedhere
\end{condlist}
\end{proof}

\noindent In the proof, (W1) or (W2) at $e^*_1$ or $e^*_2$ is the only condition that involves more than one
free thread. The preparation is the preparation in $B$ of Lemma~\ref{a3:lem:prepB} with one move for each
free thread; it is written out here because the values $y_\eps$ must be chosen, not only avoided.

\subsection*{Lemmas~\ref{lem:L1} and~\ref{lem:L2} for \texorpdfstring{$k=4p$}{k = 4p}}

\begin{lemma}[Lemma~\ref{lem:L1} for $k=4p$]\label{lem:L14p}\label{a6:lem:L14p}
Let $H$ be a subdivision as in Definition~\ref{def:good}~\textup{(SUB)} with a frame. Let $G$ be a multigraph
that contains $H$, $f$ an $H$-good $\Gam$-flow of $G$ with $A$-coordinate $u$, and $Y$ a flow in
$\PL{\Lam_f}$. Then $f$ is $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with
$A$-coordinate $u+\pi(Y)$ that is equal to $f$ outside $E(H)$. So the conclusion \condLone{} of
Lemma~\textup{\ref{lem:L1}} holds for every subdivision $H$ and every frame of $H$.
\end{lemma}

\begin{proof}
\begin{condlist}{(4)}
\item[\textup{(1)}] \emph{The sequence.} $|\Lam_f(t)|\le\len(t)\le 3$ for every original blue edge $t$, and
  $\Lam_f$ is empty on the expansion edges (Definition~\ref{def:lists}). $0$ and $Y$ are in $\PL{\Lam_f}$.
  Lemma~\ref{a6:lem:walk4p}, for $\Lam=\Lam_f$, gives a sequence $0=Y_0,Y_1,\dots,Y_\nu=Y$ in $\PL{\Lam_f}$
  of ordinary steps and double steps that are good for $\Lam_f$. We build $H$-good flows
  $f=g_0,g_1,\dots,g_\nu$ of $G$, each $\Sig$-joined to the one before it by $\Sig$-moves on cycles of $H$
  and equal to $f$ outside $E(H)$, such that $g_r$ has the $A$-coordinate $u+\pi(Y_r)$. Let $g_{r-1}$ be
  built.
\item[\textup{(2)}] \emph{An ordinary step}, $Y_r-Y_{r-1}=\sigma\chi_C$. Then
  $u+\pi(Y_r)=u+\pi(Y_{r-1})+\pi(\sigma\chi_C)$, and it is non-zero on every edge of every protected
  thread, because $Y_r$ is in $\PL{\Lam_f}$ (Definition~\ref{def:lists}). Lemma~\ref{a3:lem:step}, for the
  flow $g_{r-1}$, the cycle $C$ and $\sigma$, gives $g_r$. Its hypotheses hold: \RII{} by (S6), and
  \Cfour{} because $\len(\eps)\le 3<4=|B|$.
\item[\textup{(3)}] \emph{A double step.} $Y_{r-1}$ and $Y_r$ are $Z$ and $Z^{(3)}$, in one of the two
  orders, for a double step of a node $j$ at $Z$ with a pair $(\mu_1,\mu_2)$ that is good for $\Lam_f$. Let $t^*$
  be its charged edge. By Lemma~\ref{a2:flows}~(d) there are sets $\mathcal O^e$, $\mathcal O^f$ of
  pairwise edge-disjoint directed cycles of $H$ with $\pi(x\chi_{C_j^{e}})=x\chi^e$ and
  $\pi(x\chi_{C_j^{f}})=x\chi^f$ for every $x$ in $A$, where $\chi^e=\sum_{O\in\mathcal O^e}\chi_O$ and
  $\chi^f=\sum_{O\in\mathcal O^f}\chi_O$. Put $u_0=u+\pi(Z)$. Then
  \[
    u+\pi(Z^{(1)})=u_0+\mu_1\chi^e=u_1,\qquad u+\pi(Z^{(2)})=u_0+\mu_2\chi^f=u_2,\qquad
    u+\pi(Z^{(3)})=u_3,
  \]
  in the notation of Lemma~\ref{a6:lem:DS2}. We check its hypotheses.
  \begin{condlist}{(3c)}
  \item[\textup{(3a)}] $u_0$ and $u_3$ are non-zero on every edge of every protected thread, because $Z$
    and $Z^{(3)}$ are in $\PL{\Lam_f}$ (Definition~\ref{def:lists}). This is (J1), and the extra hypothesis
    of Lemma~\ref{a6:lem:DS2}~(b).
  \item[\textup{(3b)}] For an original blue edge $t$ and an edge $e$ of $\thr{t}$:
    $u_1(e)=u(e)+Z^{(1)}(t)$, so $u_1(e)=0$ if and only if $Z^{(1)}(t)=-u(e)$, an element of $\Lam_f(t)$.
    For $t\ne t^*$, $Z^{(1)}(t)$ is not in $\Lam_f(t)$, because the double step is good; so $u_1$ is
    non-zero on $\thr{t}$. On $t^*$, $Z^{(1)}(t^*)$ is in $\Lam_f(t^*)$ (Lemma~\ref{a6:lem:fourflows}~(b)).
    The set $\Lam_f(t^*)=\{-u(e) : e\in E(\thr{t^*})\}$ has $3$ elements
    (Lemma~\ref{a6:lem:fourflows}~(a)), and $\thr{t^*}$ has at most $3$ edges; so the edges of $\thr{t^*}$
    give three different elements, and exactly one edge $e^*_1$ of $\thr{t^*}$ has $u_1(e^*_1)=0$.
  \item[\textup{(3c)}] In the same way, $u_2$ is $0$ on exactly one edge $e^*_2$ of the protected threads,
    and $e^*_2$ lies on $\thr{t^*}$. So (J2) holds, with the charged thread $\thr{t^*}$.
  \end{condlist}
  If $Y_{r-1}=Z$: $g_{r-1}$ is $H$-good with $A$-coordinate $u_0$, and Lemma~\ref{a6:lem:DS2}~(a) gives an
  $H$-good flow $g_r$ with $A$-coordinate $u_3=u+\pi(Y_r)$, equal to $g_{r-1}$ outside $E(H)$. If
  $Y_{r-1}=Z^{(3)}$: $g_{r-1}$ has $A$-coordinate $u_3$, and Lemma~\ref{a6:lem:DS2}~(b) gives $g_r$ with
  $A$-coordinate $u_0=u+\pi(Y_r)$, equal to $g_{r-1}$ outside $E(H)$.
\item[\textup{(4)}] \emph{The end.} $g_\nu$ is $H$-good, equal to $f$ outside $E(H)$, and has the
  $A$-coordinate $u+\pi(Y)$.\qedhere
\end{condlist}
\end{proof}

\begin{corollary}[Lemma~\ref{lem:L2} for $k=4p$]\label{a6:cor:L2}
Let $G$ be a bridgeless multigraph and $H$ a subgraph of $G$ that is a cycle with at most $5$ edges
\textup{(}case \textup{CYC)}, or a subdivision as in Definition~\ref{def:good}~\textup{(SUB)} with any frame
\textup{(}case \textup{SUB)}. Let $G^*=G/H$ be the multigraph obtained from $G$ by the identification of
$V(H)$ to one vertex and the deletion of $E(H)$. Let $f$ be an $H$-good $\Gam$-flow of $G$ with restriction
$f^*$ to $G^*$, and let $g^*=f^*+\lambda\chi_{C^*}$ be the result of a $\Sig$-move of $G^*$. Then $f$ is
$\Sig$-joined to an $H$-good $\Gam$-flow $g$ of $G$ whose restriction to $G^*$ is $g^*$. This holds for
every $\lambda$ in $\Sig$, also for $\lambda=\pm(1+2p)$.
\end{corollary}

\begin{proof}
This is the frame form of Lemma~\ref{lem:L2}. Its hypotheses: $|A|=p\ge 13\ge 8$; \RIm{} by
Lemma~\ref{a6:lem:V}~(a); \RII{} by (S6). In the case SUB the frame must have \Ctwo, \Cthree, \Cfour{} and
\condLone. Every thread has at most $3$ edges, so the left sides of \Ctwo, \Cthree, \Cfour{} are at most
$3+3+3=9<13\le|A|$, $3+3+2=8<13\le|A|$ and $3<4=|B|$; and \condLone{} holds by Lemma~\ref{a6:lem:L14p}.
Lemma~\ref{lem:L2} is stated for every $\lambda$ in $\Sig$.
\end{proof}

\subsection*{The theorem}

\begin{theorem}[The modulus $4p$]\label{thm:4p}\label{a6:thm:4p}
Let $p\ge 13$ be a prime and $k=4p$. Then
\begin{condlist}{(a)}
\item[\textup{(a)}] $\Mk(G)$ is connected for every finite bridgeless multigraph $G$ \textup{(}loops
  allowed\textup{)};
\item[\textup{(b)}] $\Ik(G)$ is connected for every finite bridgeless loopless multigraph $G$.
\end{condlist}
This is Theorem~\textup{\ref{thm:Z}} with the frame form of the master theorem
\textup{(}Theorem~\textup{\ref{thm:masterframe})}, for $a=p$, $b=4$ and
$\Sig=\{\pm 1,\allowbreak\pm(1+2p),\allowbreak\pm 2,\allowbreak\pm 4,\allowbreak\pm p,\allowbreak 2p\}$.
\end{theorem}

\begin{proof}
We check the hypotheses of Theorem~\ref{thm:Z} with Theorem~\ref{thm:masterframe}, one by one.
\begin{condlist}{(10)}
\item[\textup{(1)}] \emph{The groups.} $k=ab$ with $a=p\ge 2$ and $b=4\ge 2$; $\Gam=\Z_k$, $B=p\Z_k$ (the
  multiples of $p$; $4$ elements), $A=\Z_p$ (reduction modulo $p$). This is the setting of this section.
\item[\textup{(2)}] \emph{The step system.} $\Sig$ is a step system, and all its elements are liftable:
  (S3). Which statement lifts each element: $\pm1$ by Lemma~\ref{lem:liftable}~(b), $\pm(1+2p)$ by~(e),
  $\pm2$ by~(c), $\pm4$, $\pm p$, $2p$ by~(d).
\item[\textup{(3)}] \emph{$\SigA$ and $\SigB$.} $\SigA=\{\pm1,\pm2,\pm4\}$ modulo $p$, six different
  elements, with the lifts $\lift(\sigma)=\sigma$; $\SigB=\{p,2p,3p\}=B\setminus\{0\}$: (S4).
\item[\textup{(4)}] \emph{\RIm} by Lemma~\ref{a6:lem:V}~(a). \textup{(}\RI{} is false,
  Remark~\ref{a6:rem:R1}; the frame form does not need it.\textup{)}
\item[\textup{(5)}] \emph{\RII} by (S6).
\item[\textup{(6)}] \emph{\RIII.} $1$ is in $\Sig$. In $\Gam\setminus\{0\}=\{1,2,\dots,k-1\}$ any two
  elements are joined by a walk with steps $1$ or $-1$ that stays in $\{1,\dots,k-1\}$.
\item[\textup{(7)}] \emph{\AVpp.} By the Chinese remainder theorem, $x\mapsto(x\bmod p,\ x\bmod 4)$ is an
  isomorphism from $\Gam$ onto $\Z_p\times\Z_4$. It maps $B$ onto $0\times\Z_4$, the element $4$ of $\Sig$
  to $(4,0)$, which generates $\Z_p\times 0$ ($4$ is invertible modulo $p$), and the element $p$ of $\Sig$ to
  $(0,p\bmod 4)$, which generates $0\times\Z_4$ ($p$ is odd). And
  \[
    \frac{|B|-1}{|\Gam|-1}=\frac{3}{4p-1}\le\frac{3}{51}<\frac19 .
  \]
  So Lemma~\ref{lem:AVG}, with $\Gam_1=\Z_p$ and $\Gam_2=\Z_4$, gives \AV{} and \AVpp. \textup{(}A group
  isomorphism maps flows to flows and moves to moves, so the lemma applies to $\Gam$.\textup{)}
\item[\textup{(8)}] \emph{\Czero}: $|A|=p\ge 13\ge 8$.
\item[\textup{(9)}] \emph{The good subgraphs and their frames} \textup{(}\Htwo{} in the frame
  form\textup{)}. A good subgraph is a cycle with at most $5$ edges or a subdivision as in
  Definition~\ref{def:good}~(SUB). Every subdivision has a frame (Lemma~\ref{app:wellcolouring}; see Definition~\ref{def:frame}). We show that
  every frame has \Ctwo, \Cthree, \Cfour{} and \condLone. Every thread has at most $3$ edges. So:
  \Ctwo: $\len(e_i)+\len(f_i)+\max\{\len(e_i),\len(f_i)\}\le 9<13\le|A|$; \Cthree:
  $\len(e_i)+\len(f_i)+2\le 8<13\le|A|$; \Cfour: $\len(\eps)\le 3<4=|B|$; \condLone{} by
  Lemma~\ref{a6:lem:L14p}. \textup{(}\Cone{} is not needed in the frame form; it would hold,
  $2\cdot 3+3=9<13$, but \RI{} fails.\textup{)}
\item[\textup{(10)}] \emph{Conclusion.} By (1)--(9) the hypotheses of Theorem~\ref{thm:masterframe}
  hold for $\Gam$, $B$ and $\Sig$, and all elements of $\Sig$ are liftable. Theorem~\ref{thm:Z} gives
  (a) and (b).\qedhere
\end{condlist}
\end{proof}

\begin{remark}[Where $p\ge 13$ is used]\label{a6:rem:where}
The size of $p$ is used only at these places: (S4) (six different elements of $\SigA$, $|\xi|\le 8$);
Lemma~\ref{a6:lem:V} ($p$ prime for the two quoted theorems, $p\ne 7$, (S2) for $|\xi|\le 9$, and $p-7\ge 6$ in part (c)); Remark~\ref{a6:rem:R1} ($p-7\ge 6$);
Lemma~\ref{a6:lem:fourflows}~(a) ($z\notin\SigA\cup\{0\}$, $|\xi|\le 9$); Lemma~\ref{a6:lem:walk4p}, step
(3a) (the count $12<p$, the largest count of this section); Lemma~\ref{a6:lem:DS2} ((S2) for $|\xi|\le 5$);
Corollary~\ref{a6:cor:L2} and the proof of Theorem~\ref{a6:thm:4p}: \Czero, \Ctwo, \Cthree{} and
$3/(4p-1)<1/9$. For $p\le 11$ the count $12<p$ fails, and this section says nothing about
$k=4p$ with $p\le 11$. The smallest modulus of the theorem is $k=52$, with
$\Sig=\{\pm1,\pm27,\pm2,\pm4,\pm13,26\}$ in $\Z_{52}$. Theorem~\ref{a6:thm:4p} is the case (B3) of
Theorem~\ref{thm:bases}.
\end{remark}

\section{Prime powers}\label{a7:sec}

This section proves that $\Mk(G)$ and $\Ik(G)$ are connected for every prime power $k=p^N$ with $N\ge 6$
(Theorem~\ref{a7:pp}). The proof is Theorem~\ref{thm:Z} with Theorem~\ref{thm:master}, for $\Gam=\Z_k$ and
the subgroup $B=p^i\Z_k$ of the multiples of $p^i$, for a suitable $i$. The step conditions are checked by
hand. The averaging condition needs a new argument. Lemma~\ref{lem:AVG} asks for a product of two
non-trivial groups, and a cyclic group of prime-power order is not such a product. Here \AVpp{} is proved
by a deterministic argument: moves by the steps $1,p,\dots,p^{i-1}$ lower the $p$-adic valuations of the
values of the flow (the \emph{flattening}), and a count over four levels of the valuation gives a good
subgraph (Lemma~\ref{a7:VF4}).

Throughout this section $p$ is a prime, $N\ge 2$ is an integer, and $k=p^N$.

\subsection*{Valuations and the flattening process}

For an element $x\ne 0$ of $\Z_k$, its \emph{valuation} $\operatorname{val}(x)$ is the largest $j$ in $\{0,\dots,N-1\}$
such that $x$ is in $p^j\Z_k$. So $\operatorname{val}(-x)=\operatorname{val}(x)$, and for $x\ne 0$ and $0\le j\le N-1$: $x$ is in $p^j\Z_k$
if and only if $\operatorname{val}(x)\ge j$.

\smallskip
\noindent\textbf{Fact (V).} \emph{Let $x$, $y$ be non-zero elements of $\Z_k$ with $\operatorname{val}(x)\ne\operatorname{val}(y)$. Then
$x+y\ne 0$ and $\operatorname{val}(x+y)=\min\{\operatorname{val}(x),\operatorname{val}(y)\}$.}

\smallskip
\noindent\emph{Proof.} First, let $z$ be an integer that $p$ does not divide, and let $0\le j\le N-1$. Then
$p^jz$ is not $0$ in $\Z_k$ and has the valuation $j$. Indeed, it is in $p^j\Z_k$. If $p^jz=p^{j+1}w$ in
$\Z_k$ for an integer $w$ (this includes the case $p^jz=0$), then $p^N$ divides $p^j(z-pw)$, so $p$ divides
$z-pw$ and $z$, which is false.

Next, an element $x\ne 0$ with $\operatorname{val}(x)=j$ is $x=p^jz$ for an integer $z$ that $p$ does not divide: $x$ is
$p^jz$ for some integer $z$; if $p$ divided $z$, then $x$ would be in $p^{j+1}\Z_k$, which contradicts the
choice of $j$ if $j\le N-2$, and gives $x=0$ if $j=N-1$.

Now let $\operatorname{val}(x)=j<\operatorname{val}(y)=l$, and write $x=p^jz$, $y=p^lw$ with integers $z$, $w$ that $p$ does not divide.
Then $x+y=p^j(z+p^{l-j}w)$, and $p$ does not divide $z+p^{l-j}w$. By the first paragraph, $x+y\ne 0$ and
$\operatorname{val}(x+y)=j$.\qed

\medskip
For a nowhere-zero $\Z_k$-flow $g$ of a multigraph $G$ and $0\le j\le N-1$ put
\[
  E_j(g)=\{\,e\in E(G) : \operatorname{val}(g(e))=j\,\},
\]
and define $E_{<j}(g)$, $E_{>j}(g)$, $E_{\ge j}(g)$ in the same way. The valuation of $g(e)$ does not depend
on the reference orientation of $e$, because $\operatorname{val}(-x)=\operatorname{val}(x)$. Every edge lies in exactly one set $E_j(g)$,
and $E_{\ge j}(g)=E_{>j-1}(g)$ for $j\ge 1$.

\begin{lemma}[The flattening process]\label{lem:flatten}\label{a7:flatten}
Let $1\le i\le N-1$, and let $\Sig$ be a step system of $\Z_k$ that contains $1$ and $p^j$ for
$1\le j\le i-1$. Let $G$ be a finite loopless multigraph and $f$ a nowhere-zero $\Z_k$-flow of $G$. Then
$f$ is $\Sig$-joined to a nowhere-zero $\Z_k$-flow $f'$ such that for every $j$ in $\{0,\dots,i-1\}$:
\begin{condlist}{(a)}
\item[\textup{(a)}] every cycle of $G$ with no edge in $E_j(f')$ has all its edges in $E_{<j}(f')$;
\item[\textup{(b)}] $|E_{>j}(f')|\le n_j-1$, where $n_j$ is the number of components of the multigraph
  $(V(G),E_{<j}(f'))$.
\end{condlist}
\end{lemma}

\begin{proof}
\emph{The move.} Let $g$ be a nowhere-zero $\Z_k$-flow of $G$, let $0\le j\le i-1$, and let $C$ be a cycle
of $G$ with a direction and with no edge in $E_j(g)$. Put $g'=g+p^j\chi_C$. The element $p^j$ is in $\Sig$
\textup{(}for $j=0$ it is the step $1$\textup{)}, and $p^j\ne 0$ with $\operatorname{val}(p^j)=j$, because
$j\le i-1\le N-2$ \textup{(}Fact~(V), first paragraph, with $z=1$\textup{)}. For an edge $e$ of $C$ we have
$g'(e)=g(e)\pm p^j$ and $\operatorname{val}(g(e))\ne j=\operatorname{val}(\pm p^j)$. By Fact~(V), $g'(e)\ne 0$ and
$\operatorname{val}(g'(e))=\min\{\operatorname{val}(g(e)),j\}$. The edges outside $C$ keep their values. So $g'$ is nowhere zero, and
$g\to g'$ is a $\Sig$-move. On $C$, an edge with valuation less than $j$ keeps its valuation, and an edge
with valuation greater than $j$ gets the valuation $j$.

\emph{The process.} Start with $g=f$. As long as there are $j$ in $\{0,\dots,i-1\}$ and a cycle $C$ of $G$
with no edge in $E_j(g)$ and with at least one edge in $E_{>j}(g)$, make the move above with these $j$ and
$C$ \textup{(}in either direction of $C$\textup{)}. The sum of the valuations of all values of $g$ is a
non-negative integer, and every move lowers it by at least $1$. So the process stops. Let $f'$ be the last
flow. It is $\Sig$-joined to $f$. From now on $E_j$, $E_{<j}$, $E_{>j}$ are the sets of $f'$.

\emph{\textup{(a)}.} Let $C$ be a cycle with no edge in $E_j$. The process has stopped, so $C$ has no edge
in $E_{>j}$. Every edge has a valuation, so all edges of $C$ are in $E_{<j}$.

\emph{\textup{(b)}.} Let $G_j$ be the multigraph whose vertices are the $n_j$ components of
$(V(G),E_{<j})$ and whose edges are the edges of $E_{>j}$; an edge of $E_{>j}$ joins the components of its
two ends \textup{(}it is a loop of $G_j$ if they are the same component\textup{)}. We show that $G_j$ has
no cycle; then $G_j$ is a forest with $n_j$ vertices, and $|E_{>j}|=|E(G_j)|\le n_j-1$.

Suppose that $G_j$ has a cycle $O$, and let $e_1$ be an edge of $O$. Go once round $O$. At every vertex of
$O$ \textup{(}a component of $(V(G),E_{<j})$\textup{)} the edge of $O$ that arrives and the edge of $O$ that
leaves have ends in this component; join these two ends by a path inside the component. \textup{(}If $O$ is
a loop, join the two ends of $e_1$ by a path inside its component.\textup{)} This gives a closed walk $W$ of
$G$ that uses every edge of $O$ exactly once and otherwise only edges of $E_{<j}$. So $W$ uses $e_1$ exactly once, and it uses no edge
of $E_j$. The two ends $x$, $y$ of $e_1$ are different, because $G$ is loopless. The walk $W$ without its
passage through $e_1$ is a walk from $y$ to $x$ that does not use $e_1$. It contains a path $P$ from $y$ to
$x$, and $P$ does not contain $e_1$. Then $P$ and $e_1$ form a cycle of $G$ that has no edge in $E_j$ and
that has the edge $e_1$ of $E_{>j}$. This contradicts \textup{(a)}.
\end{proof}

\subsection*{Four levels give a good subgraph}

\begin{lemma}[Four levels]\label{lem:VF4}\label{a7:VF4}
Let $4\le i\le N-1$ \textup{(}so $N\ge 5$\textup{)}, and let $\Sig$ be a step system of $\Z_k$ that contains
$1$ and $p^j$ for $1\le j\le i-1$. Let $G$ be a loopless $3$-edge-connected multigraph with $n\ge 2$
vertices, and $f$ a nowhere-zero $\Z_k$-flow of $G$. Then $f$ is $\Sig$-joined to a nowhere-zero
$\Z_k$-flow $f'$ such that the multigraph
\[
  \bigl(V(G),\ \{\,e : f'(e)\notin p^i\Z_k\,\}\bigr)
\]
contains a good subgraph \textup{(}Definition~\ref{def:good}\textup{)}. So, for $\Gam=\Z_k$, $B=p^i\Z_k$,
$A=\Gam/B$ and this $\Sig$, the condition \AVpp{} of Definition~\ref{def:conditions} holds.
\end{lemma}

\begin{proof}
Let $f'$ be the flow of Lemma~\ref{a7:flatten} for this $i$, and let $E_j$, $E_{<j}$, $E_{>j}$ be the
sets of $f'$. For $0\le j\le i$ let $n_j$ be the number of components of $(V(G),E_{<j})$; for $j\le i-1$
this is the number $n_j$ of Lemma~\ref{a7:flatten}~(b). Then $n_0=n$, because $E_{<0}$ is empty. Let $m$ be the number of edges of $G$. Every vertex of $G$ has degree at least
$3$, because $G$ is loopless and $3$-edge-connected with $n\ge 2$; so $m\ge 3n/2$.

An edge $e$ has $f'(e)\notin p^i\Z_k$ if and only if $\operatorname{val}(f'(e))<i$. So the multigraph of the lemma is
$(V(G),E_{<i})$. Suppose that it contains no good subgraph. Let $1\le j\le i$. The multigraph
$(V(G),E_{<j})$ is a subgraph of $(V(G),E_{<i})$, so it contains no good subgraph either; it is loopless and
has $n_j$ components.

\smallskip
\emph{Step 1: many edges.} We have $E_{\ge j}=E_{>j-1}$, and $j-1$ is in $\{0,\dots,i-1\}$. By
Lemma~\ref{a7:flatten}~(b),
\[
  |E_{<j}|\ =\ m-|E_{>j-1}|\ \ge\ \tfrac32\,n-n_{j-1}+1 .
\]

\emph{Step 2: few edges.} Let a component of $(V(G),E_{<j})$ have $n'$ vertices and $m'$ edges. If $n'\ge 3$,
then $m'\le\frac43 n'-2$: otherwise Lemma~\ref{lem:extraction}~(a), applied to this component \textup{(}a
loopless multigraph with $n'\ge 3$ vertices and more than $\frac43 n'-2$ edges\textup{)}, gives a good
subgraph of the component, and so of $(V(G),E_{<i})$. If $n'=2$, then $m'\le 1$: two parallel edges form a
cycle with $2$ edges and $2$ vertices, which is a good subgraph of the kind \textup{(CYC)}. If $n'=1$, then
$m'=0$, because there is no loop. In all three cases $m'\le\frac43\,(n'-1)$. The sum over the $n_j$
components gives
\[
  |E_{<j}|\ \le\ \tfrac43\,(n-n_j).
\]

\emph{Step 3: the recursion.} Steps~1 and~2 give $\frac32 n-n_{j-1}+1\le\frac43 n-\frac43 n_j$, that is
\[
  n_j\ \le\ \tfrac34\bigl(n_{j-1}-\tfrac16\,n-1\bigr)\qquad(1\le j\le i).
\]
The right side grows with $n_{j-1}$. Define numbers $\alpha_j$, $\beta_j$ by $\alpha_0=1$, $\beta_0=0$ and
$\alpha_j=\frac34(\alpha_{j-1}-\frac16)$, $\beta_j=\frac34(\beta_{j-1}+1)$. Then $n_0=\alpha_0n-\beta_0$, and
by induction on $j$, $n_j\le\alpha_jn-\beta_j$ for $0\le j\le 4$ \textup{(}here $4\le i$ is
used\textup{)}. The values are:
\[
\begin{array}{c|ccccc}
  j & 0 & 1 & 2 & 3 & 4\\ \hline
  \alpha_j & 1 & \frac58 & \frac{11}{32} & \frac{17}{128} & -\frac{13}{512}\\[2pt]
  \beta_j & 0 & \frac34 & \frac{21}{16} & \frac{111}{64} & \frac{525}{256}
\end{array}
\]
\textup{(}For example $\alpha_4=\frac34\bigl(\frac{17}{128}-\frac16\bigr)=\frac34\cdot\bigl(-\frac{13}{384}\bigr)$
and $\beta_4=\frac34\cdot\frac{175}{64}$.\textup{)} So $n_4\le-\frac{13}{512}\,n-\frac{525}{256}<0$. But
$n_4\ge 1$. This contradiction shows that $(V(G),E_{<i})$ contains a good subgraph.

\smallskip
The last sentence of the lemma: the $A$-coordinate of $f'$ is $0$ exactly on the edges $e$ with
$f'(e)\in p^i\Z_k=B$, so $\supp(\quo{f'})=\{\,e : f'(e)\notin p^i\Z_k\,\}$; and $f'$ is $\Sig$-joined to
$f$.
\end{proof}

The count uses part~(b) of Lemma~\ref{a7:flatten} only for $j\le 3$. Three levels would not be enough for
this count, because $\alpha_3>0$.

\subsection*{The steps \texorpdfstring{$\pm 2^j$}{+-2\^{}j} in \texorpdfstring{$\Z_{2^r}$}{Z\_\{2\^{}r\}}}

\begin{lemma}[The powers of $2$]\label{lem:D}\label{a7:D}
Let $r\ge 2$, and let $\Delta_r$ be the graph on $\Z_{2^r}$ in which $x$ and $y$ are adjacent if $y-x$ is
$2^j$ or $-2^j$ for some $j$ with $0\le j\le r-1$. Then for every set $X$ of at most $2r-2$ elements of
$\Z_{2^r}$, the graph $\Delta_r-X$ is connected.
\end{lemma}

\begin{proof}
\emph{The degree.} Let $r'\ge 2$. In $\Z_{2^{r'}}$ the elements $\pm 2^j$, $0\le j\le r'-1$, are $2r'-1$
different non-zero elements: they are not $0$; $2^j\ne 2^l$ for $j<l$, since $1\le 2^j<2^l\le 2^{r'-1}$; and
$2^j=-2^l$ with $j\le l$ means $2^j+2^l=2^{r'}$ \textup{(}the sum is between $2$ and $2^{r'}$\textup{)}, so
$2^j(1+2^{l-j})=2^{r'}$; for $j<l$ the factor $1+2^{l-j}$ is odd and at least $3$, which is impossible; so
$j=l=r'-1$. Hence every vertex of $\Delta_{r'}$ has degree $2r'-1$.

\emph{Induction on $r$.} $\Delta_2$ is the complete graph on $4$ vertices \textup{(}the steps are $\pm 1$
and $2$\textup{)}; after the deletion of at most $2$ vertices it is connected. Let $r\ge 3$, and let $X$ be
a set of at most $2r-2$ elements. Each of the two classes of parity of $\Z_{2^r}$ has $2^{r-1}\ge 4$
elements. One of the two classes of parity contains at most $r-1$ elements of $X$. The
translation $x\mapsto x+1$ is an automorphism of $\Delta_r$ that exchanges the two classes. So we may assume
that the even class contains $w\le r-1$ elements of $X$.

\emph{The two classes.} The map $2x\mapsto x$ is a bijection from the even elements of $\Z_{2^r}$ onto
$\Z_{2^{r-1}}$. Two even elements $2x$, $2y$ are adjacent in $\Delta_r$ if and only if $2(y-x)=\pm 2^j$ in
$\Z_{2^r}$ for some $j\ge 1$ \textup{(}$\pm 1$ is odd\textup{)}, that is $y-x=\pm 2^{j-1}$ in
$\Z_{2^{r-1}}$ with $0\le j-1\le r-2$. So the even class induces a copy of $\Delta_{r-1}$. In the same way
the odd class induces a copy of $\Delta_{r-1}$ \textup{(}by $2x+1\mapsto x$\textup{)}.

\emph{The even survivors.} We have $w\le r-1\le 2(r-1)-2$, because $r\ge 3$. By induction the even elements
outside $X$ induce a connected graph. There are $2^{r-1}-w>0$ of them.

\emph{Attached odd survivors.} An odd element $x$ has exactly two even neighbours, $x-1$ and $x+1$ \textup{(}the
only odd step is $\pm 1$, and $x-1\ne x+1$\textup{)}. Call an odd element $x$ outside $X$ \emph{attached} if
$x-1$ or $x+1$ is outside $X$. An attached element is joined to the connected set of the even survivors. If
$x$ is not attached, then $x-1$ and $x+1$ are both in $X$. The even elements form a cycle of length $2^{r-1}\ge 4$
in which $y$ and $y+2$ are consecutive; so $\{x-1,x+1\}$ is an edge of this cycle with both ends in $X$, and
different $x$ give different edges. The $w<2^{r-1}$ even elements of $X$ induce a union of paths in this cycle,
with at most $\max\{0,w-1\}$ edges. So at most $\max\{0,w-1\}$ odd elements outside $X$ are not attached.

\emph{The end.} If $w\le 1$, every odd element outside $X$ is attached, and $\Delta_r-X$ is connected. Let
$w\ge 2$. There are at least $2^{r-1}-(|X|-w)\ge 2^{r-1}-2r+2+w$ odd elements outside $X$, and at most $w-1$ of them
are not attached; so at least $2^{r-1}-2r+3$ of them are attached. In the odd class, which induces a copy of
$\Delta_{r-1}$, every element has degree $2(r-1)-1=2r-3$, so it has exactly $(2^{r-1}-1)-(2r-3)=2^{r-1}-2r+2$
non-neighbours in the odd class other than itself. Let $x$ be an odd element outside $X$ that is not
attached. The attached elements are at least $2^{r-1}-2r+3$ odd elements other than $x$, so one of them is a
neighbour of $x$. So every element outside $X$ is joined to the even survivors, and $\Delta_r-X$ is
connected.
\end{proof}

\subsection*{The theorem}

\begin{theorem}[Prime powers]\label{thm:pp}\label{a7:pp}
Let $p$ be a prime, $N\ge 6$ and $k=p^N$. Then
\begin{condlist}{(a)}
\item[\textup{(a)}] $\Mk(G)=\Fl(G,\Z_k)$ is connected for every finite bridgeless multigraph $G$
  \textup{(}loops allowed\textup{)};
\item[\textup{(b)}] $\Ik(G)$ is connected for every finite bridgeless loopless multigraph $G$.
\end{condlist}
For example $k=64$, $128$, $256$, $729$, $15625$.
\end{theorem}

\begin{proof}
We apply Theorem~\ref{thm:Z} with $\Gam=\Z_k$, $k=ab$, $B=a\Z_k$, $A=\Z_a$, and with the hypotheses of
Theorem~\ref{thm:master}. The data of the two cases:
\[
\begin{array}{l|l|l}
  & p=2 & p\text{ odd}\\ \hline
  a=|A| & 2^{N-2}\ \ (\ge 16) & p^4\ \ (\ge 81)\\
  b=|B| & 4 & p^{N-4}\ \ (\ge p^2\ge 9)\\
  i\text{ with }a=p^i & N-2 & 4\\
  \Sig & \{\,\pm 2^j : 0\le j\le N-1\,\} & \{\pm 1,\pm 2\}\cup\{\,\pm p^j : 1\le j\le N-1\,\}
\end{array}
\]
In both cases $B=a\Z_k=p^i\Z_k$, and $4\le i\le N-1$ \textup{(}for $p=2$ because $N\ge 6$\textup{)}.

\begin{condlist}{(Counts)}
\item[\textup{($\Sig$)}] \emph{A step system.} No element of $\Sig$ is $0$ in $\Z_k$: the integers $1$, $2$ and
  $p^j$ with $j\le N-1$ lie between $1$ and $k-1$. And $\Sig=-\Sig$. So $\Sig$ is a step system
  \textup{(}Definition~\ref{def:stepsystem}\textup{)}.
\item[\textup{(Lift)}] \emph{Liftable.} The elements $\pm 1$ are liftable by Lemma~\ref{lem:liftable}~(b),
  $\pm 2$ by Lemma~\ref{lem:liftable}~(c), and $\pm p^j$ for $0\le j\le N-1$ by
  Lemma~\ref{lem:liftable}~(d), because $p^j$ is a divisor of $k$ with $1\le p^j<k$. So every element of
  $\Sig$ is liftable.
\item[\textup{($\SigA$)}] \emph{The $A$-parts.} The quotient map is the reduction modulo $a=p^i$, and $p^j$ is $0$
  modulo $p^i$ for $j\ge i$. For $p=2$: $\SigA$ is the set of the residues of $\pm 2^j$, $0\le j\le N-3$,
  modulo $2^{N-2}$. For $p$ odd: $\SigA$ is the set of the residues of $\pm 1$, $\pm 2$, $\pm p$,
  $\pm p^2$, $\pm p^3$ modulo $p^4$.
\item[\textup{($\SigB$)}] \emph{The steps in $B$.} For $p=2$: $B=\{0,a,2a,3a\}$, and $a=2^{N-2}$, $3a=-2^{N-2}$,
  $2a=2^{N-1}$ are in $\Sig$; so $\SigB=B\setminus\{0\}$. For $p$ odd: $\SigB=\{\,\pm p^j : 4\le j\le
  N-1\,\}$, because $\pm 1$, $\pm 2$, $\pm p$, $\pm p^2$, $\pm p^3$ are not $0$ modulo $p^4$; it contains
  $\pm a=\pm p^4$ and $\pm ap=\pm p^5$ \textup{(}$5\le N-1$\textup{)}.
\item[\RIII] Let $x\ne x'$ be non-zero elements of $\Z_k$; take their representatives in $\{1,\dots,k-1\}$,
  with $x<x'$. The walk $x,x+1,\dots,x'$ stays in $\{1,\dots,k-1\}$, so it avoids $0$, and its steps are
  $1\in\Sig$.
\item[\RII] For $p=2$: every two different elements of $B$ differ by a non-zero element of $B$, which is in
  $\SigB$; so any two elements of $B\setminus X$ are joined by one step, for every $X$. For $p$ odd: the map
  $x\mapsto ax$ is an isomorphism of $\Z_b$ onto $B$, and it maps $\pm 1$, $\pm p$ into $\SigB$. The prime
  $p$ divides $b=p^{N-4}$, and $1<p<b$ because $N-4\ge 2$. By Lemma~\ref{lem:Zb} \textup{(}for $b\ge 4$ and
  a divisor $d$ of $b$ with $1<d<b$, the set $\Z_b$ minus at most $2$ elements stays connected under the
  steps $\pm 1$, $\pm d$\textup{)}, used with $d=p$, the set $B$ minus at most $2$ elements stays connected
  under the steps of $\SigB$.
\item[\RI] For $p=2$: the graph on $A=\Z_{2^{N-2}}$ with the steps $\SigA$ is the graph $\Delta_{N-2}$ of
  Lemma~\ref{a7:D}. Put $r=N-2\ge 4$; then $2r-2=2N-6\ge 6$. By Lemma~\ref{a7:D} it stays connected after
  the deletion of at most $6$ elements. This is \RI.

  For $p$ odd: the ten residues in $\SigA$ are different and not $0$. Indeed: $0<p^j<p^4$ for $0\le j\le 3$, so
  $p^j\ne 0$, and $p^j\ne p^l$ for $j\ne l$. If $p^j=-p^l$ modulo $p^4$ with $j\le l\le 3$, then
  $p^j+p^l=p^4$, because the sum is between $2$ and $2p^3<2p^4$; so $p^j(1+p^{l-j})=p^4$; for $j<l$ the
  factor $1+p^{l-j}$ is not divisible by $p$ and is greater than $1$, which is impossible; and $j=l$ gives
  $2p^j=p^4$, which is impossible for odd $p$. Next, $2=\pm p^j$ modulo $p^4$ would mean that $p^4$ divides
  $p^j\mp 2$; this number is not $0$, because $p$ is odd, and its absolute value is at most $p^3+2<p^4$.
  The same holds for $-2$. Finally $2\ne 0$ and $2\ne -2$ modulo $p^4$, because $p^4$ divides neither $2$
  nor $4$. So $\SigA=-\SigA$, $1$ is in $\SigA$, and $|\SigA|=10\ge 9$. By Lemma~\ref{lem:ninesteps}
  \textup{(}for $a\ge 10$, a set of at least $9$ non-zero elements of $\Z_a$ that is closed under $x\mapsto
  -x$ and contains $1$, used as a step set: $\Z_a$ minus at most $6$ elements stays connected\textup{)}, used
  with $a=p^4\ge 81$ and the step set $\SigA$, \RI{} holds.
\item[\AVpp] $\Sig$ contains $1$ and $p^j$ for $1\le j\le i-1$: for $p=2$ the elements $2^j$ with
  $j\le N-3$; for $p$ odd the elements $p$, $p^2$, $p^3$. So Lemma~\ref{a7:VF4}, with this $i$, gives \AVpp{}
  for $\Gam=\Z_k$, $B=p^i\Z_k=a\Z_k$.
\item[\textup{(Counts)}] \emph{The counts.} $|A|=a\ge 16\ge 10$ and $|B|=b\ge 4$. So \Czero{} holds, and by
  Remark~\ref{rem:counts} every frame is counted. Every subdivision has a frame
  \textup{(}Lemma~\ref{app:wellcolouring}; see Definition~\ref{def:frame}\textup{)}. So in \AVpp{} the good subgraph is a cycle with at most $5$
  edges or a subdivision with a counted frame: \Htwo{} holds. This is the check in the proof of
  Corollary~\ref{cor:i}.
\end{condlist}
So $\Gam$, $B$, $\Sig$ satisfy the hypotheses \Hone{} and \Htwo{} of Theorem~\ref{thm:master}, and every
element of $\Sig$ is liftable. Theorem~\ref{thm:Z} gives (a) and (b).
\end{proof}

\begin{remark}\label{a7:rem}
\textup{(1)} Where $N\ge 6$ is used. For $p=2$: Lemma~\ref{a7:VF4} needs $i=N-2\ge 4$,
Remark~\ref{rem:counts} needs $|A|=2^{N-2}\ge 10$, and \RI{} needs $2(N-2)-2\ge 6$ in Lemma~\ref{a7:D}. For $p$ odd: Lemma~\ref{lem:Zb} needs a divisor of
$b=p^{N-4}$ strictly between $1$ and $b$, so $N-4\ge 2$. The case $N\le 5$ is not treated here.

\textup{(2)} What is quoted. For $p=2$ the proof uses no quoted theorem beyond those of Sections~\ref{a1:sec} to~\ref{a3:sec}.
For $p$ odd, Lemma~\ref{lem:ninesteps} rests on the theorem of Mader and Watkins on vertex-transitive
graphs. For $p=2$ the steps $\pm 2$ are of the form $\pm p^j$; for $p$ odd they are needed in this argument,
because without them $|\SigA|=8$.
\end{remark}

\section{Two coprime factors}\label{a8:sec}

This section proves connectivity for a modulus $k=ab$ whose two factors $a$ and $b$ are coprime and each
large enough (Theorem~\ref{thm:twocoord} and Corollary~\ref{cor:enlarged}). It gives every multiple of
$1120=32\cdot 35$, every product $pq$ of two different primes $p,q\ge 43$, and every $p^2q$ with
different primes $p\ge 7$ and $q\ge 43$. For a product of two different primes it is the only result of
this paper that gives the integer graphs $\Ik(G)$ for all graphs $G$.

The proof is not a case of Theorem~\ref{thm:master}. Every move changes only one of the two residues of
the flow, modulo $a$ or modulo $b$, on a cycle on which the other residue has no zero. We call such a move
a \emph{guarded move}. The divisor extension (Theorem~\ref{thm:divext}) lifts every guarded move to the
integer flows (Lemma~\ref{a8:lem:guarded}). Remark~\ref{a8:rem:master} says what Theorem~\ref{thm:master}
gives for these moduli, and why Theorem~\ref{thm:Z} does not give the integer flows here.

\subsection*{Guarded moves}\label{a8:guarded-sec}

In this section $a,b\ge 2$ are coprime integers and $k=ab$, except in
the subsection `List avoidance on a $3$-edge-connected graph'. For $x$ in $\Z_k$, $\rho_a(x)$ and $\rho_b(x)$ are its residues modulo $a$
and modulo $b$. By the Chinese remainder theorem the map $x\mapsto(\rho_a(x),\rho_b(x))$ is a bijection from
$\Z_k$ onto $\Z_a\times\Z_b$, and it is additive. The map $\rho_a$ is a bijection from the subgroup
$b\Z_k$ \textup{(}it has $a$ elements\textup{)} onto $\Z_a$: if $\rho_a(bx)=0$, then $a$ divides $x$,
because $a$ and $b$ are coprime, and so $bx=0$ in $\Z_k$. Let $\iota_a\colon\Z_a\to b\Z_k$ be its inverse.
So $\rho_a(\iota_a(z))=z$ and $\rho_b(\iota_a(z))=0$ for every $z$ in $\Z_a$. In the same way
$\iota_b\colon\Z_b\to a\Z_k$ is the inverse of the restriction of $\rho_b$ to $a\Z_k$. Every $x$ in $\Z_k$
is $\iota_a(\rho_a(x))+\iota_b(\rho_b(x))$.

For a map $f$ from $E(G)$ to $\Z_k$, the maps $\rho_a(f)$ and $\rho_b(f)$ are taken edge by edge. The map
$f$ is a flow if and only if $\rho_a(f)$ and $\rho_b(f)$ are flows, and $f(e)=0$ if and only if
$\rho_a(f)(e)=0$ and $\rho_b(f)(e)=0$. For a $\Z_a$-flow $w$ of $G$, the map $\iota_a(w)$ is a
$\Z_k$-flow with values in $b\Z_k$, because $\iota_a$ is additive; in the same way for $\iota_b$.

\begin{definition}[Guarded moves]\label{a8:def:guarded}
Let $f$ be a nowhere-zero $\Z_k$-flow of a multigraph $G$. A move $f\to f+\lambda\chi_C$ of $\Mk(G)$ is a
\emph{guarded $a$-move} if $\lambda$ is in $b\Z_k$ and $\rho_b(f)(e)\ne 0$ for every edge $e$ of $C$. It is
a \emph{guarded $b$-move} if $\lambda$ is in $a\Z_k$ and $\rho_a(f)(e)\ne 0$ for every edge $e$ of $C$. A
\emph{guarded move} is a guarded $a$-move or a guarded $b$-move.
\end{definition}

A guarded $a$-move does not change the residues modulo $b$, so its reverse is a guarded $a$-move. If
$\lambda\ne 0$ is in $b\Z_k$ and $\rho_b(f)$ has no zero on $C$, then $f+\lambda\chi_C$ is nowhere zero: on
$C$ its residue modulo $b$ is that of $f$, and outside $C$ nothing changes. So $f\to f+\lambda\chi_C$ is
then a guarded $a$-move. The same holds with $a$ and $b$ exchanged.

\begin{lemma}[Guarded moves]\label{a8:lem:guarded}
\begin{condlist}{(a)}
\item[\textup{(a)}] Let $f$ be a nowhere-zero $\Z_k$-flow of a multigraph $G$, let $E'$ be a set of edges
  with $\rho_b(f)(e)\ne 0$ for every $e$ in $E'$, and let $w$ be a $\Z_a$-flow of $G$ that is $0$ outside
  $E'$. Then $f$ is joined to $f+\iota_a(w)$ by a sequence of guarded $a$-moves. All flows of the sequence
  are equal to $f$ outside $E'$, and their residues modulo $b$ are those of $f$. The same holds with $a$
  and $b$ exchanged.
\item[\textup{(b)}] Let $f\to g$ be a guarded move of $\Mk(G)$. Then all integer lifts of $f$ and all
  integer lifts of $g$ lie in one component of $\Ik(G)$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) The restriction of $w$ to the graph $(V(G),E')$ is a $\Z_a$-flow of this graph. By
Lemma~\ref{lem:cycledec}~(a), $w=x_1\chi_{C_1}+\dots+x_\nu\chi_{C_\nu}$ with $x_r$ in $\Z_a$ and cycles
$C_r$ all of whose edges are in $E'$. Put $f_r=f+\sum_{r'\le r}\iota_a(x_{r'})\chi_{C_{r'}}$. Then $f_0=f$
and $f_\nu=f+\iota_a(w)$, because $\iota_a$ is additive. Every $f_r$ has the residues of $f$ modulo $b$,
because the values of $\iota_a$ are in $b\Z_k$; so $f_r(e)\ne 0$ for $e$ in $E'$. Outside $E'$ we have
$f_r=f$, which is not $0$. If $x_r\ne 0$, the step from $f_{r-1}$ to $f_r$ is the move with
$\lambda=\iota_a(x_r)\ne 0$ on $C_r$, and $\rho_b(f_{r-1})=\rho_b(f)$ has no zero on $C_r$: a guarded
$a$-move. If $x_r=0$, then $f_r=f_{r-1}$, and we skip the step.

(b) Let $g=f+\lambda\chi_C$ be a guarded $a$-move. Then $f$ and $g$ have the same reduction $w=\rho_b(f)$
modulo $b$. If $w(e)=0$, then $e$ is not on $C$, so $f(e)=g(e)$. Theorem~\ref{thm:divext} with $m=a$ and
$q=b$ gives the claim. For a guarded $b$-move use Theorem~\ref{thm:divext} with $m=b$ and $q=a$.
\end{proof}

\begin{lemma}[Averaging in one coordinate]\label{lem:avgcoord}\label{a8:lem:avgcoord}
Let $G$ be a multigraph with $m$ edges and $f$ a nowhere-zero $\Z_k$-flow of $G$. Then $f$ is joined by
guarded $a$-moves to a flow $f'$ with $\rho_b(f')=\rho_b(f)$ such that $\rho_a(f')$ has at most $m/a$
zeros.
\end{lemma}

\begin{proof}
Let $E'$ be the set of the edges $e$ with $\rho_b(f)(e)\ne 0$, and $G'=(V(G),E')$. Every edge $e$ of
$E'$ lies on a cycle of $G'$. If not, $e$ is not a loop, and its two ends are in different components of
$G'-e$. Let $X$ be the vertex set of the component of $G'-e$ that contains the head of $e$. Add the
conservation equations of the $\Z_b$-flow $\rho_b(f)$ over the vertices of $X$. An edge with both ends in
$X$ drops out, the edges outside $E'$ carry $0$, and $e$ is the only edge of $E'$ with exactly one end in
$X$. So $\rho_b(f)(e)=0$, a contradiction.

Let $\mathcal{F}$ be the finite group of the $\Z_a$-flows of $G'$. For an edge $e$ of $E'$ the map
$y\mapsto y(e)$ is a homomorphism from $\mathcal{F}$ onto $\Z_a$: $e$ lies on a cycle $C$ of $G'$, and
$x\chi_C$ is in $\mathcal{F}$ with the value $x$ or $-x$ on $e$. So for every $e$ in $E'$ exactly
$|\mathcal{F}|/a$ flows $y$ in $\mathcal{F}$ have $\rho_a(f)(e)+y(e)=0$. Summed over $e$ in $E'$: the number
of pairs $(y,e)$ with $y$ in $\mathcal{F}$, $e$ in $E'$ and $\rho_a(f)(e)+y(e)=0$ is
$|E'|\,|\mathcal{F}|/a$. So some $y$ in $\mathcal{F}$ has $\rho_a(f)(e)+y(e)=0$ for at most $|E'|/a\le m/a$
edges $e$ of $E'$. Extend $y$ by $0$ to a $\Z_a$-flow of $G$. For an edge $e$ outside
$E'$ we have $\rho_b(f)(e)=0$, so $\rho_a(f)(e)\ne 0$, because $f(e)\ne 0$; and $y(e)=0$. So
$\rho_a(f)+y$ has at most $m/a$ zeros. By Lemma~\ref{a8:lem:guarded}~(a) with this $E'$, $f$ is joined by
guarded $a$-moves to $f'=f+\iota_a(y)$, with $\rho_a(f')=\rho_a(f)+y$ and $\rho_b(f')=\rho_b(f)$.
\end{proof}

\subsection*{List avoidance on a \texorpdfstring{$3$}{3}-edge-connected graph}\label{a8:avoid-sec}

In this subsection $\Gam$ is a finite abelian group and $B$ is a subgroup of $\Gam$; $a$, $b$ and $k$ are
not used.

\begin{definition}[One-value avoidance]\label{a8:def:onevalue}
A finite abelian group $\Gam$ has \emph{one-value avoidance} if for every good subgraph $H$ of a
multigraph \textup{(}Definition~\ref{def:good}\textup{)} and every map $z\colon E(H)\to\Gam$ there is a
$\Gam$-flow $w$ of $H$ with $w(e)\ne z(e)$ for every edge $e$ of $H$.
\end{definition}

If $\Gam$ has one-value avoidance, then $|\Gam|\ge 6$: on a cycle $C$ with $5$ edges the flows are the
maps $x\chi_C$, and every edge excludes one value of $x$.

The next two lemmas use the objects of Section~\ref{a2:sec} for a loopless $3$-edge-connected multigraph
$G$ on at least two vertices, seen as the subdivision $H=G$ of $H_0=G$ in which every thread has one edge;
this is a good subgraph of the kind (SUB) of Definition~\ref{def:good}. So there are the auxiliary graph
$Q$ (Definition~\ref{def:threads}), a frame (Definition~\ref{def:frame}) and its official cycles
$C_1,\dots,C_s$ (Definition~\ref{def:official}). The original edges of $Q$ are the edges of $G$; the free
edges are the original red edges. The reference orientation of $G$ is the direction of the threads; a
change of the reference orientation of an edge $e$ replaces the values of all flows on $e$, and a set of
values excluded on $e$, by their negatives, and changes nothing else. By Lemma~\ref{a2:flows}~(c), the
restriction of a $\Gam$-flow of $Q$ to the original edges is a $\Gam$-flow of $G$. The reverse choice,
Lemma~\ref{lem:reverse}, applies with the trivial subgroup $\{0\}$ in the place of $B$, so that $\Gam$ is in
the place of $A$; we use its part~(a) in this form. For a free edge $\eps$, let $F_\eps$ be the cycle formed by
$\eps$ and the path between the ends of $\eps$ in the blue spanning tree of the component of $Q$ that
contains $\eps$ \textup{(}Definition~\ref{def:frame}~(F1)\textup{)}, directed along $\eps$. Its only red edge
is $\eps$.

\begin{lemma}[Subgroup list avoidance]\label{lem:Ct}\label{a8:lem:Ct}
Let $j\ge 1$ be an integer, and let $|B|\ge j+1$ and $|\Gam|>2j\,|B|$. Let $G$ be a loopless
$3$-edge-connected multigraph on at least two vertices, and for every edge $e$ of $G$ let $\Phi(e)$ be a set
of at most $j$ elements of $\Gam$. Then $G$ has a $\Gam$-flow $w$ with $w(e)\notin\Phi(e)$ for every edge
$e$.
\end{lemma}

\begin{proof}
Use the frame and the notation above. Define a list assignment: $\Lam(t)=\Phi(t)+B=\{\,z+y : z\in\Phi(t),\
y\in B\,\}$ for every original blue edge $t$, and $\Lam(t)$ empty for every blue expansion edge. Then
$|\Lam(t)|\le j\,|B|$, so $|\Lam(e_i)|+|\Lam(f_i)|\le 2j\,|B|<|\Gam|$ for every node $i$. By
Lemma~\ref{lem:reverse}~(a) with $Y_0=0$ there is a $\Gam$-flow $Y$ of $Q$ with $Y(t)\notin\Lam(t)$ for
every blue edge $t$. So $Y(t)+y\notin\Phi(t)$ for every original blue edge $t$ and every $y$ in $B$.

Let $\eps$ be a free edge. The $|B|\ge j+1$ elements $Y(\eps)+y$, $y$ in $B$, are different, and at most
$j$ of them are in $\Phi(\eps)$. Choose $y_\eps$ in $B$ with $Y(\eps)+y_\eps\notin\Phi(\eps)$. Put
$Y'=Y+\sum_\eps y_\eps\chi_{F_\eps}$, the sum over all free edges. A free edge $\eps$ lies on $F_\eps$ and on
no other cycle $F_{\eps'}$, so $Y'(\eps)=Y(\eps)+y_\eps\notin\Phi(\eps)$. On a blue edge $t$ the difference
$Y'(t)-Y(t)$ is a sum of elements $\pm y_\eps$, so it is in $B$; hence $Y'(t)\notin\Phi(t)$ if $t$ is
original. Every original edge is blue or free. By Lemma~\ref{a2:flows}~(c) the restriction $w$ of $Y'$ to
the original edges is a $\Gam$-flow of $G$, and $w(e)\notin\Phi(e)$ for every edge $e$ of $G$.
\end{proof}

\begin{lemma}[Cyclic list avoidance]\label{lem:Bt}\label{a8:lem:Bt}
Let $j\ge 1$ and $N>2j(2j+1)$ be integers. Let $G$ be a loopless $3$-edge-connected multigraph on at least
two vertices, and for every edge $e$ of $G$ let $\Phi(e)$ be a set of at most $j$ elements of $\Z_N$. Then
$G$ has a $\Z_N$-flow $w$ with $w(e)\notin\Phi(e)$ for every edge $e$.
\end{lemma}

\begin{proof}
Use the frame and the notation above, with $\Gam=\Z_N$, and put $d=j+1$. For every original blue edge $t$
let $\Lam(t)$ be the set of the elements $z-y$ of $\Z_N$ with $z$ in $\Phi(t)$ and an integer $y$ with
$|y|\le j$; for a blue expansion edge $\Lam(t)$ is empty. Then $|\Lam(t)|\le j(2j+1)$, so
$|\Lam(e_i)|+|\Lam(f_i)|\le 2j(2j+1)<N$ for every node $i$. By Lemma~\ref{lem:reverse}~(a) with
$Y_0=0$ there is a $\Z_N$-flow $Y$ of $Q$ with $Y(t)\notin\Lam(t)$ for every blue edge $t$. So
$Y(t)+y\notin\Phi(t)$ for every original blue edge $t$ and every integer $y$ with $|y|\le j$.

The $2j+1$ integers $y$ with $|y|\le j$ have different residues modulo $N$, because $2j<N$. Let $\eps$ be a
free edge, and let $\Psi(\eps)$ be the set of the residues modulo $d$ of the integers $y$ with $|y|\le j$
and $Y(\eps)+y$ in $\Phi(\eps)$. For every $z$ in $\Phi(\eps)$ at most one such $y$ has $Y(\eps)+y=z$; so
$|\Psi(\eps)|\le j<d$. Choose $x_\eps$ in $\Z_d$ outside $\Psi(\eps)$. Let $\eta$ be the $\Z_d$-flow
$\sum_\eps x_\eps\chi_{F_\eps}$ of $Q$, the sum over all free edges; so $\eta(\eps)=x_\eps$ for every free
edge $\eps$. By Corollary~\ref{cor:lifting} \textup{(}for the modulus $d\ge 2$, zeros allowed\textup{)}
there is an integer flow $L$ of $Q$ with $L=\eta$ modulo $d$ and $|L(e)|\le d-1=j$ for every edge $e$. Put
$Y'=Y+L$, where $L$ is read modulo $N$; this is a $\Z_N$-flow of $Q$.

On an original blue edge $t$: $|L(t)|\le j$, so $Y'(t)=Y(t)+L(t)\notin\Phi(t)$. On a free edge $\eps$:
if $Y(\eps)+L(\eps)$ were in $\Phi(\eps)$, the residue of $L(\eps)$ modulo $d$ would be in $\Psi(\eps)$,
because $|L(\eps)|\le j$; but this residue is $x_\eps$. So $Y'(\eps)\notin\Phi(\eps)$. By
Lemma~\ref{a2:flows}~(c) the restriction $w$ of $Y'$ to the original edges is a $\Z_N$-flow of $G$ with
$w(e)\notin\Phi(e)$ for every edge $e$ of $G$.
\end{proof}

The integer flow $L$ is what makes the corrections on the free edges work in the two moduli $d$ and $N$ at
once: it is one integer flow, and it is small on every edge.

\begin{corollary}[One-value avoidance]\label{cor:Cprime}\label{a8:cor:Cprime}
Let $N=de$ with integers $d\ge 4$ and $e\ge 7$, or let $N\ge 43$. Then $\Z_N$ has one-value avoidance.
\end{corollary}

\begin{proof}
Let $H$ be a good subgraph of a multigraph, and $z\colon E(H)\to\Z_N$. In both cases $N\ge 28$.

\emph{$H$ is a cycle with at most $5$ edges.} Direct it. Its $\Z_N$-flows are the maps $x\chi_H$, $x$ in
$\Z_N$ (conservation at its vertices of degree $2$). An edge $e$ excludes the one value
$x=\chi_H(e)\,z(e)$. At most $5<N$ values are excluded; take another one.

\emph{$H$ is a subdivision as in Definition~\ref{def:good}~\textup{(SUB)}.} Give the edges of every
thread the direction of the thread; this changes $z$ by signs only. By Lemma~\ref{a2:flows}~(a) the
$\Z_N$-flows of $H$ are the maps with the value $w_0(t)$ on every edge of $\thr{t}$, for a $\Z_N$-flow $w_0$
of $H_0$. Put $\Phi(t)=\{\,z(e) : e\in E(\thr{t})\,\}$; it has at most $3$ elements. $H_0$ is loopless and
$3$-edge-connected, with at least two vertices. If $N=de$ with $d\ge 4$ and $e\ge 7$, let $B$ be the
subgroup of $\Z_N$ of order $d$ \textup{(}the multiples of $e$\textup{)}: $|B|=d\ge 4=3+1$ and
$N=de\ge 7d>6d=2\cdot 3\cdot|B|$. Lemma~\ref{lem:Ct} with $j=3$ gives $w_0$ with $w_0(t)\notin\Phi(t)$ for
every edge $t$ of $H_0$. If $N\ge 43$, then $N>42=2\cdot 3\cdot(2\cdot 3+1)$, and Lemma~\ref{lem:Bt} with
$j=3$ gives such a $w_0$. The flow of $H$ that has the value $w_0(t)$ on $\thr{t}$ avoids $z$.
\end{proof}

\subsection*{The theorem of two coprime factors}\label{a8:theorem-sec}

From here on $a$, $b$ and $k=ab$ are as in the subsection `Guarded moves'.

\begin{theorem}[Two coprime factors]\label{thm:twocoord}\label{a8:thm:twocoord}
Let $a\ge 9$ and $b\ge 6$ be coprime integers such that $\Z_a$ and $\Z_b$ have one-value avoidance, and let
$k=ab$.
\begin{condlist}{(a)}
\item[\textup{(a)}] On every bridgeless multigraph $G$ \textup{(}loops allowed\textup{)} any two
  nowhere-zero $\Z_k$-flows are joined by a sequence of guarded moves. In particular $\Mk(G)$ is
  connected.
\item[\textup{(b)}] $\Ik(G)$ is connected for every finite bridgeless loopless multigraph $G$.
\end{condlist}
\end{theorem}

\begin{proof}
A \emph{target} of a multigraph is a $\Z_k$-flow $h$ such that $\rho_a(h)$ and $\rho_b(h)$ are both
nowhere zero. A target is nowhere zero.

\smallskip
\noindent\textsc{Claim.} On every connected bridgeless multigraph $G$ \textup{(}loops allowed\textup{)},
every nowhere-zero $\Z_k$-flow is joined to every target by a sequence of guarded moves.

\begin{condlist}{(4)}
\item[\textup{(1)}] \emph{The claim gives the theorem.} Let $G$ be bridgeless. By Theorem~\ref{q:flows}
  \textup{(}Seymour, Tutte\textup{)}, every bridgeless multigraph, loops allowed, has
  a nowhere-zero flow with values in any abelian group of order at least $6$. So $G$ has a nowhere-zero
  $\Z_a$-flow $h_a$ and a nowhere-zero $\Z_b$-flow $h_b$, because $a\ge 9$ and $b\ge 6$. Then
  $h=\iota_a(h_a)+\iota_b(h_b)$ is a target. A cycle of $G$ lies in one component of $G$, and a guarded
  move of a component is a guarded move of $G$. So, component after component, the claim joins every
  nowhere-zero $\Z_k$-flow of $G$ to $h$ by guarded moves. The reverse of a guarded move is a guarded move.
  This gives (a), because guarded moves are moves of $\Mk(G)$.

  For (b) let $G$ be loopless, and let $F$, $F'$ be vertices of $\Ik(G)$. Their reductions $f$, $f'$
  modulo $k$ are nowhere-zero $\Z_k$-flows, because $1\le|F(e)|\le k-1$. By (a) a sequence of guarded moves
  leads from $f$ to $f'$. By Lemma~\ref{a8:lem:guarded}~(b), all integer lifts of two consecutive flows of
  the sequence lie in one component of $\Ik(G)$. Every flow of the sequence has an integer lift, and all
  integer lifts of one flow lie in one component (Lemma~\ref{lem:liftable}~(a); $k\ge 54$). So all of them
  lie in one component, and it contains $F$ and $F'$.
\item[\textup{(2)}] \emph{The induction.} We prove the claim by induction on the number $n$ of vertices of
  $G$; for each $n$ first for the loopless graphs, then for the graphs with loops. A connected loopless
  multigraph with one vertex has no edge and only the empty flow. A connected bridgeless loopless
  multigraph with $n\ge 2$ vertices has a cut with exactly $2$ edges or is $3$-edge-connected: a cut with
  one edge consists of a bridge. So three cases remain: \textup{(I)}, \textup{(II)}, \textup{(III)}. In all of
  them $f$ is a nowhere-zero $\Z_k$-flow and $h$ is a target of $G$.
\item[\textup{(I)}] \emph{$G$ has a loop.} Let $G^-$ be $G$ without its loops. It is connected, bridgeless
  and loopless, and it has $n$ vertices; so the claim holds for $G^-$. The restrictions of $f$ and $h$ to
  $G^-$ are a nowhere-zero flow and a target. A guarded move of $G^-$ is a guarded move of $G$: its cycle
  has no loop, and the values on the loops do not change. So $f$ is joined by guarded moves to the flow
  that is equal to $h$ on $E(G^-)$ and to $f$ on the loops. Now let $e$ be a loop, directed, with the
  values $x=f(e)\ne 0$ and $x'=h(e)$; a loop is a cycle with one edge. If $\rho_b(x)\ne 0$, first add
  $\iota_a(\rho_a(x')-\rho_a(x))\,\chi_e$: a guarded $a$-move \textup{(}if it is not $0$\textup{)},
  because $\rho_b(x)\ne 0$; the new value $x_1$ has $\rho_a(x_1)=\rho_a(x')\ne 0$. Then add
  $\iota_b(\rho_b(x')-\rho_b(x_1))\,\chi_e$: a guarded $b$-move, because $\rho_a(x_1)\ne 0$. The new value is
  $x'$. If $\rho_b(x)=0$, then $\rho_a(x)\ne 0$, and the two moves are made in the other order: first the
  $b$-move, guarded by $\rho_a(x)\ne 0$, then the $a$-move, guarded by $\rho_b(x')\ne 0$. No other edge
  changes. Do this for every loop. The result is $h$.
\item[\textup{(II)}] \emph{$G$ is loopless and has a cut with exactly two edges $e_1$, $e_2$.} Let $G/e_1$
  be obtained from $G$ by the identification of the two ends of $e_1$ and the deletion of $e_1$. It is
  connected and has $n-1$ vertices. It is bridgeless: if an edge $e\ne e_1$ lies on a cycle $O$ of $G$,
  then the edges of $O$ other than $e_1$ form a closed trail of $G/e_1$ through $e$, and every edge of a
  closed trail lies on a cycle of the trail. It can have loops. By induction the claim holds for
  $G/e_1$. The restriction of a flow of $G$ to $E(G/e_1)$ is a flow of $G/e_1$ \textup{(}add the two
  conservation equations at the ends of $e_1$\textup{)}, and every flow of $G/e_1$ is the restriction of
  exactly one flow of $G$: conservation at one end of $e_1$ fixes the value on $e_1$. In a flow of $G$,
  with values in any abelian group, the value on $e_1$ is the value on $e_2$ or its negative
  \textup{(}conservation over one side of the cut\textup{)}. So a flow of $G$ is nowhere zero, or a target,
  if and only if its restriction is. Let $g'\to g'+\lambda\chi_{C'}$ be a guarded move of $G/e_1$. The
  edges of $C'$ form a cycle of $G$, or a path of $G$ between the two ends of $e_1$; in the second case
  add $e_1$. This gives a cycle $C$ of $G$ with $\chi_C=\chi_{C'}$ on $E(G/e_1)$. In the second case the
  path crosses the cut and does not use $e_1$, so $C'$ contains $e_2$. Let $g$ be the flow of $G$ with
  restriction $g'$. Then $g+\lambda\chi_C$ is the flow of $G$ with restriction $g'+\lambda\chi_{C'}$, and
  $g\to g+\lambda\chi_C$ is a guarded move of the same kind: the residue that guards is not $0$ on the
  edges of $C'$, and, if $e_1$ is on $C$, also on $e_1$, because its value there is $\pm$ its value on
  $e_2$. So the claim for $G/e_1$ gives the claim for $G$.
\item[\textup{(III)}] \emph{$G$ is loopless and $3$-edge-connected, $n\ge 2$.} Let $m$ be the number of
  edges. Every vertex has degree at least $3$, so $m\ge 3n/2$. By Lemma~\ref{lem:avgcoord}, $f$ is joined
  by guarded $a$-moves to a flow $f'$ such that $\rho_a(f')$ has at most $m/a\le m/9$ zeros. So
  $\supp(\rho_a(f'))$ has at least $(8/9)\,m\ge(4/3)\,n>(4/3)\,n-2$ edges. If $n\ge 3$,
  Lemma~\ref{lem:extraction}~(a) gives a good subgraph $H$ of the loopless multigraph
  $(V(G),\supp(\rho_a(f')))$. If $n=2$, then $m\ge 3$, and the support has at least $8m/9>2$ edges; two of
  them are parallel and form a good subgraph $H$ of the kind (CYC). In both cases $H$ is connected, it has
  at least two vertices, and $\rho_a(f')$ has no zero on $E(H)$.

  Let $G^*=G/H$ be obtained from $G$ by the identification of $V(H)$ to one vertex $v_H$ and the deletion
  of $E(H)$. It has fewer vertices than $G$, and it is connected. It is bridgeless: if an edge $e$ of
  $G^*$ lies on a cycle $O$ of $G$, the edges of $O$ outside $E(H)$ form a closed trail of $G^*$ through
  $e$, and every edge of a closed trail lies on a cycle of the trail. It can have loops. By induction the
  claim holds for $G^*$. The restriction of a flow of $G$ to $E(G^*)$ is a flow of $G^*$ \textup{(}add the
  conservation equations at the vertices of $H$; the edges of $H$ drop out\textup{)}. So the restriction
  of $f'$ is a nowhere-zero flow of $G^*$, and the restriction $h^*$ of $h$ is a target of $G^*$. So there
  are guarded moves of $G^*$ that lead from the restriction of $f'$ through flows
  $g_0,g_1,\dots,g_\nu=h^*$.

  \emph{The cycles.} For a cycle $C^*$ of $G^*$ we fix a cycle $C$ of $G$ with $\chi_C=\chi_{C^*}$ on
  $E(G^*)$ and $E(C)\subseteq E(C^*)\cup E(H)$. If $C^*$ does not pass $v_H$, its edges form a cycle of
  $G$; take it. Otherwise $C^*$ passes $v_H$ once, and its edges form, in $G$, a cycle or a path $P$
  between two different vertices $v_1$, $v_2$ of $H$ whose inner vertices are not in $V(H)$; a loop of
  $G^*$ at $v_H$ is such a path with one edge, because $G$ is loopless. Add a path of $H$ between $v_2$ and
  $v_1$; $H$ is connected. Direct $C$ along $C^*$.

  \emph{The invariant.} We build flows $x_0=f',x_1,\dots,x_\nu$ of $G$, each joined to the one before it by
  guarded moves, such that the restriction of $x_r$ to $E(G^*)$ is $g_r$ and $\rho_a(x_r)$ has no zero on
  $E(H)$. Such a flow is nowhere zero. $x_0=f'$ has these properties. Let $x=x_{r-1}$ be built, and let
  $g_r=g_{r-1}+\lambda\chi_{C^*}$, with the cycle $C$ of $C^*$.

  \emph{A guarded $b$-move of $G^*$} \textup{(}$\lambda$ in $a\Z_k$, $\rho_a(g_{r-1})$ has no zero on
  $C^*$\textup{)}. Then $\rho_a(x)$ has no zero on $E(C)$: not on $E(H)$ by the invariant, and not on
  $E(C^*)$, where $x$ is equal to $g_{r-1}$. So $x\to x+\lambda\chi_C$ is a guarded $b$-move. Put
  $x_r=x+\lambda\chi_C$. It has the residues of $x$ modulo $a$, and its restriction to $E(G^*)$ is $g_r$.

  \emph{A guarded $a$-move of $G^*$} \textup{(}$\lambda$ in $b\Z_k$, $\rho_b(g_{r-1})$ has no zero on
  $C^*$\textup{)}.
  \begin{condlist}{(iii)}
  \item[\textup{(i)}] $\Z_b$ has one-value avoidance. So there is a $\Z_b$-flow $w_b$ of $H$ with
    $w_b(e)\ne-\rho_b(x)(e)$ for every edge $e$ of $H$. Extend it by $0$ to a flow of $G$. By
    Lemma~\ref{a8:lem:guarded}~(a), with $a$ and $b$ exchanged and $E'=E(H)$ \textup{(}$\rho_a(x)$ has no
    zero there\textup{)}, $x$ is joined by guarded $b$-moves to $x'=x+\iota_b(w_b)$. Now $\rho_b(x')$ has
    no zero on $E(H)$; $\rho_a(x')=\rho_a(x)$; and $x'=x$ outside $E(H)$.
  \item[\textup{(ii)}] $\Z_a$ has one-value avoidance. So there is a $\Z_a$-flow $w_a$ of $H$ with
    $w_a(e)\ne-\rho_a(x')(e)-\rho_a(\lambda)\chi_C(e)$ for every edge $e$ of $H$. Extend it by $0$. By
    Lemma~\ref{a8:lem:guarded}~(a) with $E'=E(H)$ \textup{(}$\rho_b(x')$ has no zero there\textup{)}, $x'$
    is joined by guarded $a$-moves to $x''=x'+\iota_a(w_a)$. Now $\rho_b(x'')=\rho_b(x')$, and $x''=x$
    outside $E(H)$. \textup{(}$\rho_a(x'')$ can have zeros on $E(H)$.\textup{)}
  \item[\textup{(iii)}] $\rho_b(x'')$ has no zero on $E(C)$: not on $E(H)$ by (i), and not on $E(C^*)$,
    where $x''$ is equal to $g_{r-1}$. So $x''\to x''+\lambda\chi_C$ is a guarded $a$-move. Put
    $x_r=x''+\lambda\chi_C$. Its restriction to $E(G^*)$ is $g_{r-1}+\lambda\chi_{C^*}=g_r$. On $E(H)$,
    $\rho_a(x_r)=\rho_a(x')+w_a+\rho_a(\lambda)\chi_C$, which has no zero by the choice of $w_a$.
  \end{condlist}

  \emph{The end.} The flow $x_\nu$ is equal to $h$ outside $E(H)$, and $\rho_a(x_\nu)$ has no zero on
  $E(H)$. So $\rho_a(x_\nu)$ has no zero at all, because $\rho_a(h)$ has none. By
  Lemma~\ref{a8:lem:guarded}~(a), with $a$ and $b$ exchanged and $E'=E(G)$, $x_\nu$ is joined by guarded
  $b$-moves to the flow $x'$ with $\rho_b(x')=\rho_b(h)$ and $\rho_a(x')=\rho_a(x_\nu)$
  \textup{(}add $\iota_b$ of the $\Z_b$-flow $\rho_b(h)-\rho_b(x_\nu)$\textup{)}. Now $\rho_b(x')=\rho_b(h)$
  has no zero. By Lemma~\ref{a8:lem:guarded}~(a) with $E'=E(G)$, $x'$ is joined by guarded $a$-moves to
  the flow with the residues $\rho_a(h)$ and $\rho_b(h)$, that is to $h$. Together: $f$ is joined to $f'$,
  to $x_\nu$, and to $h$ by guarded moves.\qedhere
\end{condlist}
\end{proof}

\begin{corollary}[Two admitted factors]\label{cor:enlarged}\label{a8:cor:enlarged}
Call an integer $N\ge 2$ an \emph{admitted factor} if $N=de$ with integers $d\ge 4$ and $e\ge 7$, or if
$N\ge 43$.
\begin{condlist}{(a)}
\item[\textup{(a)}] Let $k=ab$ with coprime admitted factors $a$ and $b$. Then $\Mk(G)$ is connected for
  every finite bridgeless multigraph $G$ \textup{(}loops allowed\textup{)}, and $\Ik(G)$ is connected for
  every finite bridgeless loopless multigraph $G$.
\item[\textup{(b)}] Every multiple of a product of two coprime admitted factors is again such a product.
\item[\textup{(c)}] In particular \textup{(a)} holds for every multiple of $1120=32\cdot 35$, for $k=pq$
  with different primes $p,q\ge 43$, and for $k=p^2q$ with different primes $p\ge 7$ and $q\ge 43$.
\end{condlist}
\end{corollary}

\begin{proof}
(a) An admitted factor is at least $4\cdot 7=28$. So $a\ge 9$ and $b\ge 6$. By Corollary~\ref{cor:Cprime},
$\Z_a$ and $\Z_b$ have one-value avoidance. Theorem~\ref{thm:twocoord} gives the claim.

(b) Let $k=ab$ with coprime admitted factors $a$, $b$, and let $k'$ be a multiple of $k$. For every prime
$p$ that divides $k'/k$, let $p^{v}$ be the largest power of $p$ that divides $k'/k$. Put it to $b$ if $p$
divides $b$, and to $a$ otherwise. This gives $k'=a'b'$, where $a'$ is a multiple of $a$ and $b'$ is a multiple of
$b$. A prime that divides $a'$ divides $a$ or was put to $a$; in both cases it does not divide $b$, and it
was not put to $b$. So $a'$ and $b'$ are coprime. A multiple of an admitted factor is an admitted factor:
a multiple of $de$ is $de'$ with a multiple $e'$ of $e$, so $e'\ge 7$; and a multiple of a number $N\ge 43$
is at least $43$.

(c) $32=4\cdot 8$ and $35=5\cdot 7$ are coprime admitted factors; use (b). A prime $p\ge 43$ is an admitted
factor. For a prime $p\ge 7$, $p^2=p\cdot p$ with $p\ge 4$ and $p\ge 7$ is an admitted factor.
\end{proof}

\begin{remark}[The admitted factors]\label{a8:rem:admitted}
The admitted factors below $43$ are $28$, $32$, $35$, $36$, $40$, $42$. So the admitted factors are the
integers $N\ge 28$ other than $29$, $30$, $31$, $33$, $34$, $37$, $38$, $39$, $41$. The smallest product
of two coprime admitted factors is $1120$. Indeed, let $ab<1120$ with admitted factors $a\le b$. Then
$a^2<1120$ gives $a\le 33$, so $a$ is $28$ or $32$, and $b<1120/28=40$ gives $b$ in
$\{28,32,35,36\}$; of these pairs only $32$, $35$ is coprime, and $32\cdot 35$ is not smaller than
$1120$. Every multiple of
$1120$ is also a multiple of $4$ from $52$ on, so Theorem~\ref{thm:bases} gives it as well. The two
lemmas give one-value avoidance only for the admitted factors; other orders are not treated.
\end{remark}

\begin{remark}[The master theorem for these moduli]\label{a8:rem:master}
Let $a\ge 10$ and $b\ge 4$ be coprime and $k=ab$. The connectivity of $\Mk(G)$ in
Theorem~\ref{thm:twocoord}~(a) then also follows from Theorem~\ref{thm:master}. Put $\Gam=\Z_k$,
$B=a\Z_k$ \textup{(}order $b$\textup{)}, $A=\Z_a$, and $\Sig=\Gam\setminus\{0\}$. Then
$\SigA=A\setminus\{0\}$ and $\SigB=B\setminus\{0\}$, so \RI, \RII{} and \RIII{} hold with walks of one
step. By the Chinese remainder theorem $\Z_k=\Z_a\times\Z_b$; the element $b$ of $\Sig$ generates the
factor $\Z_a\times 0$ and the element $a$ generates $0\times\Z_b$, and
$(|B|-1)/(|\Gam|-1)=(b-1)/(ab-1)<1/9$ because $a\ge 10$. So Lemma~\ref{lem:AVG} gives \AV{} and \AVpp. And
$|A|=a\ge 10$, $|B|=b\ge 4$: Corollary~\ref{cor:i} applies. This is a special case of
Theorem~\ref{thm:G10}, for $\Gam=\Z_k$.

Theorem~\ref{thm:Z} does not give the integer graphs $\Ik(G)$ in this way, because it asks that every
element of $\Sig=\Gam\setminus\{0\}$ is liftable (Definition~\ref{def:liftable}), and this is not shown.
For $k=pq$ a smaller $\Sig$ does not help either. Let $k=pq$ with different primes $p,q\ge 5$. The
elements that Lemma~\ref{lem:liftable} shows to be liftable are $\pm 1$, $\pm 2$, $\pm p$, $\pm q$: in
part~(e), $c=1$ modulo $p$ and modulo $q$ means $c=1$ modulo $k$. With $B=p\Z_k$, the only ones of them in
$B$ are $\pm p$. The map
$jp\mapsto j$ identifies $B$ with $\Z_q$ and $\pm p$ with the steps $\pm 1$, and $\Z_q$ without the two
elements $1$, $3$ is not connected by these steps. So \RII{} fails; the same holds for $B=q\Z_k$. The
guarded moves do not need liftable steps: Lemma~\ref{a8:lem:guarded}~(b) lifts every guarded move,
whatever its step.
\end{remark}

\section{Every multiple of four from 52 on; the moduli by their number of prime factors}\label{a9:sec}

This section collects the integer moduli. Theorem~\ref{thm:bases} gives $k=40$, $k=48$ and every multiple
of $4$ from $52$ on. Theorem~\ref{thm:omega4} gives every $k$ with at least four prime factors that is not a
prime power, except $24$, $36$ and $54$. Proposition~\ref{prop:omega3} and Corollary~\ref{a9:cor:table} say
exactly which $k$ these results reach \textup{(}Definition~\ref{a9:def:covered}\textup{)}, by the number
of prime factors.
Corollary~\ref{cor:density}: the moduli $k$ for which $\Mk(G)$ and $\Ik(G)$ are connected for every finite
bridgeless loopless multigraph $G$ have natural density one.

$\Omega(k)$ is the number of prime factors of $k$ counted with multiplicity, $\omega(k)$ the number of
different prime factors, and $\tau(a)$ the number of positive divisors of $a$. For a set $D$ of non-zero
elements of $\Z_a$ with $D=-D$, the \emph{graph on $\Z_a$ with the step set $D$} has the vertex set $\Z_a$;
two vertices $x$, $y$ are adjacent if $y-x$ is in $D$. The \emph{sign class} of an element $x$ is
$\{x,-x\}$. For a split $k=ab$, $D$ always denotes the step set of Criterion~\ref{crit:F10}: the non-zero
residues modulo $a$ of $\pm 1$, $\pm 2$ and $\pm q$, for all divisors $q$ of $k$ with $1\le q<k$.

\subsection*{How Criterion~\ref{crit:F10} is used}\label{a9:f10-sec}

Most cases below are uses of Criterion~\ref{crit:F10}, which is Theorem~\ref{thm:Z} together with
Corollary~\ref{cor:i}. For every use we name the split $k=ab$ (with $k$ not a prime power, $a\ge 10$ and a
composite $b\ge 4$) and the reason why the deletion condition holds. The other data of the proof do not
depend on the case. We list them once, so that each hypothesis of Theorem~\ref{thm:master} can be
checked.
\begin{condlist}{(D6)}
\item[\textup{(D1)}] $\Gam=\Z_k$, $B=a\Z_k$ \textup{(}order $b$\textup{)}, $A=\Z_a$. $\Sig$ is the set of
  the elements $\pm 1$, $\pm 2$, $\pm q$ of $\Z_k$, for the divisors $q$ of $k$ with $1\le q<k$. They are
  liftable by Lemma~\ref{lem:liftable}~(b), (c), (d).
\item[\textup{(D2)}] $\SigA=D$, and \RI{} is the deletion condition: the graph on $\Z_a$ with the step set
  $D$ stays connected after the deletion of at most $6$ elements.
\item[\textup{(D3)}] Let $d$ be the least prime factor of $b$; so $1<d<b$. The divisors $a$ and $ad$ of
  $k$ give $\pm a$, $\pm ad$ in $\SigB$; under $j\mapsto aj$ these are the steps $\pm 1$, $\pm d$ of
  $\Z_b$, and \RII{} is Lemma~\ref{lem:Zb}.
\item[\textup{(D4)}] \RIII: two non-zero elements of $\Z_k$ are joined by steps $1$ or $-1$ without passing
  $0$.
\item[\textup{(D5)}] \AV: let $p$ be a prime factor of $k$, $k_1$ the largest power of $p$ that divides
  $k$, and $k_2=k/k_1$. Both are divisors of $k$ with $1<k_1,k_2<k$, because $k$ is not a prime power. By
  the Chinese remainder theorem $\Z_k=\Z_{k_1}\times\Z_{k_2}$; the element $k_2$ of $\Sig$ generates the
  factor $\Z_{k_1}\times 0$, and $k_1$ generates $0\times\Z_{k_2}$. And $(|B|-1)/(|\Gam|-1)=(b-1)/(ab-1)<1/9$, because $a\ge 10$. So
  Lemma~\ref{lem:AVG} gives \AV{} and \AVpp.
\item[\textup{(D6)}] The counts: $|A|=a\ge 10$ and $|B|=b\ge 4$. So \Czero{} holds, and every frame is
  counted: the left sides of \Cone, \Ctwo, \Cthree, \Cfour{} are at most $9$, $9$, $8$, $3$
  (Remark~\ref{rem:counts}). This is Corollary~\ref{cor:i}, and Theorem~\ref{thm:Z} gives the
  connectivity of $\Mk(G)$ and $\Ik(G)$.
\end{condlist}
Criterion~\ref{crit:F10} says that the deletion condition holds if $D$ has at least $9$ elements, and, if
$a$ is a prime, if $D$ has at least $7$ elements. If $D$ has at most $6$ elements, the deletion condition
fails: delete the elements of $D$, the neighbours of $0$; then $0$ has no neighbour, and other vertices
remain, because $a\ge 10$.

\begin{lemma}[Many divisors]\label{a9:lem:divisors}
Let $k$ be not a prime power, and $k=ab$ with $a\ge 10$ and a composite number $b\ge 4$. If $\tau(a)\ge 6$,
or if $a$ is odd and $\tau(a)\ge 5$, then $D$ has at least $9$ elements. So, by Criterion~\ref{crit:F10},
$\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless multigraph $G$.
\end{lemma}

\begin{proof}
Every divisor $q$ of $a$ with $1\le q<a$ is a divisor of $k$ with $q<k$, so the residues $\pm q$ modulo $a$
are in $D$. The residue of $q$ is $q$ itself, not $0$, and different $q$ give different residues. Let
$q\equiv-q'$ modulo $a$ for two such divisors. Then $q+q'=a$, because $2\le q+q'\le 2a-2$. So $q$ divides
$a-q=q'$ and $q'$ divides $q$, hence $q=q'=a/2$. Therefore the residues $\pm q$ form a set $R_0$ with
$2\,(\tau(a)-1)$ elements if $a$ is odd, and with $2\,(\tau(a)-1)-1$ elements if $a$ is even \textup{(}only $a/2$
is its own negative\textup{)}. If $\tau(a)\ge 6$, then $|R_0|\ge 9$.

Let $a$ be odd and $\tau(a)\ge 5$; so $|R_0|\ge 8$. The residues $2$ and $-2$ are in $D$. They are different
and not $0$, because $a$ is odd and $a\ge 10$. They are not in $R_0$: $2$ is not a divisor of the odd number
$a$; and $2\equiv-q$ with a divisor $q<a$ gives $q=a-2$, so $q$ divides $2$, and $a=q+2$ is $3$ or $4$,
which is not the case. As $R_0=-R_0$, also $-2$ is not in $R_0$. So $|D|\ge 10$.
\end{proof}

\subsection*{Every multiple of four from 52 on}\label{a9:bases-sec}

\begin{theorem}[The bases]\label{thm:bases}\label{a9:thm:bases}
Let $k=40$, or $k=48$, or let $k$ be a multiple of $4$ with $k\ge 52$. Then $\Mk(G)$ and $\Ik(G)$ are
connected for every finite bridgeless loopless multigraph $G$. The cases and the theorems that give them:
\begin{condlist}{(B6)}
\item[\textup{(B1)}] $k=40$: Theorem~\ref{thm:k40}, that is Theorem~\ref{thm:Z} with
  Corollary~\ref{cor:i}, $a=10$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm 2,\allowbreak\pm 4,\allowbreak\pm 5,\allowbreak\pm 8,\allowbreak\pm 10,\allowbreak 20\}$.
\item[\textup{(B2)}] $k=48$: Theorem~\ref{thm:k48}, that is Theorem~\ref{thm:Z} with
  Corollary~\ref{cor:i}, $a=12$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm 2,\allowbreak\pm 3,\allowbreak\pm 4,\allowbreak\pm 6,\allowbreak\pm 8,\allowbreak\pm 12,\allowbreak\pm 16,\allowbreak 24\}$.
\item[\textup{(B3)}] $k=4p$ with a prime $p\ge 13$: the theorem of the double step
  \textup{(}Theorem~\ref{thm:4p}\textup{)}, that is Theorem~\ref{thm:Z} with
  Theorem~\ref{thm:masterframe}, $a=p$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm(1+2p),\allowbreak\pm 2,\allowbreak\pm 4,\allowbreak\pm p,\allowbreak 2p\}$.
\item[\textup{(B4)}] $k=2^N$ with $N\ge 6$: the theorem of the prime powers
  \textup{(}Theorem~\ref{thm:pp}\textup{)}, that is Theorem~\ref{thm:Z} with Corollary~\ref{cor:i},
  $a=2^{N-2}$, $b=4$, $\Sig=\{\pm 2^j : 0\le j\le N-1\}$, and \AVpp{} by the flattening of valuations.
\item[\textup{(B5)}] $k$ a multiple of $8$, $k\ge 56$, $k$ not a power of $2$: Criterion~\ref{crit:F10}
  with $a=k/4$, $b=4$ \textup{(}the nine residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $a/2$\textup{)}.
\item[\textup{(B6)}] $k=4m$ with $m$ odd and composite \textup{(}so $m\ge 15$\textup{)}:
  Criterion~\ref{crit:F10} with $a=m$, $b=4$ \textup{(}the ten residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm d_0$,
  $\pm 2d_0$, $d_0$ the least prime factor of $m$\textup{)}.
\end{condlist}
Every multiple of $4$ from $52$ on is in one of the cases \textup{(B3)--(B6)}.
\end{theorem}

\begin{proof}
(B1) to (B4) are the theorems named there, with their proofs in their sections.

(B5) Let $k$ be a multiple of $8$ with $k\ge 56$ that is not a power of $2$. It is not a prime power: it is
even and has an odd prime factor. Use Criterion~\ref{crit:F10} with $a=k/4$ and $b=4$ \textup{(}composite;
in \textup{(D3)} $d=2$; in \textup{(D5)} the prime $2$\textup{)}. Here $a$ is even, $a\ge 14$, and $a\ne 16$,
because $k\ne 64$. The numbers $4$, $8$ and $a/2=k/8$ are divisors of $k$ smaller than $k$. So the nine
residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $a/2$ modulo $a$ are in $D$. They are different and not $0$.
Indeed, $0<a/2<a$ and $8<a$. The difference of two of the eight elements $\pm 1$, $\pm 2$, $\pm 4$, $\pm 8$
is, up to its sign, one of $1$, $2$, $3$, $4$, $5$, $6$, $7$, $8$, $9$, $10$, $12$, $16$; the number $a$
divides none of them, because $a\ge 14$ and $a\ne 16$. And $a/2\equiv x$ modulo $a$, with $x$ one of the
eight, gives $a-2x=2ja$ for an integer $j$, so $a$ divides $2x$; with $2\le|2x|\le 16$ and $a\ge 14$ this
means $a=16$, which is excluded. So $|D|\ge 9$, and Criterion~\ref{crit:F10} applies.

(B6) Let $k=4m$ with $m$ odd and composite, and $k\ge 52$. Then $m\ge 13$, and so $m\ge 15$, because $13$
is a prime. $k$ is not a prime power. Use Criterion~\ref{crit:F10} with $a=m$ and $b=4$ \textup{(}in
\textup{(D3)} $d=2$; in \textup{(D5)} the prime $2$, $\Z_k=\Z_4\times\Z_m$\textup{)}. Let $d_0$ be the least prime
factor of $m$; it is odd, $d_0\ge 3$, and $d_0^2\le m$. The numbers $4$, $d_0$ and $2d_0$ are divisors of
$k=4m$ smaller than $k$. The five integers $1$, $2$, $4$, $d_0$, $2d_0$ are different, because $d_0$ is odd
and at least $3$, and $2d_0\ge 6$. They are smaller than $m/2$: $4<15/2\le m/2$; if $m=15$, then $2d_0=6<m/2$;
if $m>15$, then $m\ge 21$ and $2d_0\le 2\sqrt{m}<m/2$. For two integers $x$, $y$ with $0<x,y<m/2$, the
residues of $x$ and $-y$ modulo $m$ are different, because $0<x+y<m$; and those of $x$ and $y$ are different
if $x\ne y$. So the ten residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm d_0$, $\pm 2d_0$ are different and not $0$:
$|D|\ge 10$, and Criterion~\ref{crit:F10} applies.

\emph{The last sentence.} Let $k=4m\ge 52$, so $m\ge 13$. If $m$ is odd and a prime, then $k=4p$ with
$p=m\ge 13$: case (B3). If $m$ is odd and composite: case (B6). If $m$ is even, then $8$ divides $k$ and
$k\ge 56$; if $k$ is a power of $2$, then $k=2^N$ with $2^N\ge 64$, so $N\ge 6$: case (B4); otherwise
case (B5).
\end{proof}

Criterion~\ref{crit:F10} also gives, in the same way as (B5) and (B6), every $k=2^e m$ with $e\ge 2$ and an
odd composite $m\ge 15$ \textup{(}$a=m$, $b=2^e$\textup{)}; all these $k$ are already in (B5) or (B6).

\subsection*{Twice a prime cube}\label{a9:2p3-sec}

\begin{lemma}[The steps $\pm 1$, $\pm 2$, $\pm p$, $\pm 2p$ in $\Z_{p^2}$]\label{lem:local}\label{a9:lem:local}
Let $p\ge 5$ be an integer. The graph on $\Z_{p^2}$ with the step set
$\{\pm 1,\pm 2,\pm p,\pm 2p\}$ stays connected after the deletion of at most $6$ elements.
\end{lemma}

\begin{proof}
Let $X$ be the set of the deleted elements, $|X|\le 6$. The \emph{rows} are the $p$ residue classes modulo
$p$; each row has $p$ elements. For a row $i$ let $d_i$ be the number of its elements in $X$.

\emph{A row with at most $3$ deleted elements stays connected.} Order the elements of a row as
$x,x+p,x+2p,\dots,x+(p-1)p$ in a cycle. The steps $\pm p$, $\pm 2p$ join two elements at distance $1$ or $2$
along this cycle. Between two consecutive remaining elements \textup{(}along the cycle\textup{)} lie the
deleted elements of a gap. If at most one gap has $2$ or more elements, the remaining elements are joined
along the cycle, around the one long gap. Two gaps with $2$ or more elements need at least $4$ deleted
elements. Every such row keeps at least $p-3\ge 2$ elements. \textup{(}For $p=5$ the row is a complete
graph.\textup{)}

Call a row \emph{good} if $d_i\le 3$. At most one row is not good, because two such rows need at least $8$
deleted elements. The step $+1$ maps the row $i$ onto the row $i+1$ \textup{(}modulo $p$\textup{)}, one to
one; this is a set of $p$ disjoint edges between the two rows, also from the row $p-1$ to the row $0$. A
deleted element meets at most one of these edges.

\emph{Case 1: one row $i_0$ is not good.} Then $d_{i_0}\ge 4$, and the other rows together contain at most
$2$ deleted elements. The good rows form a path in the cycle of the rows $0,1,\dots,p-1$ \textup{(}the cycle
without the row $i_0$\textup{)}. Two consecutive good rows are joined by an edge between two remaining
elements, because $2<p$. Each good row is connected. So all remaining elements of the good rows lie in one
component. A remaining element $x$ of the row $i_0$ has the four different neighbours $x+1$, $x-1$, $x+2$,
$x-2$; they lie in other rows, because $p\ge 5$ does not divide $1$ or $2$. At most $2$ of them are deleted.
So $x$ lies in the same component.

\emph{Case 2: all rows are good.} Then every row is connected and has remaining elements. Say that the link
between the rows $i$ and $i+1$ \emph{fails} if none of the $p$ edges between them has two remaining ends.
Then $d_i+d_{i+1}\ge p\ge 5$. Two failed links without a common row need at least $10$ deleted elements.
Two failed links with the common row $i$ need $d_{i-1}+d_i+d_{i+1}\ge 2p-d_i\ge 10-3=7$ deleted elements.
So at most one link fails. A cycle without one edge is connected. So all remaining elements lie in one
component.
\end{proof}

\begin{proposition}[$k=2p^3$]\label{prop:2p3}\label{a9:prop:2p3}
Let $p\ge 5$ be a prime and $k=2p^3$. Then $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless
loopless multigraph $G$.
\end{proposition}

\begin{proof}
Use Criterion~\ref{crit:F10} with $a=p^2\ge 25$ and $b=2p$ \textup{(}composite, $b\ge 10$; in
\textup{(D3)} $d=2$; in \textup{(D5)} the prime $2$, $\Z_k=\Z_2\times\Z_{p^3}$, with the generators $p^3$ and
$2$\textup{)}. $k$ is not a prime power. The divisors $q$ of $k$ with $q<k$ are $1$, $2$, $p$, $2p$, $p^2$,
$2p^2$, $p^3$; the last three are $0$ modulo $p^2$. So $D=\{\pm 1,\pm 2,\pm p,\pm 2p\}$ modulo $p^2$, and
Lemma~\ref{lem:local} is the deletion condition.
\end{proof}

\subsection*{At least four prime factors}\label{a9:omega4-sec}

\begin{theorem}[Four prime factors]\label{thm:omega4}\label{a9:thm:omega4}
Let $k$ be not a prime power, $\Omega(k)\ge 4$, and $k\notin\{24,36,54\}$. Then $\Mk(G)$ and $\Ik(G)$ are
connected for every finite bridgeless loopless multigraph $G$.
\end{theorem}

\begin{proof}
In every case below we give a split $k=ab$ for Criterion~\ref{crit:F10} with $a\ge 10$ and a composite
$b\ge 4$, and we show $|D|\ge 9$; or we name another theorem. The data \textup{(D1)}--\textup{(D6)} are
those of the subsection `How Criterion~\ref{crit:F10} is used'.

\smallskip
\emph{Step 1: $\Omega(k)\ge 5$.} Write $k$ as a product of $\Omega(k)$ primes, the \emph{entries}; not all
entries are equal. If $k=48$, use Theorem~\ref{thm:bases}~(B2). Otherwise we put two entries into $b$ and
the others into $a$; then $b$ is a product of two primes, so $b\ge 4$ and $b$ is composite. We use one fact:
if $a$ has two different prime factors and $\Omega(a)\ge 3$, then $\tau(a)\ge 6$. \textup{(}If
$a=y^ey'^f\cdots$ with different primes $y$, $y'$, then $\tau(a)\ge(e+1)(f+1)$; with exactly two different primes
$e+f\ge 3$ gives $(e+1)(f+1)\ge 6$; with three or more different primes $\tau(a)\ge 8$.\textup{)}
\begin{condlist}{(1c)}
\item[\textup{(1a)}] $\Omega(k)\ge 6$. Choose two different primes $y$, $y'$ among the entries. Put $y$,
  $y'$ and $\Omega(k)-4\ge 2$ further entries into $a$, and the two remaining entries into $b$. Then $a$ has two
  different prime factors, $\Omega(a)\ge 4$, and $a\ge 2\cdot 3\cdot 2\cdot 2=24$.
\item[\textup{(1b)}] $\Omega(k)=5$, and some entry $y$ is at least $5$. Choose an entry $y'\ne y$ and a
  third entry $y''$. Put $a=yy'y''$, and the two remaining entries into $b$. Then $a$ has two different prime
  factors, $\Omega(a)=3$, and $a\ge 5\cdot 2\cdot 2=20$.
\item[\textup{(1c)}] $\Omega(k)=5$, and all entries are $2$ or $3$. Then $k$ is $2^4\cdot 3=48$,
  $2^3\cdot 3^2=72$, $2^2\cdot 3^3=108$ or $2\cdot 3^4=162$. For $72$, $108$, $162$ put $a=18$ and
  $b=4$, $6$, $9$; $\tau(18)=6$.
\end{condlist}
In all three cases $\tau(a)\ge 6$ and $a\ge 18$, and Lemma~\ref{a9:lem:divisors} applies.

\smallskip
\emph{Step 2: $\Omega(k)=4$.} There are four types; $p$, $q$, $r$, $u$, $v$, $w$, $z$ are primes.

\emph{Type $p^3q$, $p\ne q$.} If $p=2$, then $k=8q$: $q=3$ gives $24$, excluded; $q=5$ gives $40$, which is
Theorem~\ref{thm:bases}~(B1); $q\ge 7$ gives a multiple of $4$ with $k\ge 56$, which is
Theorem~\ref{thm:bases}. If $q=2$, then $k=2p^3$: $p=3$ gives $54$, excluded; $p\ge 5$ is
Proposition~\ref{prop:2p3}. Now let $p$ and $q$ be odd.

If $p\not\equiv\pm 1$ modulo $q$, put $a=pq\ge 15$ and $b=p^2\ge 9$. The six residues $\pm 1$, $\pm 2$,
$\pm q$ modulo $pq$ are in $D$ \textup{(}$q$ divides $k$\textup{)}. They are different: $1$, $2$, $q$ are
different and smaller than $pq/2$. None of them is a multiple of $p$. The four residues $\pm p$, $\pm p^2$
are in $D$; they are non-zero multiples of $p$, because $q$ does not divide $p$ or $p^2$. They are
different: $p\equiv-p$ or $p^2\equiv-p^2$ modulo $pq$ would mean that $q$ divides $2$ or $2p$, and
$p\equiv\pm p^2$ modulo $pq$ means that $q$ divides $1\mp p$, that is $p\equiv\pm 1$ modulo $q$. So
$|D|\ge 10$.

If $p\equiv\pm 1$ modulo $q$, then $p>q$: for $p<q$ it would mean $p=1$ or $p=q-1$, and $q-1$ is even.
Also $q\ne p-1$, because $p-1$ is even; so $q\le p-2$. Put $a=p^2\ge 25$ and $b=pq\ge 15$. The
six residues $\pm 1$, $\pm 2$, $\pm q$ modulo $p^2$ are different \textup{(}$1$, $2$, $q$ are different and
smaller than $p^2/2$\textup{)} and not multiples of $p$. The four residues $\pm p$, $\pm pq$ are in $D$. They
are the residues $p\cdot x$ with $x$ in $\{1,-1,q,-q\}$, and these four values of $x$ are different modulo
$p$, because $3\le q\le p-2$ and $p$ is odd. So the four residues are different non-zero multiples of $p$,
and $|D|\ge 10$.

\emph{Type $p^2q^2$, $p<q$.} If $p=2$ and $q=3$, then $k=36$, excluded. If $p=2$ and $q\ge 5$, then $k$ is a
multiple of $4$ with $k\ge 100$: Theorem~\ref{thm:bases}. Now let $p$ and $q$ be odd. Put $a=b=pq\ge 15$.
As above, $\pm 1$, $\pm 2$, $\pm q$ are six different residues modulo $pq$, none a multiple of $p$. The four
residues $\pm p$, $\pm p^2$ are different non-zero multiples of $p$, because $p\not\equiv\pm 1$ modulo $q$:
$3\le p\le q-2$. So $|D|\ge 10$.

\emph{Type $p^2qr$, $p$, $q$, $r$ different.} If $p=2$, then $k=4qr\ge 60$: Theorem~\ref{thm:bases}. If one
of $q$, $r$ is $2$, say $r=2$, then $k=2p^2q$ with different odd primes $p$, $q$; put $a=pq\ge 15$ and
$b=2p\ge 6$. The residues $\pm 1$, $\pm 2$ modulo $pq$ are four different units. The residues $\pm p$,
$\pm 2p$ are non-zero multiples of $p$, and they are four different residues unless $q=3$, when they are
two; in the same way $\pm q$, $\pm 2q$ give four residues, or two if $p=3$. Multiples of $p$ and multiples
of $q$ have only $0$ in common, and units are neither. At most one of $p$, $q$ is $3$. So $|D|\ge 4+2+4=10$.

Now let $p$, $q$, $r$ be odd. If $p\not\equiv\pm 1$ modulo $qr$, put $a=qr\ge 15$ and $b=p^2\ge 9$. The
eight residues $\pm 1$, $\pm 2$, $\pm q$, $\pm r$ are different: the first four are units, the others are
non-zero multiples of $q$ or of $r$, and $qr$ is odd. The residue of $p$ is a unit, so it is not $\pm q$ or
$\pm r$. If $p\not\equiv\pm 2$ modulo $qr$, then $\pm p$ are two new residues. If $p\equiv\pm 2$, then
$p^2\equiv 4$, and $\pm 4$ are two new residues: $4$ is a unit, and $4\not\equiv\pm 1,\pm 2,-4$ modulo
$qr\ge 15$. So $|D|\ge 10$. If $p\equiv\pm 1$ modulo $qr$, then $p\ge qr-1>q,r$. Put $a=pq\ge 15$ and
$b=pr\ge 15$. The eight residues $\pm 1$, $\pm 2$, $\pm p$, $\pm q$ modulo $pq$ are different. The residues
$\pm r$ are two more: $r$ is a unit modulo $pq$, so not $\pm p$, $\pm q$; and $3\le r<p$ gives
$r\not\equiv\pm 1,\pm 2$ \textup{(}$pq-2>p$\textup{)}. So $|D|\ge 10$.

\emph{Type $uvwz$, $u<v<w<z$.} Put $a=wz\ge 35$ and $b=uv\ge 6$. The eight residues $\pm 1$, $\pm 2$,
$\pm w$, $\pm z$ modulo $wz$ are different: $wz$ is odd, the first four are units, and $\pm w$, $\pm z$ are
non-zero multiples of $w$ or of $z$. The divisor $b$ of $k$ is a unit modulo $a$, so it is not $\pm w$,
$\pm z$. We have $w\ge u+2$ and $z\ge v+2$, so $a-b\ge(u+2)(v+2)-uv=2u+2v+4>2$; with $6\le b<a$ this gives
$b\not\equiv\pm 1,\pm 2$ modulo $a$. And $b\not\equiv-b$, because $a$ is odd and $0<b<a$. So $\pm b$ are two
new residues, and $|D|\ge 10$.

In every case of Step~2 with a split, $a\ge 15$ and $b\ge 6$ is composite; $|D|\ge 10\ge 9$, and
Criterion~\ref{crit:F10} applies. The four types are all the non-prime-powers with $\Omega(k)=4$.
\end{proof}

\subsection*{The moduli by their number of prime factors}\label{a9:table-sec}

\begin{definition}[Covered]\label{a9:def:covered}
An integer $k\ge 2$ is \emph{covered} if one of the following four results applies to it:
\begin{condlist}{(4)}
\item[\textup{(1)}] Theorem~\ref{thm:bases}: $k=40$, $k=48$, or $k$ is a multiple of $4$ with $k\ge 52$;
\item[\textup{(2)}] Theorem~\ref{thm:pp}: $k=p^N$ with a prime $p$ and $N\ge 6$;
\item[\textup{(3)}] Corollary~\ref{cor:enlarged}~(a): $k$ is the product of two coprime admitted factors;
\item[\textup{(4)}] Criterion~\ref{crit:F10}: $k$ is not a prime power, and some split $k=ab$ with $a\ge
  10$ and a composite $b\ge 4$ has the deletion condition.
\end{condlist}
\end{definition}

For every covered $k$, $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless multigraph
$G$. The proofs of Theorem~\ref{thm:omega4}, Lemma~\ref{a9:lem:divisors} and Proposition~\ref{prop:2p3} use
only (1) and (4); so every $k$ that they give is covered.

\begin{proposition}[Three prime factors]\label{prop:omega3}\label{a9:prop:omega3}
Let $p$, $q$, $r$ be primes.
\begin{condlist}{(iii)}
\item[\textup{(i)}] Let $p\ne q$. Then $k=p^2q$ is covered if and only if
  \begin{condlist}{($\gamma$)}
  \item[$(\alpha)$] $p=2$ and $q\ge 13$; or
  \item[$(\beta)$] $p\ge 7$ and $q\ge 43$; or
  \item[$(\gamma)$] $q\ge 11$, and none of $p$, $p^2$ is congruent to $1$, $-1$, $2$ or $-2$ modulo $q$.
  \end{condlist}
\item[\textup{(ii)}] Let $p<q<r$ be odd. Then $k=pqr$ is covered, except $k=105=3\cdot 5\cdot 7$, which is
  not covered.
\item[\textup{(iii)}] Let $3\le p<q$ be odd. Then $k=2pq$ is covered, except the ten values
  $30$, $42$, $70$, $110$, $182$, $286$, $506$, $646$, $1406$, $1798$, which are not covered.
\end{condlist}
In particular: $4q$ is covered exactly for the primes $q\ge 13$; $9q$ exactly for the primes $q\ge 13$;
$25q$ exactly for the primes $q\ge 11$ other than $13$ and $23$; no $p^2q$ with $q$ in $\{2,3,5,7\}$ is
covered; and among the products of three different primes exactly $30$, $42$, $70$, $105$, $110$, $182$,
$286$, $506$, $646$, $1406$, $1798$ are not covered.
\end{proposition}

\begin{proof}
Let $\Omega(k)=3$ and let $k$ not be a prime power. We first see which of the four results can apply.
(1) needs $4\mid k$, so $k=4q$ with an odd prime $q$; and $4q$ is not $40$ or $48$; so (1) applies exactly
to $k=4q$ with $q\ge 13$. (2) does not apply. For (3), the coprime splits of $k$ come from its prime powers.
A prime is an admitted factor if and only if it is at least $43$, because a number $de$ with $d,e\ge 2$ is
not a prime. For (4), $b$ is composite, so $\Omega(b)\ge 2$ and $\Omega(a)\le 1$; with $a\ge 10$, $a$ is a
prime, $a\ge 11$, and $\Omega(b)=2$. A divisor $q'$ of $k$ that is a multiple of $a$ gives the residue $0$.
So $D$ is the set of the residues of $\pm 1$, $\pm 2$ and $\pm q'$ for the divisors $q'$ of $k$ that are not
multiples of $a$. As $a$ is an odd prime, $D$ is a union of sign classes with two elements each. If $D$ has
at least four sign classes, then $|D|\ge 8\ge 7$ and the deletion condition holds by
Criterion~\ref{crit:F10}; if it has at most three, then $|D|\le 6$, and the deletion condition fails
\textup{(}the paragraph before Lemma~\ref{a9:lem:divisors}\textup{)}.

(i) $k=p^2q$. (1) is exactly $(\alpha)$. (3): the only coprime split is $p^2$ and $q$. The prime $q$ is
admitted exactly if $q\ge 43$. The number $p^2$ is admitted exactly if $p\ge 7$: $4$, $9$, $25$ are smaller
than $28$, and for $p\ge 7$, $p^2=p\cdot p$ with $p\ge 4$ and $p\ge 7$. So (3) is exactly $(\beta)$. (4):
$a=p$ or $a=q$. For $a=p$ the divisors that are not multiples of $p$ are $1$ and $q$, so $D$ has at most the
three sign classes of $1$, $2$, $q$: no. For $a=q\ge 11$ they are $1$, $p$, $p^2$, so
$D=\{\pm 1,\pm 2,\pm p,\pm p^2\}$ modulo $q$; all are non-zero, because $q\ge 11$ and $q\ne p$. The sign
classes of $1$ and $2$ are different, because $q\ge 5$. The class of $p^2$ is that of $p$ exactly if
$p\equiv\pm 1$, since $p$ is invertible modulo $q$. So there are four classes exactly if neither $p$ nor
$p^2$ is $\pm 1$ or $\pm 2$ modulo $q$, that is $(\gamma)$.

The readings. For $p=2$: $(\beta)$ fails, and $(\gamma)$ fails because $p=2$. For $p=3$, $(\alpha)$ and
$(\beta)$ fail; for $q\ge 11$, $3$ is not $\pm 1$, $\pm 2$, and $9$ is $\pm 1$ or $\pm 2$ exactly if $q$
divides $8$, $10$, $7$ or $11$, that is $q=11$. For $p=5$: $5$ is not $\pm 1$, $\pm 2$ modulo $q\ge 11$, and
$25$ is exactly if $q$ divides $24$, $26$, $23$ or $27$, that is $q=13$ or $q=23$. For $q\le 7$ none of
$(\alpha)$, $(\beta)$, $(\gamma)$ holds.

(ii) $k=pqr$ with odd $p<q<r$. (1) does not apply. If $r<11$, then $k=3\cdot 5\cdot 7=105$: (4) needs a
prime $a\ge 11$, and the nontrivial coprime splits for (3) are $3\cdot 35$, $5\cdot 21$ and $7\cdot 15$;
each has a factor smaller than $28$, so Corollary~\ref{cor:enlarged}\textup{(a)} does not apply.
Thus $105$ is not covered. Let $r\ge 11$, and take $a=r$, $b=pq$. The divisors that are not multiples of
$r$ are $1$, $p$, $q$, $pq$. The classes of $1$, $2$, $p$, $q$ modulo $r$ are different unless $q=r-2$: $p$
and $q$ are odd and smaller than $r$, so neither is $\equiv 1$ or $\equiv 2$, neither is $r-1$, $p=r-2$ is
impossible because $p<q<r$ and $q$ is odd, and $p\equiv-q$ would mean $p+q=r$, but $p+q$ is even. So if
$q\ne r-2$, there are four classes. Let $q=r-2$. Then $pq\equiv-2p$, and its class is new unless
$2p\equiv\pm 1$: $2p\equiv\pm 2$ would give $p\equiv\pm 1$, and $2p\equiv\pm p$ would give $r\mid p$ or
$r\mid 3$. As $2p<2r$, $2p\equiv\pm 1$ means $r=2p-1$ or $r=2p+1$. If $r=2p+1$, then $q=2p-1$. One of
the three primes $p$, $2p-1$, $2p+1$ is divisible by $3$, so it is $3$; as $2p-1$ and $2p+1$ are larger
than $3$, $p=3$, and $r=7<11$, which is not the case. If $r=2p-1$, then $q=2p-3$, and $p\ge 7$
\textup{(}$p=3$ gives $q=p$, $p=5$ gives $r=9$\textup{)}, so $q\ge 11$. Take instead $a=q$ and $b=pr$.
Modulo $q$: $r\equiv 2$ and $pr\equiv 2p\equiv 3$. The classes of $1$, $2$, $3$, $p$ are different, because
$q\ge 11$ and $p\equiv\pm 1,\pm 2,\pm 3$ modulo $q=2p-3$ would give $p\le 6$. So in all cases with $r\ge 11$
there are four classes, and (4) applies.

(iii) $k=2pq$ with odd $3\le p<q$. (1) does not apply, because $4\nmid k$. (3): the coprime splits are $2$
and $pq$, $p$ and $2q$, $q$ and $2p$. The factor $2$ is not admitted. A number $2s$ with an odd prime $s$
is admitted exactly if $2s\ge 43$, because $2s=de$ with $d\ge 4$ and $e\ge 7$ is impossible. So (3)
applies exactly if $p\ge 43$, or $q\ge 43$ and $p\ge 23$; that is, exactly if $p\ge 23$ and $q\ge 43$.
(4): $a$ is $p$ or $q$ \textup{(}$a=2$ is too small\textup{)}. For $a=q\ge 11$, $D=\{\pm 1,\pm 2,\pm p,\pm
2p\}$ modulo $q$. Its four classes are different unless $q=p+2$, $q=2p-1$ or $q=2p+1$: $p\equiv\pm 1$ is
impossible; $p\equiv\pm 2$ only as $p=q-2$; $2p\equiv\pm 1$ only as $q=2p\mp 1$; $2p\equiv\pm 2$ would give
$p\equiv\pm 1$; $2p\equiv\pm p$ would give $q\mid p$ or $q\mid 3$. In these three exceptional forms, also
$a=p$ fails if $p\ge 11$: $D=\{\pm 1,\pm 2,\pm q,\pm 2q\}$ modulo $p$, and $q\equiv 2$ or $q\equiv\pm 1$
modulo $p$, so there are at most three classes. If $q<11$, then $p<11$ too, and (4) needs $a\ge 11$. So (4)
applies exactly if $q\ge 11$ and $q$ is none of $p+2$, $2p-1$, $2p+1$.

So $k$ is not covered exactly if \textup{[}$q<11$, or $q\in\{p+2,2p-1,2p+1\}$\textup{]} and \textup{[}$p<23$
or $q<43$\textup{]}. With $q<11$: $(3,5)$, $(3,7)$, $(5,7)$, that is $30$, $42$, $70$. With $q=p+2\ge 11$
and $q<43$ \textup{(}if $p<23$, then $q<43$ as well\textup{)}: $(11,13)$, $(17,19)$, $(29,31)$, that is
$286$, $646$, $1798$; the pair $(41,43)$ has $q=43$ and $p\ge 23$. With $q=2p-1\ge 11$ and $p\le 19$: $p=7$
and $p=19$ \textup{(}$q=13$, $37$\textup{)}, that is $182$, $1406$; for $p=11$, $13$, $17$ the number $2p-1$
is not a prime. With $q=2p+1\ge 11$ and $p\le 19$: $p=5$ and $p=11$ \textup{(}$q=11$, $23$\textup{)}, that
is $110$, $506$; for $p=7$, $13$, $17$, $19$ the number $2p+1$ is not a prime. For $p\ge 23$ the forms
$q=2p\pm 1$ have $q\ge 45$. These are the ten values.
\end{proof}

\begin{corollary}[The covered moduli]\label{a9:cor:table}
Let $k\ge 2$.
\begin{condlist}{(d)}
\item[\textup{(a)}] A prime power $k=p^e$ is covered if and only if $e\ge 6$. In particular no prime is
  covered.
\item[\textup{(b)}] A product $k=pq$ of two different primes is covered if and only if $p\ge 43$ and
  $q\ge 43$.
\item[\textup{(c)}] For $\Omega(k)=3$, $k$ not a prime power: Proposition~\ref{prop:omega3}.
\item[\textup{(d)}] If $\Omega(k)\ge 4$ and $k$ is not a prime power, then $k$ is covered if and only if
  $k\notin\{24,36,54\}$.
\end{condlist}
\end{corollary}

\begin{proof}
(a) (1) needs $4\mid k$, so $k=2^e$; $2^e$ is not $40$ or $48$, and $2^e\ge 52$ means $e\ge 6$. (2) is
$e\ge 6$. (3) and (4) do not apply to a prime power.

(b) (1) does not apply: $4\nmid pq$. (2) does not apply. (4) needs a composite $b$, so $\Omega(b)\ge 2$
and $a=1$: no. (3): the only coprime split is $p$ and $q$, and a prime is an admitted factor exactly if it is
at least $43$.

(d) Theorem~\ref{thm:omega4} and the sentence after Definition~\ref{a9:def:covered} give every other $k$.
The three values are not covered: (1) does not apply, because $24$ and $36$ are smaller than $40$, and
$4\nmid 54$; (2) does not apply; (3) needs two admitted factors, so $k\ge 28\cdot 28$; (4) needs
$k=ab\ge 40$ with $4\le b\le k/10$, which fails for $24$ and $36$; for $54$ it gives $b=4$ or $b=5$, and neither divides $54$.
\end{proof}

\subsection*{Density one}\label{a9:density-sec}

\begin{corollary}[Density one]\label{cor:density}\label{a9:cor:density}
Let $S^*$ be the set of the integers $k\ge 2$ such that $\Mk(G)$ and $\Ik(G)$ are connected for every
finite bridgeless loopless multigraph $G$. Then $S^*$ has natural density $1$: the number of elements of
$S^*$ that are at most $x$, divided by $x$, tends to $1$ as $x$ tends to infinity.
\end{corollary}

\begin{proof}
If $\omega(k)\ge 5$, then $\Omega(k)\ge 5$, $k$ is not a prime power, and $k\ge 2\cdot 3\cdot 5\cdot
7\cdot 11$; so $k$ is in $S^*$ by Theorem~\ref{thm:omega4}. So it is enough to show that the set $T$ of the
positive integers $n$ with $\omega(n)\le 4$ has density $0$.

Fix $y\ge 2$, and let $P_y$ be the product of the primes $p\le y$. Let $T_y$ be the set of the positive
integers that are divisible by at most $4$ of the primes $p\le y$. Then $T$ is a subset of $T_y$. Whether
$n$ is in $T_y$ depends only on the residue of $n$ modulo $P_y$; so $T_y$ has the density
$\delta_y=|T_y\cap[1,P_y]|/P_y$. Let $n$ be a uniformly random element of $\{1,\dots,P_y\}$. By the Chinese
remainder theorem the events ``$p$ divides $n$'', for the primes $p\le y$, are independent, and the event
for $p$ has the probability $1/p$. Let $X$ be the number of these events that occur. Then its mean is
$\mu_y=\sum_{p\le y}1/p$, and its variance is $\sum_{p\le y}(1/p)(1-1/p)\le\mu_y$. If $\mu_y>4$, Chebyshev's
inequality \textup{(}Theorem~\ref{q:chebyshev}\textup{)} gives
\[
  \delta_y=\Pr[X\le 4]\ \le\ \Pr\bigl[\,|X-\mu_y|\ge\mu_y-4\,\bigr]\ \le\ \frac{\mu_y}{(\mu_y-4)^2}.
\]
The sum of $1/p$ over all primes diverges \textup{(}Euler; Theorem~\ref{q:euler}\textup{)}, so $\mu_y$ tends to infinity, and
$\delta_y$ tends to $0$. For every $y$ the upper density of $T$ is at most $\delta_y$. So $T$ has density
$0$, and $S^*$ has density $1$.
\end{proof}

\begin{remark}[Moduli that are not covered]\label{a9:rem:notcovered}
The moduli that are not covered include the primes, the prime powers
$p^e$ with $e\le 5$, the values $24$, $36$, $54$ and the eleven products of three different primes of
Proposition~\ref{prop:omega3}. For $k\ge 6$ in these cases, the connectivity of $\Ik(G)$ for all graphs is open
\textup{(}Section~\ref{a12:sec}\textup{)}. For example $k=44=4\cdot 11$ is not covered (Proposition~\ref{prop:omega3}~(i): $4q$ is covered
only for $q\ge 13$): it is smaller than $52$ and is not $40$ or $48$; its only split for
Criterion~\ref{crit:F10} is $a=11$, $b=4$, with $D=\{\pm 1,\pm 2,\pm 4\}$ modulo $11$; and $44$ is not the
product of two coprime admitted factors. \textup{(}The modular graph $\Mk(G)$ with $k=44$ is connected by
Theorem~\ref{thm:G10}.\textup{)}
\end{remark}

\section{One graph: larger moduli, few edges, few vertices, short cycles}\label{a10:sec}

Theorem~\ref{thm:bases} gives moduli $k$ for which $\Ik(G)$ and $\Mk(G)$ are connected for \emph{every}
finite bridgeless loopless multigraph $G$: $k=40$, $k=48$ and every multiple of $4$ from $52$ on. We call
them the \emph{bases}. This section fixes one graph $G$ and gives \emph{every} $k$ from a bound on, prime
numbers $k$ included. The bound depends on $G$:
\begin{condlist}{(d)}
\item[\textup{(a)}] on the length of a longest cycle: every $k\ge\max(48,c(G)+4)$, and every $k\ge 40$ if
  every cycle has at most $39$ edges (Corollary~\ref{a10:pergraph});
\item[\textup{(b)}] on the number of edges: every $k\ge 40$ if $G$ has at most $189$ edges
  (Corollary~\ref{a10:C189});
\item[\textup{(c)}] on the number of vertices: every $k\ge 40$ if $G$ has at most $149$ vertices
  (Corollary~\ref{a10:N149});
\item[\textup{(d)}] on short cycles: every $k\ge 40$ if every edge lies on a cycle with at most $8$ edges, or
  if $G$ is connected with diameter at most $3$ (Corollaries~\ref{a10:SC1}, \ref{a10:diam},
  \ref{a10:SC2}).
\end{condlist}
All four go up one level at a time, from $k-1$ to $k$, starting at a base. This section does \emph{not}
prove that $\Ik(G)$ is connected for every bridgeless $G$ and every large $k$.

\subsection*{Setting}

In this section $G$ is a finite bridgeless loopless multigraph, and $k\ge 3$ is an integer, unless something
else is said. The conventions are those of Section~\ref{sec:flows}. In particular $\Ik(G)$ is the graph on
the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ for every edge $e$, and $F$, $F'$ are adjacent if
$F'-F=\lambda\chi_C$ for a cycle $C$ with a direction and an integer $\lambda\ne 0$ (a move).

For a flow $F$ of $\Ik(G)$, $G_F$ is the orientation of $G$ in which $F$ is positive: every edge is
directed so that its value is in $[1,k-1]$. We change the reference orientation freely
(Section~\ref{sec:flows}). In a statement about one flow $F$ the values are read in $G_F$; an edge of $G$
with this direction is an \emph{arc}, and its \emph{value} $F(e)$ is its size $|F(e)|$. An arc is a
\emph{top} if its value is $k-1$, a \emph{$1$-arc} if its value is $1$, and a \emph{middle arc} if its
value is in $[2,k-2]$. For a set $X$ of vertices, $\operatorname{in}(X)$ and $\operatorname{out}(X)$ are the
numbers of arcs of $G_F$ that enter $X$ and that leave $X$; $\operatorname{in}_v(X)$ and
$\operatorname{out}_v(X)$ count only the arcs of value $v$. The sum of the conservation equations over the
vertices of $X$ gives
\[
  \sum_{e\text{ leaves }X}F(e)\;=\;\sum_{e\text{ enters }X}F(e)\qquad\text{(the flow out of $X$ is the flow
  into $X$).}
\]
By Lemma~\ref{lem:cycledec}~(b), applied to $F$ with the reference orientation $G_F$, every arc of $G_F$
lies on a \emph{directed cycle} of $G_F$, that is a cycle that passes all its arcs in their direction.

\emph{Joined} means: in the same component of $\Ik(G)$, for the $k$ of the context. A flow of $\Ik(G)$
\emph{descends} if it is joined to a flow of $\Ik[k-1](G)$. $c(G)$ is the number of edges of a longest
cycle of $G$, and $c(G)=0$ if $G$ has no cycle. For an integer $k_0\ge 2$ put
\[
  \sigma(k_0)=\sum_{\lambda=1}^{k_0-1}\Bigl\lceil\frac{k_0}{\lambda}\Bigr\rceil .
\]
One quoted theorem is used: Hoffman's circulation theorem, Theorem~\ref{q:hoffman}.

\begin{lemma}[One level]\label{a10:level}
Let $G$ be any finite multigraph and $k\ge 3$.
\begin{condlist}{(b)}
\item[\textup{(a)}] The vertices of $\Ik[k-1](G)$ are the flows of $\Ik(G)$ with all sizes at most $k-2$, and
  two of them are adjacent in $\Ik[k-1](G)$ if and only if they are adjacent in $\Ik(G)$.
\item[\textup{(b)}] If $\Ik[k-1](G)$ is connected and every flow of $\Ik(G)$ descends, then $\Ik(G)$ is
  connected.
\end{condlist}
\end{lemma}

\begin{proof}
(a) holds by the definitions: the adjacency is the same rule in both graphs. (b) If $\Ik[k-1](G)$ has no
vertex, then no flow of $\Ik(G)$ descends, so $\Ik(G)$ has no vertex and is connected. Otherwise, by (a),
the connected graph $\Ik[k-1](G)$ lies in one component of $\Ik(G)$, and every flow of $\Ik(G)$ is joined to
it.
\end{proof}

\begin{lemma}[From integers to residues]\label{a10:image}
Let $G$ be any finite multigraph and $k\ge 2$. If $\Ik(G)$ is connected, then $\Mk(G)$ is connected. So
each statement of this section that $\Ik(G)$ is connected gives that $\Mk(G)$ is connected.
\end{lemma}

\begin{proof}
Let $f$, $f'$ be vertices of $\Mk(G)$. By Corollary~\ref{cor:lifting} they have integer lifts $F$, $F'$.
Take a path $F=F_0,F_1,\dots,F_\nu=F'$ in $\Ik(G)$, and let $f_r$ be the reduction of $F_r$ modulo $k$. It
is a nowhere-zero $\Z_k$-flow, because $1\le|F_r(e)|\le k-1$. If $F_r-F_{r-1}=\lambda\chi_C$, then
$f_r-f_{r-1}$ is $\lambda\chi_C$ modulo $k$: either $f_r=f_{r-1}$, or $f_{r-1}$ and $f_r$ are adjacent in
$\Mk(G)$. So $f=f_0$ and $f'=f_\nu$ are joined in $\Mk(G)$.
\end{proof}

\begin{lemma}[Same orientation]\label{a10:sameor}
Let $F$ and $T$ be flows of $\Ik(G)$ with $G_T=G_F$. Then $F$ and $T$ are joined, by moves of the form
$\chi_O$.
\end{lemma}

\begin{proof}
Use the reference orientation $G_F$. By Lemma~\ref{lem:cycledec}~(b),
$T-F=\chi_{O_1}+\dots+\chi_{O_j}$, where every directed cycle $O_r$ passes its edges in the direction of the
sign of $T-F$. So on every edge $e$, every partial sum $F+\chi_{O_1}+\dots+\chi_{O_r}$ has a value between
$F(e)$ and $T(e)$, that is in $[1,k-1]$. All partial sums are in $\Ik(G)$, and two consecutive ones differ
by a move.
\end{proof}

\subsection*{Larger moduli on one graph}

\begin{lemma}[Top-value reduction]\label{lem:top}\label{a10:top}
Let $F$ be a flow of $\Ik(G)$ with a top $e$, and let $C$ be a directed cycle of $G_F$ through $e$. Let
$\lambda$ be an integer with $1\le\lambda\le k-2$ that is not the value of any arc of $C$. Then
$F-\lambda\chi_C$ is a flow of $\Ik(G)$ that is adjacent to $F$ \textup{(}$\chi_C$ is read in $G_F$, so it
is $1$ on the arcs of $C$\textup{)}, and its tops are the tops of $F$ that are not on $C$.
\end{lemma}

\begin{proof}
An arc of $C$ has a value $v$ with $1\le v\le k-1$ and $v\ne\lambda$. Its new value $v-\lambda$ is not $0$,
and $1-\lambda\le v-\lambda\le k-1-\lambda$; so $|v-\lambda|\le\max\{\lambda-1,k-1-\lambda\}\le k-2$. The arcs
outside $C$ keep their values. So $F-\lambda\chi_C$ is in $\Ik(G)$, no arc of $C$ is a top of it, and the
tops outside $C$ do not change. It is adjacent to $F$ because $\lambda\ne 0$.
\end{proof}

\begin{theorem}[Larger moduli on one graph]\label{thm:L}\label{a10:L}
Let $k_0\ge 2$ be an integer with $k_0\ge c(G)+1$ such that $\Ik[k_0](G)$ is connected. Then $\Ik(G)$ and
$\Mk(G)$ are connected for every $k\ge k_0$.
\end{theorem}

\begin{proof}
Induction on $k$; for $k=k_0$ this is the hypothesis and Lemma~\ref{a10:image}. Let $k>k_0$, so $k\ge 3$,
and let $\Ik[k-1](G)$ be connected. A flow of $\Ik(G)$ without a top is in $\Ik[k-1](G)$. Let $F$ be a flow
of $\Ik(G)$ with a top $e$. Take a directed cycle $C$
of $G_F$ through $e$. It has at most $c(G)\le k_0-1\le k-2$ arcs, so at most $k-3$ arcs other than $e$. The
value of $e$ is $k-1$. So at most $k-3$ of the $k-2$ integers $1,\dots,k-2$ are values of arcs of $C$, and
some $\lambda$ in $[1,k-2]$ is not. By Lemma~\ref{a10:top}, $F$ is adjacent to a flow with fewer tops. Repeat
this with the new flow and its own orientation. The number of tops goes down at every step; so $F$ is
joined to a flow without tops, that is a flow of $\Ik[k-1](G)$. So every flow of $\Ik(G)$ descends, and
$\Ik(G)$ is connected by Lemma~\ref{a10:level}~(b). $\Mk(G)$ is connected by Lemma~\ref{a10:image}.
\end{proof}

\begin{corollary}[One graph: the bound by the longest cycle]\label{cor:pergraph}\label{a10:pergraph}
Let $G$ be a finite bridgeless loopless multigraph, and $c=c(G)$. Then $\Ik(G)$ and $\Mk(G)$ are connected
for every $k\ge\max(48,\,c+4)$. If $c\le 39$, they are connected for every $k\ge 40$. Since
$c\le|V(G)|$, this holds in particular for every $k\ge\max(48,\,|V(G)|+4)$.
\end{corollary}

\begin{proof}
Let $k_0$ be the least multiple of $4$ with $k_0\ge\max(48,c+1)$. It is a base, so $\Ik[k_0](G)$ is
connected by Theorem~\ref{thm:bases}, and $k_0\ge c+1$. If $c+1\le 48$, then $k_0=48$; otherwise
$k_0\le(c+1)+3=c+4$. So $k_0\le\max(48,c+4)$, and Theorem~\ref{a10:L} gives every $k\ge k_0$. If
$c\le 39$, take the base $k_0=40\ge c+1$ in Theorem~\ref{a10:L}.
\end{proof}

\subsection*{One missing value; few edges}

\begin{theorem}[One missing value]\label{thm:V}\label{a10:V}
Let $\lambda$ be an integer with $1\le\lambda\le k-2$, and let $F$ be a flow of $\Ik(G)$ with no arc of size
$\lambda$. Then $F$ is joined, by moves of the form $-\lambda\chi_O$ with directed cycles $O$ of $G_F$, to a
flow with all sizes at most $k-2$. In particular $F$ descends.
\end{theorem}

\begin{proof}
\emph{Claim \textup{($*$)}. Let $F$ be any flow of $\Ik(G)$ and $1\le\lambda\le k-2$. Let $Y$ be an integer
flow of $G$ with values in $\{0,1\}$ in the orientation $G_F$, with $Y(e)=1$ on every top and $Y(e)=0$ on
every arc of value $\lambda$. Then $F$ is joined, by moves $-\lambda\chi_O$ with directed cycles $O$ of
$G_F$, to a flow with all sizes at most $k-2$.}

Proof of the claim. Use the reference orientation $G_F$, and write $v(e)=F(e)$, so $1\le v(e)\le k-1$. By
Lemma~\ref{lem:cycledec}~(b), $Y=\chi_{O_1}+\dots+\chi_{O_\nu}$ with pairwise
edge-disjoint directed cycles $O_1,\dots,O_\nu$ of $G_F$ \textup{(}$Y$ has values in $\{0,1\}$\textup{)}, and
every arc with $Y(e)=1$ is on exactly one of them. Put $F_r=F-\lambda\,(\chi_{O_1}+\dots+\chi_{O_r})$ for
$r=0,\dots,\nu$. An arc on one of $O_1,\dots,O_r$ has in $F_r$ the value $v(e)-\lambda$. It is not $0$,
because $Y(e)=1$ and so $v(e)\ne\lambda$. And $v(e)-\lambda\le k-1-\lambda\le k-2$, $\lambda-v(e)\le
\lambda-1\le k-3$. Every other arc keeps its value. So every $F_r$ is in $\Ik(G)$, and $F_r-F_{r-1}=
-\lambda\chi_{O_r}$ is a move. In $F_\nu$ an arc on some $O_r$ has a size at most $k-2$, and an arc on no
$O_r$ has $Y(e)=0$; so it is not a top of $F$, and its size $v(e)$ is at most $k-2$. This proves the claim.

Now let $F$ have no arc of size $\lambda$. In the orientation $G_F$ put $x(e)=F(e)/(k-1)$. Then $0<x(e)\le 1$, $x(e)=1$ exactly on the
tops, and $\partial x=0$. By Lemma~\ref{lem:rounding} there is $Y\colon E(G)\to\{0,1\}$ with $\partial Y=0$
and $Y(e)=1$ on every top. This $Y$ is an integer flow, and the condition on the arcs of value $\lambda$ is
empty. The claim gives the theorem.
\end{proof}

\begin{corollary}[Every size occurs]\label{cor:V1}\label{a10:V1}
Let $F$ be a flow of $\Ik(G)$ that does not descend. Then $F$, and every flow that is joined to $F$, has
arcs of every size $1,2,\dots,k-1$.
\end{corollary}

\begin{proof}
A flow joined to $F$ does not descend either. If it has no arc of a size $\lambda\le k-2$, it descends by
Theorem~\ref{a10:V}. If it has no arc of size $k-1$, it is in $\Ik[k-1](G)$, so it descends.
\end{proof}

\begin{corollary}[The cut for one size]\label{cor:V2}\label{a10:V2}
Let $1\le\lambda\le k-2$, and let $F$ be a flow of $\Ik(G)$ that is \emph{not} joined by moves of the form
$-\lambda\chi_O$, with directed cycles $O$ of $G_F$, to a flow with all sizes at most $k-2$. Then there is a
set $X$ of vertices with
\[
  \operatorname{out}_{k-1}(X)\ \ge\ \operatorname{in}(X)-\operatorname{in}_\lambda(X)+1
  \qquad\text{and}\qquad
  \lambda\cdot\operatorname{in}_\lambda(X)\ \ge\ k-1 .
\]
So at least $\lceil(k-1)/\lambda\rceil$ arcs of value $\lambda$ enter $X$.
\end{corollary}

\begin{proof}
On the arcs of $G_F$ put $l(e)=u(e)=1$ on the tops, $l(e)=u(e)=0$ on the arcs of value $\lambda$, and
$l(e)=0$, $u(e)=1$ on all other arcs \textup{(}a top does not have the value $\lambda\le k-2$\textup{)}. An
integer flow $Y$ with $l\le Y\le u$ is a flow as in Claim~($*$) of the proof of Theorem~\ref{a10:V}; the claim
would join $F$ by moves $-\lambda\chi_O$ to a flow with all sizes at most $k-2$. This is excluded. So by
Theorem~\ref{q:hoffman} some set $X$ has
\[
  (\text{sum of $l$ over the arcs that leave $X$})>(\text{sum of $u$ over the arcs that enter $X$}),
\]
that is $\operatorname{out}_{k-1}(X)>\operatorname{in}(X)-\operatorname{in}_\lambda(X)$. All values are in
$[1,k-1]$, and the flow out of $X$ is the flow into $X$:
\[
  (k-1)\operatorname{out}_{k-1}(X)\ \le\ \lambda\operatorname{in}_\lambda(X)+(k-1)\bigl(\operatorname{in}(X)
  -\operatorname{in}_\lambda(X)\bigr)\ \le\ \lambda\operatorname{in}_\lambda(X)+(k-1)\bigl(\operatorname{out}_{k-1}(X)-1\bigr).
\]
So $\lambda\operatorname{in}_\lambda(X)\ge k-1$.
\end{proof}

\begin{corollary}[The count of the edges]\label{cor:V3}\label{a10:V3}
Let $F$ be a flow of $\Ik(G)$ that does not descend. Then for every $\lambda$ with $1\le\lambda\le k-2$ the
flow $F$ has at least $\lceil(k-1)/\lambda\rceil$ arcs of size $\lambda$, and it has a top. So
$|E(G)|\ge 1+\sigma(k-1)$.
\end{corollary}

\begin{proof}
$F$ is not joined to any flow with all sizes at most $k-2$, because such a flow is in $\Ik[k-1](G)$.
Corollary~\ref{a10:V2} gives the arcs of size $\lambda$, for every $\lambda$. Arcs of different sizes are
different arcs. $F$ has a top, because $F$ is not in $\Ik[k-1](G)$. So
$|E(G)|\ge 1+\sum_{\lambda=1}^{k-2}\lceil(k-1)/\lambda\rceil=1+\sigma(k-1)$.
\end{proof}

\begin{corollary}[One level at a time]\label{cor:Citer}\label{a10:Citer}
Let $k_0\ge 3$, let $\Ik[k_0](G)$ be connected, and let $|E(G)|\le\sigma(k_0)$. Then $\Ik(G)$ and $\Mk(G)$
are connected for every $k\ge k_0$.
\end{corollary}

\begin{proof}
First, $\sigma(k+1)\ge\sigma(k)$ for $k\ge 2$: for $\lambda\le k-1$ the term $\lceil(k+1)/\lambda\rceil$ is
at least $\lceil k/\lambda\rceil$, and there is one more term. Induction on $k$; $k=k_0$ is the hypothesis.
Let $k>k_0$, and let $\Ik[k-1](G)$ be connected. If a flow of $\Ik(G)$ does not descend,
Corollary~\ref{a10:V3} gives $|E(G)|\ge 1+\sigma(k-1)\ge 1+\sigma(k_0)$, a contradiction. So every flow
descends, and Lemma~\ref{a10:level}~(b) gives the step. $\Mk(G)$: Lemma~\ref{a10:image}.
\end{proof}

\begin{corollary}[At most $189$ edges]\label{cor:C189}\label{a10:C189}
Let $G$ be a finite bridgeless loopless multigraph.
\begin{condlist}{(c)}
\item[\textup{(a)}] If $G$ has at most $189$ edges, then $\Ik(G)$ and $\Mk(G)$ are connected for every
  $k\ge 40$.
\item[\textup{(b)}] If $G$ has at most $235$ edges, then they are connected for every $k\ge 48$.
\item[\textup{(c)}] In general, they are connected for every $k\ge k_0$, for every base $k_0$ with
  $\sigma(k_0)\ge|E(G)|$.
\end{condlist}
\end{corollary}

\begin{proof}
(c) is Corollary~\ref{a10:Citer} with Theorem~\ref{thm:bases}. (a) and (b) are (c) with $\sigma(40)=189$ and
$\sigma(48)=235$. The terms $\lceil 40/\lambda\rceil$ and $\lceil 48/\lambda\rceil$ are:
\begin{center}\small
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}l|ccccccccccc@{}}
$\lambda$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$, $9$ & $10,\dots,13$ & $14,\dots,19$ &
  $20,\dots,39$\\
\hline
$\lceil 40/\lambda\rceil$ & $40$ & $20$ & $14$ & $10$ & $8$ & $7$ & $6$ & $5$ & $4$ & $3$ & $2$
\end{tabular}

\smallskip
\begin{tabular}{@{}l|cccccccccccc@{}}
$\lambda$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$, $9$ & $10$, $11$ & $12,\dots,15$ & $16,\dots,23$ &
  $24,\dots,47$\\
\hline
$\lceil 48/\lambda\rceil$ & $48$ & $24$ & $16$ & $12$ & $10$ & $8$ & $7$ & $6$ & $5$ & $4$ & $3$ & $2$
\end{tabular}
\end{center}
So $\sigma(40)=40+20+14+10+8+7+6+2\cdot 5+4\cdot 4+6\cdot 3+20\cdot 2=115+16+18+40=189$, and
$\sigma(48)=48+24+16+12+10+8+7+2\cdot 6+2\cdot 5+4\cdot 4+8\cdot 3+24\cdot 2=147+16+24+48=235$.
\end{proof}

\subsection*{Few vertices}

In this subsection $k\ge 4$. For a flow $F$ of $\Ik(G)$ let $\Phi(F)=\sum_e|F(e)|$, the sum of the sizes. A
\emph{failure} \textup{(}for $G$ and $k$\textup{)} is a component of $\Ik(G)$ that contains no flow of
$\Ik[k-1](G)$. Put
\[
  S(k)=\sum_{\lambda=2}^{k-2}\Bigl\lceil\frac{k-1}{\lambda}\Bigr\rceil=\sigma(k-1)-(k-1).
\]

\begin{lemma}[A potential]\label{lem:N1}\label{a10:N1}
Let $\mathcal{U}$ be a component of $\Ik(G)$, and let $F$ be a flow of $\mathcal{U}$ with the least $\Phi$ in
$\mathcal{U}$. Then there is a map $\theta\colon V(G)\to\Z$ such that for every arc $e$ of $G_F$ from $x$ to
$y$:
\begin{align*}
  \theta(y)-\theta(x)&=1&&\text{if $e$ is a middle arc;}\\
  \theta(y)-\theta(x)&\le 1&&\text{if $e$ is a $1$-arc;}\\
  \theta(y)-\theta(x)&\ge 1&&\text{if $e$ is a top.}
\end{align*}
\end{lemma}

\begin{proof}
Let $R$ be the directed multigraph on $V(G)$ with the following arcs and costs. Every arc $e$ of $G_F$ from
$x$ to $y$ gives an arc $x\to y$ of cost $+1$ if $F(e)\le k-2$, and an arc $y\to x$ of cost $-1$ if
$F(e)\ge 2$. A middle arc gives both.

\emph{Every directed cycle of $R$ has a cost of at least $0$.} Let $O$ be a directed cycle of $R$
\textup{(}distinct vertices; $R$ has no loop, because $G$ has none\textup{)}. If $O$ uses both arcs that
come from one arc $e$ of $G_F$, then after the first of them $O$ is at an end of $e$, and the only arc of
$O$ that leaves this vertex is the second one; so $O$ consists of these two arcs, and its cost is $0$.
Otherwise $O$ uses pairwise different edges of $G$ and passes pairwise different vertices, so it is a cycle
$C$ of $G$ with a direction \textup{(}two parallel edges give a cycle with $2$ edges\textup{)}. Put
$F'=F+\chi_C$, with $\chi_C$ read in $G_F$. If $O$ uses the arc $x\to y$ of $e$, then $C$ passes $e$ in its
direction and $F'(e)=F(e)+1\le k-1$. If $O$ uses the arc $y\to x$ of $e$, then $C$ passes $e$ against its
direction and $F'(e)=F(e)-1\ge 1$. All other values are equal. So $F'$ is in $\Ik(G)$, positive on $G_F$,
and adjacent to $F$; so $F'$ is in $\mathcal{U}$, and $\Phi(F')-\Phi(F)$ is the cost of $O$. Since $F$ has
the least $\Phi$ in $\mathcal{U}$, the cost is at least $0$.

\emph{The potential.} For a vertex $y$ let $\theta(y)$ be the least cost of a directed path of $R$ that ends
at $y$ \textup{(}the path with the one vertex $y$ and no arc has cost $0$; there are finitely many
paths\textup{)}. Let $x\to y$ be an arc of $R$ with cost $\kappa$, and let $P$ be a path that ends at $x$ with
cost $\theta(x)$. If $y$ is not on $P$, then $P$ followed by the arc is a path that ends at $y$, so
$\theta(y)\le\theta(x)+\kappa$. If $y$ is on $P$, let $P_1$ be the part of $P$ up to $y$ and $P_2$ the part
from $y$ to $x$. Then $P_2$ followed by the arc $x\to y$ is a directed cycle of $R$, so
$\operatorname{cost}(P_2)+\kappa\ge 0$, and $\theta(y)\le\operatorname{cost}(P_1)=\theta(x)-\operatorname{cost}
(P_2)\le\theta(x)+\kappa$. In both cases $\theta(y)\le\theta(x)+\kappa$.

An arc $e$ of $G_F$ from $x$ to $y$ with $F(e)\le k-2$ gives $\theta(y)-\theta(x)\le 1$. If $F(e)\ge 2$, the
arc $y\to x$ of cost $-1$ gives $\theta(x)\le\theta(y)-1$. A middle arc has both; a $1$-arc has the first
\textup{(}$1\le k-2$\textup{)}; a top has the second \textup{(}$k-1\ge 2$\textup{)}.
\end{proof}

\begin{lemma}[A forest of middle arcs]\label{lem:N2}\label{a10:N2}
Every component $\mathcal{U}$ of $\Ik(G)$ contains a flow $F^*$ that has the least $\Phi$ in $\mathcal{U}$ and
whose middle arcs contain no cycle of $G$.
\end{lemma}

\begin{proof}
Among the flows of $\mathcal{U}$ with the least $\Phi$, take a flow $F$ with the least number of middle arcs.
Suppose that $C$ is a cycle of $G$ all of whose edges are middle arcs of $F$. Give $C$ a direction, and take
$\theta$ from Lemma~\ref{a10:N1}. Every arc of $C$ has $\theta(y)-\theta(x)=1$. The sum of $\theta(y)-\theta(x)$
over the arcs that $C$ passes in their direction, minus the same sum over the arcs that $C$ passes against
their direction, is $0$, because it is a sum of differences of $\theta$ once round $C$. So $C$ passes as many
arcs in their direction as against it. $C$ has at least $2$ edges, so it passes at least one arc in its
direction.

Put $F_j=F+j\chi_C$ \textup{(}$\chi_C$ read in $G_F$\textup{)} for $j=0,1,2,\dots$, and let $j_0\ge 1$ be the
least $j$ such that $F_j$ has the value $1$ or $k-1$ on some arc of $C$. It exists, because the value of an
arc that $C$ passes in its direction grows by $1$ at every step. For $j<j_0$ all values of $F_j$ on $C$ are
in $[2,k-2]$, so all values of $F_{j_0}$ on $C$ are in $[1,k-1]$. The values outside $C$ do not change. So
$F_0,\dots,F_{j_0}$ are in $\Ik(G)$, all positive on $G_F$, and two consecutive ones differ by a move. Each step adds $1$ to the values of the arcs that $C$ passes in
their direction and subtracts $1$ from the values of the other arcs of $C$; there are as many arcs of the
first kind as of the second, so $\Phi(F_j)=\Phi(F)$ for $0\le j\le j_0$.
So $F_{j_0}$ is in $\mathcal{U}$ and has the least $\Phi$. Its middle arcs are among those of $F$, and an arc
of $C$ is not a middle arc of $F_{j_0}$. So $F_{j_0}$ has fewer middle arcs than $F$, a contradiction.
\end{proof}

\begin{theorem}[A failure needs many vertices]\label{thm:N}\label{a10:N}
Let $k\ge 4$, and let $\mathcal{U}$ be a failure for $G$ and $k$. Then
\[
  |V(G)|\ge 1+S(k)\qquad\text{and}\qquad|E(G)|\ge k+S(k).
\]
\end{theorem}

\begin{proof}
Take $F^*$ in $\mathcal{U}$ from Lemma~\ref{a10:N2}. Let $1\le\lambda\le k-2$. The flow $F^*$ is not joined to
any flow with all sizes at most $k-2$ \textup{(}such a flow is in $\Ik[k-1](G)$\textup{)}, in particular not
by moves $-\lambda\chi_O$ with directed cycles $O$ of $G_{F^*}$. By Corollary~\ref{a10:V2}, $F^*$ has at least $\lceil(k-1)/\lambda\rceil$ arcs of
size $\lambda$. For $2\le\lambda\le k-2$ these are middle arcs, and arcs of different sizes are different. So
$F^*$ has at least $S(k)$ middle arcs. They form a forest of $G$, which has at most $|V(G)|-1$ edges. So
$|V(G)|-1\ge S(k)$. For the edges: $F^*$ has in addition at least $k-1$ arcs of size $1$
\textup{(}$\lambda=1$\textup{)} and at least one top \textup{(}$F^*$ is not in $\Ik[k-1](G)$\textup{)}.
\end{proof}

\begin{corollary}[At most $149$ vertices]\label{cor:N149}\label{a10:N149}
Let $G$ be a finite bridgeless loopless multigraph with $n$ vertices.
\begin{condlist}{(d)}
\item[\textup{(a)}] If $n\le 149$, then $\Ik(G)$ and $\Mk(G)$ are connected for every $k\ge 40$
  \textup{(}with any number of edges\textup{)}. If $n\le 187$, they are connected for every $k\ge 48$.
\item[\textup{(b)}] They are connected for every $k\ge k_0$, for every base $k_0$ with
  $S(k_0+1)=\sigma(k_0)-k_0\ge n$.
\item[\textup{(c)}] $S(k_0+1)\ge k_0(\ln k_0-1)$ for every $k_0\ge 4$. So \textup{(b)} holds for every
  base $k_0$ with $k_0(\ln k_0-1)\ge n$.
\item[\textup{(d)}] If $n\ge 150$, they are connected for every $k\ge 2n/\ln n+4$.
\end{condlist}
\end{corollary}

\begin{proof}
First, $S(k+1)\ge S(k)$ for $k\ge 4$: $S(k+1)=\sum_{\lambda=2}^{k-1}\lceil k/\lambda\rceil$, every term
$\lceil k/\lambda\rceil$ with $\lambda\le k-2$ is at least $\lceil(k-1)/\lambda\rceil$, and there is one more
term.

(b) Induction on $k\ge k_0$; for $k=k_0$, $\Ik[k_0](G)$ is connected by Theorem~\ref{thm:bases}. Let
$k>k_0$, and let $\Ik[k-1](G)$ be connected. Then $S(k)\ge S(k_0+1)\ge n$, so by Theorem~\ref{a10:N} there
is no failure for $G$ and $k$: every flow of $\Ik(G)$ descends. Lemma~\ref{a10:level}~(b) gives the step,
and Lemma~\ref{a10:image} gives $\Mk(G)$.

(a) $S(41)=\sigma(40)-40=149$ and $S(49)=\sigma(48)-48=187$ \textup{(}Corollary~\ref{a10:C189}\textup{)}. Use
(b) with the bases $40$ and $48$.

(c) $S(k_0+1)=\sum_{\lambda=2}^{k_0-1}\lceil k_0/\lambda\rceil\ge k_0\bigl(\frac12+\dots+\frac1{k_0-1}\bigr)\ge
k_0(\ln k_0-1)$, because $1+\frac12+\dots+\frac1{k_0-1}\ge\int_1^{k_0}\frac{dx}{x}=\ln k_0$.

(d) Put $\eta=2n/\ln n$, and let $k_0$ be the least multiple of $4$ with $k_0\ge\eta$; so $k_0<\eta+4$. The
function $\xi/\ln\xi$ grows for $\xi\ge 3$, and $\ln 150<5.02$; so $\eta\ge 300/5.02>59$, and $k_0\ge 60$ is a
base. The function $\xi(\ln\xi-1)$ grows for $\xi\ge 1$, so $k_0(\ln k_0-1)\ge\eta(\ln\eta-1)$. And
$\eta(\ln\eta-1)\ge n$ means $2(\ln 2+\ln n-\ln\ln n-1)\ge\ln n$, that is
\[
  \ln n-2\ln\ln n\ \ge\ 2-2\ln 2 .
\]
Here $\ln n\ge\ln 150>5$. The function $\xi-2\ln\xi$ grows for $\xi>2$, and at $\xi=5$ it is $5-2\ln 5>1.7$,
while $2-2\ln 2<0.62$. So $k_0(\ln k_0-1)\ge n$, and (c) gives every $k\ge k_0$, in particular every
$k\ge\eta+4$.
\end{proof}

\subsection*{Short cycles}

In this subsection $F$ is a flow of $\Ik(G)$. A \emph{lift} of $F$ is a flow $\widetilde F$ of $\Ik(G)$ with
$\widetilde F=F$ modulo $k$ \textup{(}edge by edge\textup{)}. Let $\Psi(F)$ be the number of arcs of $G_F$ that
are $1$-arcs or tops. An edge $e$ is counted in $\Psi(F)$ if and only if $F(e)$ is $1$ or $-1$ modulo $k$; so
$\Psi(F)$ depends only on $F$ modulo $k$.

\emph{Residues.} Let $C$ be a cycle of $G$ with a direction. For an arc $e$ of $G_F$ on $C$ put $r(e)=F(e)$
if $C$ passes $e$ in its direction, and $r(e)=k-F(e)$ if $C$ passes $e$ against its direction. So
$1\le r(e)\le k-1$, and $r(e)$ is the value of $F$ on $e$ measured in the direction of $C$, taken modulo $k$.
It is the same for all lifts of $F$. If the direction of $C$ is reversed, $r(e)$ becomes $k-r(e)$. Write
$C_{<\lambda}$ and $C_{>\lambda}$ for the sets of the arcs $e$ of $C$ with $r(e)<\lambda$ and with
$r(e)>\lambda$. For a set $X$ of vertices and an arc $e$ of the cut of $X$ \textup{(}the edges with one end
in $X$\textup{)} put $r_X(e)=F(e)$ if $e$ leaves $X$ and $r_X(e)=k-F(e)$ if $e$ enters $X$. If $C$ passes the
arc $e$ of the cut \emph{into} $X$, then $r_X(e)=k-r(e)$; if $C$ passes $e$ \emph{out of} $X$, then
$r_X(e)=r(e)$. \textup{(}Check the four cases: $e$ in the direction of $C$ or against it, and $e$ entering or
leaving $X$ in $G_F$.\textup{)}

\begin{lemma}[Lifts]\label{lem:lifts}\label{a10:lifts}
\begin{condlist}{(b)}
\item[\textup{(a)}] The lifts of $F$ are exactly the flows $F-kY$, where $Y$ is an integer flow of $G$ with
  values in $\{0,1\}$ in the orientation $G_F$. All lifts of $F$ are joined to $F$.
\item[\textup{(b)}] For every set $X$ of vertices, $k\operatorname{in}(X)$ is the sum of $r_X(e)$ over the
  arcs $e$ of the cut of $X$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) Let $\widetilde F$ be a lift, read in $G_F$. On an arc $e$ the number $\widetilde F(e)$ is $F(e)$ modulo
$k$ and lies in $[-(k-1),k-1]\setminus\{0\}$; so it is $F(e)$ or $F(e)-k$. So $Y=(F-\widetilde F)/k$ is an
integer flow with values in $\{0,1\}$. Conversely, for such a $Y$ the flow $F-kY$ has on every arc the value
$F(e)$ in $[1,k-1]$ or $F(e)-k$ in $[-(k-1),-1]$; so it is a lift of $F$. The lifts of $F$ are the integer
lifts of the reduction of $F$ modulo $k$, so they are joined by Lemma~\ref{lem:fibres}.

(b) The flow out of $X$ is the flow into $X$. So the sum of $r_X$ is
$\sum_{e\text{ leaves }X}F(e)+\sum_{e\text{ enters }X}\bigl(k-F(e)\bigr)=k\operatorname{in}(X)$.
\end{proof}

\begin{theorem}[A step after a change of lift]\label{thm:R}\label{a10:R}
Let $C$ be a cycle of $G$ with a direction, and $\lambda$ an integer with $1\le\lambda\le k-1$ such that
$r(e)\ne\lambda$ for every arc $e$ of $C$. The following are equivalent:
\begin{condlist}{(ii)}
\item[\textup{(i)}] some lift $\widetilde F$ of $F$ has $\widetilde F-\lambda\chi_C$ in $\Ik(G)$;
\item[\textup{(ii)}] for every set $X$ of vertices, the number of arcs of $C_{<\lambda}$ that $C$ passes into
  $X$ is at most $\operatorname{in}(X)$.
\end{condlist}
If \textup{(i)} holds, then $F$ is joined to $\widetilde F-\lambda\chi_C$, and this flow is
$F-\lambda\chi_C$ modulo $k$.
\end{theorem}

\begin{proof}
Measure every value on an arc $e$ of $C$ in the direction of $C$. Measured so, $F$ has a value that is
$r(e)$ modulo $k$. A lift $\widetilde F$ has a value that is $r(e)$ modulo $k$ and whose absolute value is in
$[1,k-1]$; so it has the value $r(e)$ or $r(e)-k$. After the step it has $r(e)-\lambda$ or
$r(e)-k-\lambda$. The first number is not $0$ and lies in $[-(k-2),k-2]$. The second is negative, and it is
at least $-(k-1)$ exactly if $r(e)\ge\lambda+1$. The values outside $C$ do not change. So
$\widetilde F-\lambda\chi_C$ is in $\Ik(G)$ if and only if $\widetilde F$ has the value $r(e)$, measured in the
direction of $C$, on every arc $e$ of $C_{<\lambda}$.

Write $\widetilde F=F-kY$ as in Lemma~\ref{a10:lifts}~(a). Let $C^+$ be the set of the arcs of
$C_{<\lambda}$ that $C$ passes in their direction, and $C^-$ the set of those that $C$ passes against their
direction. On an arc of $C^+$, $F$ has the value $r(e)$ along $C$, and $\widetilde F$ has it if and only if
$Y(e)=0$. On an arc of $C^-$, $F$ has the value $-F(e)=r(e)-k$ along $C$, and $\widetilde F$ has the value
$r(e)$ if and only if $Y(e)=1$. So \textup{(i)} holds if and only if there is an integer flow $Y$ in $G_F$
with $l\le Y\le u$, where $l=u=0$ on $C^+$, $l=u=1$ on $C^-$, and $l=0$, $u=1$ on all other arcs. By
Theorem~\ref{q:hoffman} this holds if and only if for every $X$:
\[
  (\text{number of arcs of $C^-$ that leave $X$})\ \le\ \operatorname{in}(X)-(\text{number of arcs of $C^+$
  that enter $X$}).
\]
An arc of $C^-$ that leaves $X$ is passed by $C$ into $X$, and so is an arc of $C^+$ that enters $X$; and
every arc of $C_{<\lambda}$ that $C$ passes into $X$ is of one of these two kinds. So this is \textup{(ii)}.

The last sentence: $F$ is joined to $\widetilde F$ by Lemma~\ref{a10:lifts}~(a), and
$\widetilde F\to\widetilde F-\lambda\chi_C$ is a move.
\end{proof}

\begin{corollary}[A sufficient condition]\label{a10:R1}
Let $C$ and $\lambda$ be as in Theorem~\ref{a10:R}. If the sum of $r(e)-1$ over the arcs $e$ of
$C_{<\lambda}$ is less than $k$, then \textup{(ii)} of
Theorem~\ref{a10:R} holds. In particular \textup{(ii)} holds for $\lambda=1$ \textup{(}$C_{<1}$ is
empty\textup{)} and for $\lambda=2$ \textup{(}every arc of $C_{<2}$ has $r(e)=1$\textup{)}.
\end{corollary}

\begin{proof}
Fix $X$. The cycle $C$ passes arcs of the cut of $X$ into $X$ as often as out of $X$; say $j$ times each.
Let $j'$ of the $j$ arcs that $C$ passes into $X$ be in $C_{<\lambda}$. By Lemma~\ref{a10:lifts}~(b), and
because $r_X\ge 1$ on every arc of the cut,
\begin{align*}
  k\operatorname{in}(X)\ &\ge\sum_{\substack{e\in C_{<\lambda}\\ \text{passed into }X}}\bigl(k-r(e)\bigr)+(j-j')+j
  \ =\ j'k-\sum_{\substack{e\in C_{<\lambda}\\ \text{passed into }X}}\bigl(r(e)-1\bigr)+2(j-j')\\
  &\ge\ j'k-\sum_{e\in C_{<\lambda}}\bigl(r(e)-1\bigr)\ >\ j'k-k .
\end{align*}
\textup{(}The $j'$ arcs of $C_{<\lambda}$ passed into $X$ have $r_X=k-r(e)$; the other $j-j'$ arcs passed
into $X$, the $j$ arcs passed out of $X$, and the arcs of the cut that are not on $C$ have $r_X\ge 1$, so
they add at least $(j-j')+j$; and every term $r(e)-1$ is at least $0$.\textup{)} So $\operatorname{in}(X)>j'-1$, that is
$\operatorname{in}(X)\ge j'$.
\end{proof}

\begin{theorem}[The cleaning step]\label{thm:cut}\label{a10:clean}
Let $e_0$ be a $1$-arc or a top of $F$, and let $C$ be a cycle through $e_0$, directed so that $r(e_0)=1$
\textup{(}in the direction of a $1$-arc, against the direction of a top\textup{)}.
\begin{condlist}{(b)}
\item[\textup{(a)}] Let $\lambda$ be an integer with $3\le\lambda\le k-3$ such that no arc of $C$ has $r(e)$
  in $\{\lambda-1,\lambda,\lambda+1\}$, and such that the sum of $r(e)-1$ over $C_{<\lambda}$ is less than
  $k$, or the sum of $k-1-r(e)$ over $C_{>\lambda}$ is less than $k$. Then $F$ is joined to a flow $F'$ with
  $F'=F-\lambda\chi_C$ modulo $k$ and $\Psi(F')\le\Psi(F)-1$.
\item[\textup{(b)}] Let $h\ge 0$ be an integer with $3h^2<k$ and $6h+8<k$, and put
  $I_{\mathrm{low}}=[2,3h+4]$ and $I_{\mathrm{high}}=[k-3h-4,k-2]$ \textup{(}sets of integers; they are
  disjoint, because $3h+4<k-3h-4$\textup{)}. If at most $h$ arcs of $C$ have $r(e)$ in $I_{\mathrm{low}}$,
  or at most $h$ arcs of $C$ have $r(e)$ in $I_{\mathrm{high}}$, then $F$ is joined to a flow $F'$ with
  $\Psi(F')\le\Psi(F)-1$.
\end{condlist}
\end{theorem}

\begin{proof}
(a) First case: the sum over $C_{<\lambda}$ is less than $k$. No arc of $C$ has $r(e)=\lambda$. By
Theorem~\ref{a10:R} and Corollary~\ref{a10:R1}, $F$ is joined to $F'=\widetilde F-\lambda\chi_C$, which is
$F-\lambda\chi_C$ modulo $k$. Second case: the sum over $C_{>\lambda}$ is less than $k$. Let $C'$ be $C$
with the other direction; its residues are $k-r(e)$, none of them is $k-\lambda$, and $3\le k-\lambda\le
k-3$. The arcs with $k-r(e)<k-\lambda$ are the arcs of $C_{>\lambda}$, and the sum of $(k-r(e))-1$ over them
is less than $k$. Theorem~\ref{a10:R} and Corollary~\ref{a10:R1} for $C'$ and $k-\lambda$ give $F'$ joined to
$F$ with $F'=F-(k-\lambda)\chi_{C'}=F+(k-\lambda)\chi_C=F-\lambda\chi_C$ modulo $k$.

The count. An edge outside $C$ keeps its value modulo $k$. An arc $e$ of $C$ has in $F'$ the value
$r(e)-\lambda$ modulo $k$, measured in the direction of $C$. It is counted in $\Psi(F')$ if and only if
$r(e)-\lambda$ is $1$ or $-1$ modulo $k$. Since $r(e)-\lambda$ lies in $[4-k,k-4]$, this means
$r(e)=\lambda+1$ or $r(e)=\lambda-1$, which is excluded. So no edge of $C$ is counted in $\Psi(F')$, while
$e_0$ is counted in $\Psi(F)$.

(b) First case: at most $h$ arcs of $C$ have $r(e)$ in $I_{\mathrm{low}}$. Look at the $3h+1$ integers
$\lambda$ in $[3,3h+3]$. An arc with $r(e)$ in $I_{\mathrm{low}}$ has $r(e)$ in $\{\lambda-1,\lambda,
\lambda+1\}$ for at most $3$ of them. An arc with $r(e)=1$ or $r(e)\ge 3h+5$ has this for none of them,
because $\lambda-1\ge 2$ and $\lambda+1\le 3h+4$. So at most $3h$ values of $\lambda$ are excluded, and some
$\lambda$ in $[3,3h+3]$ has no arc of $C$ with $r(e)$ in $\{\lambda-1,\lambda,\lambda+1\}$. For this
$\lambda$, an arc of $C_{<\lambda}$ has $r(e)=1$, or $2\le r(e)\le\lambda-2$; the arcs of the second kind
have $r(e)$ in $I_{\mathrm{low}}$, so there are at most $h$ of them, each with $r(e)-1\le\lambda-3\le 3h$. So
the sum of $r(e)-1$ over $C_{<\lambda}$ is at most $3h^2<k$. And $3\le\lambda\le 3h+3\le k-3$, because
$6h+8<k$. Part~(a) applies.

Second case: at most $h$ arcs of $C$ have $r(e)$ in $I_{\mathrm{high}}$. Look at the $3h+1$ integers
$\lambda$ in $[k-3h-3,k-3]$. An arc with $r(e)=k-1$ or $r(e)\le k-3h-5$ has $r(e)$ in
$\{\lambda-1,\lambda,\lambda+1\}$ for none of them, because $\lambda+1\le k-2$ and $\lambda-1\ge k-3h-4$; an
arc with $r(e)$ in $I_{\mathrm{high}}$ for at most $3$. So some $\lambda$ has no arc of $C$ with $r(e)$ in
$\{\lambda-1,\lambda,\lambda+1\}$. An arc of $C_{>\lambda}$ has $r(e)=k-1$, or $\lambda+2\le r(e)\le k-2$;
the arcs of the second kind have $r(e)$ in $I_{\mathrm{high}}$, so there are at most $h$ of them, each with
$k-1-r(e)\le k-3-\lambda\le 3h$. So the sum of $k-1-r(e)$ over $C_{>\lambda}$ is at most $3h^2<k$. And
$k-3\ge\lambda\ge k-3h-3\ge 3$. Part~(a) applies.
\end{proof}

\begin{theorem}[Short cycles]\label{thm:SC}\label{a10:SC}
Let $h\ge 0$ be an integer with $3h^2<k$ and $6h+8<k$. If every edge of $G$ lies on a cycle of $G$ with at
most $2h+2$ edges, then every flow of $\Ik(G)$ is joined to a flow with all sizes in $[2,k-2]$. In particular
every flow of $\Ik(G)$ descends.
\end{theorem}

\begin{proof}
Induction on $\Psi(F)$. If $\Psi(F)=0$, then $F$ has no $1$-arc and no top. Otherwise take a $1$-arc or a top
$e_0$, and a cycle $C$ through $e_0$ with at most $2h+2$ edges, directed so that $r(e_0)=1$. The residue $1$
is in neither $I_{\mathrm{low}}$ nor $I_{\mathrm{high}}$. The other arcs of $C$ are at most $2h+1$, and the
two sets are disjoint; so one of them contains the residues of at most $h$ arcs of $C$.
Theorem~\ref{a10:clean}~(b) gives $F'$ joined to $F$ with $\Psi(F')<\Psi(F)$. A flow with all sizes in
$[2,k-2]$ is in $\Ik[k-1](G)$.
\end{proof}

\begin{corollary}[Every edge on a short cycle]\label{cor:SC1}\label{a10:SC1}
\begin{condlist}{(b)}
\item[\textup{(a)}] If every edge of $G$ lies on a cycle with at most $8$ edges, then every flow of $\Ik(G)$
  descends for every $k\ge 28$, and $\Ik(G)$ and $\Mk(G)$ are connected for every $k\ge 40$.
\item[\textup{(b)}] Let $h\ge 4$. If every edge of $G$ lies on a cycle with at most $2h+2$ edges, then
  $\Ik(G)$ and $\Mk(G)$ are connected for every $k\ge k_h$, where $k_h$ is the least multiple of $4$ with
  $k_h\ge 3h^2$ \textup{(}so $48\le k_h\le 3h^2+3$\textup{)}.
\end{condlist}
\end{corollary}

\begin{proof}
(a) Take $h=3$: $3h^2=27<k$ and $6h+8=26<k$ for $k\ge 28$, so Theorem~\ref{a10:SC} applies. $\Ik[40](G)$ is
connected by Theorem~\ref{thm:bases}. For $k\ge 41$, every flow of $\Ik(G)$ descends, and
Lemma~\ref{a10:level}~(b) gives every $k\ge 40$ by induction. $\Mk(G)$: Lemma~\ref{a10:image}.

(b) $k_h\ge 3\cdot 16=48$ is a multiple of $4$, so $\Ik[k_h](G)$ is connected by Theorem~\ref{thm:bases}.
For $k\ge k_h+1$: $3h^2\le k_h<k$, and $6h+8\le 3h^2<k$, because $3h^2-6h-8\ge 16$ for $h\ge 4$. So
Theorem~\ref{a10:SC} applies, and the induction is as in (a).
\end{proof}

Examples for (a): complete graphs on at least $3$ vertices \textup{(}every edge is on a triangle\textup{)},
complete bipartite graphs with at least $2$ vertices on each side and hypercubes of dimension at least $2$
\textup{(}every edge is on a cycle with $4$ edges\textup{)}, and every bridgeless loopless multigraph whose
cycles all have at most $8$ edges.

\begin{corollary}[Diameter]\label{cor:diam}\label{a10:diam}
Let $G$ be connected, with at least one edge, and let $\operatorname{diam}(G)$ be its diameter. Then every
edge of $G$ lies on a cycle with at most $2\operatorname{diam}(G)+1$ edges. So, if
$\operatorname{diam}(G)\le 3$, then $\Ik(G)$ and $\Mk(G)$ are connected for every $k\ge 40$; if
$\operatorname{diam}(G)\ge 4$, they are connected for every $k\ge k_{\operatorname{diam}(G)}$
\textup{(}Corollary~\ref{a10:SC1}~(b)\textup{)}.
\end{corollary}

\begin{proof}
Write $\operatorname{dist}$ for the distance in $G$, and $d_G=\operatorname{diam}(G)$. Let $e$ be an edge
with ends $x\ne y$.

\emph{Case 1: some vertex $w$ has $\operatorname{dist}(w,x)=\operatorname{dist}(w,y)=j$.} Then $j\le d_G$.
Take shortest paths $P$ from $w$ to $x$ and $P'$ from $w$ to $y$. Every vertex of a shortest path from $w$
has, as its distance from $w$, its position on the path. So $P$ does not contain $y$ \textup{(}$y$ has the
distance $j$, and the only vertex of $P$ with the distance $j$ is $x$\textup{)}, $P'$ does not contain $x$,
and neither path uses $e$. Let $z$ be the last vertex of $P$ that lies on $P'$ \textup{(}$w$ lies on
both\textup{)}; $z\ne x$, $z\ne y$. The part of $P$ from $z$ to $x$, the edge $e$, and the part of $P'$ from
$y$ back to $z$ form a cycle through $e$: the first part meets $P'$ only in $z$. It has at most $2j+1\le
2d_G+1$ edges.

\emph{Case 2: there is no such $w$.} Then $V(G)$ is the disjoint union of
$V_x=\{w:\operatorname{dist}(w,x)<\operatorname{dist}(w,y)\}$ and
$V_y=\{w:\operatorname{dist}(w,y)<\operatorname{dist}(w,x)\}$, and the two distances of a vertex differ by
exactly $1$, because $x$ and $y$ are adjacent. The edge $e$ is not a bridge, so $G-e$ has a path from $x$ in
$V_x$ to $y$ in $V_y$, and some edge $e'\ne e$ of this path joins a vertex $x_1$ in $V_x$ to a vertex $y_1$
in $V_y$. Now $\operatorname{dist}(y_1,y)+1=\operatorname{dist}(y_1,x)\le\operatorname{dist}(x_1,x)+1$ and
$\operatorname{dist}(x_1,x)+1=\operatorname{dist}(x_1,y)\le\operatorname{dist}(y_1,y)+1$; so
$\operatorname{dist}(x_1,x)=\operatorname{dist}(y_1,y)=i'$, and $i'+1=\operatorname{dist}(x_1,y)\le d_G$. A
shortest path from $x$ to $x_1$ stays in $V_x$: a vertex $z$ on it has
$\operatorname{dist}(z,y)\ge\operatorname{dist}(x_1,y)-\operatorname{dist}(z,x_1)=i'+1-(i'-\operatorname{dist}(z,x))
=\operatorname{dist}(z,x)+1$. In the same way a shortest path from $y_1$ to $y$ stays in $V_y$. These two paths,
with $e'$ and $e$, form a cycle through $e$ with $2i'+2\le 2d_G$ edges.

The rest: if $d_G\le 3$, every edge lies on a cycle with at most $7\le 8$ edges, and
Corollary~\ref{a10:SC1}~(a) applies. If $d_G\ge 4$, use Corollary~\ref{a10:SC1}~(b) with $h=d_G$, because
$2d_G+1\le 2d_G+2$.
\end{proof}

\begin{corollary}[All but a few edges on short cycles]\label{cor:SC2}\label{a10:SC2}
Let $h\ge 0$ be an integer with $3h^2<k$ and $6h+8<k$. Call an edge \emph{short} if it lies on a cycle with at
most $2h+2$ edges. An \emph{edge cut} is the set of the edges with one end in $X$ and one end outside $X$,
for a set $X$ of vertices.
\begin{condlist}{(c)}
\item[\textup{(a)}] Every flow of $\Ik(G)$ is joined to a flow $F'$ in which no short edge is a $1$-arc or a
  top.
\item[\textup{(b)}] If no edge cut of $G$ contains $k$ or more edges that are not short, then every flow of
  $\Ik(G)$ descends. This holds in particular if $G$ has at most $k-1$ edges that are not short.
\item[\textup{(c)}] If all edges of $G$ except at most $40$ lie on cycles with at most $8$ edges, then
  $\Ik(G)$ and $\Mk(G)$ are connected for every $k\ge 40$.
\end{condlist}
\end{corollary}

\begin{proof}
(a) As long as a short edge $e_0$ is a $1$-arc or a top, apply Theorem~\ref{a10:clean}~(b) with a cycle
through $e_0$ that has at most $2h+2$ edges, as in the proof of Theorem~\ref{a10:SC}. Every time $\Psi$ goes
down.

(b) Take $F'$ from (a). In this proof $\operatorname{in}$, $\operatorname{out}$ are counted in $G_{F'}$.
If $G_{F'}$ has an integer flow $T$ with $1\le T(e)\le k-2$ on every arc, then $T$ is in $\Ik[k-1](G)$ and
$G_T=G_{F'}$, so $T$ is joined to $F'$ by Lemma~\ref{a10:sameor}, and $F'$ descends. Otherwise, by
Theorem~\ref{q:hoffman} with $l=1$ and $u=k-2$ on all arcs, some set $X$ has
$\operatorname{out}(X)>(k-2)\operatorname{in}(X)$. Then $\operatorname{out}(X)\ge 1$, the flow out of $X$ is
positive, so is the flow into $X$, and $\operatorname{in}(X)\ge 1$; hence $\operatorname{out}(X)\ge k-1$.
Every arc that leaves $X$ and is not a $1$-arc has a value of at least $2$:
\[
  (k-1)\operatorname{in}(X)\ \ge\ \text{flow into }X\ =\ \text{flow out of }X\ \ge\ \operatorname{out}_1(X)
  +2\bigl(\operatorname{out}(X)-\operatorname{out}_1(X)\bigr).
\]
With $\operatorname{in}(X)\le(\operatorname{out}(X)-1)/(k-2)$ this gives
\begin{align*}
  \operatorname{out}_1(X)\ &\ge\ 2\operatorname{out}(X)-\frac{(k-1)(\operatorname{out}(X)-1)}{k-2}
  \ =\ \frac{(k-3)\operatorname{out}(X)+(k-1)}{k-2}\\
  &\ge\ \frac{(k-3)(k-1)+(k-1)}{k-2}\ =\ k-1 .
\end{align*}
Also the flow into $X$ is at least $\operatorname{out}(X)>(k-2)\operatorname{in}(X)$, so some arc that
enters $X$ has a value greater than $k-2$: it is a top. So the cut of $X$ contains at least $k$ arcs that are
$1$-arcs or tops of $F'$. By (a) none of them is short. This contradicts the hypothesis. So $F'$, and hence
every flow, descends.

(c) Take $h=3$. For every $k\ge 41$: $27<k$, $26<k$, and $G$ has at most $40\le k-1$ edges that are not
short; so by (b) every flow of $\Ik(G)$ descends. $\Ik[40](G)$ is connected by Theorem~\ref{thm:bases}.
Lemma~\ref{a10:level}~(b) and induction give every $k\ge 40$, and Lemma~\ref{a10:image} gives $\Mk(G)$.
\end{proof}

\subsection*{Remarks}

\begin{remark}[How the bounds compare]\label{a10:rem-compare}
The four kinds of bound do not compare in general. For a graph with a Hamiltonian cycle on $n$ vertices,
Theorem~\ref{a10:L}, with the base $k_0$ of the proof of Corollary~\ref{a10:pergraph}, gives every
$k\ge\max(48,4\lceil(n+1)/4\rceil)$, and Corollary~\ref{a10:pergraph} gives every $k\ge 40$ if $n\le 39$;
Corollary~\ref{a10:N149}~(d) gives every $k\ge 2n/\ln n+4$ for $n\ge 150$. A graph with many
vertices and only short cycles is better for Corollary~\ref{a10:pergraph} or~\ref{a10:SC1}. A graph with at
most $149$ vertices can have any number of edges, and a graph with at most $189$ edges can have a cycle with
more than $39$ edges. Corollary~\ref{a10:SC1} is a local condition: the graph can be as large as we like and
can have long cycles.
\end{remark}

\begin{remark}[Computations; not part of a proof]\label{a10:rem-computations}
No proof of this section uses a computer. The following values were computed by a short program, as a check
of the arithmetic only: $\sigma(52)=262$, $\sigma(56)=286$, $\sigma(60)=308$, $\sigma(100)=572$; and
$\sigma(k_0)-k_0=149$, $187$, $210$, $230$, $248$, $472$, $1085$ for $k_0=40$, $48$, $52$, $56$, $60$, $100$,
$200$. The least base $k_0\ge 48$ with $\sigma(k_0)-k_0\ge n$ \textup{(}Corollary~\ref{a10:N149}~(b)\textup{)}
is $188$ for $n=1000$, $1360$ for $n=10{,}000$, and $10{,}612$ for $n=100{,}000$.
\end{remark}

\section{The limits of the method}\label{a11:sec}

This section says where the method of this paper stops. It contains no new result. As in
Section~\ref{a0:sec}, ``$k$ is reached'' means that one of the results of this paper applies to $k$. We do not know a finite bridgeless loopless multigraph $G$ and an
integer $k\ge 6$ such that $\Ik(G)$ is not connected \textup{(}the modulus $5$ fails~\cite{EHLMNS}\textup{)}.

\subsection*{The bound \texorpdfstring{$40$}{40}}

Corollary~\ref{cor:i} needs $|A|\ge 10$ and $|B|\ge 4$. The reason is in the counts
\textup{(}Definition~\ref{def:counts}, Remark~\ref{rem:counts}\textup{)}: a thread has up to $3$ edges, so
the left sides of \Cone, \Ctwo, \Cthree{} can be $9$, $9$, $8$, and the left side of \Cfour{} can be $3$.
For $\Gam=\Z_k$ with $B=a\Z_k$ this means $k=ab\ge 40$. Theorem~\ref{thm:master} itself asks only $|A|\ge 8$
and counted frames; but no statement of this paper controls the frames of the good subgraphs that the
averaging step gives. So all results for all graphs have $k\ge 40$; for $6\le k<40$ the question for all graphs is open
\textup{(}Problem~\textup{(P1)} of Section~\ref{a12:sec}\textup{)}. For a group with $2A=0$ and $2B=0$, Part~II of~\cite{GoelS1} avoids these counts \textup{(}\cite[Theorem~13.1]{GoelS1}: $|A|\ge 8$
and any frame\textup{)} and reaches the order $32$ \cite[Corollary~13.2]{GoelS1}. This does not help
$\Z_k$: its elements $x$ with $2x=0$ form a subgroup with at most $2$ elements, so $\Z_k$ has no subgroup $B$ with
$2B=0$ and $|B|\ge 4$.

\subsection*{What a condition on the colouring would give}

Corollaries~\ref{cor:ii} and~\ref{cor:iii} are conditional \textup{(}Remark~\ref{rem:open}\textup{)}. Suppose
that every subdivision that the averaging step gives had a frame with \condS{} \textup{(}no pair consists of
two original edges whose threads both have $3$ edges\textup{)}. Then Corollary~\ref{cor:ii} would apply with
$|A|=9$. For $k=36=9\cdot 4$, the residues of $\pm 1$, $\pm 2$ and $\pm q$ for the divisors $q<36$ of $36$ form the
step system $\Sig=\{\pm 1,\pm 2,\pm 3,\pm 4,\pm 6,\pm 9,\pm 12,18\}$ of liftable elements
\textup{(}Lemma~\ref{lem:liftable}\textup{)}; modulo $9$ it gives every non-zero residue, so \RI{} holds with
walks of one step; $\SigB=\{9,18,27\}=B\setminus\{0\}$; and $\Z_{36}=\Z_4\times\Z_9$ with the generators $9$
and $4$ and the ratio $3/35<1/9$ gives \AVpp{} by Lemma~\ref{lem:AVG}. So the frame condition \condS{} would
give $k=36$. In the same way, a frame with \condNR{} \textup{(}no free thread with $3$ edges\textup{)} would,
by Corollary~\ref{cor:iii}, give $k=30=10\cdot 3$ \textup{(}$\SigA$ is all of $\Z_{10}\setminus\{0\}$,
$\SigB=\{10,20\}$, $\Z_{30}=\Z_2\times\Z_{15}$, ratio $2/29$\textup{)} and $k=36=12\cdot 3$ \textup{(}$\SigA$
misses only $\pm 5$, Lemma~\ref{a5:lem:twononsteps}; $\SigB=\{12,24\}$; ratio $2/35$\textup{)}.
In a graph without cycles with at most $5$ edges, Lemma~\ref{lem:extraction}~(b) gives a good subgraph
\textup{(}a vertex-minimal dense subgraph\textup{)} with the properties \textup{(X2)}--\textup{(X4)},
which limit the threads with $3$ edges; they do not give \condS{} or \condNR{}. So $k=30$ and
$k=36$ remain open.

\subsection*{The modulus \texorpdfstring{$44$}{44} and \texorpdfstring{$4p$}{4p} with \texorpdfstring{$p\le 11$}{p <= 11}}

The only split $44=ab$ with $a\ge 10$ and $b\ge 4$ is $a=11$, $b=4$. The liftable steps of
Section~\ref{a1:sec} give $\SigA=\{\pm 1,\pm 2,\pm 4\}$ in $\Z_{11}$, and the deletion of the six neighbours
of $0$ isolates $0$; so \RI{} fails \textup{(}Remark~\ref{a5:rem:limits}\textup{)}. The double step of
Section~\ref{a6:sec} replaces \RI{} for $k=4p$, but its walk lemma needs the count $12<p$
\textup{(}Remark~\ref{a6:rem:where}\textup{)}; so it does not reach $4p$ with $p\le 11$, that is $8$, $12$,
$20$, $28$ and $44$. And $44$ is not a product of two coprime admitted factors. So $\Ik[44](G)$ is not
reached. The modular graph $\Mk[44](G)$ is connected for every bridgeless $G$
\textup{(}Theorem~\ref{thm:G10}\textup{)}; whether this implies the connectivity of $\Ik[44](G)$ is a case of
Problem~2.6 of~\cite{EHLMNS}.

\subsection*{Primes and prime powers}

Every result of Sections~\ref{a5:sec}--\ref{a9:sec} for all graphs uses a factorization of $k$.
Theorem~\ref{thm:Z} needs $k=ab$ with $a,b\ge 2$; Lemma~\ref{lem:AVG} needs a product of two non-trivial
groups; the guarded moves of Section~\ref{a8:sec} need two coprime factors. So no prime $k$ is reached for
all graphs \textup{(}Corollary~\ref{a9:cor:table}~(a)\textup{)}. For a prime $k$, Section~\ref{a10:sec} gives the
connectivity only for single graphs, from a base on.

A cyclic group of prime-power order is not a product of two non-trivial groups, so Lemma~\ref{lem:AVG} does
not apply to $\Z_{p^e}$. Section~\ref{a7:sec} replaces it by the flattening of valuations; the proof of
Theorem~\ref{thm:pp} needs $e\ge 6$ \textup{(}Remark~\ref{a7:rem}: for $p=2$, Lemma~\ref{lem:VF4} needs $e-2\ge 4$, the count needs
$|A|=2^{e-2}\ge 10$, and \RI{} needs $2(e-2)-2\ge 6$;
for an odd $p$, Lemma~\ref{lem:Zb} needs a divisor of $p^{e-4}$ strictly between $1$ and $p^{e-4}$\textup{)}.
So $p^e$ with $e\le 5$ is not reached; for example $81$, $125$ and $243$ are not reached.

\subsection*{Two prime factors}

For $k=pq$ with different primes, Criterion~\ref{crit:F10} does not apply, because it needs a composite
factor $b$. Theorem~\ref{thm:twocoord} needs factors with one-value avoidance, and the lemmas of
Section~\ref{a8:sec} give it for a prime only from $43$ on. For the modular graph alone, more moduli are known:
for coprime $a\ge 10$ and $b\ge 4$, Theorem~\ref{thm:master} gives the connectivity of $\Mk(G)$
\textup{(}Remark~\ref{a8:rem:master}\textup{)}; but for primes $p,q\ge 5$ the liftable steps that
Section~\ref{a1:sec} provides in $B=p\Z_k$ are only $\pm p$, so \RII{} fails, and Theorem~\ref{thm:Z} does not give $\Ik(G)$.

\subsection*{One graph}

The bounds of Section~\ref{a10:sec} depend on $G$: on its longest cycle, its number of edges or of
vertices, or its short cycles. They do not give one bound for all graphs beyond the bases; in particular
they do not give every $k\ge 41$ for all graphs.

\section{Open problems}\label{a12:sec}

We end with the questions that this paper leaves open. We know no finite bridgeless loopless multigraph $G$ and
no $k\ge 6$ for which $\Ik(G)$ or $\Mk(G)$ is not connected.

\begin{condlist}{(P3)}
\item[\textup{(P1)}] \emph{The least modulus.} Is $\Ik[6](G)$ connected for every finite bridgeless loopless
  multigraph $G$? Is there any $k$ with $6\le k<40$ with this property? The modulus $5$
  fails~\cite[Theorem~3.4]{EHLMNS}.
\item[\textup{(P2)}] \emph{All moduli from $40$ on.} Is $\Ik(G)$ connected for every $k\ge 40$ and every such
  $G$? The moduli from $41$ to $47$ are not reached, and no prime is reached
  \textup{(}Proposition~\ref{prop:omega3}, Corollary~\ref{a9:cor:table} and Section~\ref{a11:sec}\textup{)}. For $k=44$ the graph $\Mk[44](G)$ is connected
  \textup{(}Theorem~\ref{thm:G10}\textup{)}, and the question for $\Ik[44](G)$ is a case of Problem~2.6
  of~\cite{EHLMNS}.
\item[\textup{(P3)}] \emph{Small groups.} What is the least order $n\ge 6$ of a finite abelian group $\Gam$
  such that $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$? By \cite[Corollary~13.2]{GoelS1}
  it is at most $32$. Is $\Fl(G,\Z_6)$ connected for every such $G$? We ask for $n\ge 6$ for these
  reasons. A group with at most two elements has at most one nowhere-zero flow on $G$. For order $3$, orient
  $K_{3,3}$ from one side to the other: its only nowhere-zero $\Z_3$-flows are the two constant flows, which
  differ on all nine edges and hence are not adjacent. Neither group of order $4$, nor the group of order $5$,
  has the property~\cite[Sections~2.4, 3 and~4]{EHLMNS}. By~\cite[Theorem~5.1]{CLSWX}, for each fixed abelian
  group $\Gam$ of order at least five it suffices to test this connectivity on simple, $2$-connected,
  $3$-edge-connected cubic graphs. For $\F_2^3$ and $\F_2^4$, Part~II of~\cite{GoelS1} proves the connectivity for every
  $4$-edge-connected $G$ \cite[Theorem~13.3]{GoelS1}, and for every $G$ whose components have at
  most $44$, respectively $19022$, vertices of odd degree \cite[Theorems~22.1 and~28.6]{GoelS1}.
\end{condlist}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\appendix

\providecommand{\TC}{\ensuremath{\mathrm{TC3}}}
\providecommand{\twoC}{\ensuremath{\mathrm{2C}}}

\section{The closure lemma of Jaeger, Linial, Payan and Tarsi}\label{app:sec}

This appendix proves the two facts on truncated cubic $3$-edge-connected graphs that Section~\ref{a2:sec}
uses: every such graph has a well colouring \textup{(}Lemma~\ref{app:wellcolouring}\textup{)}, and a well
colouring gives a closure sequence of cycles \textup{(}Lemmas~\ref{app:closureseq}
and~\ref{app:closure}\textup{)}. Both are results of Jaeger, Linial, Payan and Tarsi~\cite{JLPT}: the
generation and the colouring are \cite[Lemmas~3.2 and~3.3, pp.~175 and~177]{JLPT}, and the closure sequence is
the observation at the start of the proof of their Theorem~3.2 \cite[p.~179]{JLPT}. The proofs are written out in full. This appendix contains no new result.

\subsection*{Definitions and counts}\label{app:defs}

\TC{} is the class of the truncated cubic $3$-edge-connected graphs of Definition~\ref{a2:tc}: the graphs
$Q=Q^+-v$, where $Q^+$ is a cubic $3$-edge-connected graph on at least four vertices and $v$ is a vertex of
$Q^+$. The words $2$-join, $2$-constructible, $2$-construction, stage, node and operand are those of
Definition~\ref{a2:twoC}, and \twoC{} is the class of the $2$-constructible graphs. Graphs can have
parallel edges \textup{(}a $2$-constructible graph often has them\textup{)}.

\begin{definition}[Well colouring]\label{app:wellcoloured}
Let $Q$ be a graph in which every edge is blue or red. A \emph{red component} of $Q$ is a component of the
graph with the vertex set $V(Q)$ and the red edges. $Q/\red$ is the graph whose vertices are the red
components of $Q$ and whose edges are the blue edges of $Q$; the ends of a blue edge in $Q/\red$ are the red
components of its two ends. The colouring is a \emph{well colouring} if
\begin{condlist}{(ii)}
\item[\textup{(i)}] the blue edges form a spanning tree of $Q$, and
\item[\textup{(ii)}] $Q/\red$ is $2$-constructible.
\end{condlist}
This is the notion of Definition~\ref{def:frame}~\textup{(F1)}.
\end{definition}

\begin{lemma}[Counts]\label{app:count}
\begin{condlist}{(a)}
\item[\textup{(a)}] Let $Q=Q^+-v$ be in \TC, with $n$ vertices. Then $Q^+$ and $Q$ are simple graphs, $Q$ is
  connected, $n$ is odd, $Q$ has $3(n-1)/2$ edges, exactly three vertices of $Q$ have degree $2$
  \textup{(}the neighbours of $v$\textup{)}, and all other vertices of $Q$ have degree $3$. The smallest
  graph of \TC{} is the triangle \textup{(}$Q^+=K_4$\textup{)}.
\item[\textup{(b)}] Let $U_0$ be a graph on $j$ vertices with a $2$-construction. Then $U_0$ is connected,
  has no loop, and has $2(j-1)$ edges. Two stages are disjoint, or one is a subgraph of the other. Every edge
  of $U_0$ is an edge of exactly one node. Every stage $U$ is an induced subgraph of $U_0$, and the edges of
  $U$ are the edges of the nodes that are subgraphs of $U$.
\item[\textup{(c)}] In a well coloured graph no blue edge has both ends in one red component. If a graph of
  \TC{} with $n$ vertices is well coloured and has $j$ red components, then $2(j-1)=n-1$, and the red edges
  form a forest.
\end{condlist}
\end{lemma}

\begin{proof}
(a) A loop at a vertex $x$ of the cubic graph $Q^+$ makes the third edge at $x$ a bridge. Two parallel edges
with the ends $x$, $y$ leave at most $2$ edges between $\{x,y\}$ and the other vertices, and there are other
vertices because $Q^+$ has at least four. Both are impossible in a $3$-edge-connected graph. So $Q^+$ is
simple, and $Q$ is simple. A cubic graph has an even number of vertices, so $n=|V(Q^+)|-1$ is odd, and $Q$
has $3(n+1)/2-3=3(n-1)/2$ edges. The three neighbours of $v$ are different; they lose one edge, and no other
vertex does. If $Q$ had more than one component, one of them would get at most one of the three edges at
$v$; this edge alone, or no edge, would separate it from the rest of $Q^+$. So $Q$ is connected.

(b) Induction on the $2$-construction. For one vertex all is clear. Let $U_0$ be the $2$-join of $U'_0$ and
$U''_0$, with $j'$ and $j''$ vertices. The two graphs are connected and disjoint, and a new edge joins them;
so $U_0$ is connected. A new edge has its ends in two different graphs, so it is no loop. The number of
edges is $2(j'-1)+2(j''-1)+2=2(j-1)$. The stages other than $U_0$ are the stages of $U'_0$ and the stages of
$U''_0$; the first are subgraphs of $U'_0$ and the second are subgraphs of $U''_0$. This gives the statement
on two stages, and the statements on the edges. Let $U\ne U_0$ be a stage, say a stage of $U'_0$, and let
$t$ be an edge of $U_0$ with both ends in $V(U)$. Then $t$ is not a new edge and not an edge of $U''_0$. So
$t$ is an edge of $U'_0$, and by induction it is an edge of $U$.

(c) A blue edge with both ends in one red component is a loop of $Q/\red$; by (b) there is none. Let $Q$ be
in \TC. By (b), $Q/\red$ has $2(j-1)$ edges. They are the blue edges, and the blue spanning tree has $n-1$
edges. So $2(j-1)=n-1$. By (a) there are $3(n-1)/2-(n-1)=(n-1)/2=n-j$ red edges. A graph with $n$ vertices,
$j$ components and $n-j$ edges is a forest.
\end{proof}

\smallskip
\noindent\textbf{The graphs of the stages.} Let $Q$ be a graph with a well colouring and with a
$2$-construction of $Q/\red$. For a stage $U$ let $V_U$ be the union of the red components that are the
vertices of $U$, and let $Q_U$ be the subgraph of $Q$ induced on $V_U$. We call $Q_U$ the \emph{graph of
$U$}. For $U=Q/\red$ it is $Q$.

\begin{lemma}[The graphs of the stages]\label{app:operands}
Let $Q$ be a graph with a well colouring and with a $2$-construction of $Q/\red$, and let $U$ be a stage.
\begin{condlist}{(a)}
\item[\textup{(a)}] The edges of $Q_U$ are the red edges with both ends in $V_U$ and the edges of the nodes
  that are subgraphs of $U$.
\item[\textup{(b)}] $Q_U$ is connected.
\item[\textup{(c)}] If $U$ is a node with the operands $U'$, $U''$ and the two edges $t_1$, $t_2$, then
  $V_U$ is the disjoint union of $V_{U'}$ and $V_{U''}$, each of $t_1$, $t_2$ has one end in $V_{U'}$ and one
  end in $V_{U''}$, and $E(Q_U)=E(Q_{U'})\cup E(Q_{U''})\cup\{t_1,t_2\}$.
\end{condlist}
\end{lemma}

\begin{proof}
(a) A red edge has both ends in one red component. A blue edge with both ends in $V_U$ is an edge of $Q/\red$
whose two ends are vertices of $U$. By Lemma~\ref{app:count}~(b), $U$ is an induced subgraph of $Q/\red$, so
this edge is an edge of $U$, and the edges of $U$ are the edges of the nodes that are subgraphs of $U$.

(c) follows from (a) and Lemma~\ref{app:count}~(b).

(b) Induction on the $2$-construction. If $U$ has one vertex, $Q_U$ is one red component with its red edges.
If $U$ is a node, then $Q_{U'}$ and $Q_{U''}$ are connected, and $t_1$ joins them.
\end{proof}

\smallskip
\noindent\textbf{Two operations.} Let $Q'$ and $Q''$ be disjoint graphs, and let $d$ be $2$ or $3$.
\begin{itemize}
\item[--] A \emph{$d$-sticking} of $Q'$ and $Q''$: $z$ is a vertex of $Q'$ of degree $d$ with the edges
  $t_1,\dots,t_d$, and $z_1,\dots,z_d$ are $d$ different vertices of degree $2$ of $Q''$. The result is the
  graph $(Q'-z)\cup Q''$ in which every $t_i$ keeps its end in $Q'-z$ and gets $z_i$ as its other end.
\item[--] A \emph{growing} of $Q'$ at an edge $y_1y_2$ and a vertex $x'$ of degree $2$: put a new vertex
  $y$ on the edge $y_1y_2$ \textup{(}the edge becomes the path $y_1,y,y_2$\textup{)}, and add a new vertex
  $x$ with two edges, to $x'$ and to $y$.
\end{itemize}

\subsection*{Generation}\label{app:generation-sec}

\begin{lemma}[Generation]\label{lem:A2}\label{app:generation}
Every graph $Q$ of \TC{} other than the triangle is a $3$-sticking or a $2$-sticking of two graphs of \TC{}
with fewer vertices, or a growing of a graph of \TC{} with fewer vertices.
\end{lemma}

\begin{proof}
Let $Q=Q^+-v$, and let $Q$ be not the triangle. Then $|V(Q^+)|\ge 6$.

\smallskip
\textsc{Case 1}: $V(Q^+)$ is the disjoint union of two sets $V_1$, $V_2$ with $|V_1|,|V_2|\ge 2$ and with
exactly three edges between $V_1$ and $V_2$.
\begin{itemize}
\item[(1a)] The three edges are pairwise disjoint. Suppose that a vertex $x$ of $V_1$ meets two or three of
  them \textup{(}the same for $V_2$\textup{)}. Move $x$ to the other side. Then $2$ or $0$ edges join the two
  sides, and both sides are non-empty because $|V_1|\ge 2$. This is impossible.
\item[(1b)] $|V_i|$ is odd: three times $|V_i|$ is twice the number of edges inside $V_i$, plus $3$. So
  $|V_i|\ge 3$.
\item[(1c)] Let $Q^+/V_2$ be the graph obtained from $Q^+$ by the identification of all vertices of $V_2$ to
  one new vertex and the deletion of the edges inside $V_2$. The new vertex has degree $3$ \textup{(}the
  three edges between $V_1$ and $V_2$\textup{)}, and every other vertex keeps its degree $3$. Put
  $Q_1^+=Q^+/V_2$ and $Q_2^+=Q^+/V_1$. Both graphs are cubic. They are $3$-edge-connected: a partition of
  the vertex set of $Q_1^+$ into two non-empty sets gives such a partition of $V(Q^+)$ with the same edges
  between the two sets \textup{(}put $V_2$ on the side of the new vertex\textup{)}; the same for $Q_2^+$.
  They have $|V_i|+1\ge 4$ vertices.
\end{itemize}
By symmetry let $v$ be in $V_1$, and let $z$ be the vertex of $Q_1^+$ that comes from $V_2$. Put
$Q'=Q_1^+-v$, and let $Q''$ be the subgraph of $Q^+$ induced on $V_2$; this is $Q_2^+$ minus the vertex that
comes from $V_1$. Both are in \TC. The vertices of degree $2$ of $Q''$ are the three ends in $V_2$ of the
edges between $V_1$ and $V_2$. By (1a), at most one of these three edges is at $v$.
\begin{itemize}
\item[--] No one is at $v$: then $z$ has degree $3$ in $Q'$, and $Q$ is the $3$-sticking of $Q'$ and $Q''$
  at $z$.
\item[--] One of them is at $v$; let $y'$ be its end in $V_2$: then $z$ has degree $2$ in $Q'$, and $Q$ is
  the $2$-sticking of $Q'$ and $Q''$ at $z$. The two edges of $z$ go to two of the three vertices of degree
  $2$ of $Q''$; the third one is $y'$.
\end{itemize}
$Q'$ has $|V_1|$ vertices and $Q''$ has $|V_2|$ vertices. $Q$ has $|V_1|+|V_2|-1$ vertices; by (1b) this is
more than each of the two numbers.

\smallskip
\textsc{Case 2}: there is no such pair $V_1$, $V_2$. Then $Q^+$ has no triangle: exactly three edges leave a
triangle of a simple cubic graph, and $|V(Q^+)|\ge 6$, so a triangle would give a pair as in Case~1. Let $x$
be a neighbour of $v$, and $xy$ an edge of $Q$. In $Q^+$ the neighbours of $x$ are $v$, $y$, $x'$, and the
neighbours of $y$ are $x$, $y_1$, $y_2$. Because $Q^+$ is simple and has no triangle, $v$, $x'$, $y_1$, $y_2$
are four different vertices, and they are different from $x$ and $y$. Let $\widehat{Q}^{+}$ be the graph
obtained from $Q^+$ by the deletion of the edge $xy$ and the suppression of $x$ and $y$: the path
$v,x,x'$ becomes a new edge $vx'$, and the path $y_1,y,y_2$ becomes a new edge $y_1y_2$.

\textsc{Claim}: $\widehat{Q}^{+}$ is cubic and $3$-edge-connected, and it has $|V(Q^+)|-2\ge 4$ vertices.

\emph{Proof of the claim.} $\widehat{Q}^{+}$ is cubic by its construction. Suppose that $V(\widehat{Q}^{+})$
is the disjoint union of two non-empty sets $V'$, $V''$ such that the set $E^*$ of the edges between them has
at most $2$ elements \textup{(}$E^*$ can be empty\textup{)}. Put $x$ back: on the side of $v$ and $x'$ if
they are on the same side; on any side if the edge $vx'$ is in $E^*$ \textup{(}then exactly one of the edges
$vx$, $xx'$ joins the two sides, in the place of $vx'$\textup{)}. Do the same for $y$ with $y_1$, $y_2$. This
is a partition of $V(Q^+)$ into two non-empty sets, and the number of edges of $Q^+$ between them is $|E^*|$
if $x$ and $y$ are on the same side, and $|E^*|+1$ if they are not.

If $vx'$ or $y_1y_2$ is in $E^*$, we can choose the sides such that $x$ and $y$ are together. Then at most
$2$ edges of $Q^+$ join the two sides: impossible. In the other case $x$ and $y$ have no choice. If they are
on the same side, again at most $2$ edges join the sides: impossible. If they are on different sides and
$|E^*|\le 1$, at most $2$ edges join the sides: impossible. If they are on different sides and $|E^*|=2$,
exactly three edges join the sides, and the sides contain $\{x,v,x'\}$ and $\{y,y_1,y_2\}$: a pair as in
Case~1, which does not exist.

So $\widehat{Q}^{+}$ is connected \textup{(}$E^*$ empty\textup{)} and $3$-edge-connected. This proves the
claim.

\smallskip
The vertex $v$ is a vertex of $\widehat{Q}^{+}$, so $\widehat{Q}=\widehat{Q}^{+}-v$ is in \TC. The vertex
$x'$ is a neighbour of $v$ in $\widehat{Q}^{+}$, so it has degree $2$ in $\widehat{Q}$. And $y_1y_2$ is an
edge of $\widehat{Q}$, because $y_1$ and $y_2$ are not $v$. The graph $Q$ is the growing of $\widehat{Q}$ at
the edge $y_1y_2$ and the vertex $x'$, with the new vertices $y$ and $x$. $\widehat{Q}$ has two vertices
fewer than $Q$.
\end{proof}

\subsection*{Well colouring}\label{app:wellcolouring-sec}

\begin{lemma}[Well colouring]\label{lem:A3}\label{app:wellcolouring}
Every graph of \TC{} has a well colouring.
\end{lemma}

\begin{proof}
Induction on the number of vertices. By Lemma~\ref{app:generation} it is enough to show three things: the
triangle has a well colouring; a graph of \TC{} that is a sticking of two well coloured graphs of \TC{} has a
well colouring; a graph of \TC{} that is a growing of a well coloured graph of \TC{} has a well colouring.

\smallskip
\textsc{Triangle}. Colour two edges blue and one edge red. The blue edges form a spanning tree. There are
two red components, and the two blue edges join them: $Q/\red$ is the $2$-join of two single vertices.

\smallskip
\textsc{Sticking}. Let $Q'$ and $Q''$ in \TC{} be well coloured, with the blue trees $T'$ and $T''$. Let
$Q$ be the $d$-sticking of $Q'$ and $Q''$ at $z$, with the edges $t_1,\dots,t_d$ of $z$ and their new ends
$z_1,\dots,z_d$. Keep all colours.

(i) The blue edges of $Q$ are the edges of $T'$ and of $T''$; the edges of $T'$ at $z$ have a new end. Their
number is $(|V(Q')|-1)+(|V(Q'')|-1)=|V(Q)|-1$. The tree $T''$ connects $V(Q'')$. Every component of $T'-z$
contains a neighbour of $z$ in $T'$, and the edge from this neighbour to $z$ ends now in $V(Q'')$. So the
blue edges form a connected spanning subgraph of $Q$ with $|V(Q)|-1$ edges: a spanning tree.

(ii) Let $\Omega$ be the red component of $z$ in $Q'$; it is a vertex of $Q'/\red$. By
Lemma~\ref{app:count}~(c) the red edges of $Q'$ form a forest. So $\Omega$ without $z$ is the disjoint union
of trees $\Omega_i$, one for every \emph{red} edge $t_i$ at $z$; the end of $t_i$ other than $z$ is in
$\Omega_i$. \textup{(}If no edge at $z$ is red, then $\Omega=\{z\}$ and there is no $\Omega_i$.\textup{)}
In $Q$, a red edge $t_i$ joins $\Omega_i$ to the red component of $z_i$ in $Q''$, and a blue edge $t_i$ is a
blue edge at the red component of $z_i$. All other red components of $Q'$ and of $Q''$ are not changed. So
the red components of $Q$ are: the red components of $Q'$ other than $\Omega$; and the red components of
$Q''$, some of them enlarged by trees $\Omega_i$. An edge of $Q'/\red$ at $\Omega$ is a blue edge of $Q'$
with one end in $\Omega$. This end is $z$ or a vertex of some $\Omega_i$. In both cases the edge ends now in
a red component that comes from $Q''$. Its other end is a vertex of $Q'/\red$ other than $\Omega$, because
$Q'/\red$ has no loop. So $Q/\red$ is obtained in this way: take $Q'/\red$ without the vertex $\Omega$, and
$Q''/\red$, and every edge of $Q'/\red$ at $\Omega$, with its end $\Omega$ moved to some vertex of
$Q''/\red$.

It remains to show that such a graph is $2$-constructible. \textsc{Claim}: let $U_a$ and $U_b$ be disjoint
$2$-constructible graphs and $\omega$ a vertex of $U_a$; let $U$ be obtained from $U_a$ without $\omega$,
from $U_b$, and from every edge of $U_a$ at $\omega$, with its end $\omega$ moved to some vertex of $U_b$.
Then $U$ is $2$-constructible. Proof by induction on a $2$-construction of $U_a$. If $U_a$ has only the
vertex $\omega$, then $U=U_b$. If $U_a$ is the $2$-join of $U'_a$ and $U''_a$ and $\omega$ is in $U'_a$,
make the same change in $U'_a$; by induction the result $U'$ is $2$-constructible. Each of the two new edges
of the $2$-join has one end in $U''_a$ and one end in $U'_a$; if this end was $\omega$, it is now a vertex of
$U_b$, which is in $U'$. So $U$ is the $2$-join of $U'$ and $U''_a$. This proves the claim. So $Q$ is well
coloured.

\smallskip
\textsc{Growing}. Let $Q'$ in \TC{} be well coloured with the blue tree $T'$, and let $Q$ be the growing of
$Q'$ at the edge $y_1y_2$ and the vertex $x'$, with the new vertices $y$ and $x$. Colour the edges $xx'$ and
$xy$ blue. Keep the colours of the old edges other than $y_1y_2$.

\emph{The edge $y_1y_2$ is red.} Colour $y_1y$ and $yy_2$ red. The blue edges are those of $T'$, and $xx'$,
and $xy$: a spanning tree of $Q$ \textup{(}$x$ hangs on $x'$, and $y$ hangs on $x$\textup{)}. The vertex $y$
is now in the red component of $y_1$ and $y_2$, and $x$ is a new red component with one vertex. So $Q/\red$
is $Q'/\red$ and one new vertex $x$ with two edges, to the red components of $x'$ and of $y$: a $2$-join of
$Q'/\red$ and a single vertex.

\emph{The edge $y_1y_2$ is blue.} $T'$ without the edge $y_1y_2$ has two components, $T'_1$ with $y_1$ and
$T'_2$ with $y_2$. If $x'$ is in $T'_1$, colour $yy_2$ blue and $y_1y$ red. If $x'$ is in $T'_2$, colour
$y_1y$ blue and $yy_2$ red. Look at the first case; the second one is the same with $y_1$ and $y_2$
exchanged. The number of blue edges is $(|V(Q')|-1)-1+3=|V(Q)|-1$, and the blue edges connect $V(Q)$: $T'_1$,
then the path $x',x,y,y_2$, then $T'_2$. So they form a spanning tree. The vertex $y$ is in the red
component of its red neighbour $y_1$. The vertices $y_1$ and $y_2$ are in different red components of $Q'$,
by Lemma~\ref{app:count}~(c). So the blue edge $yy_2$ joins the same two red components that $y_1y_2$
joined. And $x$ is a new red component with one vertex and with two blue edges. Again $Q/\red$ is a $2$-join
of $Q'/\red$ and a single vertex.

In all cases $Q$ is well coloured.
\end{proof}

\subsection*{From a 2-construction to a closure sequence}\label{app:closure-sec}

\begin{lemma}[Closure sequence]\label{lem:A4}\label{app:closureseq}
Let $Q$ be a graph with a well colouring and with a $2$-construction of $Q/\red$. Number the nodes
$1,\dots,s$ such that every node comes after all nodes that are subgraphs of its two operands. Then there are
cycles $C_1,\dots,C_s$ of $Q$ such that, for every $i$, the cycle $C_i$ contains the two edges of the node
$i$, and all other edges of $C_i$ are red edges or edges of nodes with a smaller number. So, with the set $R$
of the red edges,
\[
  E(Q)=R\cup E(C_1)\cup\dots\cup E(C_s),
\]
and each $C_i$ has at most two edges outside $R\cup E(C_1)\cup\dots\cup E(C_{i-1})$.
\textup{(}Here it is not used that the red edges form a forest.\textup{)}
\end{lemma}

\begin{proof}
Let $i$ be a node with the operands $U'$, $U''$ and the edges $t_1$, $t_2$. By
Lemma~\ref{app:operands}~(b),~(c) the graphs $Q_{U'}$ and $Q_{U''}$ are connected and disjoint, and each of
$t_1$, $t_2$ has one end in each of them. Take a path of $Q_{U'}$ between the ends of $t_1$ and $t_2$ in
$V_{U'}$, and a path of $Q_{U''}$ between their ends in $V_{U''}$; a path can have length $0$. The two paths
with $t_1$ and $t_2$ form a cycle $C_i$. \textup{(}If both paths have length $0$, it is the cycle of length
$2$ with the edges $t_1$, $t_2$.\textup{)} By Lemma~\ref{app:operands}~(a), an edge of $Q_{U'}$ or of
$Q_{U''}$ is red, or it is an edge of a node that is a subgraph of $U'$ or of $U''$; such a node has a number
$h<i$, and its edges are on $C_h$. By Lemma~\ref{app:count}~(b) every blue edge is an edge of a node, so it
is on one of the cycles.
\end{proof}

\begin{lemma}[The closure lemma]\label{lem:A}\label{app:closure}
Let $Q$ be a truncated cubic $3$-edge-connected graph. Then $Q$ has a spanning tree $T_0$ and cycles
$C_1,\dots,C_s$ such that, with $R=E(Q)\setminus E(T_0)$,
\[
  E(Q)=R\cup E(C_1)\cup\dots\cup E(C_s),
\]
and each $C_i$ has at most two edges outside $R\cup E(C_1)\cup\dots\cup E(C_{i-1})$.
\end{lemma}

\begin{proof}
Lemma~\ref{app:wellcolouring} gives a well colouring of $Q$. Let $T_0$ be the tree of the blue edges; then
$R$ is the set of the red edges. Take a $2$-construction of $Q/\red$ and number its nodes as in
Lemma~\ref{app:closureseq}. This lemma gives the cycles.
\end{proof}

\begin{remark}[How the closure sequence is used]\label{app:reverse}
In the words of~\cite{JLPT}, Lemma~\ref{app:closure} says that $Q$ is the $2$-closure of the spanning
subgraph with the edge set $R$. For $i=1,\dots,s$ let $N_i$ be the set of the edges of $C_i$ outside
$R\cup E(C_1)\cup\dots\cup E(C_{i-1})$. The sets $N_i$ are disjoint, each has at most two edges, and their
union is $E(T_0)$. For a group $A$ and elements $x_1,\dots,x_s$ of $A$, the value of the $A$-flow
$x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ on an edge of $N_i$ does not depend on $x_1,\dots,x_{i-1}$. So the
coefficients can be chosen in the order $x_s,\dots,x_1$: when $x_i$ is chosen, the values on $N_i$ are
final, and every value that is forbidden on an edge of $N_i$ forbids one value of $x_i$. This is the reverse
choice.

For a frame \textup{(}Definition~\ref{def:frame}\textup{)}, the official cycles of
Lemma~\ref{lem:official} are a sequence as in Lemma~\ref{app:closureseq}, with $N_i=\{e_i,f_i\}$; they are
fixed by the frame, and they have the additional property \textup{(O4)}.
\end{remark}

\section*{Discussion}
This version corrects one sentence in the proof of Proposition~\ref{prop:omega3}, for $k=105$: the earlier
version listed $35$ among the factors smaller than $28$, but $35=5\cdot 7$ is an admitted factor. The conclusion
stands, since each coprime split $3\cdot 35$, $5\cdot 21$, $7\cdot 15$ of $105$ has a factor smaller than $28$. No
other mathematical statement changed.

Three directions stay open (Section~\ref{a12:sec}). \emph{The least modulus.} $\Ik(G)$ and $\Mk(G)$ are connected
for $k=40$, $k=48$ and every multiple of $4$ from $52$ on, and the modulus $5$ fails~\cite[Theorem~3.4]{EHLMNS};
whether $\Ik[6](G)$ is connected for every $G$ is unknown. \emph{All moduli from $40$ on.} For $\Ik(G)$ the
moduli from $41$ to $47$ and the primes are not reached; for $k=44$ the graph $\Mk[44](G)$ is connected
(Theorem~\ref{thm:G10}). \emph{Small groups.}
The least order $n\ge 6$ of a finite abelian group whose flow graphs are all connected is at most
$32$~\cite[Corollary~13.2]{GoelS1}; for $\F_2^3$ and $\F_2^4$ the connectivity is proved only for some graphs:
every $4$-edge-connected $G$~\cite[Theorem~13.3]{GoelS1}, and every $G$ whose components have at most $44$,
respectively $19022$, vertices of odd degree~\cite[Theorems~22.1 and~28.6]{GoelS1}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}